\documentclass[11pt]{article}
\usepackage[a4paper,left=27mm,right=27mm,top=25mm,bottom=25mm]{geometry}
\ifdefined\UseLegacyTextSymbols\UseLegacyTextSymbols\fi
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,needspace,enumitem,xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\newcommand{\FlohrChecksURL}{https://github.com/Doctorfm98/Flohr-in-Algebras-Type-A/blob/fea748ee852b2600b727399844f3c950222ee209/Flohr-certificates-v2.zip}
\newcommand{\FlohrChecksArchive}{%
  \href{\FlohrChecksURL}{\texttt{Flohr-certificates-v2.zip}}}
\allowdisplaybreaks
\hypersetup{bookmarksdepth=3,pdftitle={Flohr Algebras of type A II: Near-group categories and ribbon equivalences},pdfauthor={David E. Evans and Andrew Riesen}}
\makeatletter
\newcommand{\equationalias}[2]{\AtEndDocument{%
  \ifcsdef{r@#2}{\begingroup
    \csletcs{series@alias@value}{r@#2}%
    \immediate\write\@auxout{\string\newlabel{#1}{\unexpanded\expandafter{\series@alias@value}}}%
  \endgroup}{}}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{criterion}{Proposition}
\newtheorem*{consequence}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\FPdim}{\operatorname{FPdim}}
\newcommand{\Dim}{\operatorname{Dim}}
\newcommand{\Cent}{\operatorname{Cent}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\rib}{\mathrm{rib}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\cR}{\mathcal R}
\newcommand{\cP}{\mathcal P}

\newcommand{\cF}{\mathcal F}

\newcommand{\tC}{\widetilde{\mathcal C}}
\newcommand{\one}{\mathbf 1}

\newcommand{\Id}{\operatorname{Id}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Ga}{\Gamma}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Fun}{\operatorname{Fun}}
\renewcommand{\Vec}{\mathrm{Vec}}
\newcommand{\Oc}{\mathcal O}
\newcommand{\Hc}{\mathcal H}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\src}[1]{\texttt{\detokenize{#1}}}

\setlist[enumerate]{itemsep=3pt,topsep=5pt,parsep=0pt}
\title{\LARGE Flohr Algebras of type $A$~II:\\[1pt]
       Near-group categories and ribbon equivalences}
\author{David E. Evans \and Andrew Riesen}
\date{16 December 2026}
\newcommand{\minorheading}[1]{\par\addvspace{3.25ex plus 1ex minus .2ex}%
  \noindent\textbf{#1}\quad\ignorespaces}
\begin{document}
\maketitle
\begin{abstract}
We determine the ribbon categories $\Rep(V_{N,k})$ of the Flohr algebras of
type $A_{N-1}$ for $N\ge2$ and $k\ge3$. The conformal embedding of Part~I
makes the lattice vertex algebra $V_{\sqrt{k-2}\,A_{N-1}}$ a commutative
algebra object $A$ in $\Rep(V_{N,k})$. We call the
category of all right $A$-modules the lattice boundary. We reconstruct the
boundary from the cyclic near-group subcategories of the simple roots and the
central lifts of their invertible objects. The local $A$-modules lift to the
Drinfeld centre of the boundary, where their centralizer is ribbon~equivalent to
$\Rep(V_{N,k})$. In $\Rep(V_{N,3})$ the centralizer of the simple currents is the
Drinfeld centre of the Yang--Lee realization of the type-$A_{N-1}$
Fibonacci--Hecke category. For these Yang--Lee centres and their positive Galois
conjugates we compute ranks and modular data and give a product formula for state
space dimensions in every genus.
\end{abstract}

\tableofcontents

\section{Introduction}\label{main:B1}

In Part~I \cite{PartI} we constructed the vertex operator algebras $V_{N,k}$, proved their
strong rationality and determined their simple modules and modular data. By the
Verlinde formula the modular matrices determine the multiplicities in a tensor
product of two simples. Fix bases for the corresponding spaces of intertwining
operators. In a product of three simples we obtain two bases according as we
decompose the first two factors or the last two. How can we determine the change
of basis?

We use the conformal embedding constructed in Part~I,
\[
             V_{N,k}\ \subset\ V_{\sqrt{k-2}\,A_{N-1}},
             \qquad N\ge2,\quad k\ge3 .
\]
In Part~I we also determined which simple $V_{N,k}$-modules occur on restricting
modules for the lattice vertex algebra. For $V_{3,4}$ these account for $15$ of
the $54$ simples.

What becomes of the other $39$? Regard the lattice vertex algebra as a commutative
algebra object $A$ in $\Rep(V_{N,k})$. Its local modules are the lattice modules.
A local simple $U$ occurs in $A\otimes X$ precisely when the simple $X$ occurs in
$U|_{V_{N,k}}$. Thus for each of the other $39$ simples the free module $A\otimes
X$ has only nonlocal summands.

We call the category of all right $A$-modules, with tensor product over $A$, the
\emph{lattice boundary}. The inverse braiding gives each local module a
half-braiding in the boundary. The resulting pointed subcategory of its Drinfeld
centre has centralizer ribbon equivalent to $\Rep(V_{N,k})$. We must therefore
determine the tensor structure of the boundary and this central lift.

\subsection{The lattice boundary and its centre}\label{sec:category}

Put $r=N-1$, $M=k-2$, $Q=A_r$, $P=Q^*$ and $W=S_N$. We call
$M$ the mass. The \emph{slots} are the $N$ coordinates on $\Z^N$, in which $Q$ is
the sum-zero lattice. The roots have squared length two and $\rho$ is the Weyl
vector. Write $t>1$ for the solution of $t+t^{-1}=k$
and $P_W(u)=\sum_{w\in W}u^{\ell(w)}$, where $\ell$ is the
length for the simple transpositions. In the notation of
Part~I, with $P^+$ the dominant weights, the
diagonal extension is
\[
 V=V_{N,k}=\bigoplus_{\lambda\in P^+\cap Q}L(\lambda,\lambda)
                 \subset U_{M,r}=V_{\sqrt M Q}.
\]
Here $L(\lambda,\mu)$ is a completely degenerate module of the
principal $W$-algebra of $\mathfrak{sl}_N$ at shifted level $t$.
The lattice Hamiltonian is $L_0^{\rm lat}-(\sqrt M\rho)(0)$.
In Theorem~\ref{thm:cutinduction} the lowest vector of the $\lambda$-summand
begins with $e^{-\sqrt M\lambda}$. Further charges increase by $\sqrt M$ times
sums of positive roots. This fixes the sign of the charge labels.

Write $\cR=\Rep V$, $A=U_{M,r}|_V$ and
$\mathcal B=\cR_A$. The tensor unit of $\mathcal B$ is $A$.
The algebra $A$ is connected \'etale, and the local modules,
that is, the modules whose action is unchanged by double
braiding with $A$, form the category
\[
 \mathcal B^{\rm loc}=\cR_A^0=\cP_{M,r},
 \qquad U_g=V_{\sqrt M Q+g/\sqrt M},\qquad g\in G=P/MQ
\]
by Corollary~\ref{cor:H2fromH1}. We call $g$ the charge of $U_g$. For $X\in\cR$ let
$F_A(X)=A\otimes X$ with the right action given by the braiding.
The assertion about the $39$ modules follows from
\[
 \Hom_{\mathcal B}(F_A(X),U_g)
                \cong \Hom_{\cR}(X,U_g|_V).
\]
The object $U_g$ has self-braiding, categorical dimension and
twist, respectively,
\[
 q_M(g)=e^{\pi i(g,g)/M},\qquad
 d_\rho(g)=e^{-2\pi i(\rho,g)},\qquad
 \theta_\rho(g)=d_\rho(g)q_M(g)
 \qquad\text{(Proposition~\ref{prop:PMQ}).}
\]
Since $2\rho\in Q$, the dimension is a sign. We use $\rev$
for the reverse ribbon category. In particular, the local
category enters the following equivalence with both braiding
and twist reversed.
By a marking here we mean the normalized embedding of Part~I together with the
labels $g$ and the central lift of the $U_g$.
We also use $\mathcal C$ for $\cR$ when discussing modules
over a commutative algebra. In the next theorem $I$ denotes
the right adjoint of the forgetful functor from the centre.

\begin{theorem}[The centre of the lattice boundary]
\label{thm:actual-relative-centre}
Put $\mathcal C=\Rep(V_{N,M+2})$, $A=U_{M,r}|_V$ with the preceding marking, and
$\mathcal B=\mathcal C_A$. There is a
ribbon equivalence
\begin{equation}\label{eq:actual-relative-centre}
 \Xi:Z(\mathcal B)\ \simeq_\rib\
       \mathcal C\boxtimes\cP_{M,N-1}^{\rev}.
\end{equation}
The central lift of the local lattice modules is the second
factor. Consequently
\[
 \mathcal C\simeq_\rib
 \Cent_{Z(\mathcal B)}(\cP_{M,N-1}^{\rev}).
\]
Under this identification the forgetful functor is
\[
 \Phi(X\boxtimes U_g)=F_A(X)\otimes_A U_g,
 \qquad F_A(X)=A\otimes X.
\]
If $I$ is its right adjoint, then
\begin{equation}\label{eq:actual-lattice-induced-unit}
 I(\one)=\bigoplus_{g\in P/MQ}
                  (U_{-g}|_{V_{N,M+2}})\boxtimes U_g .
\end{equation}
Tensoring by the second pointed factor acts freely on
$\Irr Z(\mathcal B)$, with orbit set canonically identified with
$\Irr\mathcal C$.
\end{theorem}
\begin{proof}
The canonical extension is connected \'etale and its local category
is the marked pointed ribbon category $\cP_{M,N-1}$ by
Corollary~\ref{cor:H2fromH1}. The algebra $A$ has trivial
twist and nonzero categorical dimension by the Frobenius normalization
in Part~I following that corollary. The induced spherical trace is
\[
 \tr_{\mathcal B}(f)=\frac{\tr_{\mathcal C}(f)}{\dim_{\mathcal C}A}
 \qquad(f\in\End_{\mathcal B}X),
\]
with the underlying map on the right
\cite[Definition~2.3 and the ensuing discussion]{NSWg}. Indeed the dimension formula on simples gives this trace formula by taking ordinary matrix traces on the multiplicity spaces.
The extension-centre theorem
\cite[Corollary~3.30 and Remark~3.31]{DMNO} gives the braided
equivalence in \eqref{eq:actual-relative-centre}. To check the pivot,
the free image of $X$ has dimension $\dim_{\mathcal C}X$ by the
trace formula, and the local image has its prescribed dimension
$d_\rho(g)$. Dimensions in the centre are computed after forgetting.
The two pivotal structures therefore agree on every simple pair,
since their ratio is a tensor automorphism of the identity and all
simple dimensions are nonzero. This proves ribbon compatibility.
The two central functors use the braiding and inverse braiding,
respectively. Hence the marked local lift is the second factor,
and the displayed forgetful functor follows from their construction.
The two factors are nondegenerate, so centralizing the second one
recovers the first.

For a simple $X\in\mathcal C$, free--forgetful adjunction and the
invertibility of $U_g$ give
\[
 \Hom_{\mathcal B}(F_A(X)\otimes_A U_g,\one)
 \cong\Hom_{\mathcal B}(F_A(X),U_{-g})
 \cong\Hom_{\mathcal C}(X,U_{-g}|_V).
\]
These are exactly the multiplicities in
\eqref{eq:actual-lattice-induced-unit}. On simple pairs $(X,g)$,
the pointed factor acts by translation of $g$. Its action is free
and its orbits are indexed by $X$.
\end{proof}

\subsection{The two Fibonacci--Hecke categories at mass one}

There is a second centralizer in the case $k=3$. The simple
currents $M_a$ of Theorem~\ref{thm:KL}, $a\in P/Q$, then form
a nondegenerate pointed subcategory of $\cR$. Its centralizer
is a Drinfeld centre in its own right.

For the construction allow arbitrary mass $M$. The currents grade $\mathcal B$ by
$P/Q$, with $\deg U_g=g+Q$. Write $\mathcal B_0$ for the neutral component
($\mathcal B^0$ in Part~III). Its local charges form $T=\ker(G\to P/Q)=Q/MQ$. For
each simple root $\alpha_i$, the rank-one embedding of Section~\ref{main:B2} takes
the unique noninvertible neutral simple to a self-dual simple $Y_i\in\mathcal B_0$
satisfying
\[
        Y_i^2=\bigoplus_{a\in\Z/M}U_{a\alpha_i}\ \oplus\ M Y_i.
\]
Here and below we suppress $\otimes_A$ in products of boundary
objects. For $M=1$ this becomes $Y_i^2=\one\oplus Y_i$.
The two possible categorical dimensions are $\varphi$ and $-\varphi^{-1}$,
where $\varphi=(1+\sqrt5)/2$. The trace induced by the lattice
inclusion gives the latter.

He and Liu classified fusion categories generated by Fibonacci
objects \cite{h3-HL}. For the simple centres associated with
connected ADE diagrams they asked for uniform ranks, modular
data and realizations \cite[\S6]{HeLiuSimple}. Distinct generators commute
precisely at nonadjacent vertices. Write $\cF^-_r,\cF^+_r$ for their type-$A_r$
Fibonacci--Hecke categories with Yang--Lee and Fibonacci generators respectively.
We prove
\[
  \mathcal B_0\simeq\cF^-_r,\qquad
  \Rep(V_{N,3})\simeq_{\rib}\cP_{1,r}\boxtimes Z(\cF^-_r).
\]
For $N=3$ the $q^{1/4}$ term of the transformed vacuum character $\eta(\tau)^2\ch
V_{3,3}(-1/\tau)$ rules out commuting generators. The interval embeddings of
Section~\ref{main:B2} apply this calculation to every adjacent pair.
This proves the equivalences without the comparison of
associators in Sections~\ref{main:B5} and~\ref{main:B6}.

In particular the rank of either centre is
\[
      [z^N]\prod_{j\ge1}\frac{(1-z^j)^2}{1-3z^j+z^{2j}} .
\]
We restrict the Fourier transforms of Part~I to the vacuum fibre for monodromy
with the simple currents and remove the pointed factor. The vacuum row factors
over primitive periodic orbits of $(u,v)\mapsto(v,3v-u)$ on $(\R/\Z)^2$.
This gives the dimensions of the spaces of states in every genus
and the spectra of Dehn twists about simple closed curves
(Theorem~\ref{thm:centre-fourier} and
Corollary~\ref{cor:centre-surfaces}). The vertex algebra gives
the Yang--Lee centre as a full ribbon subcategory. We obtain
the positive centre by Galois conjugation of the tensor category.

\subsection{The fusion ring and the simple roots}\label{sec:boundary-ambiguity}

For arbitrary mass the $Y_i$ generate $\mathcal B_0$. Identify $T$ with the
vectors in $(\Z/M)^N$ of coordinate sum zero. A simple of $\mathcal B_0$ is
specified by a permutation $w\in S_N$ and a coset of $H_w=(1-w)(\Z/M)^N$ in $T$.
The group $T$ acts by
translation on the cosets. If $c(w)$ counts the cycles, including
fixed points, the orbit has $M^{c(w)-1}$ elements. In the notation
of Section~\ref{paperII:sec:boundary-ring}, Corollary~\ref{cont:actualR2}
gives the based rings
\[
 K_0(\mathcal B_0)\cong R_M(A_r),\qquad
 K_0(\mathcal B)\cong\Z[G]\otimes_{\Z[T]}R_M(A_r)=:\widetilde R_M(A_r).
\]
For $V_{3,4}$ the six permutations give $4+3\cdot2+2=12$
neutral simples. The full boundary has three components and
hence $36$ simples. Of these, $|P/2Q|=12$ are local. Only
$|Q/2Q|=4$ are both local and neutral.

Even the ring presents a difficulty. For $N=3$ the $M$ summands $Z_j$ of
$Y_1Y_2Y_1$ form the orbit of the longest permutation, with stabilizer the
highest-root line $\langle\alpha_1+\alpha_2\rangle$. Number them by $j\in\Z/M$ so
that $\alpha_1$ adds one. With the origin of Theorem~\ref{prop:charge-sixpoint},
the contribution of this orbit to $Z_jZ_l$ is
\[
 M\sum_a Z_a+M Z_{j+l}.
\]
For $M=3$ the coefficients of $Z_0,Z_1,Z_2$ in $Z_0^2$ are
therefore $(6,3,3)$. Replacing the displayed sum by
$(M+1)\sum_a Z_a$ gives $(4,4,4)$ instead. All the products
by the simple roots remain unchanged.

In fact the replacement gives another associative based ring.
The charges $T$ are central by their half-braidings. In the decomposition over
their characters $\chi$, the difference vanishes at the trivial character and at
those nontrivial on the highest-root line. For each
remaining character the block has basis $e_\chi,z=e_\chi Z_0$,
where $e_\chi$ is the character idempotent. The relation
$z^2=M e_\chi+Mz$ becomes $z^2=M e_\chi$. Both blocks are
associative. The modification preserves positivity of the
structure constants, the involution and the coefficient of the
unit in every product, as well as Frobenius--Perron dimensions and the six-point
vacuum multiplicities, including that of $(Y_1Y_2)^3$.

The projective action of the common stabilizer on $\Hom(\one,Z_0 Z_0 Z_j^*)$
distinguishes the products
(Theorem~\ref{prop:charge-sixpoint}). In higher rank formal
codegrees settle the four-slot case. Restriction to proper
parabolics determines the other coefficients without a trace hypothesis on the
idempotents in the parabolic subrings
(Theorems~\ref{h3:r2:four} and~\ref{h3:r2:intrinsic}).

\paragraph*{A categorical obstruction to the alternative.}
The example concerns based rings. For $M\equiv2\pmod4$ one
can already rule out the alternative by a dimension argument.
Each affected block gives two one-dimensional characters
$\chi'$ extending $\chi$, with $\chi'(Z_0)=\pm\sqrt M$.
In the formal codegree $\sum_b\chi'(b)\chi'(b^*)$, the $M^2$
invertibles contribute $M^2$ and the $M$ translates of $Z_0$
contribute $M$ each. The character vanishes on all other basis elements. For a spherical
categorification of global dimension $M^2P_{S_3}(t^{\pm1})$
the ratio of this dimension to $2M^2$ would be the dimension
of a simple in its centre \cite[Theorem~2.13]{h3-Ostrik}.
Since $P_{S_3}(t)=(M+3)t(1+t)$, the norm of either ratio is
$(M+3)^2(M+4)/4$, which is not an integer in these masses.
This obstruction alone leaves open the individual coefficients
in the Fourier blocks with basis $e_\chi,e_\chi Z_0$.

\subsection{From the root categories to the associator}

Even the complete multiplication table leaves the question
with which we began. For example, on the two simple objects
of the category of $\Z/2$-graded vector spaces one can multiply
the associator by $(-1)^{abc}$ in degrees $a,b,c$. The pentagon
still holds. A normalized change of bases on products of two
simples leaves the sign on the triple $(1,1,1)$ unchanged.

For each $i$ the objects $U_{a\alpha_i}$ and $Y_i$ form a
cyclic near-group category. We keep its tensor structure, its
spherical trace and the central lifts of its charges. In
particular we know the change of basis on $Y_i^3$ and the
maps which pass a charge through $Y_i$. For adjacent roots
the words $s_i s_j s_i$ and $s_j s_i s_j$ in the simple reflections represent the
same permutation. The products $Y_iY_jY_i$ and $Y_jY_iY_j$ each have $M$ distinct
simple summands. Comparing them requires a
map on each of these summands. The maps on the separate root
categories determine the comparison up to the changes of bases
described in Theorem~\ref{h3:two:realization}.

The difficulty in extending a comparison from two roots to
three is that a change of bases on one root affects both pairs
containing it. We use the regular action. Left multiplication
commutes with each of the right root actions by associativity.
We express these commutations on one semisimple category whose
simples are the basis of $R_M(A_r)$. The lattice boundary gives a
solution of the resulting equations (Theorem~\ref{cont:uniform:fc:existence}).

We first compare two left actions in the presence of one right action, and
conversely. At $w$ the common charges identify the actions on the intersection of
the left parabolic with the $w$-conjugate of the right one. The remaining scalars
compare the two paths around each face. Their products around three-cells satisfy
the cellular equations of He and Liu. This proves uniqueness up to marked
equivalence
(Theorem~\ref{cont:uniform:fc:unique}). Evaluating the comparison
on the tensor unit gives the maps on tensor products which
make this equivalence monoidal
(Proposition~\ref{cont:uniform:fc:lift}).

The root traces determine the pivotal structure on the neutral boundary.
To obtain the full boundary, we use the pointed category of local lattice
modules on $G$, with the prescribed dimensions $d_\rho(g)$, and identify its
charges in $T$ with those in the neutral boundary. This also gives the
central lift (Corollary~\ref{cont:uniform:fc:h3}, denoted (H3)
in
Part~I). Theorem~\ref{thm:relcentre} then recovers the ribbon
category of $V$. We return in Section~\ref{main:B8} to the
free modules $F_A(X)$. The multiplicities of their simple summands describe the
simple representations of the tube algebra and enter
the study of boundary conditions in Part~III \cite{PartIII}.

\clearpage
\section{Root subcategories and parabolic embeddings}\label{main:B2}

The lattice inclusion of Part~I restricts in the direction of each simple root to
the rank-one construction for $V_{2,k}$. To multiply the resulting boundary
objects we need all these constructions over the same embedded copy of $V_{N,k}$.

For $N\ge3$ the root lattice along a simple root and its orthogonal complement
together have index two in the full lattice. On the root line we retain the
rank-one Flohr algebra and in the perpendicular space the whole lattice algebra.
Adjoining the corresponding simple current from the second coset gives the
\emph{root parabolic}.

We use the initial charge of a diagonal field to show that the parabolic contains
every summand of $V_{N,k}$. To see that induction preserves the spaces of
morphisms between the rank-one boundary objects, we restrict an induced module
back to the two factors. Of its two summands only one has the original transverse
lattice coset.

\subsection{The two root lattices in three slots}\label{sec:allrank-axes}
In three slots the two simple roots $\alpha_1,\alpha_2$ already
illustrate the distinction between a root lattice and the
diagonal algebra on that lattice. Put $\gamma_i=\sqrt M\alpha_i$
and $U^{(i)}=V_{\Z\gamma_i}\subset U_{M,2}$. Write $D$ for
translation in the next two propositions.
\begin{proposition}[The rank-one subalgebras]\label{prop:axes}
For each $i$ and $\lambda\in\C^\times$, $U^{(i)}$ contains a vertex subalgebra $W_i\cong V_{2,M+2}$ with conformal vector $\omega_i=\frac1{4M}\gamma_i(-1)^2\one+\frac12\gamma_i(-2)\one+\lambda D^2e^{\gamma_i}$, whose translation and Hamiltonian are those of $U_{M,2}$ restricted to $U^{(i)}$.  Given a marked embedding of $V_{3,k}$, the join $B_i=\langle V_{3,k},W_i\rangle\subset U_{M,2}$ is a conformal vertex algebra between $V_{3,k}$ and $U_{M,2}$, and $a_i=B_i|_V$ is a connected subalgebra of $A$.
\end{proposition}

\begin{proof}
Apply the two-slot case of Theorem~\ref{thm:cutinduction} with the rank-one
conformal vector before the change of lattice coordinates, as in
Section~\ref{sec:cut-conditions}. The longitudinal lattice has a generator of norm
$2M$. A lattice character multiplying $e^{\gamma_i}$ by a nonzero scalar allows
any nonzero $\lambda$. Since $(D^2v)_{(n)}=n(n-1)v_{(n-2)}$, the correction has
vanishing $0$- and $1$-modes, and the orthogonal projection of $\rho$ to
$\R\alpha_i$ is $\alpha_i/2$, so the restricted Hamiltonian is $(\omega_i)_{(1)}$.
The join is therefore homogeneous and contains the conformal vector of $V_{3,k}$.
A $V$-module map $V\to B_i$ is determined by the image of the vacuum, which lies
in the kernel of the translation, the scalars.
\end{proof}

Adjoining just one of the two root lattices recovers the
ambient lattice in the marked coordinates of Part~I.

\begin{proposition}[Generation of the lattice at $k=4$]\label{prop:k4parent}
For $M=2$ and $i=1,2$, in the raw axes of Theorem~\ref{thm:cutinduction},
$\langle V_{3,4},U^{(i)}\rangle=U_{2,2}$.
\end{proposition}

\begin{proof}
This is the case $M=2$ of the argument on p.~\pageref{par:raw-join}
below, which uses just the two nonzero simple-root stress coefficients
and the leading term of the adjoint lift.
\end{proof}

The same conclusion holds in another realization provided it has
the following stress and adjoint coefficients. Put $\gamma_i=\sqrt2\alpha_i$, $\delta=\gamma_1+\gamma_2$ and $\eta=\gamma_1+2\gamma_2$. Assume the stress is $T=T^0+\kappa D^2e^{\gamma_1+\eta}$, $\kappa=112640/59049$, where $T^0$ is the bare shifted lattice stress. The neutral term has zero fifth product with $e^{-\gamma_1}$. Since $(\gamma_1+\eta,-\gamma_1)=-4$, the fifth product of the second term is $20\kappa\,\varepsilon\, e^\eta$ with a nonzero cocycle sign $\varepsilon$. Thus $e^\eta$ is in the join $J=\langle V_{3,4},U^{(1)}\rangle$.

Assume also that a weight-six adjoint field $\Psi$ has coefficient
one at $e^{-\delta}$. This is the only term of minimal charge height. Indeed a ground of charge
$x\gamma_1+y\gamma_2$ has energy $2(x^2+y^2-xy-x-y)$; writing $s=x+y$ and $d=x-y$
gives $(s^2+3d^2)/2-2s$. At energy at most six, $s\ge-2$ and $s=-2$ forces $d=0$.
Filter by increasing minimal $s$ (larger charges are higher filtration). In
$\operatorname{gr}J$ we now have $e^{-\delta}$, $e^\eta$ and $e^{\pm\gamma_1}$.
The leading lattice products with $e^{-\delta}$ give $e^{-\gamma_2}$ from
$e^{\gamma_1}$ and $e^{\gamma_2}$ from $e^\eta$. Opposite root exponentials
generate the root Heisenberg fields and the entire lattice algebra. Each
homogeneous energy has only finitely many charges and oscillator degrees, so
equality in the associated graded implies $J=U_{2,2}$. Interchanging simple roots
in the argument gives the second equality since both required
coefficients are symmetric.

\subsection{Lattice parabolics and root generators}\label{sec:lattice-parabolics}

Put $L=\sqrt M Q$. We first prove that every root parabolic contains the diagonal algebra.

In three slots write $\alpha=\alpha_1$, $\beta=\alpha_2$.
Let $D_\alpha=V_{2,M+2}$ be the algebra on the first root
and $J_\alpha$ its nontrivial diagonal simple current. Denote
by $I_N^\lambda$ the inclusion of the $\lambda$-summand of
\eqref{eq:V}, normalized at its leading charge.
\paragraph*{Why the entire diagonal lies in the parabolic.}\label{par:parabolic-retract}
Put $q=\sqrt M\alpha$, $p=\sqrt M(\alpha+2\beta)$ and $B=D_\alpha\otimes V_{\Z
p}$. The root parabolic is $E=B\oplus J$ with $J=J_\alpha\otimes V_{\Z p+p/2}$. We
call $B$ and $J$ the integral and half-integral sheets according to the
longitudinal momentum in units of $q$. The embedded principal $W$-algebra of
$\mathfrak{sl}_3$ lies in $E$, with the even and odd marked rank-one lifts on the
integral and half-integral sheets respectively.

The inclusion $E\subset A=V_{\sqrt M Q}$ has a $B$-linear
retraction $\pi_0$. Indeed both factors of $B$ are strongly
rational, and each sheet is ordinary for the rank-one Flohr
Hamiltonian and the positive transverse lattice grading.
For $Z=A,E$ the action $m_{J,Z}:J\boxtimes_B Z\to Z$ is
invertible by associativity and $J\boxtimes_B J\simeq B$
under multiplication. Thus
\[
 \pi_0\longmapsto m_{J,E}(1\boxtimes\pi_0)m_{J,A}^{-1}
\]
is an involution on $\Hom_B(A,E)$ preserving retractions.
Averaging gives an $E$-linear retraction $\pi$ commuting
in particular with the transverse zero mode $p(0)$.

For $\lambda\in P^+\cap Q$ consider the component of
$I_3^\lambda$ at the transverse momentum of its leading charge.
By \eqref{eq:marked-cut-square} this component lands, on all
descendants, in the marked rank-one simple of label
$(\lambda,\alpha)$ tensored with the transverse Fock.
Its parity selects exactly the sheet of $E$ at that momentum.
Thus $\pi I_3^\lambda$ is a principal module map with unchanged
leading component. Multiplicity one on p.~\pageref{par:lift-all} of Part~I
gives $\pi I_3^\lambda=I_3^\lambda$, proving the inclusion.
For the conformal comparison we use the transverse stress with background $p/2$, since the full background is $(q+p)/2$. The positive transverse grading above was used only to split the sheets.
The conformal vector of this principal embedding and the sum of the conformal
vectors of the longitudinal and transverse factors of $B$ differ by
$\partial^2v$ in $A$, hence by $\partial^2\pi v$ in $E$.
This change fixes translation and energy on every module
and preserves the Jacobi identity, derivative property and
grading for intertwining operators.

Reversing the diagram gives a parabolic for $\beta$ containing the reflected
principal embedding. The conjugacy of principal embeddings in
Section~\ref{detail:uniform-marked-tangents} takes the original embedding to the
reflected one. Apply its inverse to this parabolic. The exponentials of
positive-charge current zero modes in the conjugacy preserve each lattice coset,
and uniqueness of the diagonal simple images identifies the transported diagonal.

\paragraph*{Passing all weight-lattice sectors to the next parabolic.}\label{par:parabolic-tower}
For $N\ge3$ and every mass, including one, put $q=\sqrt M\alpha_i$, $K=L\cap
q^\perp$. In each lattice sector $U_{-M\lambda}$, $\lambda\in P$, the two sheets
relative to $\Z q\perp K$ have longitudinal momenta respectively integral and
half-integral in units of $q$. Keep $D_{\alpha_i}$ on the integral sheet and its
nontrivial diagonal simple current $J_{\alpha_i}$ on the other, with the whole
prescribed transverse coset on each. Denote the resulting subspace by
$E_{-M\lambda}$. The rank-one current products make it a module of the neutral
parabolic $E_0$. The two sheets are exchanged by its odd summand. The averaging
construction on p.~\pageref{par:parabolic-retract} gives an $E_0$-module
retraction $U_{-M\lambda}\to E_{-M\lambda}$. It preserves every transverse
Heisenberg zero mode. These statements transport under a lattice coordinate change
acting on every coset.

We prove the inclusion simultaneously for the diagonal algebra and the current
sectors by induction on $N$. In size two this is the rank-one even and odd
statement. For the induction step cut off the last of the $N$ coordinates as in
the proof of Theorem~\ref{thm:cutinduction}. The algebra for the first $N-1$
coordinates together with the perpendicular boson is a sum of old diagonal
modules, in their weight cosets, tensored with the new transverse Focks. For each
old simple root the induction hypothesis therefore puts the \emph{principal} map
in its extended parabolic.

The old coordinate changes extend by the identity on the new perpendicular boson.
For a newly lifted $I_N^\lambda$ project to the momentum of its leading ground
along this new perpendicular direction. By \eqref{eq:marked-cut-square} the whole
fibre of this map factors through the old marked lift times the outer Fock, hence
takes values in the prescribed $E_{-M\lambda}$.

The parabolic retraction preserves this particular outer momentum even in the transported coordinates: the change uses only the old bosons. It fixes this fibre. Composing with $I_N^\lambda$ consequently gives a nonzero principal map with the same leading component. Uniqueness on p.~\pageref{par:lift-all} of Part~I gives equality with $I_N^\lambda$. This proves the entire inductive assertion for every inherited root.

Reverse the diagram and make the same cut, now separating the first coordinate.
The homogeneous tangent theorem in Section~\ref{detail:uniform-marked-tangents}
conjugates the two principal maps after matching their rank-one restrictions in
each simple-root direction and accounting for the diagram automorphism of the
neutral fields. The torus rescalings and positive-current flows in this conjugacy
act on all cosets. They carry the entire family of uniquely marked simple images
with them, with the labels permuted by diagram reversal. This transports the
missing end root and finishes the induction. Thus for $M\ge2$ the simultaneous
parabolics used by Corollary~\ref{cor:allparabolic-gram} exist. In the proof of
that corollary a single generating exponential $e^p$ in each lattice coset gives
the upper bound on endomorphisms. Induction through the maximal parabolic on the
orbit of $\omega_{N-1}$ gives the matching lower bound at every $M\ge2$, including
when every orbit has a stabilizer.

Thus all the root parabolics contain the given copy of $V$.
We show in Lemma~\ref{lem:physical-root-generation} that their
intersection is precisely $V$.

\phantomsection\label{par:raw-join}\minorheading{The join in marked coordinates.}
In three slots the marked coordinates of
Theorem~\ref{thm:cutinduction} give
$\langle V_{3,M+2},U^{(i)}\rangle=U_{M,2}$ at every mass.
Use the axes of Section~\ref{sec:allrank-axes}, with $D$ again denoting translation.
The stress has neutral part
and, at height one, the two nonzero terms
$\lambda_j D^2e^{\gamma_j}$ on the raw axes. In the join with
$U^{(i)}$, apply $\gamma_i(2)$ to the stress and project to the
$-M$-eigenspace of $\gamma_i(0)$. This projection is a polynomial
on the finite set of charges in the vector. The neutral term
and the $i$-axis disappear. On the other axis the leading term is
$2\lambda_j(\gamma_i,\gamma_j)e^{\gamma_j}$ by the translation
identity. The negative diagonal lift of the highest root has
first term $e^{-\gamma_1-\gamma_2}$. Its product with $e^{\gamma_i}$
therefore supplies $e^{-\gamma_j}$ in the associated graded.
Both signs of both simple roots now occur, so the finite filtration
in each energy gives the entire lattice. This proves the join for the raw axes.
In particular this proves Proposition~\ref{prop:k4parent}.

\subsubsection{Simultaneous parabolics and their rank-one boundaries}
\label{detail:rank-four-parabolics}\label{ho2:sec:four-parabolics}
\label{detail:five-slot-parabolics}\label{ho2:sec:five-parabolics}
\label{detail:six-slot-parabolics}\label{ho2:sec:six-parabolics}
The inclusion just proved restricts to each consecutive interval
of roots. The intermediate parabolic algebras are connected \'etale in $\cR$. Indeed each is a sum of distinct simple-current sheets over its rectangular subalgebra, distinguished by their transverse cosets. A nonzero ideal contains a sheet and hence the vacuum by multiplication with its inverse sheet. Connectedness follows from the inclusion in $A$. The exactness and bimodule splitting argument for a simple commutative algebra in the proof of Corollary~\ref{cor:H2fromH1} now gives separability. The same argument applies to the maximal parabolics below.

We now pass from inclusions of vertex algebras to
tensor functors between the corresponding boundaries. The
point is that the extra coset in the lattice extension gives
no new morphisms between modules of transverse charge zero.
For $q_i=\sqrt M\alpha_i$ and $K_i=L\cap q_i^\perp$, the rectangular
sublattice $\mathbb Zq_i\perp K_i$ has index two in $L$ when
$N\ge3$, because $(\alpha_i,Q)=\mathbb Z$. Its nontrivial glue sheet
has longitudinal component $q_i/2$ and a nonzero transverse half-coset.
Otherwise $q_i/2$ would belong to $L$. Take the neutral rank-one
boundary modules at transverse label zero and induce through the
extension pairing the odd longitudinal current with the transverse half-coset. As
in the proof of
Corollary~\ref{cor:parabolic-ring}, induction is tensor on these
modules. The nonidentity term in the free--forgetful adjunction has
nonzero transverse momentum, so it contributes no morphisms between
them. Extension of scalars identifies the induced rectangular lattice
algebra with $A$. Forgetting parabolic locality is fully faithful and
preserves the relative tensor product over $A$, since both constructions
coequalize the same $A$-actions. This gives the marked root
objects with
\[
 Y_i^2=\sum_{a\in\langle\alpha_i\rangle}U_a+M Y_i.
\]
Their central marking is inherited from the local lattice category,
and they are neutral because each occurs in its square.

The rank-one calculation below supplies the displayed
multiplicities. Since each induction retains the transverse
labels, the same construction for a proper interval gives
the same root objects there.

\subsubsection{The grading from the simple currents}\label{detail:paired-fundamental-grading}
The grading comes from central objects which become the unit in
$\mathcal B$. This works also when $M$ and $N$ have a common factor. Put $H=P/Q$ and let $J_a$ be the
current $M_a$ of Theorem~\ref{thm:KL} for $a\in H$.
Here $Ma$ in a charge subscript denotes the image of $a$
under multiplication by $M$ from $P/Q$ to $P/MQ$. With the leading
charge convention of \eqref{eq:marked-cut-square}, the marked lift
of this sector in $U_{-Ma}$ gives a nonzero morphism
$J_a\to U_{-Ma}|_V$. By adjunction both objects in the resulting
map $F_A(J_a)\to U_{-Ma}$ are invertible, whence
\[
       F_A(J_a)\cong U_{-Ma},\qquad
       J_a\boxtimes U_{Ma}\in Z(\mathcal B).
\]
The central objects on the right forget to the tensor unit and
are pairwise distinct by their first coordinates. A half-braiding
of the unit is a tensor automorphism of the identity. On $U_g$
its scalar is the double braiding with the lifted local charge,
since the latter crosses the underlying unit trivially. By
\eqref{eq:actual-relative-centre} this is
$\exp(-2\pi i(a,g))$. The pairing of $P/Q$ with itself is perfect.
Thus every degree occurs, and under this pairing the degree of
$U_g$ is $g+Q$. In particular its kernel on $G$ is $T$.
The term $Y_i$ in $Y_i^2$ puts $Y_i$ in degree zero.

Tensoring by a local invertible identifies each homogeneous
component with the neutral one as a linear category. Hence they
have equal rank and Frobenius--Perron dimension. In three slots
the neutral dimension is $M^2P_{S_3}(t)$ once the index $\FPdim(A)$ is known
from Corollary~\ref{cor:parabolic-ring} and its mass-two argument,
or from Theorem~\ref{thm:actual-mass-one-boundary} at mass one.
Only the marking and the free-module adjunction enter the grading.

\paragraph*{The rank-one rule.}
We record a derivation in two slots that applies to both
parities of $M$. By Theorem~\ref{cont:lb:lb:branch}, the
two cosets in $P/MQ$ fixed by the rank-one Weyl reflection contribute two distinct
summands each,
and the other $2M-2$ cosets contribute one apiece. From
\eqref{eq:actual-lattice-induced-unit} it follows that
$\dim\End I(\one)=2(M+1)$. This is the rank of the boundary
by adjunction. Its neutral component therefore has the $M$
root charges and one further simple $R$.

In $\Rep(V_{2,k})$ let $Y$ denote the nonvacuum summand of the restricted lattice
algebra, so that $A=\one\oplus Y$. The two rows of
Theorem~\ref{thm:uniformS} and the hook formula of
Proposition~\ref{prop:hook}, identified by
Theorem~\ref{cont:h4:thm:recognition}, give
$\FPdim Y=t$ and $\dim Y=t^{-1}$. Thus the full boundary has
Frobenius--Perron dimension $2M(1+t)$ by the local dimension
formula. Consequently $\FPdim R=\sqrt{Mt}=t-1>1$.
Duality and each charge fix $R$. Rigidity puts every
charge in $R^2$ once, and $(t-1)^2=M+M(t-1)$ fixes the
remaining multiplicity. Hence
\[
          R^2=\bigoplus_{a\in Q/MQ}U_a\ \oplus\ M R .
\]
The algebra $A$ centralizes the currents because their
free images are local. Thus $F_A Y$ is neutral. The same
branching rule and adjunction give
$\dim\Hom(F_A Y,U_g)=\delta_{g,0}$, so $F_A Y=\one\oplus R$
by dimensions. The free functor is pivotal, and hence
$\dim R=t^{-1}-1$. This proves the rank-one input used in
the parabolic embeddings directly from the two-slot data
of Part~I.

\subsection{The two parabolics in three slots}
\label{sec:N3gate}
\label{series:three-slot-parabolic-input}

In three slots the common inclusion gives two descriptions of
each lattice module. Restriction to one parabolic identifies
the modules with charges related by the corresponding reflection.
Using both reflections determines the multiplicity matrix. This
also gives a proof of the boundary rank and the minimum conformal weight among the
simple $V_{3,k}$-modules that
does not require the three-slot labelling theorem of Part~I.
In this subsection put $Q=\mathbb Z\alpha+\mathbb Z\beta=A_2$,
$(\alpha,\alpha)=(\beta,\beta)=2$, $(\alpha,\beta)=-1$,
$P=Q^*$ and $\rho=\alpha+\beta$. Let $M\ge1$, $k=M+2$,
$t>1$ satisfy $t+t^{-1}=k$, and set
\[
 D=V_{3,k},\qquad \mathcal C=\Rep D,\qquad L=\sqrt M Q.
\]
Here $V$ is another notation for $D$ and $\cR$ for $\mathcal C$.
For the local Fock calculation write $U=(V_L,\widetilde T)$ for
the marked lattice extension,
$A=U|_D$, and
$U_\delta=V_{L+\delta/\sqrt M}$, $\delta\in G=P/MQ$.
The marked operators satisfy
$\widetilde T_{(0)}=L_{-1}$ and
$\widetilde T_{(1)}=L_0^{\rm lat}-(\sqrt M\rho)(0)$.
The principal algebra is $W^\Psi(\mathfrak{sl}_3)$ with
$\Psi=t$. For $x\in\delta+MQ$, $F_x$ denotes the Fock of physical
charge $x/\sqrt M$ and
$\xi=x/M-\rho$ its principal coordinate. In the resolved principal characters of
Part~I the coset labelling $U_\delta$ is
$y_\delta=\rho-\delta/M+Q$. These opposite coordinates are
distinguished even though their scalar theta functions agree.
We also write $X_\delta=\delta/M-\rho+Q=-y_\delta$ for the
Fourier block coordinate and
$q_M(\delta)=\exp(\pi i(\delta,\delta)/M)$ for the local twist, since $\rho\in Q$ in three slots.

For the first root put $q=\sqrt M\alpha$ and
$p=\sqrt M(\alpha+2\beta)$. Then $q\perp p$ and
$\mathbb Zq\perp\mathbb Zp$ has index two in $L$.
Write $D_\alpha=V_{2,M+2}$ for the longitudinal rank-one algebra,
$J_\alpha$ for its odd marked current,
$B_\alpha=D_\alpha\otimes V_{\mathbb Zp}$, and
\[
 E_\alpha=B_\alpha\oplus
       (J_\alpha\otimes V_{\mathbb Zp+p/2}).
\]
The second parabolic is obtained by exchanging $\alpha,\beta$.
By Section~\ref{detail:paired-fundamental-grading} the current
$M_a$ with minuscule representative $\omega_a$ has free image
$U_{-M\omega_a}$.

\begin{corollary}[Three-slot local modules]\label{thm:N3local}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The algebra $A$ is connected \'etale, twist-free and has
nonzero categorical dimension.
\item Its local simples are the $U_\delta$, and
$\mathcal C_A^0\simeq_\rib\cP_{M,2}$.
\item $Z(\mathcal C_A)\simeq_\rib
\mathcal C\boxtimes\cP_{M,2}^{\rev}$, with its local central lift.
\end{enumerate}
\end{corollary}
\begin{proof}
Apply Corollary~\ref{cor:H2fromH1}, its nonzero-dimension proof,
and Theorem~\ref{thm:actual-relative-centre}.
Here $\rho\in Q$, so $d_\rho$ is trivial on $P/MQ$.
\end{proof}

\begin{proposition}[Three-slot orbit and boundary ranks]
\label{prop:N3rank}
The boundary rank equals
$\sum_{\delta\in G}\dim\End_D(U_\delta)$.
The Weyl action has $(M+1)(M+2)/2$ orbits: three fixed classes,
$3(M-1)$ orbits of size three, and
$(M-1)(M-2)/2$ free orbits.
\end{proposition}
\begin{proof}
Adjunction in the centre identifies the indicated sum with
$\dim\End_{Z(\mathcal C_A)}I(\one)
=\operatorname{rank}\mathcal C_A$.
The group $G$ has $3M^2$ elements. Each reflection fixes $3M$.
The common fixed set has three elements, and the fixed set of
either three-cycle is exactly this common set, since
$(1-(123))P=Q$. Thus the reflection-only locus has
$9(M-1)$ elements, forming $3(M-1)$ orbits.
The remaining $3(M-1)(M-2)$ elements form free orbits of size six.
\end{proof}

Theorem~\ref{thm:marked-rational} gives $-M$ as a lower bound for the conformal
weights. Write (U) for the assertion that exactly one simple attains this bound
and that its lowest space is a line. Denote the simple with the unsigned character
of Corollary~\ref{cor:unsigned-positive} by $U_{\min}$.

\subsubsection{Generic cosets}

If the stabilizer of a charge is trivial, its Fock spaces have
distinct principal central characters. The diagonal fields then
connect all of them. At a reflection wall two Fock spaces can
belong to one block, and the order of the two factors in the
filtration by charge height matters.
For $x\in\delta+MQ$ let $F_x$ be the Fock space of charge $x/\sqrt M$ and put
$\xi=x/M-\rho$.  Fix $x_0\in\delta+MQ$. For $x=x_0+M(a\alpha+b\beta)$ use height
$a+b$. The sum of the Fock spaces of height at least $h$ is a principal submodule
for each $h$, since the corrections raise height. On the associated graded the
$F_x$ carry the Feigin--Frenkel action.  The highest weight of $F_x$ is that of
the Verma module $M(\xi)$ with parameter $\Lambda=\sqrt
M\xi=\alpha_+\xi+\alpha_-\xi$, $\alpha_+=\sqrt t$, $\alpha_-=-1/\sqrt t$. It
depends only on the Weyl orbit of $\xi$. This local physical coordinate is the
negative of the resolved record, whose coset is $y_\delta=\rho-\delta/M+Q$. For
the identity permutation $e$, Part~I uses $K_e=M\,\id$ and $C_e=-\sqrt M\,\id$,
so $\Lambda=C_e(-\xi)$. The theta sum $\Theta_e(X;\tau)=\sum_{y\in X}\exp(\pi
i\tau M(y,y))$ is unchanged by $X\mapsto-X$. Thus
$\Theta_e(-y_\delta)=\Theta_e(y_\delta)$ is an equality of scalar characters only.

\begin{lemma}\label{lem:N3verma}
$M(\xi)$ is irreducible iff $(\xi,\alpha)\notin\Z\setminus\{0\}$ for every positive root $\alpha$, and then $F_x\cong M(\xi)$.  Moreover $(\xi,\alpha)\in\Z$ iff $M\mid(x,\alpha)$, iff $s_\alpha\delta=\delta$.  So:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item if $\delta$ has trivial stabilizer in $W$, every $F_x$ is an irreducible Verma module, and the $F_x$, $x\in\delta+MQ$, are pairwise non-isomorphic;
\item if the stabilizer is generated by $s_\alpha$, the integral Weyl group of every $\xi$ is $\langle s_\alpha\rangle$: $F_x$ is irreducible if $(\xi,\alpha)=0$, and otherwise $F_x$ and $F_{x'}$, where $x'=M\rho+s_\alpha(x-M\rho)$, have the same highest weight and lie in one block, with two composition factors each;
\item if $\delta$ is fixed by $W$, then $\xi\in P$ and the integral Weyl group is $W$.
\end{enumerate}
\end{lemma}

\begin{proof}
The Kac determinant of $M(\Lambda)$ vanishes iff $(\Lambda,\alpha)=r\alpha_++s\alpha_-$ for a root $\alpha$ and positive integers $r,s$.  Here $(\Lambda,\alpha)=(\xi,\alpha)(\alpha_++\alpha_-)$ and $\alpha_+/\alpha_-=-t$ is irrational, so this holds iff $r=s=(\xi,\alpha)$.  An irreducible Verma module embeds in the Fock module of the same highest weight, with the same character.  The second statement holds because $(\rho,\alpha)\in\Z$ and $s_\alpha x=x-(x,\alpha)\alpha$.  In (1), $F_x\cong F_{x'}$ gives $\xi'=w\xi$, hence $w\delta=\delta$ and $w=1$.  This also gives (3). In (2) put $n=|(\xi,\alpha)|>0$. In the two-array notation used below, irrationality leaves only one integral reflection. By \cite[Theorem~8.10]{Dhillon} the only other possible highest weight is obtained by reflecting one array, up to simultaneous Weyl action. Its energy increases by $n^2$. At this first vanishing grade the unique zero in the determinant \cite{BMP} has exponent one, so the radical there is a line. The reflected Verma is irreducible since the integral pairings now have opposite signs. Every further factor would have to start at one of the same two grades, which are exhausted. The two Focks are Verma and contragredient Verma by the individual determinants in Lemma~\ref{series:wall-orientation} below, which use only the vanishing criterion.
\end{proof}

\begin{theorem}[Generic cosets]\label{thm:N3generic}
If the stabilizer of $\delta$ in $W$ is trivial, then $U_\delta$ is a simple $V$-module with character $\Theta_e(X_\delta)/\eta^2$. Its principal restriction is
\[
 U_\delta\cong\bigoplus_{x\in\delta+MQ} M(x/M-\rho).
\]
\end{theorem}

\begin{proof}
Let $u_\lambda$ be the normalized lowest vector of the
$\lambda$-summand of $V$ and let $v_x$ denote the component of
$v$ in the associated graded at charge $x$.

By Lemma~\ref{lem:N3verma}(1) the graded pieces are irreducible and lie in pairwise distinct blocks, so the block decomposition splits the filtration, as in \cite[Lemma~4.2, \S4.5]{ERodd}; write $\mathcal Q_x$ for the summand isomorphic to $F_x$.  A $V$-submodule $S$ is a sum of some $\mathcal Q_x$.  Let $\mathcal Q_x\subset S$ and $\lambda\in P^+\cap Q$.  The lowest-height part of $Y(u_\lambda,z)v$, $v\in\mathcal Q_x$, is $Y(e^{-\sqrt M\lambda},z)v_x\ne0$, which lies in $F_{x-M\lambda}$, so $\mathcal Q_{x-M\lambda}\subset S$.  The contragredient of $U_\delta$ is $U_{-\delta}$, with $\mathcal Q_x$ paired with the summand of charge $2\sqrt M\rho-x/\sqrt M$.  The annihilator $S^\perp\subset U_{-\delta}$ is a $V$-submodule. If $\mathcal Q_{x+M\lambda}\not\subset S$, the previous step applied to $S^\perp$ puts the summand dual to $\mathcal Q_x$ in $S^\perp$, a contradiction.  So $\mathcal Q_{x+M\lambda}\subset S$, and since $P^+\cap Q$ generates $Q$, $S=U_\delta$.
\end{proof}

\subsubsection{The orientation of a reflection-wall Fock block}\label{sec:N3char}\label{series:reflection-wall}
Let $\delta$ have stabilizer $\langle s_\alpha\rangle$ with $\alpha$ simple.  For
$x\in\delta+MQ$ put $\xi=x/M-\rho$ and $n(x)=(\xi,\alpha)$.  By
Lemma~\ref{lem:N3verma}(2) the blocks of $U_\delta$ are \emph{wall blocks},
containing one irreducible Fock module $F_x$ with $n(x)=0$, and \emph{two-element
blocks} $B$ with graded pieces $F_{\rm lo}$ ($n=-n_0<0$) and $F_{\rm hi}$
($n=n_0$).  In a two-element block take $\xi$ from the representative with
$n=n_0>0$. Write $L(\xi)$ for the simple quotient of $M(\xi)$ and $K(\xi)$ for its
singular submodule, an irreducible Verma module. Each occurs twice in the block.
The orientation is the following. It also agrees with the rank-one convention
\cite[(4.5)]{ERodd}.
\begin{lemma}[Reflection-wall orientation]\label{series:wall-orientation}
\begin{enumerate}[label=\textup{(F)},leftmargin=3em]
\item in a two-element block, $0\to F_{\rm hi}\to B\to F_{\rm lo}\to0$ is the height filtration, $F_{\rm hi}$ is the Verma module $M(\xi)\supset K(\xi)$, and $F_{\rm lo}$ is of contragredient type, with socle $L(\xi)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the triangular Miura action \textup{(F)} follows from the individual Fock determinant of Section~\ref{sec:det-descent}. For a Fock with physical momentum $p=x/\sqrt M$ its centred parameter is $\sqrt t(p-\sqrt M\rho)=(t-1)\xi$. A determinant wall on a positive root $\beta$ has equation $(t-1)(\xi,\beta)=a-tb$ with $a,b$ positive integers. Comparing rational coefficients gives $a=b=-(\xi,\beta)$. The only integral positive root in this coset is $\alpha$. At the higher charge $(\xi,\alpha)>0$, so the ground map from the Verma has nonzero determinant in every grade. The dual of the lower Fock has the negated centred parameter, giving the same nonvanishing and hence the contragredient orientation. The two charges differ by $Mn_0\alpha$ in $x$-coordinates, so the higher charge is the submodule in the positive-height filtration. The argument also applies to the contragredient coset.
\end{proof}

The orientation just proved will be denoted \textup{(F)}.
For any $D$-submodule $S\subset U_\delta$, the leading exponential
of a diagonal field gives the elementary propagation rule
\begin{equation}\label{series:eq:leading-propagation}
 \operatorname{gr}_xS\ne0
 \quad\Longrightarrow\quad
 \operatorname{gr}_{x-M\lambda}S\ne0
 \qquad(\lambda\in P^+\cap Q).
\end{equation}
Indeed its lowest-charge term is the ordinary lattice operator
of $e^{-\sqrt M\lambda}$, which has no nonzero vector annihilated
by all coefficients. Every other term has higher charge.
At $M=2$ we shall use this implication to bound the number
of summands of a lattice restriction. It will also identify
the wall characters in Section~\ref{paperVII:lattice-calibrations}.

\subsubsection{The multiplicity matrix}

The restrictions of the lattice modules need not be simple.
Their pairwise inner products can nevertheless be found without
first separating the individual summands. The vacuum column
of the local $S$-matrix gives the row sums, and induction from
the two parabolics determines which entries agree.
Put $\mathsf G_{\gamma\delta}=\dim\Hom_V(U_\gamma,U_\delta)$ and $g=\mathsf G_{00}=\dim\End_V(V_L)$.  Let $P_w$ be the permutation matrix of $w\in W$ on $P/MQ$, and $(S^0,T^0)$ the Weil representation of $(P/MQ,q_M)$.

\begin{proposition}\label{prop:N3G}
For the canonical three-slot algebra,
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\mathsf G$ is symmetric with non-negative integer entries and commutes with $S^0$ and $T^0$.
\item $\mathsf G_{\gamma\delta}=0$ unless $\delta\in W\gamma$.
\item $\sum_{\delta\in W\gamma}\mathsf G_{\gamma\delta}=g$ for every $\gamma$. In particular $\dim\End_V(U_\gamma)=g$ at the three $W$-fixed classes.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $m_{\gamma X}$ be the multiplicity of the simple module $X$ in $U_\gamma$, so $\mathsf G=mm^{\rm t}$.  By Corollary~\ref{thm:N3local}(3), $\bigoplus_{\gamma,X}m_{\gamma X}X\boxtimes U_\gamma^*$ is a Lagrangian algebra in $\cR\boxtimes\cP^\rev_{M,2}$, so its multiplicity vector is invariant under the modular data \cite[\S4]{KirillovOstrik}: $mS^\cR=S^0m$ and $mT^\cR=T^0m$.  Since $S^\cR$, $S^0$ are symmetric, $mm^{\rm t}$ commutes with $S^0$ and $T^0$.

(2) A nonzero homomorphism gives a common composition factor over $W^\Psi(\mathfrak{sl}_3)$.  Write the parameter of a highest-weight module as $\alpha_+a+\alpha_-b$ with $a,b\in P\otimes\Q$. The pair is determined up to the diagonal action of $W$ since $\alpha_+/\alpha_-$ is irrational.  A singular vector of $M(\alpha_+a+\alpha_-b)$ for the root $\beta$ has parameter $\alpha_+s_\beta a+\alpha_-b$ \cite{BMP}, so by the linkage principle \cite{Dhillon} every composition factor of $M(\xi)$ has $b\in W\xi$; and $W\xi$ determines $W\gamma$.

(3) By (2), $\mathsf G_{\delta0}=g\,\delta_{\delta,0}$, and the $(\gamma,0)$ entry of $\mathsf GS^0=S^0\mathsf G$ is $|P/MQ|^{-1/2}\sum_\delta\mathsf G_{\gamma\delta}=|P/MQ|^{-1/2}g$.
\end{proof}

\begin{theorem}[Weyl branching from the two marked parabolics]\label{thm:two-parabolic-gram}
Suppose $M\ge3$ and the same diagonal $D=V_{3,M+2}$ lies in the two simple-root parabolics constructed in Section~\ref{sec:lattice-parabolics}, with the coordinate changes acting on every lattice coset. Then
\[
 \mathsf G_{\gamma\delta}=\#\{w\in S_3:w\gamma=\delta\},
 \qquad \operatorname{rank}(\cR_A)=3(M+1)(M+2).
\]
The restrictions on a free orbit are one simple module. A restriction on an orbit of size three is the sum of two distinct simples. At a fixed point its endomorphism space has dimension six. This last number alone leaves the dimensions of the individual multiplicity spaces undetermined.
\end{theorem}
\begin{proof}
We first show that a reflection of the charge leaves the
restriction unchanged. A free orbit will then determine the
common row sum.

For the first simple root $\alpha$, put $q=\sqrt M\alpha$ and $p=\sqrt M(\alpha+2\beta)$, where $\beta$ is the other simple root. The orthogonal lattice $\Z q\perp\Z p$ has index two in $L$. The parabolic $E$ is the simple-current extension of $B=D_\alpha\otimes V_{\Z p}$ by $J=J_\alpha\otimes V_{\Z p+p/2}$, where $D_\alpha$ is the rank-one Flohr algebra and $J_\alpha$ its odd current. Indeed its two sheets have the even and odd longitudinal sectors, and their product is the nonzero rank-one pairing with the transverse lattice product (Section~\ref{ho2:sec:uniform-a2-lattice}).

Fix a representative of $\delta/\sqrt M$ and retain in $U_\delta$ the parity with its unshifted transverse coset. Call this $B$-module $T_\delta$. It is the restriction of one longitudinal lattice coset tensored with one transverse coset. The action gives
\[
   E\boxtimes_B T_\delta \ \xrightarrow{\ \sim\ }\ U_\delta|_E ,
\]
where the left side denotes induction from $B$. On the even sheet the map is the identity. On the other sheet act with $J$ twice. Associativity and the isomorphism $J\boxtimes_B J\simeq B$ give mutually inverse maps between $J\boxtimes_B T_\delta$ and the odd sheet, up to the fixed nonzero multiplication scalar. This argument applies also to the shifted conformal vectors: the lattice actions and translation are the prescribed ones on both sheets.

Reflect the chosen representative in $\alpha$. Its transverse component is
unchanged and its longitudinal component is negated. In rank one the two reflected
lattice cosets have isomorphic restrictions to $D_\alpha$ by the two-slot case of
Theorem~\ref{cont:lb:lb:branch}. Let $H_\alpha$ be the orthogonal projection of
$\sqrt M\rho$ to the root line. The correction $2H_\alpha=q$ is a longitudinal
lattice vector. Consequently $T_\delta\simeq T_{s_\alpha\delta}$, and induction
followed by restriction to $D$ gives $U_\delta|_D\simeq U_{s_\alpha\delta}|_D$.
The same argument in the other parabolic gives the second simple reflection: the
transporting torus characters and positive zero-mode exponentials preserve each
coset label. Thus each row of $\mathsf G$ is constant on its Weyl orbit, and zero
off it by Proposition~\ref{prop:N3G}.

The class of $\rho$ is free, since its pairings with the positive roots are $1,1,2$, and the only points fixed by a three-cycle are the three $W$-fixed classes (Proposition~\ref{prop:N3rank}). By Theorem~\ref{thm:N3generic} its restriction is simple. The six entries on that orbit are therefore one. The constant row sum of Proposition~\ref{prop:N3G} equals six; on any orbit of size $s$ each entry is $6/s$. Summing the diagonal gives the claimed rank. At a point with stabilizer of order two the squared norm of the multiplicity vector is two, which forces the two indicated simple summands.
\end{proof}

\begin{corollary}[The three-slot boundary ring and the minimum]\label{cor:parabolic-ring}
Under the hypotheses of Theorem~\ref{thm:two-parabolic-gram}, and with the grading characters constructed in Section~\ref{detail:paired-fundamental-grading}, the neutral lattice boundary has marked based ring $R_M(A_2)$, and the full boundary has its weight-torus extension $\widetilde R_M(A_2)$. Its root objects have categorical dimension $t^{-1}-1$. Moreover $\FPdim A=P_{S_3}(t)$ and \textup{(U)} holds.
\end{corollary}
\begin{proof}
The three half-braidings of the unit in Section~\ref{detail:paired-fundamental-grading} give the grading before the index is known. Their restriction to the invertible lattice modules is the quotient $P/MQ\to P/Q$. Tensoring by such an invertible bijects the simple objects in the three components. Hence the rank of the neutral component is $(M+1)(M+2)$ by the theorem.

We describe the induced root objects explicitly. In the $\alpha$ parabolic put $A_0=V_{\Z q}\otimes V_{\Z p}$. The induced algebra $E\boxtimes_B A_0$ is the lattice algebra $A$: the even sheet is $A_0$ and the odd sheet is the indicated half-lattice coset. Longitudinally the free image of $J_\alpha$ is the half-coset, since the nonzero morphism from its free image to that local coset is between invertibles. In particular $J_\alpha$ centralizes the longitudinal lattice algebra. Its monodromy therefore grades the category of modules of that algebra by signs: the two monodromy eigenspaces are submodules and their signs multiply under relative tensor product.

The self-dual near-group simple $R$ of the rank-one boundary occurs in its own
square, hence has trivial sign. All objects it generates centralize $J_\alpha$.
Give them transverse label zero. They centralize $J$, so induction by $E$ is a
tensor functor on these objects and, by extension of scalars, on their
$A_0$-module structures. For two such modules its Hom space is the direct sum of
the original $A_0$-linear Hom and the Hom into the object tensored with $J$. The
latter vanishes by its transverse coset $p/2+\Z p$.

Forgetting $E$-locality embeds $(\Rep E)_A$ fully and tensorially in $(\Rep D)_A$:
an $A$-linear map commutes with the restricted $E$-action and both relative tensor
products coequalize the same $A$ actions. This proves the required root embedding.
Write $X$ and $Y$ for the images of $R$ under the embeddings for $\alpha$ and
$\beta$, respectively. The invertible simples of the two root subcategories have
charges in $\langle\alpha\rangle$ and $\langle\beta\rangle$ in $Q/MQ$,
respectively, and every such charge occurs. The roots are neutral since each
occurs in its square.

The centrally lifted local group supplies the adjacent half-braidings of
Theorem~\ref{prop:charge-sixpoint}. On $Q/MQ$ its reverse quadratic form is
$\exp(-\pi i(a,a)/M)$, the diagonal of the triangular bicharacter there with
$\zeta=\exp(-2\pi i/M)$. The classification of braided pointed categories
identifies these markings on the same charge group. The boundary is spherical
because $A$ is connected \'etale, twist-free and has nonzero categorical dimension
(Corollary~\ref{thm:N3local} and \cite[Definition~2.3 and the paragraph following
it]{NSWg}). Before using a mixed coupling, that is, a nonzero map $\one\to(XY)^3$,
the proof of Theorem~\ref{prop:charge-sixpoint} already gives $M^2$ charges, two
disjoint orbits of $M$ translated roots, the distinct objects $XY,YX$ and the $M$
distinct summands of $XYX$. The translated roots are distinguished by their
stabilizer, and the remaining families by their Frobenius--Perron dimensions.
These account for $(M+1)(M+2)$ objects, the full neutral rank. The transitive
orbit in $YXY$ must thus coincide with that in $XYX$. The six-point space is
nonzero, so the theorem gives the asserted ring. Central lattice translations give
the three cosets of the full ring, with their common $Q/MQ$ identified and
multiplication induced by moving a central translate across a neutral object.

Put $P=P_{S_3}(t)$, $j=P_{S_3}(t^{-1})$ and $v=\sqrt3\,M$. The neutral ring has Frobenius--Perron dimension $M^2P$. The three components have equal dimension, while the pointed local category has dimension $3M^2$. The \'etale dimension formula gives $\FPdim_{\cR} A=P$. Applying the conjugation of Corollary~\ref{cor:unsigned-positive} to this index gives $\dim_{\cR}A=j$. Dimensions in $\cR_A$ are respectively the underlying Frobenius--Perron and categorical dimensions divided by $P$ and $j$ \cite[\S3.3]{DMNO}, \cite[Definition~2.3 and (2.3)]{NSWg}. The quadratic conjugation thus acts in the boundary as well. It sends the positive root dimension $t-1$ to $t^{-1}-1$.

The simple $U_{\min}$ of Corollary~\ref{cor:unsigned-positive} has lowest space of
dimension one, of weight $-M$, by the unsigned character formula.
We first determine
the normalization of its row, allowing other simples of the
same lowest weight. The positive row in
Theorem~\ref{thm:marked-rational} gives $S_{{U_{\min}}i}=S_{{U_{\min}}0}d_i$
where $d_i=\FPdim i$. The leading coefficient of $S\ch {U_{\min}}$
is positive by Poisson summation, so $S_{{U_{\min}}0}>0$. The modular identity
$S^2=C$ and $\FPdim\cR=v^2P^2$ give $S_{{U_{\min}}0}=1/(vP)$.
Similarly $\Dim\cR=v^2j^2$ gives $S_{00}=\pm1/(vj)$.
Conjugating $\dim_\cR {U_{\min}}=S_{0{U_{\min}}}/S_{00}=\pm j/P$ gives
$d_{U_{\min}}=\pm P/j$. Positivity fixes the plus sign.

For each simple $i$ let $b_i$ be the dimension of its space at the lower bound
$-M$. The unsigned character in Corollary~\ref{cor:unsigned-positive} and Poisson
summation give the leading coefficient of $S\ch {U_{\min}}$ at this bound:
\[
 \sum_i S_{{U_{\min}}i}b_i=\frac1{6v}
 \left(1+3\frac{t-1}{t+1}+2\frac{(t-1)^2}{t^2+t+1}\right)
 =\frac1{vj}.
\]
But $S_{{U_{\min}}i}=S_{0{U_{\min}}}d_i>0$, and ${U_{\min}}$ alone already
contributes $1/(vj)$ since $b_{U_{\min}}=1$. Thus $b_i=0$ for every other simple.
The lower bound in Theorem~\ref{thm:marked-rational} excludes lower weights. This
proves \textup{(U)} without using \textup{(U)} to compute the index.
\end{proof}

\paragraph*{The mass-two case.}
For $M=2$ the conclusions of Theorem~\ref{thm:two-parabolic-gram} and Corollary~\ref{cor:parabolic-ring} still hold for the same two-parent construction and the grading of Section~\ref{detail:paired-fundamental-grading}. The bound at the missing free orbit can be replaced by a wall calculation. The two parents identify all restrictions on an orbit, and Proposition~\ref{prop:N3G} still makes their row sums equal to some $g$.

Choose a coset with stabilizer generated by a simple reflection $s_\alpha$, for example the class of the other fundamental weight. Write $x\in\delta+2Q$ and $n=(x/2-\rho,\alpha)$. Its principal restriction has one irreducible Fock at each wall charge $n=0$, and two Focks in each two-element block off the wall, as in Lemma~\ref{lem:N3verma}. Lemma~\ref{series:wall-orientation}, proved directly from the individual determinant, gives a Verma at the higher charge and a co-Verma with simple socle at the lower one. This orientation uses no branching formula. Wall charges exist because $(Q,\alpha)=\Z$.

Decompose the $V$-restriction into individual simple summands. Two wall blocks in different summands would propagate to a common wall block: their charges differ by $2(Q\cap\alpha^\perp)$, and one may subtract dominant elements of $2(Q\cap\alpha^\perp)$ from both to make the charges equal. This uses only the leading exponential in the triangular marking, as in \eqref{series:eq:leading-propagation}. Thus one simple summand accounts for all wall blocks. Let $S$ be the direct sum of the other summands. In an off-wall block its intersection with the higher Fock is zero. Any nonzero leading vector there propagates to a wall on subtracting $2n\rho$ for $n>0$. Consequently the projection of $S$ in this block into the lower Fock is injective. Two summands of $S$ cannot both meet the same block: their images would be disjoint nonzero submodules of a co-Verma of length two with simple socle. Nor can two summands have disjoint block supports. Starting at any two of their lower leading charges, subtract twice sufficiently dominant root-lattice weights to reach the same strictly lower charge. Both summands would then meet its block. There is therefore at most one further summand. It is distinguished from the first by its absence on the wall. In particular $\dim\End_V(U_\delta)\le2$.

Each wall orbit has size three, so $g\le6$. There are six orbits, hence $\operatorname{rank}(\cR_A)=6g$. The current grading divides the rank equally into three components. In the neutral component the rank-one embeddings and the part of Theorem~\ref{prop:charge-sixpoint} preceding the coupling assumption already give four charges, four translated roots, $XY,YX$, and the two constituents of $XYX$. Their twelve distinct classes give $2g\ge12$. Thus $g=6$. The remainder of Corollary~\ref{cor:parabolic-ring} now applies verbatim. The common-diagonal parabolics in Section~\ref{sec:lattice-parabolics} establish these hypotheses at $V_{3,4}$. Its boundary has twelve neutral simples and thirty-six simples in all. The reflection-wall character formulas at this mass follow directly.

\begin{proposition}[Dimensions]\label{prop:N3dims}
Using the proved unique-minimum assertion (U), put $P=P_{S_3}(t)$.  The vector
$e^{\sqrt M\rho}$ spans the lowest weight space of $U_{\min}$, of weight $-M$, and
\[
 \FPdim A=P,\qquad\FPdim\cR=3M^2P^2,\qquad\FPdim\cR_A=3M^2P=\FPdim\widetilde R_M(A_2).
\]
\end{proposition}

\begin{proof}
Under (U), $\FPdim X=\lim_{\epsilon\downarrow0}\ch X(i\epsilon)/\ch V(i\epsilon)$ for every simple $X$ \cite[Lemma~6.3]{ERodd}, provided the limit for $V$ is positive.  By \eqref{eq:weil}, $\Theta_w(X;i\epsilon)/\eta(i\epsilon)^2\sim|D_w|^{-1/2}e^{\pi/6\epsilon}$, so $\ch U\sim e^{\pi/6\epsilon}/\sqrt3M$, and by Theorem~\ref{thm:asymptotic} $\ch V\sim e^{\pi/6\epsilon}/(\sqrt3MP)>0$.  This gives $\FPdim A$.  The other two follow from $\FPdim\cR^0_A=3M^2$ and the dimension formulas for connected \'etale algebras \cite{DMNO}.
\end{proof}

\subsection{Weyl multiplicities and the boundary rank}

The proof for three slots used a free Weyl orbit. Such an orbit
need not exist for a fixed mass in higher rank. We replace it
by the orbit of a fundamental weight with stabilizer $S_{N-1}$
and use induction. The upper bound comes from evaluating a
homomorphism on a single lattice exponential.
\paragraph*{A cyclic exponential and a uniform upper bound.}\label{par:cyclic-exponential}
For any $N,M$ and cosets $\gamma,\delta\in P/MQ$ one has
\begin{equation}\label{eq:wall-upper}
 \dim\Hom_V(U_\gamma,U_\delta)\le
       |\{w\in S_N:w\gamma=\delta\}|.
\end{equation}
The bound includes weights on walls and $M=1$. We use lattice momenta, so $U_\gamma$ has charges in $\gamma/\sqrt M+L$ and $H=\sqrt M\rho$.

Choose $p$ sufficiently deep in the dominant chamber in this coset. We claim that
$e^p$ generates $U_\gamma$ over $V$. The ordinary neutral Fock at $p$ is generated
from its ground: the individual ground determinant in
Section~\ref{sec:det-descent} has no zero, since the two entries of the principal
parameter pair, the rational weight arrays multiplying $\alpha_+$ and $\alpha_-$
in the convention of Part~I, both equal $\rho-p/\sqrt M$ and have negative simple
pairings. Principal words in the charged map on $e^p$ therefore lift the whole
Fock, with corrections in $p+\sqrt M Q_+$. The ground is a genuine principal
highest vector with the neutral central character: a nonzero positive charge
increment increases the ground energy because $p-H$ is strictly dominant.

Choose a cutoff $D$ containing generating spaces for every simple summand of $U_\gamma|_V$. This is possible by strong rationality and finite length. Only finitely many momenta $q$ have ground energy at most $D$. Choose the same $p$ large enough that $\lambda=(p-q)/\sqrt M\in Q\cap P^+$ for all these $q$. Multiply the lifts of the preceding paragraph by the $V$-field with lowest term $e^{-\sqrt M\lambda}$. On the leading charge the coefficient span is the entire Fock at $q$.

In the polynomial realization of the Heisenberg module, the exponential vertex operator is multiplication by $\exp(\sum_{j>0}a(-j)z^j/j)$ followed by the oscillator translation $h(-j)\mapsto h(-j)-(a,h)z^{-j}$, the charge shift and a nonzero scalar monomial, with $a=q-p$. A functional at a fixed oscillator grade annihilating every coefficient would annihilate the same operator applied to polynomials translated by the inverse substitution (a finite Laurent polynomial on each input). The charge shift identifies the two oscillator spaces. Taking the lowest power of $z$ in the creation exponential then makes the functional zero.

All further terms in the fields and input words increase charge. At each energy at most $D$ the leading projections are thus onto every Fock slice, and finite triangular elimination gives the entire slice. This includes the chosen generators, proving the claim.

Evaluation on $e^p$ injects the Hom space into the principal highest vectors of its energy and central character in $U_\delta$. Filter this latter space by charge height. Its first nonzero components are ordinary highest vectors in Focks in the block of $p$. For these physical cosets the two rational arrays of a charge $q'$ both equal $\rho-q'/\sqrt M$. Linkage preserves their individual Weyl orbits.

The block argument on p.~\pageref{par:lift-all} of Part~I also works for rational arrays: in sorting an adjacent inversion use the rank-one isomorphism whenever either Kac label is nonintegral; irrationality excludes any other positive integral Kac pair. When both labels are integral use the two axial exact sequences there.

The integral affine Weyl group governing linkage of these pairs acts on the first
weight array. Its action is conjugate, by translation by the second array, to a
subgroup of the finite Weyl group. Thus a charge in this block must have
$q'=H+w(p-H)$, by equality of the two rational arrays. It has the same energy as
$p$, so its slice at the specified energy is a single oscillator-free line. All
these momenta are distinct for our choice of $p$. Its class is $w\gamma$, since
$\rho-w\rho\in Q$. At a height with several incomparable charges the associated
graded space injects into the direct sum of these lines. Summing their dimensions
proves \eqref{eq:wall-upper}.

\Needspace{4\baselineskip}
\begin{corollary}[Weyl multiplicities for $M\ge2$]\label{cor:allparabolic-gram}
For $N\ge2$ and $M\ge2$ the lattice restrictions and the full boundary of the marked extension satisfy
\[
\dim\Hom_V(U_\gamma,U_\delta)=|\{w\in S_N:w\gamma=\delta\}|,\qquad
\operatorname{rank}(\cR_A)=N\prod_{j=1}^{N-1}(M+j).
\]
\end{corollary}
\begin{proof}
Strong rationality and the local ribbon structure follow from Theorem~\ref{thm:marked-rational} and Corollary~\ref{cor:H2fromH1}. The dimension normalization is on p.~\pageref{par:etale-nonzero} of Part~I. For each simple root the induction on p.~\pageref{par:parabolic-tower} gives a common-diagonal parabolic with its two transverse parity sectors. The proof of Theorem~\ref{thm:two-parabolic-gram} therefore identifies restrictions on any Weyl orbit, in every rank. Distinct orbits have disjoint support by \eqref{eq:wall-upper}. Put $\mathsf G_{\gamma\delta}=\dim\Hom_V(U_\gamma,U_\delta)$ and $g=\mathsf G_{00}$. The branching intertwiner gives $\mathsf GS^0=S^0\mathsf G$. The vacuum column of $S^0$ is a constant times the Weyl-invariant sign $d_\rho(\delta)$. Its column equation gives ordinary row sum $g$ on every orbit. By \eqref{eq:wall-upper}, $g\le N!$.

For the reverse bound, use induction on $N$. In two slots the rank-one lattice branching theorem gives the stated matrix, including the two fixed cosets by Theorem~\ref{cont:lb:lb:branch} in two slots. Equivalently use an orbit of size two in $P/MQ$, which exists at every $M\ge2$. Put $m=N-1$. The first $m$ slots and the outer vector $p=\sqrt M(1,\ldots,1,-m)$ give a sublattice of index $m$. Let $B=V_{m,M+2}\otimes V_{\Z p}$. The maximal parabolic $E$ is the sum of the $m$ marked old currents times the transverse cosets $jp/m+\Z p$, $j\in\Z/m$. This is a simple-current extension by the full-weight comparison on p.~\pageref{par:rectangle-descent} of Part~I. These cosets are all different. The construction of Theorem~\ref{thm:cutinduction} puts the principal algebra in $E$. For each sector the inclusion of the matched old-current submodule splits over $B$ by rationality of its factors. Average that projection over the $m$ current actions, as for the two translates on p.~\pageref{par:parabolic-retract}. The resulting retraction is $E$-linear and preserves the outer momentum. Equation~\eqref{eq:marked-cut-square} and unique lifting identify the initial sheet, hence put $V_{N,M+2}$ in $E$.

Take the local class $\delta=\omega_m+MQ$, whose first $m$ coordinates coincide and whose last coordinate differs by one. The orbit has size $N$, also at $M=2$. Its rectangular-lattice sheet containing $\omega_m/\sqrt M$ is the tensor product $T$ of the old zero lattice coset restricted to $V_{m,M+2}$ with a single transverse lattice coset (the old orthogonal projection of $\omega_m$ is zero). The action gives $E\boxtimes_B T\cong U_\delta|_E$: the old current freely induces to its marked invertible local lattice charge, and the transverse shifts run through the $m$ different rectangular sheets, each once. Equivalently the action of each invertible summand is an isomorphism onto its sheet by multiplying with the inverse. Frobenius reciprocity thus gives $\End_E U_\delta\cong\End_B T$ as vector spaces. All other transverse Hom spaces vanish. The induction hypothesis gives $\dim\End_B T=m!$. Restricting to $V$ only enlarges this endomorphism space. On the orbit of size $N$ the row sum consequently satisfies $g=N\dim\End_V U_\delta\ge N!$. Equality with the upper bound yields $\mathsf G_{\gamma\delta}=N!/|S_N\gamma|$ on each orbit.

For any rank write $b_{\delta,X}=[U_\delta|_V:X]$ for the lattice branching
multiplicities, denoted by $m$ in three slots. Then $\mathsf G=bb^{\mathsf t}$. In
the centre description for the extension the induced unit has these
multiplicities, and its endomorphism dimension equals the number of simple
boundary objects. Hence the rank equals $\operatorname{tr}\mathsf G$. The
$S_N$-orbits in $P/MQ$ are the integral points of the closed affine alcove,
numbering $\binom{M+N-1}{N-1}$. The trace is $N!$ times this number, as claimed.
\end{proof}

\Needspace{9\baselineskip}
\section{The Fibonacci--Hecke boundary at \texorpdfstring{$k=3$}{k=3}}\label{main:B3}

At $M=1$ the root charges disappear. Each $Y_i$ satisfies
$Y_i^2=\one\oplus Y_i$, so the classification of He and Liu
\cite{h3-HL} reduces the tensor problem to identifying the
diagram of the generators and their common dimension. The
first question is already interesting for three slots. Do the
two Yang--Lee objects commute, or do they generate the category
of type $A_2$?

A term of the transformed vacuum character distinguishes the
two possibilities. This determines every edge by the parabolic
embeddings of Section~\ref{main:B2}. We can then remove the
pointed factor from the modular matrices of Part~I and compute
the modular data of the two type-$A$ centres. The calculation
uses no tensor comparison at higher mass.

\subsection{The neutral boundary at mass one}

Write $\mathcal B_N=\mathcal B_0$ in this section to indicate
the number of slots. The current category is nondegenerate
because $\gcd(M,N)=1$, and its free image exhausts the local
modules.
\begin{theorem}[The mass-one boundary]
\label{thm:actual-mass-one-boundary}
At $M=1$, the neutral component $\mathcal B_N$ of the canonical
lattice boundary is pivotally equivalent to the type-$A_{N-1}$
Yang--Lee category $\cF^-_{N-1}$. Its rank is $N!$, and the
Gram matrix $\mathsf G$ of the restricted lattice modules is $N!$ times the identity.
\end{theorem}
\begin{proof}
\emph{The pointed factor.}\label{par:mass-one-maximal}
The free images of the currents are the $U_g$ by
Section~\ref{detail:paired-fundamental-grading}.
A free module is local precisely when its source centralizes $A$.
On the currents the free functor identifies the braiding and the
twist with those of the nondegenerate lattice category. Hence
M\"uger's decomposition gives
\[
 \cR=\mathcal J\boxtimes\mathcal K,\qquad
 A\in\mathcal K,\qquad
 \cR_A=\mathcal J\boxtimes\mathcal B_N,\qquad
 \mathcal B_N=\mathcal K_A ,
\]
where $\mathcal J$ is generated by the currents and
$\mathcal K=\Cent_{\cR}(\mathcal J)$. Here $A$ is Lagrangian in
$\mathcal K$ since the local part of $\mathcal K_A$ is trivial.
Every lattice label is Weyl fixed. By \eqref{eq:wall-upper} the
Gram matrix is diagonal, and the free currents translate its
diagonal entries transitively. Write it as $g\,\id$, $g\le N!$.
Equation~\eqref{eq:actual-lattice-induced-unit} gives
$\dim\End I(\one)=Ng$. By adjunction this is the rank of $\cR_A$,
since the underlying object of $I(\one)$ is the sum of $X\otimes X^*$
over simple $X$. Thus $\rk\mathcal B_N=g$.

\smallskip
\noindent\emph{The marked generators.}
In two slots the rank-one rule of
Section~\ref{detail:paired-fundamental-grading} gives a generating
simple of dimension $-\varphi^{-1}$ with
$\varphi=(1+\sqrt5)/2$. This is the Yang--Lee branch
\cite{h3-HL}. For larger $N$ use the elementary parabolics $E_i$
along $\alpha_i$. Theorem~\ref{thm:cutinduction}, the extension
to all cosets on p.~\pageref{par:parabolic-tower} and the tangent
comparison of Section~\ref{detail:uniform-marked-tangents}
place these over the same diagonal. For the residue calculation in the tangent
comparison at $M=1$ see p.~\pageref{par:mass-one-residue} of Part~I. The conjugations
are torus rescalings and positive-charge zero modes, so they
preserve the leading charges in the filtration of Section~\ref{main:B2}. For $i\ne
j$ the vector
$2\alpha_j-(\alpha_i,\alpha_j)\alpha_i$ is transverse to $\alpha_i$
and pairs positively with $\alpha_j$. Its bare exponential in the
$i$th parabolic before conjugation gives a leading charge impossible in $E_j$.
Indeed leading charges in $E_j$ are antidominant along $\alpha_j$,
by the injection of the rank-one simple at its first charge.
Consequently the $E_i$ are pairwise distinct.

The intersection and dimension argument of
Lemma~\ref{lem:physical-root-generation} uses only this common
diagonal and the rank-one calculation. In particular it does not
use the present rank assertion. It gives generators $Y_i$ of
$\mathcal B_N$ satisfying $Y_i^2=\one+Y_i$. The subcategory
local over $E_i$ is generated by $\mathcal J$ and $Y_i$, so the
$Y_i$ are distinct by \cite[Theorem~4.10 and Remark~4.12]{DMNO}.
The rank-one inclusion is pivotal.
Indeed the trace on the induced rectangular algebra and on
each induced module is divided by the same extension dimension.
Their ratios, hence the dimensions of the $Y_i$, are unchanged.
The classification in \cite[Theorems~1.1 and~1.5, Corollary~15.3]{h3-HL}
now applies to these generators. Equivalently, one may switch
all the rank-one branches by one Galois automorphism and switch back.

\smallskip
\noindent\emph{The edge in three slots.}
The possibilities are $A_2$ and $A_1\sqcup A_1$. In the second case
$\mathcal B_3$ is the product of two Yang--Lee categories. Its centre
has twists of order dividing five, since the rank-one category
admits the modular realization $M(2,5)$ with nontrivial twist
$\exp(-2\pi i/5)$. The Lagrangian equivalence
$\mathcal K\simeq_{\rib}Z(\mathcal B_3)$ follows by the argument
of Theorem~\ref{thm:actual-relative-centre} in $\mathcal K$.
All twists in $\cR$ would then have order dividing $15$.

In fact $\eta(\tau)^2\ch V_{3,3}(-1/\tau)$ has a nonzero
$q^{1/4}$ coefficient. In Proposition~\ref{prop:character} and
\eqref{eq:weil} the vacuum coset is zero since $\rho\in Q$. For $w\in S_3$ the
lattice discriminant group is $D_w=K_w^{-1}P/Q$, where $K_w=3-w-w^{-1}$. For
either three-cycle $K_w=4\,\id$ on the
trace-zero plane. For a root $\alpha$ the vector $\alpha/4$
belongs to $K_w^{-1}P$ and contributes with positive sign.
The identity and the reflections have discriminant group orders $3$
and $15$, respectively, so their quadratic forms have odd level.
There is no cancellation. But a simple of lowest weight $h$
contributes only powers congruent to $h+(2-c)/24=h+1$ modulo
$\Z$, since $c=-22$. This contradicts the asserted twist bound.
Thus the two marked nodes are adjacent.

\smallskip
\noindent\emph{Induction on the interval.}
For $N\ge4$ the first and last $m=N-1$ slots give fully faithful
tensor embeddings of the smaller neutral boundaries. Indeed give
the old neutral modules transverse label zero. Their underlying
objects lie in $\mathcal K_m$ and centralize the old currents.
Induction along the order-$m$ graph is tensor on them and is
fully faithful since each other graph term has nonzero transverse
coset. The rectangular algebra induces to $A$, and forgetting
locality over the intermediate algebra preserves the product
over $A$. The same induction on each contained elementary
parabolic preserves its marked generator. Alternatively, its
image is determined by locality over $E_i$ and degree zero,
which leave just one nonunit simple in that rank-one subcategory.

Every consecutive pair is therefore an edge by induction.
The finite ADE diagram is a forest, so these edges exhaust it.
The based ring has type $A_{N-1}$, giving $g=N!$, and the tensor
uniqueness in \cite[Corollary~15.3]{h3-HL} identifies the negative
branch. A tensor automorphism of the identity acts by a scalar
$z_i$ on $Y_i$ with $z_i^2=1$ and $z_i^2=z_i$. Thus the pivotal
structure is unique.
\end{proof}

\subsection{The mass-one ribbon factorization}

The commutative algebra $A$ in the centralizer of the currents
has just one simple local module there. Its category of modules
therefore identifies this centralizer with a Drinfeld centre.
Under this equivalence the multiplication of $A$ can be read
off from the adjunction for the forgetful functor.
Here $t=\varphi^2$, $q=q_1$ and $d_g=d_\rho(g)$. Write
$[j]_u=1+u+\cdots+u^{j-1}$, $n(\lambda)=\sum_i(i-1)\lambda_i$,
$h(\square)$ for a hook length and $f^\lambda$ for the number of
standard tableaux of shape $\lambda$.
\begin{theorem}[The mass-one ribbon category]\label{thm:k3}
For every $N\ge2$ at $k=3$ one has
\begin{equation}\label{eq:k3}
 \Rep(V_{N,3})\simeq_\rib\cP_{1,N-1}\boxtimes Z(\cF^-_{N-1}),
\end{equation}
and the lattice algebra $V_{A_{N-1}}|_{V_{N,3}}$, with its vertex multiplication, corresponds to $\one\boxtimes I(\one)$, where $I$ is the right adjoint of the forgetful functor $Z(\cF^-_{N-1})\to\cF^-_{N-1}$.  The simple modules are the pairs $(g,Z)$, $g\in P/Q$, $Z\in\Irr Z(\cF^-_{N-1})$, with
\[
 \theta_{(g,Z)}=d_g\,q(g)\,\theta_Z,\qquad \dim(g,Z)=d_g\dim Z .
\]
The canonical algebra decomposes as $I(\one)=\bigoplus_{\lambda\vdash N}f^\lambda Z_\lambda$ with $\theta_{Z_\lambda}=1$ and categorical dimension the generic degree
\[
 \dim Z_\lambda=G_\lambda(\varphi^{-2}),\qquad G_\lambda(u)=u^{n(\lambda)}\frac{\prod_{j=1}^N[j]_u}{\prod_{\square\in\lambda}[h(\square)]_u}.
\]
Here $\lambda$ is the generic-degree index. In the partition
convention of Corollary~\ref{cor:latticealgebra},
$\one\boxtimes Z_\lambda=Y_{\lambda^\prime}$. Equivalently, after translation by
$-\rho$ as in Section~\ref{sec:centre-data}, its label $(0,\lambda^\prime)$ places
the partition $\lambda^\prime$ on the zero orbit and the empty partition on every
other orbit.
In particular $Z_{(N)}=\one$.
\end{theorem}

\begin{proof}
The pointed splitting in Theorem~\ref{thm:actual-mass-one-boundary}
reduces the assertion to the Lagrangian algebra $A\in\mathcal K$.
The extension-centre equivalence of
Theorem~\ref{thm:actual-relative-centre}, applied to $\mathcal K$,
identifies $\mathcal K$ with $Z(\mathcal K_A)$ and free induction
with forgetting the half-braiding. The right adjoint at the unit
represents $X\mapsto\Hom_{\mathcal K_A}(F_A X,\one)$.
Under free-module adjunction this is $\Hom_{\mathcal K}(X,A)$.
Tensoring two maps to the unit corresponds to multiplying their
adjoints in $A$, so the identification preserves the algebra
structure. Dimensions and twists multiply in the two factors.

For the summands apply Theorem~\ref{cont:lb:lb:branch} at zero
charge and Corollary~\ref{cor:latticealgebra}. The sign convention
in the vacuum Weyl sum transposes the partition. Thus the summand
labelled $\lambda'$ has multiplicity $f^{\lambda'}=f^\lambda$
and dimension $G_\lambda(t^{-1})$. Its twist is trivial since the
twist of $A$ is trivial. The branching calculation uses only the
resolved characters of Part~I and is independent of this
identification of the centre.
\end{proof}

\subsection{Ranks and simplicity of the centre factor}
\label{extra:simplecentres}
It remains to separate the two factors in the count of
simple modules. The pointed factor contributes $N$. At $M=1$
this cancels the prefactor in Theorem~\ref{thm:zeta}, giving
\[
 \rk Z(\cF^-_{N-1})=[x^N]\prod_{j\ge1}
           \frac{(1-x^j)^2}{1-3x^j+x^{2j}}.
\]
For $N=2,3,4,5$ the two ranks are
\[
\begin{array}{c|rrrr}
 N&2&3&4&5\\ \hline
 \rk Z(\cF^-_{N-1}) &4&10&29&72\\
 \rk\Rep(V_{N,3}) &8&30&116&360
\end{array}
\]
\begin{corollary}[Consequence of He--Liu]\label{extra:HeLiu}
For $N\ge3$ the centre $Z(\cF^-_{N-1})$ is simple and prime.
Each nonunit simple object generates it as a fusion category.
Its Grothendieck ring has no nontrivial proper based fusion subring,
and no fusion category categorically Morita equivalent to
$\cF^-_{N-1}$ admits a braiding.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:actual-mass-one-boundary} identifies the neutral
category with the negative type-$A_{N-1}$ Fibonacci--Hecke category.
Its fusion rules are the Fibonacci--Coxeter rules. The diagram is
connected and has at least two vertices, so the assertions follow
from \cite[Theorem~1.1 and Corollaries~1.2--1.3]{HeLiuSimple}.
The theorem applies to any complex realization of these fusion rules.
\end{proof}
The conclusion concerns the centralizer of the currents. The full
category retains the nontrivial pointed factor in \eqref{eq:k3}.
The rank-one diagram lies outside the stated range.

\subsection{Modular matrices of the type-\texorpdfstring{$A$}{A} centres}
\label{sec:centre-data}

The centralizer consists of the simples with the same monodromy with the currents
as the vacuum. In the coordinates of Part~I this condition is an affine
congruence. Translation by $-\rho$ makes the congruence homogeneous and introduces
a phase which cancels the sign of the pointed factor.

In the rest of this section $T$ denotes the matrix of twists,
with $T_{00}=1$. The matrix acting on characters has the
additional factor $e^{-2\pi i c/24}$ for central charge $c$.
We normalize $S$ by $S_{00}>0$.
For $w\in S_N$ put
\[
 K_w=3-w-w^{-1},\qquad D_w^0=K_w^{-1}Q/Q,\qquad
 B_w(x,y)=(x,K_wy),\qquad Q_w(x)=\tfrac12 B_w(x,x).
\]
Indeed the condition on $Y\in K_w^{-1}P/Q$ is $[K_wY]=[\rho]$ in $P/Q$. Since
$K_w\rho-\rho\in Q$, the translated coordinate $x=Y-\rho$ belongs to $D_w^0$.
The forms $B_w$ and $Q_w$ take values modulo $\Z$. If the cycles of $w$ have
lengths $d_1,\ldots,d_s$, then
\[
       |D_w^0|=\prod_{j=1}^s(t^{d_j}+t^{-d_j}-2).
\]
Indeed $K_w$ acts as the identity on the constant line, and
the determinant on a cycle is the product over the $d_j$-th
roots of unity of $3-z-z^{-1}$.

Let $C$ range over the finite orbits of
$\phi(u,v)=(v,3v-u)$ on $(\R/\Z)^2$. A label $\boldsymbol\lambda$
assigns to each $C$ a partition $\lambda_C$, possibly empty, with
$\sum_C |C|\,|\lambda_C|=N$. The sum of the points on each orbit
is zero, since it is fixed by $\phi$ and $\det(1-\phi)=-1$.
There is consequently no further sum constraint.

For $x\in D_w^0$ read its coordinates modulo one along each cycle
of $w$, in the order $i,w^{-1}i,w^{-2}i,\ldots$. Consecutive
pairs follow $\phi$. A cycle travelling $a$ times around $C$
contributes a part $a$ to a partition $\mu_C(w,x)$. Define
\[
 L_w^{\boldsymbol\lambda}(x)=
 \begin{cases}
 \displaystyle\prod_C \chi^{\lambda_C}(\mu_C(w,x)),
       &|\lambda_C|=|\mu_C(w,x)|\ \text{for every } C,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Here $\chi^\nu$ is the symmetric-group character of shape $\nu$,
and the empty factor is one. This uses only symmetric-group
character tables and finite abelian groups.

\begin{theorem}[Centre matrices]\label{thm:centre-fourier}
The labels above parametrize the simples of $Z(\cF^-_{N-1})$.
The unit has partition $(1^N)$ on the zero orbit. In these labels
\[
\begin{aligned}
 S^-_{\boldsymbol\lambda,\boldsymbol\nu}
 &=\frac1{N!}\sum_{w\in S_N}\frac1{\sqrt{|D_w^0|}}
 \sum_{x,y\in D_w^0}
 L_w^{\boldsymbol\lambda}(x)L_w^{\boldsymbol\nu}(y)
 \exp(-2\pi i B_w(x,y)),\\
 T^-_{\boldsymbol\lambda,\boldsymbol\lambda}
 &=\exp(2\pi i Q_w(x))
       \qquad\bigl(L_w^{\boldsymbol\lambda}(x)\ne0\bigr).
\end{aligned}
\]
In particular $S^-_{00}=1/P_W(t^{-1})$. For the positive branch
$Z(\cF^+_{N-1})$, apply any field automorphism taking
$\sqrt5$ to $-\sqrt5$ to both matrices, up to simultaneous
relabelling. Thus $S^+_{00}=1/P_W(t)$ and the rank series in
Section~\ref{extra:simplecentres} holds on both branches.
\end{theorem}
\begin{proof}
Apply the Fourier formula of Theorem~\ref{thm:S} with the
label identification of Theorem~\ref{cont:h4:thm:recognition}. The monodromy test in
Proposition~\ref{prop:labelfacts} puts the centralizer of the
currents on the vacuum fibre $[K_w Y]=[\rho]$ in $P/Q$.
Indeed $K_w$ acts trivially on $P/Q$, and
$K_w^{-1}P/Q=(P/Q)\perp D_w^0$. Write $Y=\rho+x$ in that fibre.
The coordinate residues of $\rho$ are constant. Translating them
to zero recentres the affine recurrence of the vacuum fibre.
Equivalently $K_w x\in Q$ is precisely the homogeneous recurrence
above. Conversely each periodic string gives such residues and
their sum is zero modulo one, so a trace-zero lift exists and is
unique modulo $Q$. For a fixed multiset of primitive strings the
permutation of the identical copies of $C$ has cycle type $\mu_C$.
The resolved character of that permutation is therefore exactly
$L_w^{\boldsymbol\lambda}(x)$. At the zero string the alternating
vacuum sum gives the sign representation.

The cross terms with $\rho$ are integral. Also
$Q_w(\rho)-(\rho,\rho)/2=\|\rho-w\rho\|^2/2\in\Z$.
Dividing the character $T$ by its vacuum entry gives the asserted
twist and proves independence of the supporting pair $(w,x)$.
In the Fourier kernel the common phase is
$\epsilon=\exp(-2\pi i(\rho,\rho))=(-1)^{\binom{N+1}{3}}$.
The full discriminant has order $N|D_w^0|$. The resolved
character matrix has vacuum entry
$\epsilon/(\sqrt N\,P_W(t^{-1}))$ by Theorem~\ref{thm:uniformS}.
By \eqref{eq:k3} the normalized centre matrix is therefore
$\epsilon\sqrt N$ times the restriction to that fibre. This
cancels the phase and the pointed denominator. For the two labels the vectors are
$(L_w^{\boldsymbol\lambda}(x))_{w,x}$ and $(L_w^{\boldsymbol\nu}(x))_{w,x}$, with
$x\in D_w^0$ for each $w$. Each has squared norm $N!$ for the ordinary sum of
squared absolute values. Normalizing the two vectors accounts for the factor
$1/N!$.

Finally apply the field automorphism to a skeletal presentation
including the duality and pivotal maps. The half-braiding
equations and their intertwiners are carried to those of the
conjugate category, so taking the centre commutes with this
operation. Each generator dimension $-\varphi^{-1}$ becomes
$\varphi$. By \cite[Corollary~15.3]{h3-HL} the resulting category
is the positive type-$A$ category, with the unique pivotal
structure. The conjugate vacuum entry is positive, so the same
normalization gives the stated $S^+$.
\end{proof}

\begin{consequence}[Order of the twist]
Let $F_0=0$, $F_1=1$, $F_{d+1}=F_d+F_{d-1}$ and
$L_d=F_{d-1}+F_{d+1}$ for $d\ge1$. On either branch
\[
 \operatorname{ord}(T)=\operatorname{lcm}_{1\le d\le N} b_d,
 \qquad b_d=
 \begin{cases}
 L_d&d\text{ odd},\\
 5F_d&d\text{ even}.
 \end{cases}
\]
The first four orders, starting with $N=2$, are $5,20,60,660$.
\end{consequence}
\begin{proof}
Every $x$ occurs with nonzero coefficient by taking single-row
partitions on its strings. The required order is the least common
multiple of the levels of the quadratic forms $Q_w$. Each cycle
has integral coordinate sum since $K_w x$ is integral and $K_w$
preserves the sum on the cycle. We may choose lifts of sum zero
separately on every cycle. This splits the quadratic form
orthogonally, and a single $d$-cycle can be completed by fixed
points. It suffices to compute its level.

Write $K=3-c-c^{-1}$ on $\Z^d$ for a $d$-cycle $c$. The case
$d=1$ is trivial. For $d\ge2$ the diagonal entry $a$ of $K^{-1}$
is $F_{2d}/(t^d+t^{-d}-2)$. Indeed the successive principal
cofactors along the open chain have initial values $1,3$
and recurrence $u_j=3u_{j-1}-u_{j-2}$. The denominator is
$L_d^2$ for odd $d$ and $5F_d^2$ for even $d$ by Binet's formula.
Thus $a=F_d/L_d$ or $L_d/(5F_d)$, respectively. The elements
$x_i=K^{-1}e_i-e_1$ generate the trace-zero discriminant, since
$K^{-1}$ preserves coordinate sums. Their common quadratic value
is $(a+1)/2$ modulo one. For odd $d$ this is $F_{d+1}/L_d$,
and for even $d$ it is $(F_{d-1}+3F_d)/(5F_d)$.
These fractions are reduced by coprimality of consecutive
Fibonacci numbers and $L_d^2-5F_d^2=4(-1)^d$.
The neighbouring entry of $K^{-1}$ is $(3a-1)/2$, including
the doubled edge for $d=2$. It and $a$ have denominators
dividing $b_d$, and the same recurrence gives this for every
entry. Hence $b_d$ kills all pairings as well as the quadratic
values on the generators. The reduced fraction proves equality.
\end{proof}

The realization in \eqref{eq:k3} concerns the negative branch
inside the full vertex algebra category. Galois conjugation
here is an operation on tensor categories.

\minorheading{The ten simples in type \texorpdfstring{$A_2$}{A2}.}
For $N=3$ write $u=t^{-1}$ and $P=P_{S_3}(u)=4u(1+u)$.
The three labels at zero are the partitions of three.
There are two orbits of exact length two and five of exact
length three, from $|\mathrm{Fix}(\phi^d)|=1,5,16$ for
$d=1,2,3$. The centre data specialize to
\[
\begin{array}{lccc}
\toprule
 \text{support or partition}&\text{number}&\dim&\text{twists}\\
\midrule
 (1^3)&1&1&1\\
 (2,1)&1&u+u^2&1\\
 (3)&1&u^3&1\\
 \text{one fixed point and a two-cycle}
     &2&-P/\sqrt5&e^{2\pi i/5},e^{-2\pi i/5}\\
 \text{one three-cycle}
     &5&P/4&1,i,i,-i,-i\\
\bottomrule
\end{array}
\]
Indeed the vacuum Fourier coefficient on a primitive cycle
has the sign of the supporting permutation. For the two-cycles
one may take coordinates $(0,a/5,-a/5)$ with $a=1,2$.
For the three-cycles the primitive strings, up to cyclic order,
are $(0,1/2,1/2)$, $(0,\pm1/4,\mp1/4)$ and
$(\pm1/4,\pm1/4,1/2)$ with simultaneous signs in the last pair.
The positive spectrum replaces the two fifth roots by
$e^{\pm4\pi i/5}$, in agreement with the $2D2$ calculation
\cite[Theorem~6.8 and Example~6.9]{GI}.

Grouping the sum in Theorem~\ref{thm:centre-fourier} by
conjugacy class replaces $1/N!$ by $1/|C_{S_N}(w)|$. Since
the coordinates of $wx$ are $x_{w^{-1}i}$, this is also the
form of the matrix in \eqref{sl:fourier}.

\subsection{Surface dimensions and Dehn twists}
\label{sec:centres-surfaces}

For the dimension of the space of states only the vacuum row
is needed. Its entries factor over the periodic orbits. The
sign of the vacuum character transposes the partition on
each orbit, just as it did for the lattice algebra.
Let $\mathcal V^\pm_{g,N}$ be the space of states of the centre
$Z(\cF^\pm_{N-1})$ on a closed oriented surface of genus $g$.
For a partition $\lambda$ and a positive integer $d$ put
\[
 H_{d,\lambda}(v)=
 \frac{(v-1)^{d|\lambda|}v^{d\,n(\lambda')}}
      {\prod_{\square\in\lambda}(v^{d h(\square)}-1)},
 \qquad
 a_d=\frac1d\sum_{j\mid d}\mu(d/j)(t^j+t^{-j}-2),
\]
where $\mu$ is the M\"obius function and $H_{d,\varnothing}=1$.
The integer $a_d$ counts the primitive orbits of length $d$,
by applying inversion to $|\mathrm{Fix}(\phi^j)|$.

\begin{corollary}[Surface dimensions]\label{cor:centre-surfaces}
Put $v=t^{-1}$ on the negative branch and $v=t$ on the
positive branch. In the labelling transported by
Theorem~\ref{thm:centre-fourier} one has
\[
 S^\pm_{0,\boldsymbol\lambda}
    =\prod_C H_{|C|,\lambda_C}(v),
 \qquad
 \dim\mathcal V^\pm_{g,N}=[z^N]\prod_{d\ge1}
 \left(\sum_\lambda z^{d|\lambda|}
      H_{d,\lambda}(v)^{\,2-2g}\right)^{a_d}.
\]
The sum is over all partitions. At $g=1$ this recovers the
centre rank of Section~\ref{extra:simplecentres}.
\end{corollary}
\begin{proof}
For $u=t^{-1}$ the vacuum Fourier coefficient of a cycle of
length $\ell$ contributes
$(-1)^{\ell-1}u^{\ell/2}/(1-u^\ell)$.
Fix a primitive orbit $C$ of length $d$. A cycle making $j$
turns around $C$ has $d$ choices of initial point. Thus its
cycle-index denominator $dj$ reduces to $j$. For a partition
$\nu$ of $m=|\lambda_C|$ the resulting denominator is
$z_\nu=\prod_j j^{m_j(\nu)}m_j(\nu)!$, where $m_j(\nu)$
counts parts equal to $j$. The sign is
$(-1)^{(d-1)m}\operatorname{sgn}(\nu)$. Consequently the
factor for $C$ in the vacuum row is
\[
 (-1)^{(d-1)m}u^{dm/2}
 \sum_{\nu\vdash m}\frac{\chi^{\lambda_C'}(\nu)}{z_\nu}
             \prod_{j\in\nu}\frac1{1-u^{dj}}
 =(-1)^{(d-1)m}u^{dm/2}
       s_{\lambda_C'}(1,u^d,u^{2d},\ldots).
\]
Here $s_\lambda$ is the Schur function and the product counts
parts with multiplicity. The principal specialization used in
Proposition~\ref{prop:hook} and $1-u=\sqrt u$ give
$H_{d,\lambda_C}(u)$. This expression is rational in $u$, so
conjugation gives the positive formula. The Verlinde dimension
formula \cite[(48)]{ABO} sums
$S_{0,\boldsymbol\lambda}^{2-2g}$ over the labels. Taking
independent partitions on each orbit and recording total
length gives the product.
\end{proof}

For either centre abbreviate its matrices by $S,T$ and put
\[
 D_h(i_1,\dots,i_s)=\sum_j S_{0j}^{\,2-2h-s}
                         \prod_{b=1}^s S_{i_bj}.
\]
By the gluing rule and the labelled Verlinde formula
\cite[Definition~2.13, Lemma~2.4(ii) and (48)]{ABO}, the Dehn twist about a simple closed
curve on a surface of genus $g\ge1$ has, in the convention
where the twist of a strand is $\theta_i=T_{ii}$, characteristic
polynomial
\[
 \prod_i(X-\theta_i)^{m_i},\qquad
 m_i=\begin{cases}
 D_{g-1}(i,i^*)&\text{for a nonseparating curve},\\
 D_h(i)D_{g-h}(i^*)&\text{for a curve separating genera $h$ and $g-h$}.
 \end{cases}
\]
Indeed cutting the curve gives the summands with boundary labels
$i,i^*$, and the twist acts by $\theta_i$ on the corresponding
summand. In the nonseparating case each summand is nonzero,
since $i\otimes i^*$ contains the unit and each remaining handle
can carry the unit. Thus the order for every nonseparating
curve is the order computed in Section~\ref{sec:centre-data}.
These spectra do not determine the relative positions of the
eigenspaces for intersecting curves.

\Needspace{9\baselineskip}
\section{The fusion ring in arbitrary mass}\label{main:B4}

At mass one a reduced expression for $w$ gives a simple
object. In higher mass the corresponding product of root
objects can have several simple summands, and a summand can
occur more than once. We can see both phenomena by moving
lattice charges through the product.

A charge on the line of a simple root fixes the corresponding
root object. Inserting such a charge at each letter of a word
gives an endomorphism whenever the sum of the charges is zero.
The commutators of these endomorphisms determine a finite
twisted group algebra. Its matrix blocks account for the
multiplicities in a reduced word. To multiply individual
summands we must also distinguish the translates in each
charge orbit. This is the ambiguity illustrated by $Z_0^2$
in Section~\ref{sec:boundary-ambiguity}.

We recall the notation for the based ring of
Theorem~\ref{thm:RM}. Put $\Gamma=\Z/M$,
$T=\ker(\sum:\Gamma^N\to\Gamma)=Q/MQ$ and $G=P/MQ$.
Thus the neutral charge group denoted by $G$ in the local
notation of that theorem is denoted by $T$ here. If $w\in S_N$,
write $H_w=(1-w)\Gamma^N$, $d(w)=N-c(w)$. The neutral basis
is $b_{a,w}$ for $a\in T/H_w$. The full basis has $a\in G/H_w$.
In either basis $b_{a,1}$ represents $U_a$ and multiplication
by it translates the coset. The simple-root classes are
$b_{0,s_i}$ for $s_i=(i,i+1)$.

\subsection{Generation by the root parabolics}

For intermediate algebras of the lattice extension the
Galois correspondence reverses inclusions. Generation of the
boundary is therefore a question about the intersection of
the root parabolics. On the first nonzero charge of a vector
this intersection can be computed by screenings.
\begin{lemma}[Generators of the lattice boundary]\label{lem:physical-root-generation}\label{par:root-generation}
The lattice boundary $\cR_A$ is generated by its local invertibles
$U_g$, $g\in P/MQ$, and the marked root objects $Y_1,\ldots,Y_{N-1}$.
Its neutral component is generated by the charges $Q/MQ$ and these
root objects.
\end{lemma}
\begin{proof}
For $N=2$ the assertion below is the rank-one boundary theorem. Take $N\ge3$. The elementary parabolics of p.~\pageref{par:parabolic-tower} contain the same diagonal. Write $E_i$ for the parabolic along $\alpha_i$ and $D=V_{N,M+2}$. We claim
\[
                          \bigcap_i E_i=D .
\]
For $M\ge2$ use p.~\pageref{par:parabolic-tower}. At $M=1$ the same transport
follows from the tangent comparison in
Section~\ref{detail:uniform-marked-tangents} and the residue calculation on
p.~\pageref{par:mass-one-residue} of Part~I, as on p.~\pageref{par:mass-one-maximal}. A
vector in $E_i$ has its first charge antidominant along $\alpha_i$. At this charge
its longitudinal oscillator component is in the negative rank-one simple of that
longitudinal weight, with arbitrary transverse oscillators. Indeed each
longitudinal simple injects at its own distinct first charge and the even and odd
sheets have the prescribed transverse momenta. Positive-current gauges preserve
these first charge components; torus characters rescale them on the whole Fock.

Thus for a vector in the intersection every component of minimal height has
momentum $-\sqrt M\lambda$, $\lambda\in Q\cap P^+$. Write $S_i(m)$ for the
$m$-fold screening in the ordinary rank-one free boson along $\alpha_i$. At this
charge the component belongs to the kernels of the screening powers
$S_i(\langle\lambda,\alpha_i^\vee\rangle+1)$ for all $i$. The transverse Focks are
unchanged in this kernel statement because the screening uses only the root boson.

Write $X_\lambda=L(\lambda,\lambda)$ and let $j_N^\lambda$ be its ordinary Fock
embedding at charge $-\sqrt M\lambda$, the leading component of the lift in
Theorem~\ref{thm:cutinduction}. Arakawa--Frenkel \cite[(3.16), Theorem~4.3]{AF}
identify the common kernel in the whole Fock with $j_N^\lambda X_\lambda$. The
lifted copy in $D$ realizes its whole image. Subtract these lifts for all minimal
charges and iterate. Each grade has a finite charge set, so this proves the
equality of subalgebras.

The Galois correspondence \cite[Theorem~4.10 and Remark~4.12]{DMNO} now says that the boundary subcategories local over the $E_i$ generate $\cR_A$. In each such subcategory take all local invertibles $U_g$, $g\in G=P/MQ$, and the marked rank-one near-group object $Y_i$ embedded as in Corollary~\ref{cor:parabolic-ring}. It is self-dual and
\[
         Y_i^2=\sum_{a\in\langle\alpha_i\rangle}U_a+M Y_i .
\]
The stabilizer of $Y_i$ among $G$ is exactly this order-$M$ line, by rigid adjunction. The central lift of the local group lets its elements pass across $Y_i$. Thus the fusion subcategory generated here has the $|G|$ invertibles and $|G|/M$ distinct translates of $Y_i$. Its Frobenius--Perron dimension is $|G|(1+t)$ since $(\FPdim Y_i)^2=M t$. This is the full dimension of the subcategory local over $E_i$: the rectangular lattice algebra induces freely to $A$ over $E_i$, so $\FPdim_{\Rep E_i} A=1+t$ by the rank-one lattice index, and the local lattice category has dimension $|G|$. We have proved that the full lattice boundary is generated by the local invertibles and the $N-1$ root objects. The grading by the full-weight currents has degree map $G\to P/Q$ and each $Y_i$ has degree zero since it occurs in its square. Thus the neutral component is generated by the root objects and the charges $Q/MQ$. \end{proof}

The comparison with the independent interchanges, including the pivotal and central markings, is proved in Section~\ref{cont:allrank-h3}.

\subsection{Charge orbits and reduced products}\label{h3:section:charge}

We work first in a fusion category with the root objects
and the central action of $T$ just described. We use $g_a$
for the invertible with charge $a$, and $X_i$ for the root
object, reserving $U_a,Y_i$ for their lattice realizations.
A choice of isomorphisms $g_a X_i\to X_i$ determines a
projective action on longer products. Although its multiplier
depends on these choices, its commutator does not.

\subsubsection{Adjacent roots and the Coxeter group of charge orbits}\label{h3:part:charge}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\one}{}\renewcommand{\one}{\mathbf1}
\providecommand{\cF}{}\renewcommand{\cF}{\mathcal F}
\providecommand{\Hom}{}\renewcommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{}\renewcommand{\End}{\operatorname{End}}
\providecommand{\FPdim}{}\renewcommand{\FPdim}{\operatorname{FPdim}}
\providecommand{\Irr}{}\renewcommand{\Irr}{\operatorname{Irr}}
\providecommand{\Mat}{}\renewcommand{\Mat}{\operatorname{Mat}}
\providecommand{\im}{}\renewcommand{\im}{\operatorname{im}}
\providecommand{\radic}{}\renewcommand{\radic}{\operatorname{rad}}

The two orders of multiplication of adjacent roots have
the same stabilizer. The commutator on that stabilizer
distinguishes the two simples. For words of length three
the stabilizer is smaller, and the question is whether the
two orders give the same orbit.

\paragraph{The adjacent-root calculation}
Take $M>1$, let $C=\Z/M$, and put $T=C\alpha\oplus C\beta$ for adjacent simple roots. Fix a primitive $M$th root $\zeta$. Write $e$ for the integral form with matrix
\(\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)\)
on $\alpha,\beta$. A marking is a braided tensor functor from the pointed category on $T$, with trivial associator and braiding $\zeta^{e(a,b)}$, to $Z(\cF)$, whose underlying objects $g_a$ are distinct invertibles. Replacing $\zeta$ by $\zeta^{-1}$ gives the reverse lattice marking. Let $\cF$ be a complex fusion category with this marking and self-dual simple objects $X,Y$ with
\begin{equation}\label{h3:charge:square}
 X^2=\bigoplus_{a\in A}g_a\oplus M X,\qquad
 Y^2=\bigoplus_{b\in B}g_b\oplus M Y,\qquad
 A=C\alpha,\quad B=C\beta .
\end{equation}
Here products denote tensor products and equalities of objects denote isomorphisms. Write $P=XY$, $P'=YX$, $U=XYX$ and $V=YXY$.

\Needspace{5\baselineskip}
\begin{theorem}\label{h3:charge:adj}
The objects $P,P'$ are distinct simples. Each of $U,V$ is a multiplicity-free sum of $M$ simples in one $T$-orbit with stabilizer $C(\alpha+\beta)$. Moreover
\[
 \dim\Hom(\one,(XY)^3)=
 \begin{cases}
 M,&U\simeq V,\\
 0,&U,V\text{ have disjoint simple supports}.
 \end{cases}
\]
These cases are exhaustive. In the first case the subcategory generated by $X,Y$ has rank $(M+1)(M+2)$ and Frobenius--Perron dimension
\[
 D_2=M^2(1+2t+2t^2+t^3),\qquad t+t^{-1}=M+2,\quad t>1.
\]
In the second case $\FPdim(\cF)\ge D_2+M^2t^3$.
\end{theorem}

\begin{proof}
The stabilizers of $X,Y$ are exactly $A,B$ by rigidity and \eqref{h3:charge:square}. Since $A\cap B=0$, rigidity gives
\(\dim\End(XY)=\dim\Hom(X^2,Y^2)=1\).
The same holds for $YX$. Both are fixed by $T$. For a simple $S$ fixed by $T$, the spaces $\Hom(g_a S,S)$ are lines. Composition gives a projective stabilizer action, whose commutator character is invariant under isomorphism of $S$. To act on $XY$, use the $\alpha$-stabilizer of $X$ directly and move the $\beta$ charge across $X$ to act on $Y$. Interchanging the order of these two maps introduces the scalar $\zeta^{e(\beta,\alpha)}$ in the convention of Lemma~\ref{h3:charge:charged}. On $YX$ the corresponding scalar, in the same order of the two roots, is $\zeta^{-e(\alpha,\beta)}$. Their ratio is $\zeta^{(\alpha,\beta)}=\zeta^{-1}\ne1$. Hence $P\not\simeq P'$.

Rigidity also gives
\[
 \dim\End(U)=\dim\Hom(Y,X^2YX^2)=M .
\]
In this expansion $g_aYg_{a'}$ contributes one exactly when $a'=-a$. The terms containing one $X$ vanish since the translates of $XY,YX$ are simple of dimension $\delta^2$, distinct from $\delta=\FPdim Y=t-1$. Moving the leftmost $X$ across the Hom gives $\Hom(Y,XYX)\cong\Hom(XY,YX)=0$ for the term containing two copies of $X$. The same calculation gives $\dim\End(V)=M$.

The endomorphisms obtained by inserting the charges $(j\alpha,0,-j\alpha)$ at the three positions of $U$ span a twisted cyclic group algebra, by Lemma~\ref{h3:charge:charged}. Its dimension is $M$ and its cocycle is a coboundary over $\C$. It is all of $\End(U)$. Thus each primitive idempotent cuts out one simple with multiplicity one. To compute the orbit, multiply the three charged maps using \eqref{h3:charge:commutator}. For $x=(1,0,-1)$ and a homogeneous operator of total charge $u\alpha+v\beta$ the commutator is $\zeta^{-(u-v)}$ in that order. Indeed $S^{\mathsf T}x=(1,-1,1)$ in \eqref{h3:charge:Seifert}. Conjugation therefore translates the Fourier idempotents transitively with the claimed stabilizer. Interchange the roots to obtain the assertion for $V$. Two transitive $T$-orbits of simple isomorphism classes that intersect coincide. Finally $\Hom(\one,(XY)^3)\cong\Hom(U^*,V)$ and $U^*\simeq U$.

Write the summands of $U$ as $Z_j$. Their common dimension is $\delta^3/M=t\delta$, since $\delta^2=Mt$. The objects already exhibited are the $M^2$ invertibles, $M$ translates of each of $X,Y$, the pair $P,P'$, and the $M$ objects $Z_j$. Their dimensions and stabilizers distinguish the indicated families. The sum of their squared dimensions is $D_2$. A disjoint orbit from $V$ adds $M(t\delta)^2=M^2t^3$.

If $U=V$, this list is closed under left multiplication by $T,X,Y$. For instance $XP=X^2Y$, $XP'=U$, and $XU=M P'+M U$. All $XZ_j$ are isomorphic because $A$ acts transitively on the $Z_j$ and fixes $X$ on the right. Thus $XZ_j=P'+U$. Similarly $YZ_j=P+U$. The squares and translation give the other products with the generators. Every word consequently belongs to the additive span of the list. Taking summands gives the stated fusion subcategory.
\end{proof}

In particular, the bound $\FPdim(\cF)<D_2+M^2t^3$ forces the nonzero vacuum coupling. The theorem determines the rank and the products with the simple-root generators. An identification of every $Z_jZ_l$ still needs the action on their individual charge channels.

In the Evans--Riesen ring $R_M(A_2)$ of Theorem~\ref{thm:RM} the origin is
$Z_0=b_{0,(13)}$. The $Z$ part of $Z_jZ_l$ is $M\sum_a Z_a+MZ_{j+l}$. To see the
last term, use normalized Hecke multiplication. At a descent the path either moves
to the shorter permutation with weight one or stays at the same permutation with
weight $\sqrt M$ after charge averaging. In the product of two longest reflections
the path which stays only at the middle letter of $s_1s_2s_1$ contributes the
extra term. Averaging over all $Z$ labels loses its position.

The root-rule counterexample and its spherical codegree obstruction are given in Section~\ref{sec:boundary-ambiguity}.

\paragraph{Charge endomorphisms in arbitrary rank}
Put $Q=A_r$ and $h=r+1$.
Let $T=Q/MQ$, and let $e$ now have diagonal entries $1$, entries $-1$ immediately above the diagonal, and all other entries zero in the simple-root basis. Thus $e+e^{\mathsf T}$ is the Cartan form. Use the central marking above on this $T$. Take simple objects $X_i$ fixed by $\langle\alpha_i\rangle$, as provided by their rank-one square if the roots have been realized in a common fusion category. Only the marking and these stabilizations enter this section.

For a word of length $l$, write $v_j=\alpha_{i_j}$, $W_{\boldsymbol i}=X_{i_1}\cdots X_{i_l}$, $w=s_{i_1}\cdots s_{i_l}$, $I=\{i_1,\ldots,i_l\}$, and $m=|I|$. Put $Q_I=\sum_{i\in I}\Z\alpha_i$, $T_I=Q_I/MQ_I$ and
\[
 D_{\boldsymbol i}:C^l\longrightarrow T_I,\qquad x\longmapsto\sum_j x_jv_j,
 \qquad K=\ker D_{\boldsymbol i}.
\]
For brevity write $D_0=D_{\boldsymbol i}$ in the following formulas.

\begin{lemma}\label{h3:charge:charged}
There is an injective homomorphism from a twisted group algebra $\C_\omega[C^l]$ to the total graded endomorphism algebra $\bigoplus_{a\in T}\Hom(g_a W_{\boldsymbol i},W_{\boldsymbol i})$, of degree $D_0$. Its degree-zero part embeds $\C_\omega[K]$ in $\End(W_{\boldsymbol i})$. On homogeneous basis elements the commutator exponent is
\begin{equation}\label{h3:charge:commutator}
 L(x,y)=\sum_{p>q} e(v_p,v_q)(x_p y_q-y_p x_q)
      = e(D_0x,D_0y)-x^{\mathsf T}S y ,
\end{equation}
where
\begin{equation}\label{h3:charge:Seifert}
 S_{pp}=1,\quad S_{pq}=(v_p,v_q)\ (p<q),\quad S_{pq}=0\ (p>q).
\end{equation}
\end{lemma}
\begin{proof}
Choose stabilizing isomorphisms $g_{jv_p}X_{i_p}\to X_{i_p}$ multiplicatively at each position. This is possible since the pointed associator is trivial in the marked gauge and $H^2(C,\C^\times)=0$. To apply one at position $p$, move its charge past the earlier tensor factors by its half-braiding. Products of these operators use the marked multiplication $g_ag_b\cong g_{a+b}$. For $p>q$, performing the $p$-operator after the $q$-operator crosses its charge over the charge assigned to $q$. Naturality of the half-braiding gives the scalar $\zeta^{e(v_p,v_q)}$ relative to the opposite order. This yields the first formula. Expanding $e(D_0x,D_0y)$ gives the second.

For independence, write the word as $H X_{i_l}$. Rigidity identifies
\(\Hom(g_aH X_{i_l},H X_{i_l})\cong\Hom(g_a H,H X_{i_l}X_{i_l}^*)\).
The endomorphisms with different last charges take values in the distinct summands $H g_{jv_l}$ of the latter target, using the inclusions adjoint to the chosen stabilizers. For a fixed last charge the half-braiding and tensoring by an invertible identify this piece with the maps for the shorter word in degree $a-jv_l$. Induction now proves independence in each degree. All charge operators are homogeneous isomorphisms, so their multiplication has precisely the asserted twisted group-algebra form.
\end{proof}

\begin{theorem}\label{h3:charge:matrix}
Write $d=h-c(w)$, where $c(w)$ counts cycles including fixed points. The
degree-zero subalgebra of endomorphisms generated by the charge operators has the
explicit form
\begin{equation}\label{h3:charge:blocks}
 \C_\omega[K]\ \simeq\
 \bigoplus_{1}^{M^{m-d}}\Mat_{\,M^{(l+d)/2-m}}(\C).
\end{equation}
The group $T_I$ permutes the central idempotents transitively. Their stabilizer in $T_I$ is $H_w=(1-w)\Z^h\bmod MQ$. These idempotents are primitive in the displayed subalgebra. Extra boundary endomorphisms can further decompose the corresponding objects.
\end{theorem}
\begin{proof}
The map $D_0$ is split surjective. Write $P_I=\Hom(Q_I,\Z)$, identified with the weight lattice of the parabolic root system. By \eqref{h3:charge:commutator}, the radical of the alternating form on $K$ consists precisely of
\[
 x=S^{-\mathsf T}D_0^{\mathsf T}\lambda,\qquad
 \lambda\in P_I/MP_I,\qquad D_0 S^{-\mathsf T}D_0^{\mathsf T}\lambda=0.
\]
All statements use the natural perfect pairing with the dual free $C$-module, so apply to composite $M$. Over the integers
\[
 D_0 S^{-\mathsf T}D_0^{\mathsf T}\lambda=(1-w^{-1})\lambda .
\]
Indeed $x_j=(\lambda-\sum_{p<j}x_pv_p,v_j)$, and subtracting $x_jv_j$ applies the reflection $s_{i_j}$. On each interval block of the support $I$, $P_I$ is the projection of the integral coordinate lattice to its sum-zero space. Hence the image of $1-w^{-1}$ on $P_I$ is all integral vectors having sum zero on every cycle of $w$. This subgroup is saturated of rank $d$. The radical thus has $M^{m-d}$ elements.

The twisted algebra of a finite abelian group is semisimple in characteristic zero. Its centre is spanned by the radical elements. Their restricted multiplier is a coboundary, and the algebra is free over this centre on representatives of $K/\radic L$. Each central character therefore has a matrix block of dimension $|K|/|\radic L|$, giving \eqref{h3:charge:blocks}. The exponent of its matrix size is a nonnegative integer. This also follows by joining and splitting cycles along the word, since at least $m$ joins connect previously separate support components.

For the radical element associated to $\lambda$, the commutator exponent with an arbitrary tuple $y$ is $-\lambda(D_0y)$. The characters of the radical thus obtained exhaust its dual. The stabilizer is the annihilator of the kernel of $1-w^{-1}$ on $P_I/MP_I$. By duality it is the image of the transpose map, namely $(1-w)P_I$ modulo $MQ_I$, which is $H_w$ by the same cycle calculation.
\end{proof}

\begin{lemma}[Formal reduced-word decomposition]\label{h3:charge:formalword}
For a reduced word of length $l$, support rank $m$ and permutation
$w$ of reflection length $d$, the formal based ring satisfies
\[
 X_{i_1}\cdots X_{i_l}
   =M^{(l+d)/2-m}\sum_{a\in T_I/H_w}b_{a,w}
 \quad\text{in }R_M(A_r).
\]
Consequently equality in $\dim\End(W_{\boldsymbol i})\ge M^{l-m}$
is a precise test that the predicted charge splitting has exhausted
the endomorphisms of this word.
\end{lemma}
\begin{proof}
In the Yokonuma--Hecke realization of Section~\ref{paperII:sec:boundary-ring}, let
$e_S$ denote the average of the group elements over $S$. The image of $X_i$ is
$\sqrt M\,e_{\Gamma\alpha_i}g_i$. Here $g_w$ is the product of the Hecke
generators $g_i$ along any reduced word for $w$, distinct from the charge objects
$g_a$ indexed by $a\in T$. Thus the length-increasing product is
$M^{l/2}e_{T_I}g_w$. The prefix conjugates of the simple roots span $Q_I$ by
induction on prefixes. Expanding $e_{T_I}$ in $H_w$-cosets gives
the displayed formula. Its multiplicity is exactly the matrix size
in \eqref{h3:charge:blocks}. The equality of endomorphism dimensions therefore
exhausts the stated charge splitting.
\end{proof}

\paragraph{The products in the longest orbit for two roots}\label{sec:sixpoint}
The six-point condition identifies the two reduced words of
length three. It leaves the coefficients of the products
$Z_iZ_j$ to be found. We determine them in two steps. The
charge action gives a common divisor, and formal codegrees
bound the Fourier coefficients of the quotients.

\begin{theorem}\label{h3:charge:universal}\label{prop:charge-sixpoint}
Under the marking and square relations of Theorem~\ref{h3:charge:adj}, assume that the generated subcategory is spherical. If
\[
                 \Hom(\one,(XY)^3)\ne0 ,
\]
its Grothendieck ring, with the two root classes marked, is $R_M(A_2)$ for every $M>1$. The same conclusion follows from the strict bound $\FPdim(\cF)<D_2+M^2t^3$. In particular it follows from $\FPdim(\cF)=D_2$, in which case the two roots generate all of $\cF$.
\end{theorem}
\begin{proof}
Write $\mathcal D=\langle X,Y\rangle$ and $\Gamma=T/C(\alpha+\beta)\cong C$. Take any origin in the $\Gamma$-torsor of summands of $U$, writing $g_a Z_j=Z_{j+\bar a}$ and $Z_0^*=Z_b$. Duality on the torsor is $j\mapsto b-j$. The non-$Z$ coefficients in $Z_0^2$ are determined by rigidity. Its pointed part comprises the $M$ charges mapping to $-b$. Each of the $2M$ translates of $X,Y$ occurs once by the multiplication rows $XZ_j=P'+U$, $YZ_j=P+U$. Each of $P,P'$ occurs $M$ times, by applying two root rows. For example $P Z_j=X(P+U)$ has $M$ copies of every $Z_l$. As $\FPdim Z_j=t(t-1)$, subtraction of these contributions from $\FPdim(Z_0)^2$ gives
\[
                        \sum_j[Z_0^2:Z_j]=M(M+1).
\]

\smallskip\noindent\emph{Divisibility.}

These coefficients are multiples of $M$. All three factors in a vacuum space computing $[Z_0^2:Z_j]$ are stabilized by $\gamma=\alpha+\beta$, with $e(\gamma,\gamma)=1$. Insert charge triples $(1,-1,0)$ and $(0,1,-1)$ on their tensor product. Lemma~\ref{h3:charge:charged} applies to different simples with this same cyclic stabilizer, since its proof uses only stabilization. The commutator is a primitive $M$th root by \eqref{h3:charge:commutator}. The resulting unital $\Mat_M(\C)$ action on the vacuum space proves divisibility. Put $m_j=[Z_0^2:Z_j]/M$. Then $m_j\in\Z_{\ge0}$ and $\sum_jm_j=M+1$.

\smallskip\noindent\emph{The two-dimensional character blocks.}

Let $K=\mathbb Q(t)$ and $\mathcal O_0=\Z[t]$. Here $t+t^{-1}=M+2$ and $t>1$. The discriminant $(M+2)^2-4$ lies strictly between consecutive squares. The invertibles have categorical dimension one since they all fix the simple $P$, whose categorical dimension is nonzero. The root squares and $XYX=YXY$ force a common root dimension $\delta'$, either $t-1$ or $t^{-1}-1$. If $t'=1+\delta'$, the dimensions of $X,Y,P,P',Z_j$ are $\delta',\delta',(\delta')^2,(\delta')^2,t'\delta'$. They lie in $\mathcal O_0$ for either spherical branch. The categorical global dimension is $D(t')=M^2(1+t')(1+t'+(t')^2)$.

Every irreducible formal codegree $f$ of the based ring satisfies
\begin{equation}\label{h3:charge:order}
             f\in K,\qquad D(t')/f\in\mathcal O_0 .
\end{equation}
Indeed, by Ostrik's induction theorem \cite[Thm.~2.13]{h3-Ostrik}, $D(t')/f$ is the categorical dimension of a simple in $Z(\mathcal D)$. The pivotal forgetful functor writes it as an integral sum of the preceding dimensions.

Fix a nontrivial character $\chi$ of $\Gamma$, inflated to $T$. In the central Fourier block for $\chi$ only the pointed orbit and the $Z$ orbit survive. The two root stabilizers and the stabilizer of each length-two object restrict $\chi$ nontrivially. The block has basis $e_\chi,z=e_\chi Z_0$, with $g_a e_\chi=\chi(\bar a)e_\chi$. Set $A_\chi=\sum_jm_j\chi(j)$ and choose $\lambda^2=\chi(b)$ on the unit circle. Since $z^*=\chi(b)z$ for the conjugate-linear based involution, $s=\lambda z$ is self-adjoint. Its relation is
\[
              s^2=M e_\chi+M\lambda A_\chi s.
\]
In particular $\lambda A_\chi$ is real. The two real character values $x_1,x_2$ on $s$ have product $-M$. Their formal codegrees are $f_i=M^2+M x_i^2$: the $M^2$ invertibles have unit absolute value, all $M$ longest-reflection classes have absolute value $|x_i|$, and the other classes have value zero.

Let $u=\max_i x_i^2/M$. Since $x_1x_2=-M$, $u\ge1$ and
\[
 \{f_1,f_2\}=\{M^2(1+u),M^2(1+u^{-1})\},\qquad
             u+u^{-1}=2+M|A_\chi|^2.
\]
The ratio of the larger codegree to the smaller is $u$, hence $u\in K$ by \eqref{h3:charge:order}. Both $u$ and $u^{-1}$ are algebraic integers by the trace equation. All conjugates of $|A_\chi|^2$ are nonnegative since it is a squared absolute value in a cyclotomic field. Both real embeddings of $u$ are consequently positive. If $u>1$ it is a totally positive quadratic unit of norm one, so its trace is integral. The same conclusion holds for $u=1$. Thus $|A_\chi|^2$ is rational and, being an algebraic integer, is an integer.

It remains to compare two totally positive units in the
same quadratic field. The divisibility here is needed in the
order $\Z[t]$, even when this order is not maximal.

In fact $u=t^j$ for an integer $j\ge0$. To verify this, write $t=\eta^k$, $u=\eta^l$ for a generator $\eta>1$ of the totally positive units of $K$, using the real quadratic unit theorem. If $l>0$ put $d_n=\eta^n+\eta^{-n}-2$. We have $d_k=M$ and $d_l=M|A_\chi|^2$, so $d_k\mid d_l$ in $\Z$. In the integer ring of $K$, $(d_n)=(\eta^n-1)^2$ as ideals, since $\eta$ is a unit. Comparing valuations shows that $\eta^k-1$ divides $\eta^l-1$. The ideal generated by these two elements is $(\eta^{\gcd(k,l)}-1)$, by the Euclidean algorithm on exponents. Its absolute norm gives $d_k=d_{\gcd(k,l)}$. The $d_n$ strictly increase for $n\ge0$, proving $k\mid l$.

Now $|A_\chi|\le M+1$, whereas $t^3+t^{-3}-2=M(M+3)^2$. Thus $j\le2$. If $j=2$, the codegree pair is stable under conjugation of $K$. Conjugating \eqref{h3:charge:order} if necessary therefore gives
\[
 \frac{D(t)}{M^2(1+t^2)}=\frac{(M+3)(1+t)}{M+2}\in\mathcal O_0.
\]
This is impossible: $1,t$ are an integral basis of the additive group $\Z[t]$ and $(M+3)/(M+2)$ is not an integer. Consequently $j=0$ or $1$, and $|A_\chi|^2\in\{0,1\}$ for every nontrivial $\chi$.

Parseval's identity now forces the individual coefficients:
\[
        M\sum_j m_j^2=(M+1)^2+\sum_{\chi\ne1}|A_\chi|^2
                       \le (M+1)^2+M-1=M(M+3).
\]
The minimum of $\sum_jm_j^2$ over $M$ nonnegative integers of sum $M+1$ is $M+3$. It is attained precisely by one $2$ and $M-1$ entries $1$. Write $r$ for the exceptional label. Dualizing $Z_0^2$ gives $b-r=2b+r$, hence $b=-2r$. The reindexing $Z'_j=Z_{j-r}$ makes $Z'_0$ self-dual and gives
\[
        (Z'_i Z'_j)_Z=M\sum_{l\in\Gamma}Z'_l+MZ'_{i+j}.
\]
The non-$Z$ coefficients and the root rows were already determined. All products involving $P$ or $P'$ follow by composing the root rows or by duality. These are precisely the products of $R_M(A_2)$. The dimension assertion follows from Theorem~\ref{h3:charge:adj}.
\end{proof}

\paragraph{The charge orbits form a Coxeter system}
Return to the central marking in type $A_r$ and suppose that for each simple root there is a self-dual simple $X_i$ satisfying
\[
 X_i^2=\bigoplus_{a\in C\alpha_i}g_a\ \oplus\ M X_i .
\]
Let $\mathcal D$ be the fusion subcategory generated by these objects. It contains all $g_a$. Write $t>1$ for the root of $t+t^{-1}=M+2$. The argument from left and right matchings below adapts the based-ring proof of He and Liu for Fibonacci generators \cite[Thm.~3.1]{h3-HL}. The additional inputs here are the trace on charge orbits and the charge algebras of Theorem~\ref{h3:charge:matrix}.

\begin{theorem}\label{h3:charge:allrank}
The $T$-orbits on the simples of $\mathcal D$ are the elements of a finite Coxeter group $W'$ with marked generators $s_i'$. There is a surjection $W'\to S_{r+1}$, $s_i'\mapsto(i,i+1)$. For a reduced expression of $v\in W'$ write $w$ for its image, $l$ for its length, $I$ for its support and $m=|I|$. Then the orbit of $v$ has stabilizer $H_w$, and each of its simples has Frobenius--Perron dimension
\[
                         M^{d(w)/2}t^{l/2}.
\]
The word $W_{\boldsymbol i}$ contains exactly $M^{m-d(w)}$ distinct simples, each with multiplicity $M^{(l+d(w))/2-m}$. They form one $T_I$-orbit.

For $r\ge3$ the surjection is an isomorphism. In particular
\[
 \operatorname{rank}\mathcal D=\prod_{i=1}^{r}(M+i),\qquad
 \FPdim\mathcal D=M^r\sum_{w\in S_{r+1}}t^{\ell(w)}.
\]
For any $r$, the right side of the dimension formula is a lower bound, with equality precisely when $W'\to S_{r+1}$ is an isomorphism. No pivotal structure is required.
\end{theorem}

\begin{proof}
First average over $T$. Left and right multiplication by
a root now give two systems of matchings of the set of orbits.
Their commutation makes this set a group. We then use the
endomorphisms before averaging to determine its Coxeter
exponents and the sizes of the orbits.

Write $B=K_0(\mathcal D)\otimes\C$, let $\tau$ be the unit coefficient, and let $e=|T|^{-1}\sum_a g_a$. Centrality of the invertible classes makes $eB$ a unital algebra with unit $e$. Its basis indexed by the $T$-orbits $O$ is
\[
                   h_O=(|T|\,|O|)^{-1/2}\sum_{S\in O}[S].
\]
This basis is orthonormal for $|T|\tau(x^*y)$, and $h_{T\cdot\one}=e$. Multiplication on the left by $X_i$ has a symmetric nonnegative matrix $L_i$ with $L_i^2=M(I+L_i)$. The diagonal entry on $O$ is the average over $S\in O$ of the total multiplicity in $X_i S$ of simples in $O$. These totals coincide by $T$-equivariance, so the entry is integral. On every connected component the positive eigenvalue $\delta=t-1$ is simple by Perron--Frobenius. The other possible eigenvalue is $t^{-1}-1$, its quadratic conjugate. Integrality of the trace makes the two multiplicities equal. Thus each component has two vertices. Write $p_i(v)$ for the partner of $v$, $a_i(v)$ for the diagonal, and $b_i(v)>0$ for the off-diagonal coefficient. The quadratic relation gives
\[
                a_i(v)+a_i(p_i v)=M,\qquad
                b_i(v)^2=M+a_i(v)(M-a_i(v)).
\]
The right matrices supply matchings $q_j$ in the same way.

All left matrices commute with all right matrices. If $p_i v\ne q_j v$, the product of moves $p_i q_j v$ lies outside $\{v,p_i v,q_j v\}$ and occurs with positive coefficient. Equality with the reverse matrix product forces $p_iq_j v=q_jp_i v$. Comparing the coefficient at $q_jv$ also gives $a_i(q_jv)=a_i(v)$. When the partners coincide the two double moves both take $v$ to $v$. The left and right matching groups are each transitive, because every simple of $\mathcal D$ occurs in a root word and multiplication by $g_a$ preserves an orbit. An element of the left group fixing the unit orbit fixes all orbits by commutation with the right group. Thus the left group $W'$ acts simply transitively. Its generators are distinct nonidentity involutions: $p_i(e)$ is the orbit of $X_i$, with stabilizer exactly $C\alpha_i$ by the square relation. Each $q_i$ acts by right multiplication by $s_i'=p_i$, since it commutes with the regular left action and agrees with $p_i$ at $e$.

Use shortest-word length in $W'$. We have $a_i(e)=0$. If $a_i(v)>0$, take any shortest expression $v=t_1\cdots t_l$ in the generators. At the first change of $a_i$ along its prefixes, the previous prefix $u$ satisfies $s_i'u=ut_j$, since the diagonal is constant whenever the two partners differ. Hence $s_i'v$ is the word for $v$ with $t_j$ deleted. In particular it has length $l-1$. Both partners cannot have positive diagonal, as this would decrease length in both directions. The diagonals on each pair are consequently $0,M$, with $M$ on the longer side, and $b_i=\sqrt M$. This proves the exchange condition for every shortest expression, which characterizes Coxeter systems \cite[\S3]{h3-HL}. Moreover $eW_{\boldsymbol i}=M^{l/2}h_v$ for any reduced word. Applying the positive dimension character gives $\FPdim(h_v)=t^{l/2}$, since $\delta^2=Mt$.

\smallskip\noindent\emph{Recovering the individual summands.}

For such a word the total dimension of its charged endomorphisms is
\[
 \sum_{a\in T}\dim\Hom(g_a W_{\boldsymbol i},W_{\boldsymbol i})
       =|T|\,\tau\big((eW_{\boldsymbol i})^*(eW_{\boldsymbol i})\big)=M^l.
\]
Lemma~\ref{h3:charge:charged} already supplies $M^l$ independent operators. Therefore it exhausts the whole graded algebra. Theorem~\ref{h3:charge:matrix} now gives the number of simples, their multiplicities, and their transitive $T_I$-action with stabilizer $H_w$ for the permutation of this word. All homogeneous pieces outside $T_I$ vanish, so no charge there can stabilize an individual summand. Thus $|O_v|=M^{r-d(w)}$. Since $\FPdim(h_v)=\sqrt{|O_v|/|T|}\,\FPdim(S)$ for $S\in O_v$, we obtain the dimension formula.

\smallskip\noindent\emph{Orders of pairs of generators.}

It remains to identify the Coxeter exponents. For $i\ne j$ put $n=\operatorname{ord}(s_i's_j')$ and $W=(X_iX_j)^n$. Splitting the alternating word of length $2n$ into halves, its first half read backwards and its second half are reduced expressions of the longest element of $I_2(n)$. Their normalized orbit vectors coincide. Taking the pairing above gives
\[
                        \sum_{a\in T}\dim\Hom(g_a,W)=M^n .
\]
The word absorbs $T_{\{i,j\}}$ since the marked charges commute past earlier factors and each root absorbs its own charge. Thus every nonzero summand in this sum repeats on an entire coset of size $M^2$ and is at most $M^{n-2}$. Apply Theorem~\ref{h3:charge:matrix} to the full word of length $2n$. Its degree-zero charge algebra is a sum of matrix algebras of size $M^{n+d/2-2}$, where $d=d(((i,i+1)(j,j+1))^n)$. Every nonzero $\Hom(g_a,W)$ is a unital module for this algebra and has dimension a multiple of that size. As $M>1$, this forces $d=0$. Hence the standard adjacent transpositions satisfy every Coxeter relation of $W'$, giving the asserted surjection. In particular adjacent exponents are multiples of three.

For $r\ge3$, the Coxeter graph is connected because it contains the simple-root path. The canonical Gram matrix of a finite Coxeter system is positive definite, with off-diagonal entries $-\cos(\pi/n_{ij})$ \cite[Theorem~3.0.7]{Cashen}. A cycle would give a nonpositive value on the vector which is one on that cycle and zero elsewhere, since every edge has cosine at least $1/2$. Thus the graph has only the path edges. If one path exponent were at least six, it would meet another edge of exponent at least three. The corresponding three-vertex principal minor would be at most $1-\cos^2(\pi/6)-\cos^2(\pi/3)=0$. Hence every path exponent equals three, giving type $A_r$.

In every rank, summing squares over each orbit gives $\FPdim\mathcal D=M^r\sum_{v\in W'}t^{\ell(v)}$. The quotient cannot increase word length, which gives the bound and its equality condition. In type $A_r$ the rank is $\sum_{w\in S_{r+1}}M^{c(w)-1}$. Inserting the last letter in a cycle or as a new singleton yields the displayed product.
\end{proof}

\begin{corollary}\label{h3:charge:parabolic}
If $r\ge3$, adjacent roots obey $X_iX_jX_i\simeq X_jX_iX_j$, with a six-point vacuum space of dimension $M$. Nonadjacent roots obey $X_iX_j\simeq X_jX_i$. In particular every reduced expression of a given permutation defines the same object up to isomorphism. If $\mathcal D$ is spherical, each adjacent pair generates a categorification of $R_M(A_2)$.
\end{corollary}
\begin{proof}
Apply the matching proof also to the fusion subcategory on $X_i,X_j$, using only its two charge lines. Its matching group is $I_2(n')$. For an adjacent pair $3\mid n'$. If $n'>3$, the alternating word of length four is locally reduced. Its ordinary permutation is a three-cycle, so its simple constituents have dimension $Mt^2$ by Theorem~\ref{h3:charge:allrank}. In the full category the four-letter word can only meet orbits in the standard $A_2$ parabolic, by the matching multiplication. The largest simple dimension on those six orbits is $t(t-1)<Mt^2$, a contradiction. Thus $n'=3$. The opposite three-letter words belong to the same local charge orbit and each is fixed by the whole local charge group. Their reduced-word decompositions therefore agree, and Theorem~\ref{h3:charge:adj} gives the vacuum dimension.

For a nonadjacent pair, $2\mid n'$. If $n'>2$, the alternating word of length three is locally reduced with transposition image, giving simple dimension $t(t-1)$. Its four possible global parabolic orbits have simple dimension at most $Mt<t(t-1)$, since $t-1>M$. Hence $n'=2$. The two length-two words are fixed by the local torus and have the same orbit, so are isomorphic. Braid moves connect reduced expressions of every permutation. The spherical statement follows from Theorem~\ref{h3:charge:universal}.
\end{proof}

\par\medskip\noindent\textbf{Multiplication by an individual root}
There is also a description before averaging. Take a simple transposition $s$ and an ascent $w\to sw$ in type $A$. Write $O_-,O_+$ for the lower and upper orbits, and $H_s=C\alpha_s$. If $s$ joins two cycles of $w$, multiplication by $X_s$ sends each simple of $O_-$ to a single simple of $O_+$. It gives a $T$-equivariant surjection $O_-\to O_+$, with fibres of size $M$. If $s$ splits a cycle, it sends each simple of $O_-$ to the sum of a single $H_s$-orbit of $M$ distinct simples of $O_+$. Here the fibres give a $T$-equivariant surjection $O_+\to O_-$.

Indeed only $O_+$ occurs on an ascent by the matching rule. In the joining case the dimension ratio $\FPdim(X_s S)/\FPdim(S_+)$ is one, and in the splitting case it is $M$. In the latter case $H_s$ fixes the product and acts freely on $O_+$, since the transposed letters lie in different cycles of $sw$. This proves the two assertions and their equivariance. For the reverse move, the contribution in $O_-$ is the transpose incidence matrix by rigidity. The remaining contribution to $X_s S_+$, in $O_+$, is exactly
\[
                             \sum_{a\in H_s}g_a S_+.
\]
To see this, let $D$ be the ascent matrix and $B$ the diagonal block on $O_+$. The square relation gives $BD=MD$. In the joining case $D$ hits every upper basis vector, giving $B=MI$, and $H_s$ fixes each upper simple. In the splitting case the columns of $D$ are the disjoint fibre sums. Positivity of $B$ and $BD=MD$ show that $B$ preserves each fibre. Every column of $B$ is $H_s$-invariant since $H_s$ fixes $X_s$. Its coefficients on its fibre are equal. The matrix $B$ is symmetric, so all entries on that fibre coincide, and $BD=MD$ makes them one. This establishes the formula. The correspondence is intrinsic to the two torsors. The compatible origins and all remaining products are determined in Section~\ref{h3:section:ring}.

\endgroup

\subsection{Multiplicities and the identification of the based ring}\label{h3:section:ring}

The orbit over $w$ is a torsor for $T/H_w$. To label its
simples by cosets we must choose which one represents zero.
An arbitrary choice on each orbit need not give compatible
products on two intersecting intervals. We determine these
choices first for reflections, then for all permutations.
The control of multiplicities needed for this argument comes
from the same commutators that separated $XY$ and $YX$.

\subsubsection{A divisor of tensor multiplicities}\label{h3:part:div}\label{detail:higher-charge-divisibility}
\begingroup

\paragraph{The action on a vacuum space}
\label{h3:div:section}

Each factor of a tensor product has its own stabilizer.
The tuples of stabilizing charges with sum zero act on the
space of maps from the unit. All simple modules of the
resulting twisted group algebra have the same dimension.
This gives a divisor even for a product whose concatenated
word is not reduced.
\begin{theorem}[Higher charge divisibility]\label{h3:div:main}
Suppose the $r=n-1$ marked self-dual near-group roots occur in one
fusion category, with the central marking of $T=Q/MQ$, $M>1$.
Suppose their charge orbits have the type-$A$ identification. This is
automatic for $r\ge3$ by Theorem~\ref{h3:charge:allrank}. Write $S_w$ for any simple in the orbit labelled by $w$.
For permutations $w_1,\ldots,w_k$ let $\pi$ be the joint orbit
partition of their action on the $n$ coordinate letters, and set
$d(w)=n-c(w)$, $d(\pi)=n-|\pi|$, $p=w_1\cdots w_k$.
Then
\[
 M^{(\sum_jd(w_j)+d(p))/2-d(\pi)}
     \quad\hbox{divides}\quad
 \dim\operatorname{Hom}(\mathbf1,S_{w_1}\cdots S_{w_k}).
\]
This is a statement about tensor multiplicities. It applies to
any charge origins of the input simples and needs no spherical marking.

\end{theorem}
\begin{proof}
\par\medskip\noindent\textbf{The projective stabilizer of a simple.}
Write $C=\mathbb Z/M$ and $P_0=C^n$, so
$H_w=(1-w)P_0$. For $a,b\in H_w$ choose
$\lambda\in P_0$ with $a=(1-w^{-1})\lambda$.
The commutator exponent for the projective action of the stabilizing
charges on $S_w$ is
\[
                  c_w(a,b)=e(a,b)-(\lambda,b)\pmod M .
\]
It is independent of the lift since any $w$-fixed vector is orthogonal
to $H_w$. To compute it choose a reduced word for $w$.
In the notation of Lemma~\ref{h3:charge:charged}, its entire
graded endomorphism algebra is the twisted group algebra on $C^l$,
by the dimension equality in Theorem~\ref{h3:charge:allrank}. Its degree map is $D$, its
degree-zero subgroup is $K=\ker D$, and the commutator exponent is
$L(x,y)=e(Dx,Dy)-x^{\mathsf t}Sy$ for the unitriangular reflection
matrix $S$. The group vector
$x=S^{-\mathsf t}D^{\mathsf t}\lambda$ commutes with the whole
degree-zero algebra, has charge $Dx=(1-w^{-1})\lambda$, and satisfies
$L(x,y)=e(a,Dy)-(\lambda,Dy)$. In particular the corresponding
operator commutes with any minimal matrix idempotent at degree zero.
Its restriction to the selected simple summand is invertible. The
commutator on two such restrictions is the displayed scalar. All
other choices of the stabilizing maps differ by scalars on the
simple, so the alternating form is independent of choices. Translating
an object by a charge changes the projective stabilizer maps by
half-braiding scalars and preserves this alternating form.

\par\medskip\noindent\textbf{The radical of the many-factor charge action.}
Put $H_j=H_{w_j}$ and $H_\pi=\sum_jH_j$, the coordinate group of
vectors with zero sum on each component of $\pi$. It has order
$M^{d(\pi)}$. For each factor choose stabilizer maps
$g_{a_j}S_{w_j}\to S_{w_j}$ for $a_j\in H_j$. Crossing these charges
using their central structures gives a projective action of
\[
            K'=\{(a_j)\in\textstyle\prod H_j:\sum_j a_j=0\}
\]
on the vacuum multiplicity space. The operators are invertible, so
on any nonzero such space this is a unital representation of a twisted
finite group algebra. In each slot choose
$a_j=(1-w_j^{-1})\lambda_j$. The commutator exponent on $K'$ is
\[
 L'(a,b)=\sum_j c_{w_j}(a_j,b_j)
  +\sum_{i>j}\big(e(a_i,b_j)-e(b_i,a_j)\big)
 =-\sum_j\left(\lambda_j+\sum_{i<j}a_i,b_j\right).
\]
The last equality follows from $e+e^{\mathsf t}=(\cdot,\cdot)$ and
$e(\sum a_i,\sum b_i)=0$.

A tuple is radical precisely when the displayed functionals on the
$H_j$ come from a single functional on their sum $H_\pi$.
Each functional on $H_\pi$ is represented by some $\lambda\in P_0$:
coordinate differences in a spanning tree of each component are a
basis, and their dual equations solve successively. Therefore
\[
 a_j=(1-w_j^{-1})\Bigl(\lambda-\sum_{i<j}a_i\Bigr).
\]
The running difference starts at $\lambda$ and is transformed by
$w_j^{-1}$ at step $j$. Closure says $p^{-1}\lambda=\lambda$.
The kernel of the resulting parameterization consists precisely of
the vectors fixed simultaneously by every $w_j$, or the vectors
constant on each component of $\pi$. Thus
\[
 |K'|=M^{\sum_j d(w_j)-d(\pi)},\qquad
 |\operatorname{rad}L'|=M^{d(\pi)-d(p)} .
\]
This is valid over $\mathbb Z/M$ for composite $M$ as well.
Each irreducible representation of the twisted group algebra on $K'$
has dimension $\sqrt{|K'|/|\operatorname{rad}L'|}$. This proves the
divisibility.

\end{proof}
\begin{corollary}[Length-additive products]\label{h3:div:additive}
If $\ell(uv)=\ell(u)+\ell(v)$ and $w=uv$, the product of any two
chosen simples $S_uS_v$ is supported in exactly one
$H_\pi/H_w$-coset of the $w$-orbit, where $\pi$ is the common orbit
partition of $u,v$ and $H_\pi=H_u+H_v$. Every simple in that coset
has multiplicity
\[
             b=M^{(d(u)+d(v)+d(w))/2-d(\pi)} .
\]
\end{corollary}
\begin{proof}
Both factors are charge translates of summands of their respective
reduced words, and the joined word is reduced, so the product is
supported entirely in the $w$-orbit. Central charge translation
fixes the multiplicities along $H_\pi$-orbits, and $H_w\subset H_\pi$.
Testing against $S_w^*$ in Theorem~\ref{h3:div:main} gives the common
multiplicity divisor $b$.
The cardinality of an $H_\pi$-orbit of output simples is
$M^{d(\pi)-d(w)}$. On the other hand their total multiplicity is the
Frobenius--Perron dimension ratio $M^{(d(u)+d(v)-d(w))/2}$ by
Theorem~\ref{h3:charge:allrank}. This is exactly $b$ times the orbit cardinality.
Consequently precisely one $H_\pi/H_w$-coset occurs, each simple in
it with coefficient $b$. This proves the genus exponent and charge
support size of every length-additive Hecke path.
\end{proof}

\begin{corollary}[Arbitrary products and the group-product path]\label{h3:div:paths}
The argument also controls products of arbitrary length.
For a pair $u,v$ and output $w$, set $p=uvw^{-1}$,
$\pi=\operatorname{Orb}\langle u,v,w\rangle$, $h=d(\pi)$ and
\[
        b=M^{(d(u)+d(v)+d(w)+d(p))/2-h}.
\]
Every individual coefficient $[S_u S_v:S_w]$ is constant along
$H_\pi/H_w$-cosets in the output orbit and is divisible by $b$.
Let $m_C$ be the resulting nonnegative integer coefficient
divided by $b$ on the coset $C$. With any fixed reduced word used for
$u$, write $j(\gamma)$ for the number of stationary choices on a
usual normalized Hecke path $\gamma:u,v\rightsquigarrow w$. Then
\[
                  \sum_C m_C=
                     \sum_{\gamma:u,v\rightsquigarrow w}
                           M^{(j(\gamma)-d(p))/2}.
\]
If $\langle u,v,w\rangle$ acts transitively, this determines every
individual coefficient. More generally, if the expansion has just
one path and $j=d(p)$, one output coset occurs, with multiplicity $b$.
\end{corollary}
\begin{proof}
The inputs absorb $H_u+H_v$, with $H_w$ already fixing the output.
This proves constancy on the stated cosets. The divisibility follows
by applying Theorem~\ref{h3:div:main} to $S_uS_vS_w^*$.
For the sum formula, the normalized charge-average orbit vectors have the
standard type-$A$ Hecke multiplication with stationary factor
$\sqrt M$ by the matching proof of Theorem~\ref{h3:charge:allrank}.
On the trivial central character the average of a chosen simple
$S_x$ is $M^{d(x)/2}h_x$. Hence its coefficient on $h_w$ shows
that the total multiplicity in the $w$-orbit is
$M^{(d(u)+d(v)-d(w))/2}\sum_\gamma M^{j(\gamma)/2}$.
Divide by $b|H_\pi/H_w|=bM^{h-d(w)}$.
Write $u$ as the chosen reduced word. The moving letters form a subword $u'$ with
$u'v=w$. Move each omitted letter to the left past the preceding moving letters,
conjugating it by their product. In their original order these transpositions
multiply to $u(u')^{-1}=uvw^{-1}=p$. Their number is therefore at least $d(p)$ and
has the same parity, as required.

If $\langle u,v,w\rangle$ acts transitively, $H_\pi=T$.
There is just one output coset and the displayed formula determines
every individual coefficient, independently of the origins and
exactly as in $R_M(A_{n-1})$. In particular every binary product with
transitive $\langle u,v\rangle$ is known in full, including all
stationary paths. Even for an intransitive triple, whenever the
Hecke expansion has a single path and $j=d(p)$, precisely one output
coset occurs, with coefficient $b$ throughout it.
\end{proof}

\endgroup

\subsubsection{Fourier decomposition with respect to the charges}\label{h3:part:r2pre}

A character of $T$ retains precisely the orbits on which
it is trivial on the stabilizer. Choosing an origin in a
surviving orbit then determines a vector in the corresponding
block up to the value of the character on a charge. We use
the word \emph{corner} for this block cut out by a central
idempotent.
\begingroup

\paragraph{The choice of origins in four slots}
Put $\Gamma=\mathbb Z/M$, $a=\sqrt M$, and
$t+t^{-1}=M+2$ with $t>1$. Represent a character $c$ of $T=Q/MQ$ by an ordered
list of colours $(c_1,\ldots,c_N)\in\Gamma^N$ modulo simultaneous translation, so
that $c(h)=\exp(2\pi i\sum_j c_jh_j/M)$. The stabilizer of the chosen list is
$W_c=\prod_b S_{I_b}$, where $I_b$ is the ordered set of positions
having colour $b$. On a surviving charge orbit, put
\[
 z_w=M^{-d(w)/2}e_c[S_w],\qquad
 e_c=|T|^{-1}\sum_{h\in T}c(h)^{-1}U_h.
\]
The normalized coefficient-of-unit trace makes these vectors orthonormal.
Here and below the involution is the antilinear fusion involution, so the
complexified fusion algebra with this trace is a finite $C^*$-algebra.
We call the summand cut out by $e_c$ the colour corner. In a colour pattern the
letters $A,B$ denote distinct colours. In four slots we call a reflection short if
it lies in a proper interval, so these are $(12),(23),(34),(13),(24)$. Only $(14)$
spans the whole interval.

\begin{lemma}[Four-slot initial markings]\label{h3:r2:four-initial}
For three adjacent marked roots whose two adjacent pairs have their
marked $R_M(A_2)$ rings, the origins of these short reflections and
three-cycles can be chosen simultaneously. The long reflection $(14)$
has a self-dual origin for which $z_{(14)}=z_{(34)}z_{(13)}z_{(34)}$ on the axis
$(0,x,0,0)$ and $z_{(14)}=z_{(12)}z_{(24)}z_{(12)}$ on $(0,0,y,0)$ for nonzero
$x,y$. Each corner with exactly three equal colours is the marked ordinary
three-letter Hecke algebra. In the two-pair patterns
$AABB$ and $ABAB$, once commutativity is known, the two marked quadratic
generators and their product give the standard four-element basis.
\end{lemma}
\begin{proof}
The contiguous rank-two rings fix the origins $S_{(13)}$ and $S_{(24)}$.
Their normalized elements are self-adjoint and satisfy $x^2=1+ax$
when their endpoints have the same colour and the intermediate position
has a different colour. An adjacent root satisfies the same quadratic
whenever its endpoint colours agree. Multiplication by a root on an
ambient ascent gives a single normalized surviving orbit vector, up to
its origin phase: the root-incidence formula gives one simple on a
cycle join, and one root-charge orbit on a split.

Fix both orientations of the three-cycles by products. Use the
adjacent roots on $123$ and $234$, the pair $(13),(34)$ on $134$,
and the pair $(12),(24)$ on $124$. These are joins on ambient ascents
and are single simples, so each choice works for every colour at once.

In products of representatives we write $X_{i,i+1}=X_i$ for a simple-root
generator and $S_{(ij)}$ for the chosen origin over a transposition $(ij)$.
For $r=(14)$ consider $X_{34}S_{(13)}X_{34}$ and
$X_{12}S_{(24)}X_{12}$. Their last steps are splits, and their
$r$-parts are affine $H_{34}$- and $H_{12}$-orbits. The images of these
groups are the two complementary coordinate lines in
$T/H_r\cong\Gamma^2$, with coordinates $(a_2,a_3)$. The two affine
lines meet in a unique simple; choose it as $S_r$. Both products are
self-dual, so their unique intersection is self-dual. In colours
$(0,x,y,0)$ this choice has standard phase whenever $x=0$ or $y=0$.

For three equal colours, an exceptional endpoint leaves a contiguous
known three-site corner. If position two is exceptional, put
$b=z_{(13)}$ and $s=z_{(34)}$; reverse the positions for an exception
at three. The six vectors $1,b,s,bs,sb,sbs$ are orthonormal, and the
last is $z_r$ by the preceding choice. Quadratic reduction and cyclicity
give
\[
 \tau((bsb)^2)=\tau(b^2s^2)+a\tau(sbs\,b^2)=1.
\]
Here $\tau(bsbs)=\tau(sbs)=0$. The same reductions make $bsb$
orthogonal to the first five vectors. Thus $bsb=\xi sbs$ with
$|\xi|=1$, and self-adjointness makes $\xi=\pm1$. A semisimple
complex algebra of dimension six has a one-dimensional representation.
Its two nonzero quadratic-generator values lie in
$\{\sqrt t,-1/\sqrt t\}$, whose ratio cannot be $-1$. Evaluation
therefore gives $\xi=1$ and proves the Hecke braid.

In a commutative $AABB$ or $ABAB$ corner, the two equal-color
transpositions already give self-adjoint solutions of the quadratic.
Their product has norm one and is orthogonal to the unit and both
factors. In $AABB$ the short-root product is a single simple. In
$ABAB$ the ordinary Hecke coefficient on $(13)(24)$ in
$h_{(13)}h_{(24)}$ is one, since only the path with all three letters
moving can give this group product. Because absolute lengths add,
the total multiplicity in that orbit is one. Its unique constituent
fixes the fourth origin uniformly in the colours.
\end{proof}

\begin{lemma}[Recognition from the reflection quadratics]
\label{h3:r2:corner-recognition}
Assume the charge-orbit and charge-divisibility results. In a Fourier
corner suppose every reflection exchanging consecutive occurrences of
one colour is normalized to a self-adjoint solution of $x^2=1+ax$.
Then those generators identify the corner, with its trace and standard
basis up to unit phases, with $\bigotimes_b H_t(S_{I_b})$.
\end{lemma}
\begin{proof}
The coefficient of $h_{uv}$ in the ordinary Hecke product $h_uh_v$
is one: the moving subword of a reduced expression for $u$ would have
to represent $u$, so every letter must move. The divisibility theorem
therefore makes the $uv$-part one affine charge coset with the
specified genus multiplicity. Fourier normalization cancels its size
and mass power, giving a coefficient of absolute value one on $z_{uv}$.

For two distinct quadratic generators $x,y$, the products $xy,yx$ have
norm one, since $\tau(x^2y^2)=1$. Their group-product coefficients
already have absolute value one, so each product is solely its
group-product vector. For disjoint reflections they differ by a phase.
Conjugation by the invertible $x$ preserves the spectrum
$\{\sqrt t,-1/\sqrt t\}$ of $y$, forcing the phase to be one.
For meeting reflections $\tau(xyxy)=\tau(yxy)=0$, and
\[
 \|xyx\|^2=\tau(x^2y^2)+a\tau(yxyx^2)=1.
\]
The same group-product argument shows that $xyx$ and $yxy$ differ by
a phase. Conjugation by $xy$ makes $x$ similar to that phase times
$y$, so this phase too is one. Thus the Coxeter relations hold.

To prove trace preservation, add ordered occurrences of the colours
one at a time. If $H'$ is the preceding Young-subgroup Hecke algebra
and $s$ the new end generator, the enlarged algebra is spanned by
$H'$ and $H'h_sH'$: these are its two double cosets. Inductively the
old standard basis maps to phases times old orbit vectors. Both traces
vanish on $H'h_sH'$, because cyclicity pairs the new reflection with
old basis vectors, all orthogonal to it. The homomorphism therefore
preserves the trace. Every standard basis vector maps to a unit vector
with a group-product coefficient of absolute value one, hence to a
phase times that orbit vector. Equal dimensions prove the claim.
\end{proof}

\begin{lemma}[The two-sweep coefficient calculation]\label{h3:r2:two-sweep}
In the normalized type-$A$ Hecke algebra, let $r=(1,n)$. Among the
outputs of $h_r^2$ which interchange the two endpoints and preserve
their set, the complete list is
\[
 [h_r^2:h_r]=a+(n-2)a^3,\qquad
 [h_r^2:h_{r(i,j)}]=a^4\quad(1<i<j<n).
\]
\end{lemma}
\begin{proof}
Multiply the permutation row $[n,2,3,\ldots,n-1,1]$ on the right by
the reduced palindrome $s_1\cdots s_{n-1}s_{n-2}\cdots s_1$.
At a comparison the entries interchange, or may stay when they form
a descent. Each stay contributes $a$. The forward sweep carries the
initial $n$ to the right until an optional stay at an interior value
$i$ leaves $n$ behind and carries $i$. All later interior comparisons
must swap, since their incoming values are larger. At the rightmost
edge a stay is mandatory to leave $1$ in the last position.

Without the optional stay, the return sweep carries $n$ to the first
position by forced swaps, giving $r$ with one stay. With it, the row
before returning is
\[
 [2,\ldots,i-1,n,i+1,\ldots,n-1,i,1].
\]
The return carries $i$ left. Before meeting $n$ it can stay at most
once, at an optional value $j>i$; afterwards the remaining incoming
entries are smaller than $j$. At $n$ it must stay in order to carry
$n$ to the first position, which then happens by forced swaps.
With no $j$, the output is $r$ with three stays. With $j$, it is
$r(i,j)$ with four stays, once for every interior pair $i<j$.
These are all possible paths with the specified endpoint action.
\end{proof}

\begin{lemma}[The formal colour-corner dictionary]\label{h3:r2:formal-corners}
In the defined charged based ring $R_M(A_{n-1})$,
\[
 M^{-d(w)/2}e_c B_{0,w}\longmapsto
       \bigotimes_b h_{w|I_b}\qquad(w\in W_c)
\]
is a traced-algebra isomorphism onto the colour Hecke algebra. Once
origins give these same vectors in every corner, Fourier
inversion identifies every individual structure constant.
\end{lemma}
\begin{proof}
In the full coordinate-torus Yokonuma presentation, project to a lift
of the colour list. Represent its permutation orbit by matrix indices.
A crossing of distinct colours moves to the transposed matrix index
with coefficient one. A crossing of equal colours acts by the adjacent
Hecke generator on their ordered occurrences. The quadratic relation
is $g_i^2=1+\sqrt M e_i g_i$, where $e_i$ is the average of the torus elements
along the cyclic subgroup generated by $\alpha_i$. The braid follows from the
ordinary
Hecke braid for three equal colours, from permutation alone for three
distinct colours, and from crossing the same consecutive equal pair
once for two equal colours. Distant crossings commute. A reduced
permutation word crosses each pair of strands at most once, so the
equal-color crossings form a reduced expression for their induced
permutation. This proves the displayed standard basis, whose size
is $|W_c|$. Finally the characters trivial on $H_w$ separate
$T/H_w$, so ordinary Fourier inversion recovers each coefficient.
\end{proof}

\endgroup

\subsubsection{Four slots}\label{h3:part:r2four}

The intervals of length three have determined the products
at either end. The reflection interchanging the first and
last positions belongs to neither interval. Its square is
the first place where the one-dimensional marginal sums of
the multiplicities leave a choice. Formal codegrees will
rule out all but the required joint distribution.
\begingroup

\paragraph{A Fourier coefficient in two variables}
\label{h3:r2:four-section}\label{detail:four-slot-full-ring}
For $M\ge2$ set $a=\sqrt M$ and take $t>1$ with
$t+t^{-1}=M+2$.
Put $P_4(t)=[2]_t[3]_t[4]_t$. We use the charge
orbits, the marked adjacent $A_2$ rings and the divisibility
of tensor multiplicities proved above. We assume that the
three roots have the same spherical dimension $t'-1$ with
$t'\in\{t,t^{-1}\}$.

\begin{theorem}[The four-slot based ring]\label{h3:r2:four}
A spherical fusion category $\mathcal C$ generated by these marked type-$A_3$
roots, with the stated central marking and charge-orbit data, has
the marked based ring $R_M(A_3)$. This requires no prior specification of the
weights of the simple matrix blocks in the coefficient-of-unit trace, or
equivalently of the corresponding dimensions in the decomposition of the induced
unit.
\end{theorem}

\par\medskip\noindent\textbf{The trace and the long-reflection coefficient.}
Use the coefficient-of-unit trace, with its antilinear fusion involution.
In a normalized central Fourier corner, the surviving vectors
\[
 z_w=M^{-d(w)/2}e_c[S_w],\qquad w\in W_c,
\]
are orthonormal. The reduced-word decomposition and the common spherical
branch give
\[
 \dim S_w=(t'-1)^{d(w)}(t')^{(\ell(w)-d(w))/2}\in\mathbb Z[t],
 \qquad \Dim \mathcal C=M^3P_4(t').
\]
Indeed $(t'-1)^2=Mt'$. The order $\mathbb Z[t]$ is unchanged by
$t\mapsto t^{-1}$, and $P_4(t^{-1})=t^{-6}P_4(t)$ with $t$ a unit.

The origin construction in Lemma~\ref{h3:r2:four-initial} makes the long
reflection $r=(14)$ self-dual and fixes its phase on both character axes.
Identify $T/H_r$ with $\Gamma^2$ by the second and third coordinates. For
$(i,j)\in\Gamma^2$ let $U_{(i,j)}$ stand for a charge representing this class. Its
action on $S_r$ is independent of the representative. Define
\[
 m(i,j)=\frac{[S_r^2:U_{(i,j)}S_r]}M\in\mathbb Z_{\ge0},
 \qquad A(x,y)=\sum_{i,j}m(i,j)\zeta^{xi+yj},
 \qquad \zeta=e^{2\pi i/M}.
\]
The constant and three-equal-color Hecke calculations give
\begin{equation}\label{h3:r2:axes}
 A(0,0)=1+2M,\qquad A(x,0)=A(0,x)=1+M\quad(x\ne0).
\end{equation}
Their unnormalized coefficients in $z_r^2$ are $a+2a^3$ and $a+a^3$.
The needed standard Hecke coefficients are also computed in
Lemma~\ref{h3:r2:two-sweep}.

Fourier inversion of \eqref{h3:r2:axes} makes each nonzero row and column
of $m$ have sum one. Its zero row and column have sum $M+2$.
Consequently a partial matching $S\subset(\Gamma\setminus0)^2$ gives
\begin{equation}\label{h3:r2:matching}
 m=\mathbf1_{i=0}+\mathbf1_{j=0}+\delta_{(0,0)}
 +\sum_{(i,j)\in S}
   (\delta_{(i,j)}-\delta_{(i,0)}-\delta_{(0,j)}+\delta_{(0,0)}).
\end{equation}
Thus, for $x,y\ne0$,
\begin{equation}\label{h3:r2:A-matching}
 A(x,y)=1+\sum_{(i,j)\in S}(1-\zeta^{xi})(1-\zeta^{yj}).
\end{equation}

The unknown part of $A$ is thus encoded in the pairs of
the partial matching $S$. We next bound its values away from
the two axes and the diagonal.

\par\medskip\noindent\textbf{Formal-codegree bounds on the two-dimensional corners.}
For $x,y\ne0$ with $x\ne y$, the coloring $(0,x,y,0)$ has stabilizer
$\{1,r\}$. Its corner has orthonormal basis $1,b$, where
$b=a^{-1}e_c[S_r]=b^*$, and
\[
 b^2=1+aA(x,y)b.
\]
In particular $A(x,y)$ is real, and each cyclotomic conjugate is the
coefficient at $(ux,uy)$ for a unit $u$ modulo $M$. If $b$ has eigenvalues
$x_1,x_2$, then $x_1x_2=-1$. The two one-dimensional representations of
the whole fusion algebra have formal codegrees
\[
 f_i=M^3(1+x_i^2).
\]
There are $M^3$ charge terms of absolute value one and $M^2$
long-reflection terms of squared value $Mx_i^2$. Every other orbit
vanishes in this corner. Ostrik's induction theorem
\cite[Theorem~2.13]{h3-Ostrik} gives
\[
 \frac{P_4(t')}{1+x_i^2}\in\mathbb Z[t].
\]
Taking the ratio puts $x_i^2$ in $K=\mathbb Q(t)$. With
$u=\max_i x_i^2\ge1$, we have
\begin{equation}\label{h3:r2:unit}
 u+u^{-1}-2=MA(x,y)^2.
\end{equation}
The right side is an algebraic integer. Hence $u,u^{-1}$ are
algebraic integers.
Every embedding makes the right side nonnegative, since the conjugate
coefficient is real. Thus $u$ is a totally positive unit of norm one,
and $A(x,y)^2$ is a nonnegative rational integer.

Here the real quadratic unit theorem yields the stronger conclusion
$u=t^q$ with an integer $q\ge0$. Write $t=\eta^h$, $u=\eta^j$ for a
generator $\eta>1$ of the totally positive units. Put
$d_v=\eta^v+\eta^{-v}-2$. Equation~\eqref{h3:r2:unit} says that $d_h$
divides $d_j$ in $\mathbb Z$. As ideals in the ring of integers of $K$,
$(d_v)=(\eta^v-1)^2$, because $\eta$ is a unit. Comparing valuations
therefore shows that $\eta^h-1$ divides $\eta^j-1$. The Euclidean
algorithm on the exponents identifies their generated ideal with
$(\eta^{\gcd(h,j)}-1)$. Its absolute norm and the strict increase of
$d_v$ imply $h=\gcd(h,j)$, proving $h\mid j$.

Nonnegativity gives $|A|\le1+2M$. At $q=4$, equation~\eqref{h3:r2:unit}
would give $A^2=(M+4)(M+2)^2>(1+2M)^2$, so $q\le3$.
The value $q=3$ is excluded by
\begin{equation}\label{h3:r2:q3}
 \frac{P_4(t)}{1+t^3}
 =\frac{(M+3)(M+2)}{M+1}\,t(1+t)\notin\mathbb Z[t].
\end{equation}
Indeed $t(1+t)=(M+3)t-1$; integrality of the constant coefficient
would imply $M+1\mid2$. Consequently
\begin{equation}\label{h3:r2:Avalues}
 A(x,y)^2\in\{0,1,M+4\}.
\end{equation}
If $M+4$ is not a square, its square root is not in
$\mathbb Q(\zeta_M)$. To see this, write $M+4=dv^2$ with squarefree
$d>1$. The conductor of $\mathbb Q(\sqrt d)$ would divide $M$.
An odd prime in $d$ would divide both $M$ and $M+4$, which is impossible.
The only remaining possibility $d=2$ has conductor eight, whereas
$M=2v^2-4$ is four or six modulo eight. Thus in this case $|A(x,y)|\le1$.

\par\medskip\noindent\textbf{Eliminating the partial matching.}
For nonzero $i,j$ modulo $L\ge3$, direct summation gives
\begin{equation}\label{h3:r2:offdiag-sum}
 \sum_{\substack{x,y\ne0\\x\ne y}}
 (1-\zeta_L^{xi})(1-\zeta_L^{yj})
 =L\bigl(L-1-\mathbf1_{i+j=0}\bigr).
\end{equation}
The unrestricted product of the nonzero-character sums is $L^2$,
and the diagonal sum is $L(1+\mathbf1_{i+j=0})$. If $i=0$ or $j=0$,
both sides of the summation before simplification vanish.
For $M\ge3$, summing \eqref{h3:r2:A-matching} over the off-diagonal
characters gives
\[
 (M-1)(M-2)+\sum_{(i,j)\in S}M(M-1-\mathbf1_{i+j=0}).
\]
If $|A|\le1$ throughout those characters, this cannot exceed their
number. Hence $S$ is empty whenever $M+4$ is nonsquare.

Suppose now $M+4=s^2$, $s\ge3$. The off-diagonal values are the
integers $0,\pm1,\pm s$. Their upper bound $s$, together with
\eqref{h3:r2:offdiag-sum}, gives
\begin{equation}\label{h3:r2:matching-bound}
 |S|\le\frac{(s-1)(M-1)}M<s-1,\qquad |S|\le s-2.
\end{equation}
We first prove invariance of $m$ under simultaneous multiplication of
its two arguments by a unit $v$ modulo $M$. The Fourier transform of
$h=m^v-m$ vanishes off $x=y$, since the off-diagonal and axis values
are rational. Hence $h(i,j)=f(i+j)$ for an integer function $f$.
Its row sums vanish and $f(0)=h(0,0)=0$. If $f\ne0$, every nonzero
row of $h$ is the difference of two unit point masses, because the
corresponding rows of $m$ and $m^v$ have sum one. Thus $f$ has exactly
one $+1$ and one $-1$. If its negative entry is at $z$, the occupied
column of every nonzero row $i$ of $m$ is $z-i$. At most one is zero,
giving $|S|\ge M-2$, contrary to \eqref{h3:r2:matching-bound}. Therefore
$m^v=m$.

Let $L=p^v$ be a full prime-power divisor of $M$ and restrict to
characters $x=(M/L)x'$, $y=(M/L)y'$ with $x',y'$ distinct and nonzero
modulo $L$. Formula~\eqref{h3:r2:A-matching} is congruent to one at the
prime ideal $(1-\zeta_L)$ over $p$. For $p\ne3$, the values $\pm s$
are impossible: their squares are congruent to four modulo $p$,
whereas $A^2$ is congruent to one. Thus $|A|\le1$ on these restricted
characters, and \eqref{h3:r2:offdiag-sum} excludes a matched pair whose
two residues modulo $L$ are both nonzero.

The simultaneous-unit invariance and injectivity of a matching give
the same stabilizer in $(\mathbb Z/M)^\times$ for its two coordinates.
For odd $p$, the successive kernels of reduction modulo $p^b$ are
strictly nested, so their $p$-primary additive orders agree. The
preceding paragraph excludes every odd prime except three. At two,
only the stabilizer kernels for orders one and two coincide. If $M$
is even then $4\mid M$, so the prime-power argument excludes a shared
nonzero two-primary part. Thus every matched pair has the same
nontrivial three-primary order $3^b$, and each two-primary part is
zero or the element of order two, with at least one zero.

For each $b$, the matching is a union of unit orbits, at most one for
each input two-primary part. If there are two, write $0$ for the zero two-primary
part and $1$ for the unique element of order two. By injectivity on the outputs
their patterns are $(0,1)$ and $(1,0)$.
On the three-primary units each orbit is $j=\alpha i$ for a unit
$\alpha$ modulo $3^b$. Take $b$ maximal and put $L=3^{b-1}$.
Choose character residues on the three-primary group equal to $L$
times a nonzero residue modulo three. All smaller-order matching
orbits contribute zero. The two-primary character signs are free.

More explicitly, write $\sigma,\tau$ for the two signs on an orbit,
using $+1$ if that two-primary component is absent. Its contribution
to \eqref{h3:r2:A-matching} is
\[
 L(2+\sigma+\tau+\sigma\tau c),\qquad
 c=\begin{cases}2,&\text{the two nonzero residues cancel after }\alpha,\\
                 -1,&\text{otherwise.}\end{cases}
\]
This is the sum over the three-primary units. It also proves the
vanishing for smaller orders: their three-primary parts are annihilated
and one of the two-primary components is zero. For one maximal orbit,
choose all available signs positive. The two residue choices give
distinct Fourier values $1+3L$ and $1+6L$, both greater than one.
For two maximal orbits with equal slopes modulo three, choose cancelling
residues and change the two signs. The resulting values include
$1+6L$ and $1+12L$. With unequal slopes exactly one orbit cancels,
and changing its sign gives $1+3L$ and $1+9L$.

These restrictions lift to distinct nonzero characters of
$\mathbb Z/M$. Indeed the matching support has order at most
$2\cdot3^b<M$. For odd $M=s^2-4$, a pure power of three is impossible
because the positive odd factors $s-2,s+2$ are coprime; for even $M$
there is the extra factor four. Equal restrictions can therefore be
lifted to different characters without changing their values.
The two distinct positive values above contradict
\eqref{h3:r2:Avalues}, whose only positive value greater than one is $s$.
This proves $S=\varnothing$ also in the square case. For all $M\ge3$,
\begin{equation}\label{h3:r2:standard-m}
 m(i,j)=\mathbf1_{i=0}+\mathbf1_{j=0}+\delta_{(0,0)},
 \qquad A(x,y)=1\quad(x,y\ne0).
\end{equation}

\par\medskip\noindent\textbf{Two-pair corners without prescribed weights.}
A four-dimensional finite $C^*$-algebra with a faithful tracial state,
containing a self-adjoint $s$ with $\tau(s)=0$ and $s^2=1+as$, is
commutative. The sole alternative is $\operatorname{Mat}_2(\mathbb C)$
with normalized matrix trace. Both quadratic roots $\sqrt t,-1/\sqrt t$
would occur with equal weight; their sum is $a\ne0$, a contradiction.
Thus every two-pair corner is commutative. In the patterns $AABB$ and
$ABAB$, Lemma~\ref{h3:r2:four-initial} supplies both quadratic generators
and the consistently normalized fourth basis vector.

For $ABBA$, put $s=z_{(23)}$, $b=z_{(14)}$. The marked ascent makes
$1,s,b,sb$ orthonormal, both generators are self-adjoint, and
\begin{equation}\label{h3:r2:bquad}
 b^2=1+aAb+Bsb.
\end{equation}
There is no $s$ term because $\tau(sb^2)=\langle b,sb\rangle=0$.
For $M\ge3$, \eqref{h3:r2:standard-m} gives $A=1$. Moreover
$B\in M\mathbb Z[\zeta_M]$, by multiplicity divisibility in the
double-transposition orbit. There is no additional scaling:
$b^2=M^{-1}e_c[S_r^2]$, whereas
$e_c[S_{(14)(23)}]=Mz_{(14)(23)}$.
The constant-color coefficient is $a^4=M^2$, so $B$ is the Fourier
transform of $M$ times a nonnegative integer function of total mass $M$.

The two $s$-eigenspaces have dimension two and eigenvalues
$\lambda_+=\sqrt t$, $\lambda_-=-1/\sqrt t$. In either conditional
trace the mean of $b$ is zero and its squared norm is one, by
$\tau(b)=\tau(sb)=0$, $\tau(b^2)=1$, and $\tau(sb^2)=0$.
The two $b$ eigenvalues therefore have product $-1$ and sum
$k_\pm=a+B\lambda_\pm$. The four formal codegrees are
\[
 M^3(1+\lambda_\pm^2)(1+x_{\pm,j}^2).
\]
Their ratios within either $s$-eigenspace put $x_{\pm,j}^2$ in $K$.
These are units since $k_\pm^2$ is integral. Every conjugate of
$k_\pm^2$ is nonnegative: an extended embedding sends $B$ to the
coefficient at another $ABBA$ character and sends $t$ to $t$ or
$t^{-1}$, giving another self-adjoint conditional quadratic.
The units are therefore totally positive and
\begin{equation}\label{h3:r2:k-rational}
 k_\pm^2=M-2B+B(B+2)t^{\pm1}\in\mathbb Q.
\end{equation}
Adding and subtracting these equations first shows $B\in K$.
Write $B=u+v\sqrt{M(M+4)}$. Their irrational parts give
\[
 u(u+2)+v^2M(M+4)=0,
 \qquad v\bigl((M+2)(u+1)-2\bigr)=0.
\]
For $v=0$ this gives $B=0$ or $-2$. For $v\ne0$ it gives
\[
 B=\frac{-M\pm\sqrt{M(M+4)}}{M+2}.
\]
The latter values are not integral: their trace is
$-2+4/(M+2)$ for $M\ge3$, and their norm at $M=2$ is $-1/2$.
For $M\ge3$, $B=-2$ is excluded by $B\in M\mathbb Z[\zeta_M]$,
since the rational algebraic integer $-2/M$ would have to be integral.
Hence $B=0$, completing the marked $H_2(t)\otimes H_2(t)$ corner.

\par\medskip\noindent\textbf{Mass two.}
Now the only character with both entries nonzero is $(1,1)$, so
there is no off-diagonal two-dimensional corner. The row and column
description \eqref{h3:r2:matching} leaves $A=1$ or $A=5$.
The $ABBA$ corner is still commutative. Its $B$ is the Fourier
transform on $\mathbb Z/2$ of two nonnegative even integers summing
to four, so $B\in\{-4,0,4\}$. The same codegree argument makes
\[
 k_\pm^2=2A^2-2AB+B(B+2A)t^{\pm1}
\]
rational. Thus $B(B+2A)=0$, and the allowed set forces $B=0$ for
either $A$. If $A=5$, the conditional unit satisfies
$u+u^{-1}-2=50$, hence $u=t^3$ for $t=2+\sqrt3$.
Multiplying its codegree quotient by $1+\lambda_\pm^2\in\mathbb Z[t]$
would put $P_4(t)/(1+t^3)$ in $\mathbb Z[t]$, contrary to
\eqref{h3:r2:q3}. Thus $A=1$ and $B=0$ at mass two as well.

\par\medskip\noindent\textbf{Completion of the proof.}
The constant and three-equal-color corners are the marked Hecke
corners of Lemma~\ref{h3:r2:four-initial}. The preceding argument
identifies all two-pair and one-pair corners, and the all-distinct
corner is one-dimensional. The marked products consistently fix
the origins of transpositions, three-cycles and double transpositions.
Four-cycles survive only in the constant-color corner. These exhaust
the permutations on four letters. Fourier inversion now gives every
coefficient of $R_M(A_3)$ with its marked labels, proving
Theorem~\ref{h3:r2:four}.\qed

\endgroup

\subsubsection{Induction on the number of slots}\label{h3:part:r2all}
\begingroup

With at least five slots the square of a representative of the reflection $(1,n)$
can be studied on a proper parabolic. For an output $(1,n)(i,j)$ the endpoints
$1,n$ and the two interior positions $i,j$ still leave one position free. Giving
it the colour of the endpoints allows us to evaluate the coefficient in that
parabolic. Positivity and Fourier inversion then determine it at the other
colours.

\paragraph{The based ring in arbitrary rank}
\label{h3:r2:intrinsic-section}\label{detail:higher-reflection-positivity}\label{ho2:sec:reflection-positivity}\label{ho2:sec:levi-trace-transfer}
\begin{theorem}[The marked boundary based ring]\label{h3:r2:intrinsic}
Let $M\ge2$ and $r\ge3$. Let $\mathcal C$ be a spherical fusion
category generated by self-dual simple objects $X_1,\ldots,X_r$,
with a faithful central type-$A$ marking on $T=Q(A_r)/MQ(A_r)$,
the triangular bicharacter, and root squares
\[
 X_i^2=\bigoplus_{a\in\Gamma\alpha_i}U_a\ \oplus\ M X_i.
\]
Its full marked based ring is $R_M(A_r)$. The identification fixes
each $U_a$ and $X_i$ and canonically fixes every simple charge origin.
For $r=2$ the conclusion holds provided
$\operatorname{Hom}(\mathbf1,(X_1X_2)^3)\ne0$.
\end{theorem}
\begin{proof}
We give the origin compatibility as part of the induction. For a
consecutive root interval $I$, take the full fusion subcategory
$\mathcal C_I$ generated by its roots. The squares put all charges
$T_I=Q_I/MQ_I$ in this subcategory. Its central marking and spherical
structure are the restrictions of the given ones, with distinct
underlying invertibles. The charge-orbit theorem applies when
$|I|\ge3$. Its adjacent-pair corollary inside $\mathcal C$ gives the
braid and the nonzero six-point coupling on each two-root interval.
The spherical adjacent theorem therefore gives its marked $R_M(A_2)$.

Every charge has spherical dimension one: a root-line charge fixes
$X_i$, whose nonzero dimension solves $d^2=M+Md$, and the root
lines generate $T_I$. The adjacent braid gives
$d(X_i)^2d(X_{i+1})=d(X_{i+1})^2d(X_i)$, so the roots have one
common dimension $t'-1$, where $t'\in\{t,t^{-1}\}$.
The charge-divisibility theorem supplies the remaining input to
Theorem~\ref{h3:r2:four}. Thus every three-root interval has its full
marked $R_M(A_3)$ ring.

\par\medskip\noindent\textbf{Canonical reflection origins.}
In a recognized reflection orbit $s=(p,q)$ with minimal interval
size $h=q-p+1$, the standard square has own-orbit coefficients
\begin{equation}\label{h3:r2:intrinsic-square}
 [S_s^2:U_gS_s]
 =M\left(\delta_{g,0}+\sum_{p<i<q}\mathbf1_{L_i}(g)\right),
\end{equation}
where $L_i$ are the coordinate charge lines in that quotient.
The unique maximum is $M(h-1)$ at the standard origin. It remains
unique on the ambient charge orbit, since the additional targets have
zero coefficient. For a simple $Z$ in this orbit let $F(Z)$ be the
same-orbit target of largest multiplicity in $Z^2$. Centrality gives
\[
 F(U_aZ)=U_{2a}F(Z).
\]
In torsor coordinates this is $x\mapsto2x+c$, whose unique fixed
point is $x=-c$. No division by two is used. Consequently the
standard reflection origin is intrinsic at even and composite mass
as well. Full fusion subcategories compute the same products, so
their recognized reflection origins agree on every overlap.

\par\medskip\noindent\textbf{The one new reflection.}
Induct on the interval size $n\ge5$. All reflections except
$s_0=(1,n)$ have their canonical origins in proper intervals.
In a central Fourier corner use the orthonormal vectors
$z_w=M^{-d(w)/2}e_c[S_w]$. The one moving-path part of the
divisibility theorem says that its group-product coefficient has
absolute value one. Whenever the endpoint colour has an interior
occurrence, all consecutive-occurrence reflections lie in proper
intervals. They satisfy the Hecke quadratics, so
Lemma~\ref{h3:r2:corner-recognition} identifies this whole corner with
the ordinary colour Hecke algebra, with basis phases determined by
those marked generators.

For each interior $i$, put $b=(1,i)$ and $s=(i,n)$. The
$s_0$-part of $S_sS_bS_s$ is one affine coordinate line $L_i$ in
$T/H_{s_0}\cong\Gamma^{n-2}$. On $c_i=0$, its offset fixes the
phase of $z_{s_0}$ in the already recognized colour algebra. On
$c_i=c_j=0$ these phases agree: both use the same marked
proper-interval generators. Thus the offsets of $L_i$ and $L_j$
differ only in coordinates $i,j$. Their coordinate prescriptions
have one common point. Choose it as $S_{s_0}$. The triples defining
the lines are self-dual, so their common point is self-dual. It now
has standard phase on every corner with some $c_i=0$.

\par\medskip\noindent\textbf{Positive marginals.}
Write $k=n-2\ge3$ and $a=\sqrt M$, and define
\[
 m(g)=[S_{s_0}^2:U_gS_{s_0}]/M\in\mathbb Z_{\ge0}.
\]
On each hyperplane $c_i=0$, its Fourier transform is one plus $M$
times the number of zero interior colours. Fourier inversion away
from coordinate $i$ therefore gives the marginal
\[
 (1+M)\delta_0+\sum_{j\ne i}\mathbf1_{\text{coordinate line }j}.
\]
If $g$ has two nonzero coordinates, drop a third coordinate. The
projection is off every axis, forcing $m(g)=0$ by nonnegativity.
At a nonzero point on an axis, drop another coordinate. The only
possible contributor has marginal one. The total mass then fixes
the origin, giving
\begin{equation}\label{h3:r2:positive-marginal}
 m=\delta_0+\sum_{i=2}^{n-1}\mathbf1_{\text{coordinate line }i}.
\end{equation}
Thus the own coefficient of $z_{s_0}^2$ is $a$ on every remaining
corner, whose interior colours are all nonzero.

By Lemma~\ref{h3:r2:two-sweep}, the only other endpoint-swapping
outputs of the charge-averaged square are $s_0(i,j)$, with
coefficient $a^4$. Nonnegativity makes these the only possible endpoint-swapping orbits as well. Fix $b=(i,j)$. The product
$S_{s_0}S_b$ has exactly one simple in the $s_0b$ orbit, and fixes
its origin. Let $f$ be the nonnegative charge-multiplicity function
of this orbit in $S_{s_0}^2$. A surviving character has a common
colour $y$ at $i,j$, and remaining colours $z$. On $y=0$ the known
colour Hecke calculation gives $\widehat f(0,z)=a^4$ for every $z$.
Fourier inversion and nonnegativity force $f$ to be supported on
the $y$-axis. Hence its transform is independent of $z$. Setting
$z=0$ supplies a matching interior colour, since $n-4\ge1$. For
$y\ne0$, $b$ and $s_0$ belong to different colour factors, and this
coefficient is zero. It is therefore zero on every missing corner.

The endpoint-fixing part is exactly the unit. For a nonidentity
interior permutation $v$, the disjoint length-additive product
$z_vz_{s_0}$ is an orthonormal vector different from $z_{s_0}$,
so its pairing with $z_{s_0}$ vanishes. The unit pairing is one.
Together with \eqref{h3:r2:positive-marginal} this proves
\[
 z_{s_0}^2=1+a z_{s_0}
\]
on every missing corner. The same marginal formula is
\eqref{h3:r2:intrinsic-square} for $s_0$, so its chosen origin is
the intrinsic fixed point described above. This proves compatibility
with all larger intervals.

\par\medskip\noindent\textbf{All permutation origins.}
Lemma~\ref{h3:r2:corner-recognition} now identifies every colour corner.
To fix the remaining origins, induct on absolute length. Write
$w=vs$ with a transposition $s$ joining two cycles of $v$, so
$d(w)=d(v)+1$ and $H_v+H_s=H_w$. The group-product orbit in
$S_vS_s$ consists of one simple of multiplicity one. Choose it as
$S_w$. Every colour fixing $w$ fixes $v$ and $s$. In that corner
both and ordinary Hecke group-product coefficients are one,
so the phase of $z_w$ is one. A second choice $U_aS_w$ would
have $c(a)=1$ for every character trivial on $H_w$. Such characters
separate $T/H_w$, proving uniqueness. Lemma~\ref{h3:r2:formal-corners}
and Fourier inversion identify all individual coefficients and finish
the induction. For $r=2$ this is the spherical adjacent theorem.
\end{proof}

\begin{corollary}[Application to the lattice boundary]
\label{h3:r2:actual}\label{cont:actualR2}
For the marked lattice extension of Part~I the neutral
boundary has based ring $R_M(A_{N-1})$ for all $N\ge2$ and
$M\ge1$. The identification preserves the charge and root
labels.
Its full ring is the weight-torus extension by $G=P/MQ$.
\end{corollary}
\begin{proof}
For $N\ge4$, $M\ge2$, apply Theorem~\ref{h3:r2:intrinsic} to the
root-generated neutral subcategory. For $N=3$, Corollary~\ref{cor:parabolic-ring} and its mass-two continuation
supply the six-point coupling required by the adjacent theorem.
For rank one use Section~\ref{detail:paired-fundamental-grading}. The mass-one
case is Theorem~\ref{thm:actual-mass-one-boundary}. Every $P/Q$ component has a representative central invertible
$U_g$, $g\in G=P/MQ$. Tensoring by it identifies the component
with the neutral one. Every simple therefore has the form
$U_g\otimes X$ with $X$ neutral. Two such pairs represent the
same simple precisely when their charges differ by an element
$a\in T=Q/MQ$ and the neutral objects differ by tensoring with
$U_a$. Centrality computes products by
\[
 [U_g\otimes X]\,[U_h\otimes Y]
       =[U_{g+h}\otimes(X\otimes Y)].
\]
Thus the full based ring is the weight-torus extension
$\mathbb Z[G]\otimes_{\mathbb Z[T]}R_M(A_{N-1})$ with its
balanced simple basis. This proves the full-ring assertion
without invoking the later tensor-completion theorem.
\end{proof}

In particular the order of the neutral charge group
and the Poincar\'e polynomial of $S_N$ determine the
Frobenius--Perron dimension of the boundary.

\endgroup

\begin{corollary}[Dimensions of the canonical extension]
\label{cor:actual-extension-dimensions}
For every $N\ge2$ and $M\ge1$,
\begin{equation}\label{eq:FPdim}
 \FPdim\Rep(V_{N,M+2})=NM^{N-1}P_{S_N}(t)^2,
 \qquad \FPdim A=P_{S_N}(t).
\end{equation}
\end{corollary}
\begin{proof}
The marked ring theorem gives
$\FPdim\mathcal B=NM^{N-1}P_{S_N}(t)$.
Taking dimensions in \eqref{eq:actual-relative-centre}, and using
$\FPdim Z(\mathcal B)=(\FPdim\mathcal B)^2$ and
$\FPdim\cP_{M,N-1}=NM^{N-1}$, proves the first identity.
The second follows from
$\FPdim\mathcal B=\FPdim\mathcal C/\FPdim A$.
No tensor identification with an independently constructed boundary
is used.
\end{proof}

\Needspace{9\baselineskip}
\section{The tensor categories on one and two roots}\label{main:B5}

The square of a root $Y_i$ contains $M$ copies of $Y_i$.
Even for one root the multiplication table leaves open how the
two decompositions of $Y_i^{\otimes 3}$ are related on the
multiplicity spaces. Let $\mathcal H_i$ be the tensor subcategory generated by
$Y_i$ and the charges $U_{a\alpha_i}$. With the inherited trace and central lifts
of these labelled charges it is a marked cyclic near-group category. Its
associator supplies these changes of basis, and the marking specifies the action
of the charges on them.

For two roots a further comparison is necessary. On a simple
object $X$ we have to identify
\[
                  (Y_i X)Y_j\ \longrightarrow\ Y_i(XY_j).
\]
Regarding this map as the commutation of a left and a right
action allows us to determine it on small bimodule categories.
For adjacent roots the remaining scalars are fixed by requiring
that the two decompositions belonging to $iji$ and $jij$ agree
after tensoring on the right. This requirement also determines
the comparison on each simple summand of the two words.

As before, $N=r+1$ and $M=k-2\ge1$. Take $t>1$ with
$t+t^{-1}=M+2$. We call the marked spherical category at a
single root the \emph{seed}. From now on $\delta=t^{-1}-1$ denotes the categorical
dimension of its noninvertible simple on the lattice branch. Its Frobenius--Perron
dimension is $t-1$. We use the notation of
Radchenko and Wheeler (RW) for the cyclic data
$\chi,q,E,\lambda$, respectively the bicharacter, quadratic
refinement, finite quantum dilogarithm and Fourier scalar.

\paragraph*{Charge and marking conventions.}
Let $Q=A_r$, $P=Q^*$, and let $\rho$ be the Weyl vector.
For the ordered simple roots fix the integral form
\[
 e(\alpha_i,\alpha_j)=
 \begin{cases}1,&i=j,\\-1,&j=i+1,\\0,&\text{otherwise}.
 \end{cases}
\]
Thus $e+e^{\mathsf T}=(\ ,\ )$.  The neutral central charge
braiding is $\beta(a,b)=\exp(-2\pi i e(a,b)/M)$. The cyclic
seed convention is $\chi(a,b)=\exp(2\pi i ab/M)$.
The pointed category $\mathcal P_{M,r}$ has group $G=P/MQ$,
quadratic form $q_M(p)=\exp(\pi i(p,p)/M)$ and physical dimension
character $d_\rho(p)=\exp(-2\pi i(\rho,p))\in\{1,-1\}$.
Its twist is $q_Md_\rho$, and $\mathcal T_{M,r}$ is its restriction
to $T=Q/MQ$. The marking consists of the tensor embeddings of the rank-one
categories $\mathcal H_i$ into the boundary from Section~\ref{main:B2} and the
central functor from $\mathcal P_{M,r}^{\rev}$ of
Theorem~\ref{thm:actual-relative-centre}. On the neutral boundary we restrict the
latter to $\mathcal T_{M,r}^{\rev}$. A marked comparison preserves these functors,
including their tensorators, up to tensor natural isomorphism. In local
formulas, $n$ or $h$ denotes $N$ when it is used for the number of
coordinate slots; local group indices are declared separately.

\subsection{The marked cyclic category and its bimodules}\label{h3:section:seed}

A marking identifies the charges in different copies of
the same rank-one category. It leaves two choices of a different
kind to be examined. One can change bases in a fusion space,
and one can identify the module categories on a charge orbit
in different ways. The first affects the matrices of the
associator. The second affects the comparison of two actions
on the same orbit.

\subsubsection*{Identification of the rank-one input}
Write $\Gamma=\Z/M$ for the charge group on a simple
root. We first identify the cyclic tensor data attached to the
lattice inclusion in rank one.

\begin{criterion}[Cyclic input at every mass]
The neutral rank-one boundary is a marked spherical
Radchenko--Wheeler category. In the notation of
Proposition~\ref{h3:seedF:table} its noninvertible object has
dimension $t^{-1}-1$, and the polar form of its quadratic datum
is $\chi(g,h)=\exp(2\pi i gh/M)$. The datum is the one extracted
from the rank-one category.
\end{criterion}
\begin{proof}
Write $R$ for the noninvertible simple. In two slots we have
$A=\one\oplus Y$, $F_A Y=\one\oplus R$ and $\dim R=t^{-1}-1$
by Section~\ref{detail:paired-fundamental-grading}.

The self-duality of $A$ makes $Y$ self-dual. Under the pivotal
free functor a nondegenerate pairing of $Y$ goes to a nondegenerate
pairing on $\one\oplus R$. The two simple blocks are orthogonal
and each restriction is nonzero. Transposition commutes with
this functor. The unit block has sign $+1$, hence so does the
$R$ block. This proves $\nu_2(R)=1$ without a positivity condition.

On the charge line the inverse lattice braiding has a strict
pointed model with crossing $\beta(g,h)=\exp(-2\pi i gh/M)$.
Choose coherent left and right absorptions of the charges by $R$,
using $H^2(\Gamma,\C^\times)=0$. The half-braiding of $g$ on
$R\otimes h$, followed by right absorption, equals that on $R$
by naturality. Expanding the hexagon cancels the scalar on $R$
and gives $F_{g,R,h}^R=\beta(g,h)$ in the convention of rows
indexed by right paths. This mixed pairing is symmetric and
perfect.

The VOA application in \cite[Theorem~10.1]{EReven} uses $4\mid M$.
The algebraic argument in \cite[\S\S10.1--10.3]{EReven} starts
with an arbitrary cyclic group of order greater than one. Its
three hypotheses are the strict pointed model, the perfect
symmetric mixed pairing and the indicator just proved. We recall
why the argument respects the marking.

Keep the cyclic labels fixed and allow all perfect symmetric pairings. Consider
first the spherical cyclic near-group categories satisfying the three hypotheses,
up to tensor equivalence fixing the charge labels. Compare this set with the
normalized Leavitt data of \cite[\S10.3]{EReven}, with equality of the labelled
coefficients and with all defining identities imposed even at small orders. The
first set is finite by \cite[Theorem~2.28]{ENO05}, since there
are only finitely many labellings and the pivot is unique.
Indeed the square of $R$ contains $R$ and all charges.
The normalization and extraction of
\cite[Lemma~10.2, Proposition~10.3 and Lemma~10.4]{EReven}
give an injection into the second set after choosing one normalized system of
trivalent maps $T$ per class. Denote the extracted quadratic form and finite
quantum dilogarithm by $q_T,E_T$ and write $\lambda_T$ for the scalar in $\widehat
E_T=\lambda_T q_T E_T$, with the Fourier convention below. In particular
$\lambda_T=\widehat E_T(0)/E_T(0)$. One recovers
\[
 a=q_T^{-1},\qquad b=E_T/\sqrt M,\qquad
 d=-\sqrt M/E_T(0),\qquad c=(\sqrt M\,\lambda_T)^{-1}
\]
and $\xi(x,y)=q_T(x+y)/(q_T(x)q_T(y))$.
These determine all the tetrahedral coefficients and the changes
of corner bases, hence the labelled associator.

In the other direction the construction of
\cite[Theorem~12 and Appendix~B]{h3-RW} gives the required
categories. Its injectivity with fixed labels follows from the
intrinsic contraction in \cite[(49)--(50), proof of Proposition~10.5]{EReven}.
The left absorption gives an action of $g$ on $\Hom(R,R^2)$ by tensoring a
morphism on the left by $g$ and absorbing it on the source and the first target
factor. Choose a nonzero $T_0:R\to R^2$ on the invariant line,
and $T_g=D_{-g}T_0$, where $D_g$ inserts $g$ between the two
copies of $R$ using the two absorptions and is normalized to
fix the unit channel. With dual projections $T'_g$ one has
\[
 T'_0(T'_0\otimes 1_R)(1_R\otimes T_g)T_0
          =\frac{E(g)}{\sqrt M}\,\id_R .
\]
Rescaling $T_0$ cancels, as do reciprocal changes of the two
absorptions. The Fourier equation recovers the quadratic datum
as in that proposition. The two finite sets therefore have equal
cardinality and every marked category is realized. This counting argument does not
assert that the data $(q_T,E_T)$ extracted in the chosen trivalent bases agree
pointwise with $(q,E)$ recovered by the intrinsic contraction.

In the resulting table $F_{g,R,h}^R=\chi(g,h)^{-1}$, which fixes
the asserted polarity. A half-braiding on a fixed invertible is
unique when it exists, since its ambiguity is a tensor
automorphism of the identity and the universal grading here is
trivial. Charge tensorators agree up to a coboundary. For $M=1$
the Yang--Lee table is obtained directly with $q=1$, $\lambda=1$
and $E(0)=\varphi$. This also proves the statement in that case.
\end{proof}
\subsubsection{The rank-one associator in a basis of intertwiners}\label{h3:part:seedF}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\Hom}{}\renewcommand{\Hom}{\operatorname{Hom}}

For later use we express the associator as the change
between two bases of inclusions. In the rank-one formulas
$G$ denotes the cyclic group and $\rho$ the noninvertible
simple. We return to the lattice notation for the Weyl vector
when considering the pivotal structure.

Let $G=\Z/M$, let $q:G\to\C^\times$ be an even nondegenerate
quadratic form, and put $\chi(g,h)=q(g+h)/(q(g)q(h))$.
Let $E$ be a normalized finite quantum dilogarithm in the convention
of \cite{h3-RW}, with
\[
d=-\frac{\sqrt M}{E(0)},\qquad
\widehat E(g)=\frac1{\sqrt M}\sum_h\chi(g,h)^{-1}E(h)
=\lambda q(g)E(g).
\]
For the lattice seed fixed in this paper, $d=\delta=t^{-1}-1$.
All group indices below are read modulo $M$.

In the associator table write $G=\Gamma$ and $\rho=R$. In the Leavitt model the
simple objects $g$ and $\rho$ are represented by endomorphisms $\alpha_g$ and
$\rho$, respectively. Group products are strict. The chosen inclusion of $\rho$
into $\alpha_g\rho=\rho$ is $1$, the intertwiner into $\rho\alpha_g$ is $U_g$, and
the inclusions into $\rho^2$
are $S_g$ for output $g$ and $T_j$ for output $\rho$.
Write $v_{ab}^e:e\to ab$ for a chosen fusion inclusion, suppressing its
multiplicity index, and use a prime for the dual projection. For an object $a$,
$a(v)$ is the image of $v$ under the representing endomorphism. In this strict
model the skeletal associator entry is $R'L$, where
$L=v_{ab}^e v_{ec}^z$ is a left-tree inclusion and
$R=a(v_{bc}^f)v_{af}^z$ is a right-tree inclusion.
Rows are right paths and columns left paths.

Rescale every $T_j$ by a common $d^{1/4}$.  Only its square occurs
in the resulting off-diagonal associator blocks, so the final table
does not require adjoining a fourth root.  For two-$\rho$ triples
use the multiplicity index at the $\rho\rho\to\rho$ vertex,
irrespective of which vertex of the tree it is.

\begin{proposition}\label{h3:seedF:table}
The complete associator table is as follows.  Entries not permitted
by the fusion rules are absent; displayed Kronecker deltas give
zero entries within an allowed block.
\begin{enumerate}
\item With at most one $\rho$, every scalar is one except
\[
F_{g,\rho,h}^{\rho}=\chi(g,h)^{-1}.
\]
\item With two $\rho$ and group output $k$, every scalar is one
except
\[
F_{\rho,g,\rho}^{k}=\chi(g,k)^{-1}.
\]
With output $\rho$, row index $k$ and column index $j$,
\begin{align*}
(F_{g,\rho,\rho}^{\rho})_{k,j}
 &=\delta_{k,j}\chi(g,k),\\
(F_{\rho,g,\rho}^{\rho})_{k,j}
 &=\delta_{k,j-g},\\
(F_{\rho,\rho,g}^{\rho})_{k,j}
 &=\delta_{j,k+g}\frac{q(k)}{q(k+g)}.
\end{align*}
\item For three $\rho$ and group output $h$,
\[
(F_{\rho,\rho,\rho}^{h})_{k,j}
=\frac{\lambda q(k)\chi(k+h,j)}{\sqrt M}.
\]
\item For three $\rho$ and output $\rho$, paths are either a group
intermediate $g$, or a pair $(j,l)$ of $\rho$-channel indices.
The four blocks are
\begin{align*}
F_{h,g}&=\frac{\chi(h,g)}{d},\\
F_{h,(j,l)}&=\delta_{l,-j-h}\,q(j+h)^{-1},\\
F_{(k,m),g}&=\frac{\chi(g-k,m)^{-1}}{\lambda d\sqrt M},\\
F_{(k,m),(j,l)}&=\delta_{m,j+l}
\frac{q(k-l)}{q(l)}
\frac{E(l-k)\chi(k,m)}{\sqrt M}.
\end{align*}
\end{enumerate}
\end{proposition}

\begin{proof}
Substitute the formulas of \cite{h3-RW} for $\alpha_g$, $U_g$,
$\rho(S_g)$, $\rho(T_g)$ and their retractions in $R'L$.
For example, the group-output three-$\rho$ block is
$S_h'\rho(T_k')T_jS_h$.  Only the $SS'T'$ term of
$\rho(T_k')$ survives, giving
$\lambda q(k)\chi(k+h,j)/\sqrt M$.
For the group-to-group block with output $\rho$, the expression
is $U_{-h}\rho(S_h')S_g=\chi(h,g)/d$.
For the all-$T$ block, the Leavitt retractions force
$m=j+l$ and leave
$q(k-l)E(l-k)\chi(k,m)/(q(l)\sqrt M)$.
The other blocks follow from the same one-step contractions.
Before the common $T$ rescaling, the two off-diagonal blocks have
coefficients $1/\sqrt d$ and $1/(\lambda\sqrt d\sqrt M)$.
Their gauge factors are $\sqrt d$ and $1/\sqrt d$, respectively,
so the denominator of the last coefficient is
$\lambda d\sqrt M$. The two bases belong to the same strict
Leavitt realization. Hence the pentagon follows from the
finite-dilogarithm identities of \cite{h3-RW}.
\end{proof}

\endgroup

\subsubsection{Regular and odd modules and the four permutation sectors}\label{h3:part:modules}
\begingroup

\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\cH}{}\renewcommand{\cH}{\mathcal H}
\providecommand{\cM}{}\renewcommand{\cM}{\mathcal M}
\providecommand{\cE}{}\renewcommand{\cE}{\mathcal E}
\providecommand{\cD}{}\renewcommand{\cD}{\mathcal D}
\providecommand{\cS}{}\renewcommand{\cS}{\mathcal S}
\providecommand{\one}{}\renewcommand{\one}{\mathbf1}
\providecommand{\id}{}\renewcommand{\id}{\mathrm{id}}
\providecommand{\Hom}{}\renewcommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{}\renewcommand{\End}{\operatorname{End}}
\providecommand{\Fun}{}\renewcommand{\Fun}{\operatorname{Fun}}
\providecommand{\Vec}{}\renewcommand{\Vec}{\mathrm{Vec}}
\providecommand{\Irr}{}\renewcommand{\Irr}{\operatorname{Irr}}
\providecommand{\ev}{}\renewcommand{\ev}{\operatorname{ev}}

Let $\Gamma=\Z/M$, $h=r+1$ and let $\cM$ be the split
semisimple category whose simples are the charged permutations $(a,w)$, $w\in
S_h$, $a\in T/H_w$, corresponding to $b_{a,w}$ in the neutral basis of
Section~\ref{main:B4}. Multiplication by a root interchanges two permutation
labels. According as their charge orbits join or split, the
corresponding module is regular or is obtained by passing to
modules over the cyclic group algebra. We denote the latter
by $O$ and call it the odd module.

For a choice of right root actions on $\mathcal M$, write $\cE$ for the category
of endofunctors of $\mathcal M$ equipped with a module functor structure for each
such action. We describe the one-root models below. A left action in $\cE$
requires a bimodule structure
for each pair consisting of a left and a right root. For the
moment we consider one such pair at a time.
\paragraph{The root modules}
The cyclic near-group category $\cH$ has simples $a\in\Gamma$ and $\rho$. Its
relations are $a\rho=\rho a=\rho$ and $\rho^2=\bigoplus_a a\oplus M\rho$. We take
a cyclic seed of Radchenko--Wheeler \cite[\S5 and App.~B]{h3-RW}. Its pointed
subcategory has trivial associator, and its mixed pointed form is a perfect
bicharacter $\chi(a,b)=\zeta^{ab}$, where $\zeta=\exp(2\pi i/M)$. We use the
regular module and the module of the group algebra $B=\bigoplus_a a$. The latter
is denoted by $O$. Its base simple $u$ underlies $B$, and its other simples $z_j$,
$j\in\Gamma$, underlie $\rho$ with right action of $a$ given by the $M$ characters
$\chi(j,a)$. The group fixes $u$ and translates the $z_j$ freely. The root action
is
\[
       \rho u=\bigoplus_j z_j,\qquad \rho z_j=u\oplus\bigoplus_k z_k.
\]
For the first formula use free induction of $\rho$. For the second use transitivity of the group, adjunction, and the square of $\rho$ on $u$.

We recall also the dual of $O$. In the Leavitt realization write $v(a)=q(a)$ for
the chosen seed refinement in the half-braiding convention and $U_a$ for the
stabilizing maps. The pointed objects have central lifts with
$\sigma_{a,b}=\chi(a,b)^{-1}$ and $\sigma_{a,\rho}=v(a)U_a$. For the non-pointed
fusion channels the requisite naturality is
\[
 v(a)^2\rho(U_a)U_a\alpha_a(S_j)=\chi(a,j)^{-1}S_j,\qquad
 v(a)^2\rho(U_a)U_a\alpha_a(T_j)=v(a)T_jU_a.
\]
These follow by substituting $U_aS_j=\chi(a,j)^{-1}S_j$, $U_aT_j=T_{j-a}$ and the formula for $\rho(U_a)$ in \cite[Eqs.~(47), (48), (62), (63)]{h3-RW}. Mixed products follow from $\alpha_b(U_a)=\chi(a,b)U_a$ and $U_a U_b=U_{a+b}$. The inclusions into the root square and their retractions span the iterated fusion channels, proving the central identities on all words.

Central induction $\cH\to {}_B\cH_B$ equips $D\otimes B$ with the left action obtained by moving $B$ past $D$ and multiplying. A right-module map between induced objects is a sum of maps $D\to D'a$. Left linearity at $b$ requires the factor $\chi(b,a)^{-1}$ to be one on every nonzero component. This leaves exactly $a=0$, so central induction is fully faithful. Its target is the Morita dual of an indecomposable module, of the same Frobenius--Perron dimension as $\cH$, so it is an equivalence. On $O$ the invertibles in the dual fix the base and give all cyclic shifts on the free labels. The dual root has the matrix displayed above. For a free label, write its right action at $b$ as $\lambda(b)U_b^{-1}$. Left multiplication by $a$ changes $\lambda(b)$ by $\chi(a,b)^{-1}$ since $\alpha_a(U_b)=\chi(a,b)U_b$. In the central-induction right action one moves $a$ past $b$ using $\sigma_{b,a}^{-1}=\chi(a,b)$. The identification $\rho a\simeq\rho$ by $U_a^{-1}$ introduces no further factor since $U_a$ and $U_b$ commute. Thus the two translations on the free labels are mutually inverse.

\par\medskip\noindent\textbf{The right root graph}
Pair $v$ and $vr$ with $\ell(vr)>\ell(v)$. Write $d(v)=h-\#\operatorname{cycles}(v)$ and $\alpha_r=e_i-e_{i+1}$ for $r=(i,i+1)$. If $r$ joins two cycles, $H_{vr}=H_v+\Gamma\alpha_r$ with index $M$ over $H_v$. The root maps each of $M$ lower labels to one upper label. The reverse action returns all lowers plus $M$ copies of the upper. These labels give one regular component. If $r$ splits a cycle, $H_v=H_{vr}+\Gamma\alpha_r$ with index $M$ over $H_{vr}$. There is one lower label and $M$ upper ones, and the root has the matrix of $O$. These assertions follow by multiplying the normalized basis at an ascent. At a descent the stationary term adds the sum of all charge translates in direction $\alpha_r$. Left root graphs have the same description. This constructs the required separate right actions.

\paragraph{A left and a right action}\label{h3:modules:pairs}
To realize a left seed as a tensor functor in $\cE$ one needs compatible
associators for that left seed and each individual right seed. We construct these
on every double coset $\langle s\rangle w\langle r\rangle$. Choose its shortest
representative $w$. A \emph{charge cell} consists of the labels in this double
coset whose charge belongs to a fixed coset of
\[
                   J=H_w+\Gamma\alpha_s+\Gamma\alpha_r\ \subset T .
\]
The labels over a single permutation in this cell form a corner. The same subgroup
$J$ is obtained at any corner because crossing a single transposition leaves the
sum of the old stabilizer and that transposition's direction unchanged.

\par\medskip\noindent\textbf{Two permutation labels}
If $sw=wr$, minimality gives $w\alpha_r=\alpha_s$ and $(sw)\alpha_r=-\alpha_s$. The directions of the two charges agree modulo $H_w$ and are opposite modulo $H_{sw}$. In a joining component use the regular bimodule of $\cH$. In a splitting component use $O$ with its central-induction right action. In either case the orientations of the free charge translations agree with the indicated quotient directions. These are genuine bimodules, so both module coherence identities are included.

\par\medskip\noindent\textbf{Four permutation labels}
Suppose $sw\ne wr$. The corners $w,sw,wr,swr$ have relative lengths $0,1,1,2$. Put $V=\Gamma^2$, $f(x,y)=x\alpha+y\beta$, where $\alpha=\alpha_s$, $\beta=\alpha_r$. Identify $V^*$ with $\Gamma^2$ via $\zeta$. In the hyperbolic group $V\oplus V^*$ define
\begin{equation}\label{h3:modules:lag}
 \begin{split}
 L_w=\big\{\big((x,y),(-\xi,\eta)\big):\ &z\in\Gamma^h,\ (1-w)z=f(x,y),\\
                        &\xi=x+(\alpha,wz),\quad \eta=y-(\beta,z)\big\}.
 \end{split}
\end{equation}
Here the parentheses on coordinate vectors denote ordinary dot products. The sign convention is chosen so the Fourier exchange in the first seed sends $(x,p)$ to $(-p,-x)$, while the exchange in the tensor-reversed second seed sends $(y,p)$ to $(p,y)$.

\begin{lemma}\label{h3:modules:laglemma}
The subgroup $L_w$ is Lagrangian for the quadratic form $(c,p)\mapsto\zeta^{p(c)}$. Its four projections onto $(x,y),(\xi,y),(x,\eta),(\xi,\eta)$ are, respectively,
\begin{equation}\label{h3:modules:projs}
       K_{ij}=\{(a,b)\in V:f(a,b)\in H_{s^i w r^j}\},\qquad i,j\in\{0,1\}.
\end{equation}
\end{lemma}
\begin{proof}
Let $K=K_{00}$. The fibre over zero in \eqref{h3:modules:lag} is the image of vectors $z$ constant on the cycles of $w$, with character $(- (\alpha,z),-(\beta,z))$. This is $K^\perp$. Indeed, the composite of $f$ with the cycle-sum map has kernel $K$, and its character dual gives this image. Characters of a subgroup of a finite abelian group extend to the whole group. Hence $|L_w|=|K|\,|K^\perp|=|V|$.

Set $a=f(x,y)$. Using $wz=z-a$ gives
\[
 x\xi-y\eta=x^2-y^2+(a,z)-x(\alpha,a).
\]
Here $(a,z)\equiv (a,a)/2\pmod M$. To check this for even $M$, lift $z$ to an integer vector. The identity for $(1-w)z$ is integral, and changing its lift by $M$ times a root-lattice vector preserves its integral half-norm modulo $M$. Substitution of $(\alpha,\alpha)=(\beta,\beta)=2$ gives zero. This proves quadratic isotropy and hence the Lagrangian assertion.

For the four projections use
\begin{align*}
 (1-sw)z&=\xi\alpha+y\beta,& (1-wr)rz&=x\alpha+\eta\beta,\\
 (1-swr)rz&=\xi\alpha+\eta\beta.
\end{align*}
Each change is reversible since the reflections are involutions. This proves the exact images in \eqref{h3:modules:projs} over $\Z/M$.
\end{proof}

Let $\mathcal K=\cH\boxtimes\cH^{\mathrm{op}}$, with $\mathrm{op}$ denoting tensor reversal. Its pointed subcategory is $\Vec_V$. The subgroup $L_w$ determines a twisted group algebra $A_w$ supported on $K\subset V$. More explicitly, for $k\in K$ take any $(k,p)\in L_w$. The function $(k,l)\mapsto\zeta^{p(l)}$, $l\in K$, is well defined and alternating. Take a normalized two-cocycle on $K$ with this commutator, in the convention that the full-center labels of the resulting pointed module category are $(k,p)$. Alternating bicharacters classify such cocycles up to coboundary. The required bimodule on the charge cell is
\begin{equation}\label{h3:modules:pairmodel}
                            \mathcal K_{A_w}.
\end{equation}

\begin{prop}\label{h3:modules:pairprop}
The two seed actions on \eqref{h3:modules:pairmodel} have precisely the integer matrices of the left $s$ and right $r$ actions on the chosen four-corner charge cell.
\end{prop}
\begin{proof}
In each factor of $\mathcal K$ choose either its pointed part or the linear span of $\rho$. These four choices give four full module sectors in \eqref{h3:modules:pairmodel} under $\Vec_V$. They exhaust it because $A_w$ is pointed. The $\rho$ span is an invertible pointed bimodule because its two one-sided cocycles can be trivialized and its mixed pairing is perfect. It interchanges the two coordinate Lagrangians. With our character convention the graph $(a,-a)$ is fixed pointwise, by the central lifts computed above. On a cyclic group this forces the exchange $(a,p)\mapsto(-p,-a)$. Tensor reversal gives the exchange with opposite signs in the second factor. Equivalently these signs follow from the mixed associators $F(a,\rho,b)=\chi(a,b)^{-1}$ and $F^{\mathrm{op}}(a,\rho,b)=\chi(a,b)$.

Each sector is the corresponding invertible pointed bimodule tensored over $\Vec_V$ with $(\Vec_V)_{A_w}$. To see the identification, tensor the underlying objects and their right $A_w$ actions. Free modules $D\otimes A_w$ generate both sides by retracts, and their Hom spaces agree by free-module adjunction. The pointed module classification and its compatibility with relative tensor products \cite[Theorem~10.4 and Corollary~10.5]{h3-EH} send $L_w$ through the selected coordinate exchanges. The stabilizer of the simple labels is the projection of the resulting Lagrangian onto $V$. Lemma~\ref{h3:modules:laglemma} therefore says that the four sectors are transitive $V$-sets with stabilizers $K_{ij}$. Since $J=H_{s^iwr^j}+f(V)$ at each corner, their labels are the $J/H_{s^iwr^j}$ charge sets of the desired cell, up to choosing origins.

Consider an ascending edge in either seed coordinate. Multiplication by $\rho$ sends the lower sector entirely to the upper sector. Let $U$ be its matrix there. Rigidity gives the reverse off-diagonal block $U^{\mathsf T}$ and the lower block of the root square gives
\[
                  U^{\mathsf T}U=\sum_{a\in\Gamma}g_a\big|_{\rm lower}.
\]
Here $g_a$ denotes the pertinent coordinate charge. The matrix $U$ is $V$-equivariant, since all charges commute with the root as object classes. In a join, each diagonal entry on the right is one, so every lower label has exactly one upper successor. In a split, distinct columns have disjoint support and squared length $M$. Every upper label occurs by transitivity. There are $M$ times as many upper as lower labels, so every column has $M$ entries equal to one. Thus the incidence is the natural quotient between these nested stabilizers, or its transpose, up to an origin shift.

Choose a lower origin. The two composites of ascending edges to the top agree as functors up to isomorphism, because the two roots act from independent factors of $\mathcal K$. Pick a common top successor and one intermediate predecessor on each route. These four origins align all four incidences. Each incidence is one $V$-orbit of edges. Its size is the larger of the two sector sizes, since the corresponding stabilizers are nested. Translating all four origins therefore gives the desired charge labeling simultaneously.

Finally write $S$ for the stationary block on the upper sector. The root square gives $SU=MU$. For a join, each column of $U$ is a standard basis vector, so $S=MI$. For a split, $SU=MU$ and positivity preserve each fibre of $M$ upper successors. The relation $g_a\rho=\rho$ makes the rows constant on this freely translating fibre. Its stationary block is consequently all ones. This proves the required fold term, and completes the matrix comparison.
\end{proof}

\endgroup

\begin{theorem}[One-root and two-root module decompositions]\label{thm:N3layers}
Let $M\ge2$ and let $\mathcal D$ be a fusion category with Grothendieck ring
$R_M(A_2)$. Write $z^a=U_a$ for the charge of label $a$. Let $s,t$ be the simple
reflections and $X_s,X_t$ their marked root objects. Write $\mathcal H_s=\langle
z^a\ (a\in\Z\alpha_s),X_s\rangle$ and similarly for $\mathcal H_t$. These are the
near-group subcategories of type $\Z_M+M$. Put
$B_s=\bigoplus_{a\in\Z\alpha_s}z^a$, let $\mathcal O_s$ be the $\mathcal
H_s$-module category of $B_s$-modules and put $\mathcal
H_s'=\operatorname{Fun}_{\mathcal H_s}(\mathcal O_s,\mathcal O_s)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item As a right $\mathcal H_s$-module category, $\mathcal D\simeq\mathcal H_s^{\oplus(M+1)}\oplus\mathcal O_s$; likewise on the left and for $t$.
\item As an $(\mathcal H_s,\mathcal H_t)$-bimodule, $\mathcal D\simeq(\mathcal
H_s\boxtimes\mathcal H_t)\oplus\mathcal D_1$, where $\mathcal D_1$ has rank $M+1$
with simples $b_{ts}=b_{0,ts}$ and $b_{x,w_0}$ for $w_0=sts$ and $x\in T/H_{w_0}$.
As a left module $\mathcal D_1$ is equivalent to $\mathcal O_s$. It is an
invertible bimodule, with the right action giving a tensor equivalence $\mathcal
H_t^{\rm op}\simeq\mathcal H_s'$.
\item As an $(\mathcal H_s,\mathcal H_s)$-bimodule, $\mathcal D\simeq\bigoplus_{c\in\Z\alpha_t}z^c\mathcal H_s\oplus\mathcal D_2$, where $z^c\mathcal H_s$ is $\mathcal H_s$ twisted by $\mathrm{Ad}_{z^c}$ and $\mathcal D_2\simeq\mathcal H_s\boxtimes_{\mathrm{Vec}_{\Z/M}}\mathcal H_s$, $X\boxtimes Y\mapsto XX_tY$, of rank $2M+2$.
\end{enumerate}
\end{theorem}

\begin{proof}
The charge group fixes the simple $b_{st}$. Isomorphisms
$z^a b_{st}\to b_{st}$ therefore give a two-cochain whose
coboundary trivializes the pointed associator, by the module
pentagon. Choose this trivialization. On either root line the
remaining multiplier is a coboundary since
$H^2(\Z/M,\C^\times)=0$.
For (1), let $b$ be the lower simple in a component
of the right $\mathcal H_s$-action. If its stabilizer
in $\Z\alpha_s$ is trivial and $bX_s$ does not contain
$b$, its internal end is $\one$ and the component is
regular. There are $M$ such components over $\{1,s\}$
and one over $\{t,ts\}$. In the remaining component
$\{b_{st},b_{x,w_0}\}$ the base $b_{st}$ is fixed by
$\Z\alpha_s$ and does not occur in $b_{st}X_s$. Hence
its internal end is a pointed algebra with underlying
object $B_s$. The trivialization just chosen identifies
it with $B_s$ as an algebra.

For (2) the functor $X\boxtimes Y\mapsto XY$ is fully
faithful by rigidity, since $\mathcal H_s$ and
$\mathcal H_t$ have only $\one$ in common. Its image
has rank $(M+1)^2$. By the left version of (1),
$\mathcal D_1\simeq\mathcal O_s$ with base $b_{ts}$.
The right action defines a functor
$F\colon\mathcal H_t^{\rm op}\to\mathcal H'_s$.
For $0\ne a\in\Z\alpha_t$ we have
$b_{x,w_0}z^a=b_{x+w_0(a),w_0}$ and
$w_0(\alpha_t)=-\alpha_s\notin\Z(\alpha_s+\alpha_t)$,
so $F(z^a)\not\cong\mathrm{id}$. A module transformation
$\mathrm{id}\Rightarrow F(X_t)$ is determined at
$b_{ts}$, where it vanishes since $b_{ts}X_t$ does
not contain $b_{ts}$. Applying $\Hom(\mathrm{id},-)$ to
\[
 F(X_t)^2=\bigoplus_a F(z^a)\oplus M F(X_t)
\]
gives $\dim\End F(X_t)=1$ by self-duality. The invertibles
have distinct images, and none is isomorphic to $F(X_t)$
by the same vanishing after translation. Thus $F$ is fully
faithful. Equality of Frobenius--Perron dimensions gives
the equivalence.

For (3), $t(\alpha_s)\equiv\alpha_s\bmod\Z\alpha_t$ gives
$z^aX_t=b_{a,t}=X_tz^a$ for $a\in\Z\alpha_s$. Hence
$\{b_{a,t}\}$ is the regular $\mathrm{Vec}_{\Z/M}$-bimodule
and the product gives a bimodule functor $\Phi$ from the
relative product. For simple $Z,W\in\mathcal H_s$,
$\dim\Hom(ZX_t,X_tW)$ is $\delta_{Z,W}$ if $Z$ is
invertible and zero otherwise. These are the Hom dimensions
in the relative product. Thus $\Phi$ is fully faithful and
both sides have rank $M+1+1+M$.
\end{proof}

The argument uses just the fusion table, so the same
decompositions hold for each adjacent pair in higher rank.
The residual choices are the indicated conjugation functors
and the identification with the Morita dual in (2). We next
determine their effect on the marked tensor structure.

\subsubsection{Rigidity of the marked cyclic category}\label{h3:part:seedAut}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\Hc}{}\renewcommand{\Hc}{\mathcal H}
\providecommand{\Oc}{}\renewcommand{\Oc}{\mathcal O}
\providecommand{\one}{}\renewcommand{\one}{\mathbf1}
\providecommand{\Hom}{}\renewcommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{}\renewcommand{\End}{\operatorname{End}}
\providecommand{\Aut}{}\renewcommand{\Aut}{\operatorname{Aut}}
\providecommand{\Fun}{}\renewcommand{\Fun}{\operatorname{Fun}}

A bimodule identification can change one of the two
actions by a tensor autoequivalence. The charge marking is
essential here. It fixes two actions on the multiplicity
space of $\rho$ in $\rho^2$ which together generate the full
matrix algebra. This leaves only a scalar to determine.

Let $\Hc$ be a complex spherical fusion category with simple objects
$g\in G=\Z/M$ and $\rho$, and fusion rules
\[
g\rho=\rho g=\rho,\qquad
\rho^2=\bigoplus_{g\in G}g\oplus M\rho.
\]
Assume the pointed associator is trivial and the mixed interchange
bicharacter $\chi:G\times G\to\C^\times$ is perfect.
More precisely, we require the corner operators $X_g,Z_h$
on $V=\Hom(\rho^2,\rho)$ to satisfy the finite Heisenberg
relations given below. The cyclic Radchenko--Wheeler
categories have these properties on either spherical branch.

\begin{theorem}\label{h3:seedAut:cs:aut}
Every tensor autoequivalence of $\Hc$ which fixes the isomorphism
class of every $g\in G$ is monoidally naturally isomorphic to the
identity.  In particular, the charge-marked tensor automorphism group
of a cyclic Radchenko--Wheeler seed is trivial.
\end{theorem}

The qualification ``charge-marked'' is essential.  The theorem does
not exclude automorphisms permuting $G$, for example an automorphism
of a quadratic form preserving its quantum-dilogarithm data.

\paragraph{The action on the multiplicity space}

Every simple lies in the adjoint subcategory: $\rho$ and every $g$
occur in $\rho\rho^*$.  Consequently the universal grading group is
trivial, the pivotal structure is unique, and every tensor
autoequivalence preserves it.  The latter assertion uses the
canonical comparison of a strong tensor functor with double duals:
pulling back the target pivotal structure produces a pivotal
structure on the source, which must be the given one.

Fix coherent pointed multiplication maps and coherent isomorphisms
$L_g:g\rho\to\rho$.  The latter can be chosen because the obstruction
is a scalar two-cocycle on the cyclic group and
$H^2(G,\C^\times)=0$.  Fix a self-duality of $\rho$, expressed by a
cup $s:\one\to\rho^2$ and its compatible cap.  It may be chosen
symmetric in the seeds used here, where $\nu_2(\rho)=1$; symmetry is
not used in the argument.  Let $u_g:\rho\to\rho g$ be the pivotal
mate of $L_g$, with convention
\[
(1_\rho\otimes L_g)(u_g\otimes1_\rho)s=s.
\]
All formulas here suppress associators by coherence.

Let $F$ be the autoequivalence in Theorem~\ref{h3:seedAut:cs:aut}.  Since $\rho$
is the unique noninvertible simple, it too is fixed.  Choose
identifications of its simple images with the same simple objects.
The effect of $F$ on pointed multiplication is a scalar two-cocycle;
rescaling the identifications of $F(g)$ removes it.  After this
normalization the scalars by which $F$ changes $L_g$ form a character
of $G$, because the $L_g$ are coherent.  Rescale the identification
of $F(g)$ by this character.  Pointed multiplication remains fixed
and now all $L_g$ are fixed.  A rescaling of the identification of
$F(\rho)$ changes the cup by its square without changing any $L_g$;
a square root therefore makes $F(s)=s$.  Since $F$ is pivotal it
also fixes the cap and all mates $u_g$.

Here and below, saying that a vertex is fixed means that its image
under $F$, transported by the simple-object identifications and the
tensorator of $F$, is that vertex.  It does not suppose that $F$ was
strict or that its tensorator was already trivial.

Define operators on $V$ by
\begin{align*}
D_g&=(1_\rho\otimes L_g)(u_g\otimes1_\rho),&
X_g(f)&=fD_g,\\
Z_g(f)&=L_{-g}(1_{-g}\otimes f)
               (L_{-g}^{-1}\otimes1_\rho).
\end{align*}
Each family is a representation of $G$, and the mixed interchange
gives, in one of the two equivalent sign conventions,
\begin{equation}\label{h3:seedAut:cs:heisenberg}
Z_gX_h=\chi(g,h)^{-1}X_hZ_g.
\end{equation}
These are the intrinsic corner operators of
\cite[\S10.1, (19)--(25)]{EReven}. They also follow from the
stabilizing-map formulas in the fixed cyclic Leavitt model.
Only perfection of the pairing in \eqref{h3:seedAut:cs:heisenberg} is relevant.

For completeness, \eqref{h3:seedAut:cs:heisenberg} acts irreducibly on $V$.
The commuting finite-order operators $Z_g$ are simultaneously
diagonalizable.  If a nonzero joint weight occurs, translating it
by all $X_h$ yields all $M$ distinct weights, because $\chi$ is
perfect.  Since $\dim V=M$, each weight has dimension one.  Any
operator commuting with all $Z_g$ is diagonal on these lines, and
commuting also with every $X_h$ makes all diagonal entries equal.

The induced linear map $F_V:V\to V$ commutes with $X_g$ and $Z_h$,
since their defining vertices have all been fixed.  Hence
$F_V=\epsilon\,1_V$ for some $\epsilon\in\C^\times$.  Join two
trivalent vertices using the fixed self-duality to obtain the
bilinear theta pairing $B:V\times V\to\C$.  This pairing is
nondegenerate: bending identifies one copy with
$\Hom(\rho,\rho^2)$, and the categorical trace pairing between this
space and $V$ is nondegenerate.  Because $F$ preserves the pivotal
structure, cup and cap, it preserves $B$.  Thus
\[
B(f,h)=B(F_Vf,F_Vh)=\epsilon^2B(f,h),
\qquad\epsilon^2=1.
\]
The remaining change of simple-object identification by
$\eta_\rho=-1$, $\eta_g=1$ fixes pointed multiplication, every
$L_g$, and the cup and cap.  It changes the transported map on
$\Hom(\rho^2,\rho)$ by $-1$.  This removes $\epsilon=-1$.

We have normalized $F$ to fix all fusion vertices: pointed
multiplication, the vertices $L_g,u_g$ and their inverses, the
$\rho^2\leftrightarrow g$ vertices obtained by bending these and
the cup, and every vector in $\Hom(\rho^2,\rho)$ with its trace-dual
splitting.  Every morphism between tensor words is a linear
combination of fusion trees made from these vertices.  Consequently
all such morphisms are fixed.  Transport along a parenthesized
fusion tree now gives an isomorphism $F(X)\to X$ for every tensor
word, independent of the chosen tree because all changes of tree
are morphisms already fixed.  It is monoidal on words, and extends
uniquely to direct sums and retracts.  This is the required monoidal
natural isomorphism $F\simeq\mathrm{Id}$.
\qed

\paragraph{One-root modules and two-permutation bimodules}

Let $\Oc=\Hc_B$, where $B=\bigoplus_{g\in G}g$ is the cyclic
group algebra in $\Hc$.  Its simples consist of a base $u$ and a
free $G$-orbit $z_j$. By the central induction of
Section~\ref{h3:part:modules}, the dual of $\Oc$ is the same
cyclic category, with tensor product reversed if we use right
endofunctors in place of bimodules.
The dual invertibles fix $u$ and translate the $z_j$ faithfully.

\begin{corollary}\label{h3:seedAut:cs:module}
For either the regular module or $\Oc$, every module
autoequivalence fixing every simple label is module naturally
isomorphic to the identity.
\end{corollary}
\begin{proof}
Module autoequivalences are the invertible objects of the dual
fusion category.  For the regular module they translate the
regular charge labels freely.  For $\Oc$ they translate its free
orbit faithfully.  In either case only the dual tensor unit fixes
all labels.
\end{proof}

\begin{corollary}\label{h3:seedAut:cs:two}
Fix the left and right cyclic charge labels and their directions.
The two-permutation cells in the fixed type-$A$ boundary
construction have a unique bimodule equivalence class compatible
with their regular or odd one-sided module structures and a
specified tensor seed.  Any equivalence between two such
bimodules can, after aligning the prescribed labels, be normalized
on the separate one-sided actions by object-scalar natural
transformations.
\end{corollary}
\begin{proof}
A bimodule structure of this type identifies the opposite-side
seed with the dual of the fixed indecomposable one-sided module.
Two such identifications differ by a tensor autoequivalence of the
seed.  The fixed charge directions make it charge preserving, so
Theorem~\ref{h3:seedAut:cs:aut} removes it.  For an equivalence whose underlying
linear functor fixes labels, Corollary~\ref{h3:seedAut:cs:module} makes each
one-sided constraint module naturally isomorphic to the identity.
Natural automorphisms of the identity of a split semisimple linear
category are scalar on its simple objects.  Taking the ratio of
the two normalizations gives precisely an object-scalar cochain.
\end{proof}

\endgroup

\subsubsection{Classification of the marked bimodules}\label{h3:part:pair}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\Hc}{}\renewcommand{\Hc}{\mathcal H}
\providecommand{\Oc}{}\renewcommand{\Oc}{\mathcal O}
\providecommand{\Dc}{}\renewcommand{\Dc}{\mathcal D}
\providecommand{\Hom}{}\renewcommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{}\renewcommand{\End}{\operatorname{End}}
\providecommand{\one}{}\renewcommand{\one}{\mathbf1}

The double coset of two simple reflections contains
either two or four permutation labels. In the latter case
the internal end of an object over the shortest permutation
is supported on charges. Its commutator determines the
bimodule. In the former case we use the rigidity of the
marked cyclic category to identify the two actions.

Let $\Gamma=\Z/M$, $T=\{a\in\Gamma^n:\sum_i a_i=0\}$,
$H_w=(1-w)\Gamma^n$, and let $e$ be an integral triangular form
with $e+e^{\mathsf t}=(\ ,\ )$ on the type-$A$ root lattice.
Put $\zeta=\exp(2\pi i/M)$. Thus the cyclic form is
$\chi(a,b)=\zeta^{ab}$. The central braiding on a root
line is $\chi^{-1}$ and on the full charge group it is
\begin{equation}\label{h3:pair:up:beta}
\beta(a,b)=\zeta^{-e(a,b)}.
\end{equation}
In a convention writing $\beta(a,b)=\zeta_0^{e(a,b)}$,
the primitive root is therefore $\zeta_0=\zeta^{-1}$.

Assume that $\Dc$ is a fusion category with these central charges and fixed tensor
embeddings of the marked cyclic categories along the simple roots. Assume the
orbit and multiplication rules of Theorem~\ref{h3:charge:allrank}. Thus the charge
stabilizer above $w$ is $H_w$ and the simples there form a $T/H_w$-torsor.
Multiplication by a root acts on the paired orbits by the join and split rules of
Section~\ref{h3:part:modules}. We use the projective stabilizer computation in the
proof of
Theorem~\ref{h3:div:main}. In the present convention
it states that stabilizing maps $g_aS_w\to S_w$, $a\in H_w$, have
commutator
\begin{equation}\label{h3:pair:up:cw}
\zeta^{-c_w(a,b)},\qquad
c_w(a,b)=e(a,b)-(\lambda,b),\qquad
a=(1-w^{-1})\lambda.
\end{equation}
The proof uses the equality of the graded charge algebra
with the graded endomorphism algebra of a reduced word.
For rank at least three the required exhaustion is the equality
proved in Theorem~\ref{h3:charge:allrank}.  In rank two it
follows from the $A_2$ ring of Theorem~\ref{prop:charge-sixpoint}.
the reduced words of lengths $0,1,2,3$ have, respectively, one
unit, one root, one length-two simple, and a multiplicity-free sum
of $M$ longest-reflection simples.  Their stabilizers have orders
$1,M,M^2,M$, respectively, and in the last case $T$ permutes the
$M$ summands transitively.  Thus
\[
\sum_{a\in T}\dim\Hom(g_aW_{\mathbf i},W_{\mathbf i})
=M^{\ell(\mathbf i)}
\]
in all four cases.  The injective graded charge algebra has that
same dimension by Lemma~\ref{h3:charge:charged}, so it is the
whole graded endomorphism algebra.  The stabilizer computation
\eqref{h3:pair:up:cw} therefore applies in rank two as well, without
deducing exhaustion from orbit counts alone.  At $M=1$ all charge
algebras in this paragraph are the trivial one-dimensional algebra.

\begin{theorem}\label{h3:pair:up:main}
For any left root $s$ and right root $r$, every elementary
$(\Hc_s,\Hc_r)$-bimodule occurring in the regular action of $\Dc$
is equivalent, with its charge labels, to the corresponding
elementary bimodule of Section~\ref{h3:part:modules}.
For two-permutation cells this uses the charge-marked tensor-rigidity
theorem for the cyclic seed.  For four-permutation cells it follows
from the exact internal-end algebra computation below.
\end{theorem}

\paragraph{The four-permutation internal end}

Choose the shortest representative $w$ of a four-permutation
double cell, so $sw\ne wr$ and its four permutation labels have
relative lengths $0,1,1,2$.  Put $\alpha=\alpha_s$,
$\beta_0=\alpha_r$ and
\[
V=\Gamma^2,\qquad f(x,y)=x\alpha+y\beta_0,\qquad
K=f^{-1}(H_w).
\]
The corresponding bimodule is a left module over
$\mathcal K=\Hc_s\boxtimes\Hc_r^{\mathrm{op}}$, where the second
factor has reversed tensor product.

Choose a simple $S$ above $w$ in one charge component.  None of
the three non-pointed sector types $(\rho_s,1)$, $(1,\rho_r)$,
$(\rho_s,\rho_r)$ has a map from its action on $S$ back to $S$:
their permutation labels are $sw$, $wr$, $swr$, respectively, all
different from $w$.  Consequently the internal end algebra of $S$
in $\mathcal K$ is supported entirely on pointed objects.  Such
an object $(x,y)$ fixes $S$ exactly when $f(x,y)\in H_w$.
All corresponding Hom spaces are lines, and every nonzero
stabilizing map is an isomorphism.  Hence the internal end is a
twisted group algebra
\begin{equation}\label{h3:pair:up:end}
A_S=\C_\psi[K]\quad\text{in}\quad\mathrm{Vec}_{\Gamma^2}.
\end{equation}
The module category is reconstructed as $\mathcal K_{A_S}$.
The base object generates the full charge cell because each of
its one-sided root incidences is connected and charge translations
reach all four sectors.  Thus this reconstruction covers the
entire elementary cell, not only a submodule.

We compute the commutator of $\psi$ with all scalar conventions
visible.  For $v=(x,y)$ and $u=(x',y')$ write
\[
a=x\alpha,\quad b=y\beta_0,\quad
c=x'\alpha,\quad d=y'\beta_0,\quad
h=a+b,\quad k=c+d.
\]
The pointed action is $F_v(X)=g_aXg_b$.  The central half-braiding
identifies it with $g_hX$ by
\[
T_v(X)=1_{g_a}\otimes\sigma_{b,X}^{-1}:
g_aXg_b\longrightarrow g_ag_bX.
\]
Compare the two identifications of $F_vF_u(X)$ with $g_{h+k}X$.
Applying $T_v$ at $F_u(X)$ moves $g_b$ past $g_d$, $X$ and $g_c$.
The scalar contributions at the two pointed factors are
$\beta(b,d)^{-1}\beta(b,c)^{-1}$.  The two half-braidings at $X$
combine to the same half-braiding as in $T_{v+u}$, by the tensor
coherence of the central lift.  Therefore
\begin{equation}\label{h3:pair:up:transport}
(1_{g_h}\otimes T_u)T_v(F_uX)
=\beta(b,c+d)^{-1}T_{v+u}(X),
\end{equation}
where the coherent pointed multiplication maps are implicit.

Take stabilizing maps $f_h:g_hS\to S$ and define the maps for
$A_S$ by $f_hT_v(S)$.  Naturality of $T_v$ and
\eqref{h3:pair:up:transport} show that their multiplier is the multiplier
of the $f_h$ times $\beta(b,c+d)^{-1}$.  Its commutator is thus
\begin{equation}\label{h3:pair:up:comm1}
\zeta^{-C(v,u)},\qquad
C(v,u)=c_w(h,k)-e(b,c+d)+e(d,a+b).
\end{equation}
Since $b,d$ lie on the same cyclic root line,
$e(b,d)=e(d,b)$.  Choose $z\in\Gamma^n$ with
$h=(1-w)z$ and take $\lambda=-wz$ in \eqref{h3:pair:up:cw}.
Using $e+e^{\mathsf t}=(\ ,\ )$ gives
\begin{align*}
C(v,u)
&=e(a,c)+e(b,d)+(a,d)+(wz,c+d)\\
&=\bigl(x+(\alpha,wz)\bigr)x'
  +\bigl(y+x(\alpha,\beta_0)+(\beta_0,wz)\bigr)y'\\
&=\xi x'-\eta y',\qquad
\xi=x+(\alpha,wz),\quad\eta=y-(\beta_0,z).
\end{align*}
The last equality uses $wz=z-x\alpha-y\beta_0$ and
$(\beta_0,\beta_0)=2$.

The resulting Lagrangian subgroup is
\begin{equation}\label{h3:pair:up:lag}
L_w=\left\{\bigl((x,y),(-\xi,\eta)\bigr):
(1-w)z=x\alpha+y\beta_0\right\}\subset V\oplus V^*.
\end{equation}
Indeed its induced commutator on $K$ is
$\zeta^{-\xi x'+\eta y'}$, agreeing with \eqref{h3:pair:up:comm1}.
The value is independent of the chosen $z$, because changing $z$
by a $w$-fixed vector gives a character in $K^\perp$.

Over $\C$, alternating bicharacters classify scalar two-cocycles
on a finite abelian group up to coboundary.  The algebra
$A_S$ is therefore isomorphic to the independently prescribed
$A_w$.  This proves the four-permutation part of
Theorem~\ref{h3:pair:up:main}, including the complete multiplicity spaces
and their associators.

\paragraph{Labels and the two-permutation case}

We check that an equivalence of unlabelled pair modules can always
be made label preserving.  This is an extra issue: a based-module
permutation need not lift in an arbitrary module category.

\begin{lemma}\label{h3:pair:up:labels}
Every based-module automorphism of a four-permutation cell which
commutes with its two marked charge actions and preserves the
four permutation sectors is induced by a bimodule autoequivalence.
\end{lemma}
\begin{proof}
The pointed invertible objects of the dual category of
$\mathcal K_{A_w}$ include all invertible $A_w$-bimodules supported
on the pointed subcategory $\mathrm{Vec}_V$.  There are exactly
$|V|=M^2$ of these: their supports are the cosets of $K$ in $V$,
and, on each coset, the right action relative to the left is
parametrized by a character of $K$.  The translation-invariance
of the multiplier on the abelian group makes all these bimodules
invertible.  This can also be checked by tensoring with the
inverse coset and inverse relative character.

The possible subgroups $K$ are $0$, a coordinate line, a diagonal
line $\{(x,\pm x)\}$, or all of $V$.  Indeed, the condition defining
$K$ is the kernel of the two-column incidence matrix recording
which cycles of $w$ contain the two ends of each root.  Each
column is zero or a difference of two distinct standard basis
vectors.  Two nonzero such columns are either equal up to sign
or form a primitive rank-two incidence matrix.  This description
holds over every $\Z/M$, including composite $M$.

For $K\ne V$ its alternating multiplier is trivial.  For $K=V$
its alternating form has coefficient $0$, $1$ or $-1$.  To see
the last assertion, solve $(1-w)z=\alpha$ by a vector which is
constant off the cycle containing the ends of $\alpha$ and is
the indicator, with possible overall sign, of the oriented arc
between those ends.  Then the coefficient in
\eqref{h3:pair:up:comm1} is $(\beta_0,z)\in\{0,1,-1\}$.  It follows
that the multiplier on $V$ is either trivial or nondegenerate.

Projecting $L_w$ after the two possible coordinate
Fourier exchanges gives the following four orbit sizes, up
to interchange of the coordinates.
\[
\begin{array}{c|c|c}
K&\text{alternating form}&
 (|V/K_{00}|,|V/K_{10}|,|V/K_{01}|,|V/K_{11}|)\\\hline
0&0&(M^2,M,M,1)\\
\Gamma(1,0)&0&(M,M^2,1,M)\\
\Gamma(1,\pm1)&0&(M,1,1,M)\\
V&0&(1,M,M,M^2)\\
V&\text{nondegenerate}&(1,M,M,1)
\end{array}
\]
A charge-equivariant permutation of any one transitive sector
is a translation of that sector.  In the rows containing an
$M^2$-element sector, the incidence maps force all other
translations from its translation.  In the two remaining rows,
the two $M$-element sectors may be translated independently;
their other two neighbours are fixed singletons.  Thus in every
case the based-module automorphism group has order $M^2$.

It remains to show that the $M^2$ invertible bimodules act
faithfully on these labels.  An element fixing the $00$ sector
has support $K$ and is the regular algebra bimodule with its
right action twisted by some $\eta\in\widehat K$.
On the $10$ sector, the underlying objects have the form
$\rho_s\boxtimes g$; their pointed stabilizer is
$K\cap\Gamma(1,0)$.  Twisting by $\eta$ translates their
stabilizer-character labels by its restriction.  Thus fixing
this sector requires $\eta$ to be trivial on that intersection.
The $01$ sector similarly requires triviality on
$K\cap\Gamma(0,1)$.  In the $11$ sector the underlying object
$\rho_s\boxtimes\rho_r$ is fixed by all of $K$.  Its module
structures are the irreducible projective representations for
the multiplier on $K$, and twisting by $\eta$ fixes every such
representation only if $\eta$ is trivial on its radical.
In each of the five cases in the table, the two coordinate
intersections together with this radical generate $K$.
Consequently $\eta=1$.  The action is faithful, hence has
the full order $M^2$ of the based-module automorphism group.
\end{proof}

An equivalence obtained from the internal-end algebra calculation
can first be aligned with the $00$ charge origin.  Its permutation
of the other labels commutes with the marked actions and their
incidences.  Lemma~\ref{h3:pair:up:labels} lifts the difference from the
desired label identification to a bimodule autoequivalence.
Composing removes that difference.  This proves the fully labelled
version of the four-permutation comparison.

When $sw=wr$, the underlying one-sided module is regular in the
joining case and the group-algebra module $\Oc$ in the splitting
case.  Its opposite-side dual is the corresponding cyclic seed
(with the necessary tensor reversal convention).  The specified
charge directions fix the map on the cyclic group.  Any two
identifications of the opposite-side seed with this dual differ
by a charge-preserving tensor autoequivalence, which is trivial
by Theorem~\ref{h3:seedAut:cs:aut}.  This proves the remaining case.

\paragraph{The remaining choices for fixed root actions}

Fix the separate left and right one-root actions on the split category of charged
permutations. For each pair $(s,r)$ choose one of the elementary bimodule
structures of Section~\ref{h3:part:modules} on each component, identifying its two
one-sided restrictions with the actions just fixed. Its interchange will serve as
reference.
Theorem~\ref{h3:pair:up:main} compares the pair action with this
reference.  Its underlying labelled linear equivalence can be
identified with the identity.  The restrictions of this equivalence
to each one-root component are label-fixing module autoequivalences.
The only such autoequivalence is the identity: on a regular module
the dual invertibles translate its regular charge labels; on an
odd module they translate its free charge orbit faithfully.

Therefore each of the two one-sided constraints can be trivialized
by a natural transformation scalar on every simple label.  Their
ratio is an object cochain $\theta_{sr}:\operatorname{Irr}(\Dc)
\to\C^\times$.  In any matrix entry of the mixed interchange,
with outside labels $m,z$ and intermediate labels $v,w$, the
ratio of the entry for the regular action of $\Dc$ to the corresponding nonzero
reference entry is
\begin{equation}\label{h3:pair:up:cochain}
\frac{\theta_{sr}(z)\theta_{sr}(m)}
     {\theta_{sr}(v)\theta_{sr}(w)}.
\end{equation}
All entries belonging to the same four labels have the same
factor, even when fusion multiplicities exceed one.  This is a
consequence of module-equivalence rigidity, not a scalar ansatz
for an arbitrary change of basis.

\begin{corollary}\label{h3:pair:up:exhaustion}
After fixing all one-root models, every physical simultaneous
regular action lies in the full complex object-cochain family
\eqref{h3:pair:up:cochain} over the independently prescribed elementary
pair actions.  No additional general-linear freedom on the
root multiplicity spaces remains.
\end{corollary}

Thus the freedom in each pair separately is a change
of coordinates by a cochain on the simple objects. In comparing
several pairs one can only change a given action once. This
is the source of the compatibility problem.

\endgroup

\subsection{The marked category on two adjacent roots}\label{h3:section:tworoot}\label{cont:three-slot-h3}

Denote the two roots by $A,B$ in this subsection, and
write $P=AB$, $Q=BA$. Here $A$ is a root object, and $P,Q$
are simple products. For the ordered roots $\alpha,\beta$ corresponding to $A,B$
set $U_{a,b}=U_{a\alpha+b\beta}$. Label the simples above the longest permutation
by $Z_j$ so that $U_{a,b}Z_j=Z_{j+a-b}$. We keep the oriented cyclic data
$\chi,q,E,\lambda$ fixed.

There are four pairs of actions, with left and right root
each equal to $A$ or $B$. The pairs $AA,AB,BA$ form a tree
on the four actions. We can therefore identify these three
pairs with the bimodules just constructed. For the fourth
pair $BB$ a cochain $\theta$ remains. In suitable coordinates
its only possibly nontrivial values will be
\[
 \theta(U_{a,b})=\lambda^2\chi(a,b)^{-1},\qquad
 \theta(Z_j)=q(j)^{-1}.
\]
The summands of $ABA$ determine the dependence on $a,b,j$
through their projections. To determine the constant
$\lambda^2$ one must compare $ABA$ with $BAB$ on an entire
multiplicity space. The lattice boundary supplies an action
for which all these comparisons exist.

\subsubsection{Matrices for the elementary bimodules}\label{h3:part:odd}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Ga}{}\renewcommand{\Ga}{\Gamma}
\providecommand{\Hc}{}\renewcommand{\Hc}{\mathcal H}
\providecommand{\Oc}{}\renewcommand{\Oc}{\mathcal O}
\providecommand{\one}{}\renewcommand{\one}{\mathbf1}

The regular bimodule uses the associator of
Section~\ref{h3:part:seedF} directly. On the odd module the
inclusions must first be split into eigenspaces for the
absorbed charges. We give the resulting matrices in a common
basis so that adjacent interchanges can be composed.
Let $\Ga=\mathbb Z/M$ and let $q$ be the homogeneous Gaussian of the
specified Radchenko--Wheeler cyclic seed. Thus
\[
q(-a)=q(a),\qquad q(a+b)=q(a)q(b)\chi(a,b),
\]
where $\chi$ is a perfect symmetric bicharacter. Write $d$ for the
categorical root dimension and $E,\lambda$ for its finite quantum
dilogarithm data. The Gaussian Fourier identity is
\begin{equation}\label{h3:odd:odd:gauss}
\sum_{a\in\Ga}q(a)^{-1}\chi(a,b)=\sqrt M\lambda^3q(b).
\end{equation}
All $q(a),E(a),\lambda,d$ are nonzero. We use the skeletal seed basis
of Section~\ref{h3:part:seedF}, obtained from the strict endomorphism
model of \cite[\S5.4 and Appendix~B]{h3-RW}.
Rows of a seed $F$ matrix are right trees, columns left trees. The common
rescaling of the $\rho\rho\to\rho$ vertices has removed $\sqrt d$.

The cyclic group algebra $B_{\rm cyc}=\bigoplus_{g\in\Ga}g$ has its ordinary group
multiplication. Its right-module category has simples
\[
u=\bigoplus_{g\in\Ga}g,\qquad v_j=\rho\quad(j\in\Ga),
\]
where $v_j$ denotes the module $z_j$ of Section~\ref{h3:part:modules}, and $\rho$
is its underlying object. The right action of $h$ on $v_j$ is $\chi(j,h)$. The
right seed
action is central induction with marked half-braiding
$\beta(h,g)=\chi(h,g)^{-1}$ and $\beta(h,\rho)=q(h)$.
Consequently
\[
gv_j=v_{j-g},\qquad v_jg=v_{j+g},\qquad
g u=u=u g.
\]
The central induction supplies a coherent bimodule structure; none of
the calculations below asserts simultaneous closure of different roots.

\paragraph{Explicit splitting bases}
The underlying charge component of $u$ is indexed by $a\in\Ga$,
and the $\rho$ multiplicity in $\rho^2$ is indexed by $a\in\Ga$.
Normalize each eigenvector to coefficient $1$ at index zero when supported there, and otherwise at its unique supporting index.
The following table gives all splittings involving a root action:
\begin{equation}\label{h3:odd:odd:split}
\begin{array}{c|c|c}
\text{action}&\text{summand}&\text{underlying coefficient at }a\\\hline
\rho u&v_j&\chi(-a,j)\\
u\rho&v_j&q(a)^{-1}\chi(-a,j)\\
\rho v_i&u&\chi(i,a)\\
\rho v_i&v_j&q(a)\chi(a,j-i)\\
v_i\rho&u&q(a)\chi(i,a)\\
v_i\rho&v_j&\delta_{a,i-j}
\end{array}
\end{equation}
In the two rows with summand $u$, $a$ is a pointed output of $\rho^2$;
in the two rows with $v_j$ and input $v_i$, it is a $\rho$ fusion index.

Here is a direct verification, including the signs. On the $\rho$
part of $\rho v_i$, right multiplication by $h$ sends the fusion basis
vector $e_a$ to
\[
\chi(i,h)\frac{q(a-h)}{q(a)}e_{a-h}.
\]
Its $\chi(j,h)$ eigenvector is $q(a)\chi(a,j-i)$.
On the $\rho$ part of $v_i\rho$, the same right action is diagonal,
with eigenvalue $\chi(i-a,h)$ on $e_a$, giving $a=i-j$.
On $u\rho$, it sends $e_a$ to
$q(a)/q(a+h)e_{a+h}$, giving the second row.
The two pointed rows follow by transporting the coefficient at zero
around the regular charge orbit. These computations use only the
one- and two-root entries of the skeletal $F$ table.

\paragraph{The four root interchanges}
Write $I_{m,z}$ for the matrix of
\[
\rho(m\rho)\longrightarrow(\rho m)\rho
\]
on the multiplicity of $z$, with the splittings \eqref{h3:odd:odd:split}.
Rows are left-first paths and columns right-first paths. For $m=u$,
paths are indexed by their intermediate $v_j$. If $m=v_i$ and $z=v_l$,
there is additionally a path through $u$, indexed by $*$. All indices
below belong to $\Ga$.

\begin{theorem}\label{h3:odd:odd:matrix}
The root interchanges are
\begin{align}
(I_{u,u})_{k,j}&=\frac{\lambda^3}{\sqrt M}q(k-j),\label{h3:odd:odd:uu}\\
(I_{u,v_l})_{k,j}&=q(k-l)\chi(k-l,l-j),\label{h3:odd:odd:uv}\\
(I_{v_i,u})_{k,j}&=\frac{\lambda^2}{M}
                         \frac{q(k-j)}{q(i-j)}.\label{h3:odd:odd:vu}
\end{align}
For the last block it is particularly simple to write its inverse
$J_{i,l}=I_{v_i,v_l}^{-1}$:
\begin{align}
(J_{i,l})_{*,*}&=\frac{\sqrt M\lambda^3}{d}q(i-l),\label{h3:odd:odd:j00}\\
(J_{i,l})_{*,k}&=\chi(l-k,k-i),\label{h3:odd:odd:j0k}\\
(J_{i,l})_{j,*}&=\frac{\lambda^2}{d}q(i-l),\label{h3:odd:odd:jj0}\\
(J_{i,l})_{j,k}&=\frac{q(t)E(t)}{\sqrt M}\chi(l-k,k-i),
                      \qquad t=j+k-i-l.\label{h3:odd:odd:jjk}
\end{align}
In particular the noncentral block explicitly contains the prescribed
finite quantum dilogarithm, and every entry in \eqref{h3:odd:odd:jjk} is nonzero.
\end{theorem}

\begin{proof}
For \eqref{h3:odd:odd:uu}, evaluate at the underlying pointed output zero.
The change of basis is
\[
\frac1M\sum_a q(a)^{-1}\chi(a,k-j),
\]
which is \eqref{h3:odd:odd:uu} by \eqref{h3:odd:odd:gauss}. For
\eqref{h3:odd:odd:uv}, the inverse associator at $(\rho,a,\rho)$ shifts the
fusion index by $a$. Comparing with \eqref{h3:odd:odd:split}, the coefficient
of the path through $v_k$ is
$q(k-l)\chi(k-l,l-j)$. The dependence on the underlying charge is the
common factor $\chi(-a,k)$ and cancels.

For \eqref{h3:odd:odd:vu}, the seed matrix on the underlying group output zero is
\[
F_{\rho\rho\rho}^{0}[p,h]
 =\frac{\lambda}{\sqrt M}q(p)\chi(p,h).
\]
Its inverse has entry $\chi(p,h)^{-1}/(\sqrt M\lambda q(p))$.
Inserting the splitting bases gives
\[
\frac1{M\sqrt M\lambda q(i-j)}
  \sum_h q(h)^{-1}\chi(-h,k-j),
\]
which equals \eqref{h3:odd:odd:vu}.

For the last block compute the forward associator, so that its matrix is
$J_{i,l}$. The right-tree splitting through $u$ has group coefficient
$q(h)\chi(h,i-l)$. The left-tree splitting through $u$ has group
coefficient $q(h)^{-1}\chi(h,i-l)$. The right-tree splitting through
$v_j$ has first fusion index $i-j$ and outer coefficient
$q(a)\chi(a,l-j)$. The left-tree splitting through $v_k$ has outer
fusion index $k-l$ and first coefficient $q(a)\chi(a,k-i)$.

The $(*,*)$ entry is therefore
$d^{-1}\sum_h q(h)^{-1}\chi(h,i-l)$, giving \eqref{h3:odd:odd:j00}.
The $(*,k)$ entry uses the seed Kronecker condition $a=l-k$ and gives
\eqref{h3:odd:odd:j0k}. The $(j,*)$ entry is
\[
\frac1{\sqrt M\lambda d}
\sum_h q(h)^{-1}\chi(h,i-l),
\]
giving \eqref{h3:odd:odd:jj0}. Finally, for the $(j,k)$ entry the seed
Kronecker condition again fixes $a=l-k$. The two Gaussian factors from
this splitting cancel the denominator Gaussian in the seed $F$ entry,
and the remaining coefficient is exactly \eqref{h3:odd:odd:jjk}. Explicitly,
with $r=k-l$ and $t=j+k-i-l$, its Gaussian factor can also be written
\[
\frac{q(t)E(t)}{\sqrt M}\frac{\chi(r,i-l)}{q(r)^2}
=\frac{q(t)E(t)}{\sqrt M}\chi(l-k,k-i),
\]
since $q(r)^2=\chi(r,r)$. This proves
all the matrices uniformly, without a finite-mass interpolation.
\end{proof}

\paragraph{Change to the last-coordinate gauge}
The splittings in \eqref{h3:odd:odd:split} use coordinates $a=0,\ldots,M-1$. We
can instead normalize each splitting vector by setting its last nonzero coordinate
to one.
For the generator $1\in\Ga$, the corresponding changes from
\eqref{h3:odd:odd:split} are
\[
\rho u\to v_j:\chi(-1,j),\qquad
u\rho\to v_j:q(1)\chi(-1,j),\qquad
\rho v_i\to v_j:q(1)^{-1}\chi(1,j-i),
\]
and all other root splittings have factor one. Multiplying each matrix
entry by its source-path factor divided by its target-path factor gives
the interchange in that gauge (with the ratio inverted for $J$).

\endgroup

\subsubsection{Normalizing three of the four interchanges}\label{h3:part:cochain}
\begingroup

Write the marked $R_M(A_2)$ labels as
\[
 U_{a,b}\ (a,b\in\Gamma),\qquad A_b=U_{0,b}A,\quad B_a=U_{a,0}B,\quad
 P=AB,\quad Q=BA,\quad Z_j\ (j\in\Gamma).
\]
The root stabilizers are the two coordinate lines. The longest-reflection
torsor has quotient coordinate $j=a-b$. The single-root components are
as follows. The charge components in the second column are indexed by
the unvaried coordinate.
\begin{center}\small
\begin{tabular}{llll}
\toprule
Action & Charge regular components & Other regular component & Odd component\\
\midrule
Left $A$ & $\{U_{a,b}\}_a\cup\{A_b\}$ & $\{B_a\}_a\cup\{P\}$ & $\{Q\}\cup\{Z_j\}_j$\\
Right $A$ & $\{U_{a,b}\}_a\cup\{A_b\}$ & $\{B_a\}_a\cup\{Q\}$ & $\{P\}\cup\{Z_j\}_j$\\
Left $B$ & $\{U_{a,b}\}_b\cup\{B_a\}$ & $\{A_b\}_b\cup\{Q\}$ & $\{P\}\cup\{Z_j\}_j$\\
Right $B$ & $\{U_{a,b}\}_b\cup\{B_a\}$ & $\{A_b\}_b\cup\{P\}$ & $\{Q\}\cup\{Z_j\}_j$\\
\bottomrule
\end{tabular}
\end{center}

A change of one-sided module identifications by a scalar constant on each
connected component of that root action will be called a \emph{component gauge}.
It multiplies the incident object cochains by the corresponding functions or their
inverses.

\begin{lemma}[The remaining cochain]\label{h3:cochain:coordinates}
After fixing the elementary marked pair bimodules, every permitted
two-root assembly is represented by a single object cochain $\theta$
on the $BB$ pair. These component gauges give a unique representative with
\[
 \theta_{A_b}=\theta_{B_a}=\theta_P=\theta_Q=\theta_{Z_0}=1.
\]
The remaining gauge-invariant coordinates are
\[
 F(a,b)=\frac{\theta_{U_{a,b}}\theta_P\theta_Q}
 {\theta_{A_b}\theta_{B_a}\theta_{Z_0}},\qquad
 z_j=\frac{\theta_{Z_j}}{\theta_{Z_0}}\quad(j\ne0).
\]
Thus the complete continuous cochain family is a torus of dimension
$M^2+M-1$. Discrete marked label transports are kept separately.
\end{lemma}
\begin{proof}
Corollary~\ref{h3:pair:up:exhaustion}, applied to the pair classification of
Theorem~\ref{h3:pair:up:main}, reduces all four interchanges to
object cochains, including their multiplicity spaces. The four
single-root vertices form $K_{2,2}$. Gauges along a spanning tree set
three pair cochains to one, leaving $\theta$ on $BB$.

Let $C_b$ be the indicator of the regular charge component of $A$ at
$b$, and $R_a$ the corresponding indicator for $B$ at $a$. The
residual component-gauge lattice is generated by those $2M$ columns
and
\[
 p=\sum_a B_a+P,\qquad r=P+\sum_jZ_j,\qquad v=P-Q.
\]
These generate all four component-indicator families because
$\sum_bC_b-\sum_aR_a=\sum_bA_b-\sum_aB_a$.
In a linear relation, the $U_{a,b}$ rows first make all $C$
coefficients equal and all $R$ coefficients their negatives. The
$A$ rows make that common value zero. The $B,Z,Q$ rows then kill
the other three coefficients. More strongly, the minor on
$\{A_b\}_b,\{B_a\}_a,Q,Z_0,P$ has determinant $\pm1$.
The $A$ rows solve the $C$ coefficients, $Q$ solves $v$, $Z_0$
solves $r$, $P$ solves $p$, and the $B$ rows solve the $R$
coefficients, with no division. The lattice is therefore primitive.
This gives the stated normalization and invariants without extracting
roots. Subtracting $2M+3$ from $(M+1)(M+2)$ gives the dimension.
\end{proof}

\endgroup

\subsubsection{Naturality on the two words of length three}\label{h3:part:natural}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Ga}{}\renewcommand{\Ga}{\Gamma}
\providecommand{\Hc}{}\renewcommand{\Hc}{\mathcal H}
\providecommand{\Oc}{}\renewcommand{\Oc}{\mathcal O}
\providecommand{\Id}{}\renewcommand{\Id}{\operatorname{Id}}
\providecommand{\diag}{}\renewcommand{\diag}{\operatorname{diag}}

A projection onto a summand of $ABA$ at the unit must
extend to a transformation commuting with each right action.
Transporting the projection along two paths to the same
simple object constrains the fourth interchange. A map from
$ABA$ to $BAB$ gives a second set of equations.
Fix the marked cyclic RW seed, $\Ga=\mathbb Z/M$, its perfect form $\chi$,
and its homogeneous Gaussian $q$. We evaluate the module endofunctors on the split
semisimple category $\mathcal M$ for this pair of roots. Its simple
objects are $U_{a,b},A_b,B_a,P,Q,Z_j$, with $P=AB$, $Q=BA$ and
$j,a,b\in\Ga$. The charges $U_{1,0}$ and $U_{0,1}$ translate $Z_j$ by $+1$ and $-1$,
respectively. We use Theorem~\ref{h3:pair:up:main} and
Corollary~\ref{h3:pair:up:exhaustion}, including their complete label
transports and object-cochain conclusion.

After fixing the one-root actions and a spanning tree of the four ordered
pairs, take the $AA,AB,BA$ interchanges to be the fixed reference ones.
Only $BB$ has a residual object cochain. The primitive component-gauge
normalization gives
\begin{equation}\label{h3:natural:rt:theta}
\theta(U_{a,b})=F(a,b),\quad\theta(Z_j)=z_j,\quad z_0=1,
\qquad\theta(A_b)=\theta(B_a)=\theta(P)=\theta(Q)=1.
\end{equation}
All coordinates are nonzero complex numbers, without a unitary assumption.
A $BB$ cell with input $m$, output $n$, source intermediate $v$ and target
intermediate $w$ is multiplied by
\begin{equation}\label{h3:natural:rt:cell}
\frac{\theta(n)\theta(m)}{\theta(v)\theta(w)}.
\end{equation}

Regard $ABA$ and $BAB$ as composites of left actions on $\mathcal M$. A
simultaneous transformation is a natural transformation of these word functors
which respects each of the right root actions. We call a solution \emph{full} if,
for endomorphisms of $ABA$ and for maps $ABA\to BAB$, evaluation at the unit is
onto $\operatorname{End}(ABA)$ and $\operatorname{Hom}(ABA,BAB)$, respectively.
For the regular action every morphism in either space extends
by tensoring with the identity on the right. This gives
fullness for the lattice boundary.

\paragraph{Propagation from the unit}
Use the first-coordinate eigenvector bases of
Section~\ref{h3:part:odd}. On the odd bimodule we have
\[
I_{u,u}[k,j]=\lambda^3q(k-j)/\sqrt M.
\]
Let $T=ABA$. For a right root or charge $r$ write $\gamma_T(r,m):T(rm)\to r(Tm)$
for the interchange at $m$. Columns index the source paths and rows the target
paths. Set
\[
\mathsf F_{j,a}=\chi(-j,a)/\sqrt M,\qquad
\Pi_d=\mathsf F^{-1}E_{dd}\mathsf F,
\quad \Pi_d[a,a']=\chi(d,a-a')/M.
\]

\begin{lemma}[The balanced elementary module]\label{h3:natural:rt:balanced}
Use the anti-diagonal algebra $\bigoplus_h(h,-h)$ in
$\Hc\boxtimes\Hc^{\mathrm{op}}$. The simple right modules over this algebra may be written
\[
B_t=\bigoplus_a(a,t-a),\quad
P=\bigoplus_b(\rho,b),\quad Q=\bigoplus_a(a,\rho),\quad
Z_j=(\rho,\rho)_{\chi(j,-)}.
\]
In this description $B_t,P,Q,Z_j$ are local labels. In the $AA$ component local
$Z_j$ is global $Z_{-j}$, and in $BB$ local $P,Q,Z_j$ are global $Q,P,Z_j$. In the
odd components $AB$ and $BA$ local $u,v_j$ correspond respectively to $Q,Z_{-j}$
and $P,Z_j$.
The left one-root restrictions are the specified regular and odd models
with no additional gauge. The right regular restriction is also the
specified regular model. On the right odd restriction, identify $Z_j$
with the odd resolution $v_{-j}$ and normalize the module-functor
constraint at $(\rho,P)$ to the identity. For the comparison functor $D$ from this
right restriction to the odd model, write $\nu_x(m):D(xm)\to xD(m)$ for the
module-functor constraint, writing the acting object first. Then
\[
\nu_g(P)=q(g)^{-1},\qquad \nu_g(Z_j)=1.
\]
In fact $\nu_\rho(Z_j)$ is the identity on every output block in these splitting bases.
\end{lemma}
\begin{proof}
Evaluate the regular left restriction at the component with second
coordinate zero, and the regular right restriction at the component
with first coordinate zero. Their splitting coefficients are one there,
so the seed associators are exactly recovered. The left odd restriction
is the algebra-module construction in the first factor, with the
splittings of the preceding odd-module calculation.

For the right odd restriction the source splitting of $\rho P$ into
$Z_j$ is $\chi(b,j)$ on the second charge coordinate $b$. The target
right odd splitting is $q(b)^{-1}\chi(b,j)$. Directly, the source
module associator $(\rho,g,P)$ on $Z_j$ is $\chi(g,j)$, while the
target is $q(g)\chi(g,j)$. The module-functor square therefore forces
$\nu_g(P)=q(g)^{-1}$. The $(g,\rho,P)$ square gives
$\nu_g(Z_j)=1$. These two squares involve no value of $E$.
For completeness the $(\rho,\rho,P)$ square determines the remaining
root constraints without using $E$. On output $P$, its source associator
has entry $\chi(-j,g)$ from the intermediate $Z_j$ to the pointed seed
channel $g$. Its target associator has entry
$q(g)^{-1}\chi(-j,g)$. Since the already known pointed constraint is
$\nu_g(P)=q(g)^{-1}$, this forces $\nu_\rho(Z_j)|_P=1$.
On output $Z_l$, both source and target associators have entry
$\delta_{h,l-j}$ from intermediate $Z_j$ to root fusion channel $h$.
Hence $\nu_\rho(Z_j)|_{Z_l}=1$ as well. These are the complete
remaining simple output blocks. Thus all root constraints of this
right odd comparison are identities, and only $\nu_g(P)=q(g)^{-1}$
is nontrivial. In particular no potentially vanishing larger-matrix
entry is being inverted.
\end{proof}

Write $\rho_A,\rho_B$ for the right root actions and $g_A^h,g_B^h$ for the actions
of the charges $U_{h,0},U_{0,h}$. These are the right actions denoted below by
$R_A,R_B$ and $R_A^h,R_B^h$. On a basis indexed by $j\in\Gamma$ put $\mathsf
X_he_j=e_{j+h}$ and $\mathsf Z_he_j=\chi(j,h)e_j$. We call these matrices the
shift and clock, respectively.

\begin{lemma}[Changes of basis at $P$ and $Q$]\label{h3:natural:rt:dictionary}
Up to nonzero row scalars, the following matrices hold uniformly:
\begin{enumerate}
\item The $P$ paths of $T(A_b)$ are
$A_b\to U_{a,b}\to B_a\to P$. On them
$\gamma_T(\rho_A,U_{0,b})$ is the Fourier matrix $\mathsf F$, independently of $b$.
On the same paths
\[
\gamma_T(g_B^h,A_b)=
\diag_a\frac{F(a,b)}{F(a,b+h)}.
\]
\item The $Q$ paths of $T(B_a)$ are
$B_a\to P\to Z_j\to Q$. On them
\[
\gamma_T(\rho_B,U_{a,0})[k,j]
 =\frac{\lambda^3}{\sqrt M}q(k-j)z_j,
\]
independently of $a$. Moreover
\[
\gamma_T(g_A^h,B_a)=q(h)^{-1}\mathsf Z_{-h}\mathsf X_{-h},
\]
up to an overall nonzero scalar, which is irrelevant to projector conjugation.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first Fourier matrix, only the final $AA$ cell at $Q$ contributes
a nontrivial multiplicity matrix. Before right-module transport, its
source paths are indexed by $t=g+b$, while its target path $Z_j$ has
underlying coefficient $\chi(-j,g+b)$. Thus its matrix is
$M^{-1}\chi(j,t)$. In global long labels $Z_{-j}$ this is the stated
negative Fourier matrix. Right-module transport multiplies row $j$ by
$\nu_\rho(Z_j)|_P\ne0$ and does nothing else. Neither $b$ nor $E$
enters the relative Fourier coefficients. The charge move through the
middle $BB$ cell has precisely the factor $F(a,b)/F(a,b+h)$ from
\eqref{h3:natural:rt:cell}. The other two product cells are identities in these bases.

For the second Fourier matrix, the middle $BB$ cell at $A_0$ has scalar
one before its object cochain: both splittings into $Z_j$ have the
same underlying character. Its object-cochain factor is $z_j$.
The final $AB$ odd cell on its base $Q$ is
$\lambda^3q(k-j)/\sqrt M$, by the uniform odd-module theorem. This
proves the displayed formula. For the charge move, the first balanced
cell contributes $q(h)^{-1}$ by Lemma~\ref{h3:natural:rt:balanced}. The middle odd
cell shifts $j$ by $-h$ and contributes $\chi(-h,j)$ at the target
index. The final balanced cell has scalar one. This gives the marked
shear. The calculation uses the anti-diagonal generator $(g,g^{-1})$,
not the diagonal generator, which would change the signs for $M>2$.
\end{proof}

\begin{proposition}[Necessary charge form]\label{h3:natural:rt:chargeform}
Every full solution has
\begin{equation}\label{h3:natural:rt:form}
F(a,b)=C u(a)v(b)\chi(a,b)^{-1},\quad u(0)=v(0)=1,
\qquad z_j=q(j)^{-1}\kappa(j),
\end{equation}
where $C\ne0$, $u,v$ are nonzero functions and $\kappa$ is a character.
\end{proposition}
\begin{proof}
Let $p_d$ be the natural projector evaluating to the $Z_d$ summand of
$T(1)$. Charge translation gives $p_d(U_{0,b})=E_{d-b,d-b}$.
Part~(1) of Lemma~\ref{h3:natural:rt:dictionary} on output $P$ therefore gives
$p_d(A_b)=\Pi_{d-b}$.
Propagating instead from $A_0$ by the right $B$ charge gives
\[
D_b\Pi_dD_b^{-1}=\Pi_{d-b},\qquad
D_b=\diag_a F(a,b)/F(a,0).
\]
Comparing the $(a,0)$ entry yields
$F(a,b)/F(a,0)=[F(0,b)/F(0,0)]\chi(a,b)^{-1}$.

For the other assertion write $h(j)=q(j)z_j$. The matrix for output $Q$ in
part~(2) of Lemma~\ref{h3:natural:rt:dictionary}
is a row diagonal times $\mathsf F D_h$. At $B_a$ the evaluation
projector has long label $d+a$. The marked charge shear requires
conjugation by this Fourier matrix to carry the shear into a monomial
matrix whose permutation is exactly translation by $-g$.
After removing the clock and shift $\mathsf Z_{-g}$ and $\mathsf X_{-g}$ this says
\[
\mathsf F D_{h(j)/h(j+g)}\mathsf F^{-1}
\quad\text{is diagonal}.
\]
It is also circulant, hence scalar. Thus $h(j)/h(j+g)$ is independent
of $j$. Since $h(0)=1$, $h$ is a character. No Gaussian sum or seed
coefficient in this argument is allowed to vanish: the Fourier and
module-functor matrices used are invertible, and their row factors were
shown nonzero in Lemma~\ref{h3:natural:rt:balanced}.
\end{proof}

\paragraph{Uniqueness for a fixed character}
We compare two extensions of the same map at the
unit. The comparison first on the $A_b$ and $B_a$ determines
the two one-variable factors. The remaining constant is
detected on a block whose input and output both lie over the longest permutation,
say $Z_i$ and $Z_j$. Only
invertibility of the changes of basis is needed.

\begin{theorem}\label{h3:natural:rt:uniqueness}
Two full solutions with the same $\kappa$ in \eqref{h3:natural:rt:form} have the
same residual object cochain \eqref{h3:natural:rt:theta}. In particular there is
no continuous or exceptional-seed ambiguity in $u,v,C$ once the
character $\kappa$ is fixed.
\end{theorem}
\begin{proof}
The ratio of the two cochains is one off the pointed objects and is
\[
\theta'(U_{a,b})/\theta(U_{a,b})=c\,r(a)s(b),\qquad r(0)=s(0)=1.
\]
Let $\beta:T\to S=BAB$ and $\beta':T\to S$ be the natural braids
whose evaluation is the identity on every $Z_j$ channel. Such maps are
unique. Indeed every simple is a retract of a word of right roots applied to the
unit. Naturality with the right actions determines a simultaneous transformation
first on these words and then on their retracts. Thus evaluation is faithful and
invertibility propagates from the unit throughout the connected right-root graph.

All right-$A$ interchanges are unchanged. Hence
$\beta'(U_{a,0})=\beta(U_{a,0})$ and $\beta'(A_0)=\beta(A_0)$.
Move the right $B$ charge from the unit to $U_{0,b}$. In $S$ the first
$BB$ cell contributes $s(b)^{-1}$, and all its other corners are
nonpointed; in $T$ no pointed $BB$ corner occurs. Consequently
\[
\beta'(U_{0,b})=s(b)\beta(U_{0,b}).
\]
On a long-reflection output of $T(A_b)$ or $S(A_b)$, charge propagation
from $A_0$ encounters no pointed $BB$ corner. It therefore gives
$\beta'(A_b)|_{Z_j}=\beta(A_b)|_{Z_j}$.
Propagation instead from $U_{0,b}$ by right $\rho_A$ gives the scalar
$s(b)$. The $Z_j$ block is an invertible $M\times M$ matrix, so $s(b)=1$.

From $U_{a,0}$ move right $\rho_B$ to $B_a$. On a long-reflection
output of $S(B_a)$, the first $BB$ cell uses the root summand of
$\rho_B^2$, so its ratio is $c r(a)$. Its pointed summands lead to the
cycle output $Q$, not to a long-reflection output. All other $BB$
corners are nonpointed. Thus
\[
\beta'(B_a)|_{Z_j}=(c r(a))^{-1}\beta(B_a)|_{Z_j}.
\]
Right-$A$ charge propagation from $B_0$ instead gives $c^{-1}$ on the
same block. Invertibility forces $r(a)=1$.

It remains to prove $c=1$. Put $\epsilon(U_{a,b})=1$ and set
$\epsilon=0$ on every other simple. The ratio of a $BB$ cell is now
\begin{equation}\label{h3:natural:rt:degree}
c^{\epsilon(n)+\epsilon(m)-\epsilon(v)-\epsilon(w)}.
\end{equation}
The following table records the resulting braid ratios:
\begin{equation}\label{h3:natural:rt:table}
\begin{array}{c|c|c}
\text{input}&\text{output}&\beta'/\beta\\\hline
B_0&Q&c^{-2}\\
B_0&Z_j&c^{-1}\\
P&A_b&c^2\\
P&P&c\\
P&Q,Z_j&1\\
Q&B_a,Q&c^{-2}\\
Q&P,Z_j&c^{-1}\\
Z_j&P&1
\end{array}
\end{equation}
Here a ratio means equality of the entire indicated matrix block.
We justify every row by permutation support.

At the unit, moving right $\rho_B$ through $S$ first crosses the
$BB$ regular component. Its pointed summand has degree two in
\eqref{h3:natural:rt:degree} and then leads to $Q$. Its root summand has degree
one and then leads to $Z_j$. Moving through $T$ has degree zero. This
proves the first two rows.

Next obtain $P$ from $A_0$ by right $\rho_B$. The $S$ interchange has
degree zero. In the $T$ interchange, the first $A$ action on $A_0$
produces either a pointed object or a copy of $A_0$. A pointed object
followed by the middle $BB$ crossing gives degree two if its output is
pointed, and degree one if its output is a $B$ root. The last $A$ action
then gives respectively $A_b$ and $P$. The branch through $A_0$ gives
only $Q$ and $Z_j$ and has degree zero. This proves the three $P$ rows.

Obtain $Q$ from $B_0$ by right $\rho_A$, whose interchanges are unchanged.
The right-$A$ products are
\[
Q\rho_A=\bigoplus_a B_a\oplus M Q,
\qquad Z_j\rho_A=P\oplus\bigoplus_lZ_l.
\]
They give the two $Q$ rows from the two $B_0$ rows. Finally
$P\rho_A=\bigoplus_j Z_j$. Among the outputs in the three $P$ rows,
only a long-reflection output can yield $P$ after right multiplication
by $\rho_A$, and its ratio is one. This proves the last row.

Consider now naturality at input $Q$, right root $\rho_B$, final output
$P$. Both compound interchange matrices have degree zero. For $T$,
the middle $BB$ input is a long-reflection object, so all four relevant
corners are nonpointed. For $S$, the input to the last $BB$ crossing
can be pointed, an $A$ root, or a long-reflection object. A pointed
input can yield only pointed or $B$-root outputs; an $A$-root input
can yield only long-reflection outputs. Therefore final output $P$
comes only from a long-reflection input, again with no pointed corner.
The first $BB$ crossing at $Q$ also has no pointed corner.

Along the path which first resolves $Q\rho_B=\bigoplus_j Z_j$, the last row of
\eqref{h3:natural:rt:table} gives ratio one. Along the path which first applies
$\beta(Q)$, among the
outputs of $\beta(Q)$ only $P$ contributes to final output $P$ after
right $\rho_B$, since
\[
P\rho_B=\bigoplus_b A_b\oplus M P,
\quad Q\rho_B=\bigoplus_jZ_j,
\quad Z_j\rho_B=Q\oplus\bigoplus_lZ_l.
\]
Thus that side has ratio $c^{-1}$. The common matrix is invertible on
a nonzero space of dimension $M^3$: the $P$ block of $\beta(Q)$ has
size $M^2$ and right $\rho_B$ supplies $M$ copies of $P$.
Consequently $c^{-1}=1$. This argument has no exceptional mass or
seed denominator. It proves the theorem.
\end{proof}

\endgroup

\subsubsection{Changing the origin of the longest orbit}\label{h3:part:origin}
\begingroup

\providecommand{\Id}{}\renewcommand{\Id}{\operatorname{Id}}

In \eqref{h3:natural:rt:form} the character $\kappa$
depends on the choice of $Z_0$. Translation by $k$ multiplies
it by $\chi(-k,\cdot)$, so perfection of $\chi$ allows us
to remove it. For this to be legitimate the same translation
must be made in all four actions. We compute its effect on
the fourth interchange after restoring the other three.
Use the first-coordinate elementary models and the fixed single-root
actions of Section~\ref{h3:part:natural}.
The three tree pairs $AA,AB,BA$ have their fixed elementary cells.
The $BB$ pair has object cochain $\theta$, normalized by
\[
 \theta(U_{a,b})=F(a,b),\quad \theta(Z_j)=z_j,\quad
 \theta(A_b)=\theta(B_a)=\theta(P)=\theta(Q)=1,
 \quad z_0=1.
\]
For $k\in\Gamma$, the relabelling convention here is that
\emph{new} $Z_j$ is identified with \emph{old} $Z_{j+k}$. All other
simple labels keep their names.  This is a single relabelling of the
whole linear category and all four actions, not four independent
choices of odd-module origin.

\begin{theorem}\label{h3:origin:or:main}
After this joint relabelling, the explicit single-root comparisons and
tree normalization below return all four actions and the three tree
pairs to their original models.  The remaining normalized cochain is
\[
 F'(a,b)=\frac{F(a,b)}{z_k}\chi(k,b-a),\qquad
 z'_j=\frac{z_{j+k}}{z_k}.
\]
In particular, if $z_j=q(j)^{-1}\kappa(j)$ with $\kappa$ a character,
then $\kappa'(j)=\kappa(j)\chi(-k,j)$.  Perfectness of $\chi$ therefore
allows every full solution to be transported to $\kappa'=1$.
The procedure preserves all existing simultaneous naturality relations.
\end{theorem}

\paragraph{Comparison of the separate actions}
Let $\mathcal O=\mathcal H_{\oplus_a g_a}$ have simples
$u=\oplus_a g_a$ and $v_j=\rho$ with right algebra character
$\chi(j,a)$.  Twisting the right algebra action by
$\phi_h(g_a)=\chi(h,a)g_a$ sends $v_j$ to $v_{j+h}$.
The identification of the twisted $u$ with $u$ is the diagonal map
$S_u|_{g_a}=\chi(-h,a)$. The identifications on $v_j$ are the identity.
Twisting commutes with both left tensoring and right central induction.

In the splitting bases of \eqref{h3:odd:odd:split}, normalized to have coefficient
one at index zero when supported there and otherwise at the unique supporting index, the module comparisons
$\nu_x(m):F_h(xm)\to xF_h(m)$, on either side, are
\begin{equation}\label{h3:origin:or:nu}
 \nu_\rho(u)=\Id,\quad \nu_\rho(v_j)=\Id,
 \qquad \nu_{g_a}(u)=\chi(h,a),\quad
 \nu_{g_a}(v_j)=1.
\end{equation}
These include every root multiplicity block.  To verify them directly,
the left splitting $\rho u\to v_j$ has coordinate
$\chi(-a,j)$ and the right splitting has coordinate
$q(a)^{-1}\chi(-a,j)$; multiplication by $S_u$ changes them to the
same vectors with $j$ replaced by $j+h$.  For maps to $u$, multiplication
by $S_u^{-1}$ changes $\chi(j,a)$ and $q(a)\chi(j,a)$ to their
$j+h$ counterparts.  The left $\rho v_i\to v_j$ vector depends only
on $j-i$, and the right vector is supported at $a=i-j$, so both are
unchanged.  For a pointed action on $u$, the quotient of diagonal
entries at charges $a$ and $a+g$ is $\chi(h,g)$.
This proves the entire table, including its pointed signs.

Apply this construction on the four odd components, and use the
identity on every regular component:
\[
\begin{array}{c|c|c|c|c}
\text{action}&u&\text{local }v_j&h&\nu_{g_a}(u)\\\hline
L_A&Q&Z_{-j}&-k&\chi(-k,a)\\
R_A&P&Z_j& k&\chi(k,a)\\
L_B&P&Z_j& k&\chi(k,a)\\
R_B&Q&Z_{-j}&-k&\chi(-k,a).
\end{array}
\]
All root comparisons in this table are identities.  Thus there is no
unrecorded nonconstant matrix acting in a root multiplicity space.

\paragraph{Comparison of the four bimodules}
For a pair $L,R$, write an interchange entry with initial object $m$,
final object $z$, right-first intermediate $v$, and left-first
intermediate $w$.  Let $I^{\mathrm{old}}$ be the old entry after
replacing every $Z_j$ index by $Z_{j+k}$.  Returning the single-root
actions by the preceding table gives exactly
\begin{equation}\label{h3:origin:or:transport}
 I^{\mathrm{new}}_{w,v}
 =\frac{\nu_L(v)\nu_R(m)}{\nu_R(w)\nu_L(m)}
       I^{\mathrm{old}}_{w,v}.
\end{equation}
For the fixed elementary cells, this has the following object
cochains relative to the original fixed pair:
\begin{equation}\label{h3:origin:or:pair}
\begin{array}{c|c}
\text{pair}&\text{cochain (all unlisted values are one)}\\\hline
AA&\alpha(B_a)=\chi(k,a)\\
AB&1\\
BA&1\\
BB&\beta(A_b)=\chi(-k,b).
\end{array}
\end{equation}
Here an object cochain $f$ multiplies the entry by
$f(m)f(z)/(f(v)f(w))$.

The odd $AB$ and $BA$ statements follow already from the common
algebra-twist bimodule functor used in \eqref{h3:origin:or:nu}. The product
components are fixed.  For a balanced pair, apply the same algebra
twist to the anti-diagonal algebra.  Alternatively substitute the
splitting vectors from the complete balanced table in
Section~\ref{h3:part:gaussian} into
\eqref{h3:origin:or:transport}.  In $AA$ every local long index is replaced by
$j-k$.  The only changed root--root entries are
\[
 (B_a,Z_l),(Z_i,B_a):\ \chi(k,a),\qquad
 (Q,P),(P,Q)\text{ through }B_a:\ \chi(-k,a),
\]
which are precisely the vertex ratios of $\alpha$.  The pointed
entries have the same vertex ratios: their additional character
factors are exactly the four $\nu_{g_a}(u)$ entries of the table.
In $BB$ every local long index changes by $+k$ and local $B_b$ is
global $A_b$, giving $\beta$.  This is an identity for all pointed
and root entries, including the mixed pointed/root cases, because
the algebra-twist comparison commutes with the module associativity
and the fixed central induction.  No independent choice of a
balanced splitting is being inserted.

For an arbitrary initial $BB$ cochain, its pulled-back values are
\[
 \theta^k(U_{a,b})=F(a,b),\qquad
 \theta^k(Z_j)=z_{j+k},
\]
with its other values still one.  The four pair cochains are therefore
$\alpha,1,1,\beta\theta^k$.

\paragraph{Tree normalization}
Rescaling the one-colour comparisons by $l_A,l_B,r_A,r_B$
changes the four pair cochains by
\[
 \theta_{ij}\longmapsto \theta_{ij}\,l_i^{-1}r_j.
\]
Take $l_A=\alpha$, $r_B=\alpha$, $l_B=r_A=1$.
Then $AA,AB,BA$ return to one and the remaining cochain is
$\gamma=\alpha\beta\theta^k$.  In particular
\[
 \gamma(B_a)=\chi(k,a),\quad
 \gamma(A_b)=\chi(-k,b),\quad
 \gamma(U_{a,b})=F(a,b),\quad
 \gamma(Z_j)=z_{j+k}.
\]

The allowed component gauges are functions constant on any single-root
indecomposable component.  First multiply by $\chi(k,b)$ on each
$L_A$ regular component $\{U_{a,b}:a\in\Gamma\}\cup\{A_b\}$,
and by $\chi(-k,a)$ on each $L_B$ regular component
$\{U_{a,b}:b\in\Gamma\}\cup\{B_a\}$.  This sets all $A_b,B_a$
values to one and multiplies $F(a,b)$ by $\chi(k,b-a)$.

Put $s=z_k^{-1}$.  Multiply by $s$ on the $L_A$ odd component
$\{Q,Z_j\}$, by $s^{-1}$ on the $L_B$ regular component
$\{A_b,Q\}$, and by $s$ on each of the first $M$ $L_A$ regular
components $\{U_{a,b},A_b\}$.  Their product is $s$ on every
$U_{a,b}$ and every $Z_j$, and one on $A_b,B_a,P,Q$.
This sets the $Z_0$ value to one.  It proves precisely
\[
 F'=z_k^{-1}F\chi(k,b-a),\qquad z'_j=z_k^{-1}z_{j+k}.
\]
These component gauges are the explicit stabilizers in the proved primitive spanning-tree reduction. They alter no fixed tree cell.

\paragraph{The two Fourier bases after normalization}
The final result has exactly the original four fixed single-root
models and three tree pairs, so the two dictionaries are again
\[
 \Gamma_T(\rho_A,U_{0,b})|_P[j,a]=M^{-1}\chi(-j,a),
 \qquad
 \Gamma_T(\rho_B,U_{a,0})|_Q[l,j]
   =\frac{\lambda^3}{\sqrt M}q(l-j)z'_j.
\]
Relative to the pulled-back old matrices, the first is multiplied in
column $a$ by $\chi(k,a)$. The second is multiplied by $z_k^{-1}$,
with both old long indices equal to the new ones plus $k$.
In the pointed $P$ dictionary the diagonal ratio becomes
\[
 \frac{F'(a,b)}{F'(a,b+h)}
 =\chi(-k,h)\frac{F(a,b)}{F(a,b+h)}.
\]
The pointed $Q$ dictionary is again the fixed operator
$q(h)^{-1}\mathsf Z_{-h}\mathsf X_{-h}$, since its pairs $AA,BA$ have both returned
to their fixed models.  Thus both Gaussian and Fourier path
dictionaries, including their pointed phases, are consistent with
the stated residual cochain.  In particular the nonconstant
$\chi(k,b-a)$ factor in $F'$ has not been omitted.

Finally
$q(j+k)^{-1}\kappa(j+k)/(q(k)^{-1}\kappa(k))
=q(j)^{-1}\kappa(j)\chi(-k,j)$, proving the character statement.
Every step was a simultaneous conjugation or a coherent action
comparison, so it preserves naturality and completes the proof of
Theorem~\ref{h3:origin:or:main}.

\endgroup

\subsubsection{Determination of the cochain}\label{h3:part:gaussian}
\begingroup

\providecommand{\Ga}{}\renewcommand{\Ga}{\Gamma}
\providecommand{\Id}{}\renewcommand{\Id}{\operatorname{Id}}

Choose the origin as in Theorem~\ref{h3:origin:or:main}
so that $\kappa=1$. For the path calculations we first use
the reference values
\[
 F(a,b)=\chi(a,b)^{-1},\qquad z_j=q(j)^{-1},\qquad
 \theta(A_b)=\theta(B_a)=\theta(P)=\theta(Q)=1.
\]
Each path can be evaluated at these values independently.
We do not assume that they give a full solution. Restoring
the factors $C u(a)v(b)$ of \eqref{h3:natural:rt:form} in
the two paths to $A_b$ and $B_a$ determines $u,v$. We then
keep $C$ in the final naturality square.

All indices are in $\Ga=\mathbb Z/M$.  We use
\[
 \begin{gathered}
 q(a+b)=q(a)q(b)\chi(a,b),\qquad
 q(-a)=q(a),\qquad q(a)^2=\chi(a,a),\\
 \sum_xq(x)^{-1}\chi(x,y)=\sqrt M\lambda^3q(y).
 \end{gathered}
\]
The finite Fourier relation is $\sum_x\chi(x,y)=M\delta_{y,0}$.
The seed and module splitting bases are the first-coordinate bases of
Section~\ref{h3:part:odd}.  All products of
action symbols are chronological: $T=ABA$ applies $A$, then $B$, then
$A$; $S=BAB$ is defined similarly.  The interchange $\Gamma_T(r,m)$, written
$\gamma_T(r,m)$ above,
has columns indexed by $T(rm)$ and rows by $r(Tm)$.

The global labels are $U_{a,b},A_b,B_a,P,Q,Z_j$.  In the $AA$ balanced
component the local $Z_j$ is global $Z_{-j}$.  In the $BB$ balanced
component local $P,Q,Z_j$ are global $Q,P,Z_j$.  In the $AB$ odd
component local $u,v_j$ are global $Q,Z_{-j}$, and in the $BA$ odd
component they are global $P,Z_j$.  These signs are part of every
formula below.

\paragraph{Interchanging two roots on the balanced module}
The anti-diagonal module category is
$(\mathcal H\boxtimes\mathcal H^{\mathrm{op}})_{\oplus_a(a,-a)}$.
Write its simple objects as $B_t,P,Q,Z_i$.  For its independent
interchange $I=L_\rho R_\rho\to R_\rho L_\rho$, rows are the paths
applying the left root first and columns the paths applying the right
root first.  Its nonempty blocks are
\[
\begin{array}{c|c|c|c|c}
m&z&\text{row}&\text{column}&I_{m,z}\\\hline
B_t&Z_l&*&*&\chi(-t,l)\\
Q&P&j\ (Z_j)&t\ (B_t)&\chi(j,t)/M\\
Q&Z_l&j\ (Z_j)&h\ (Q)&\delta_{j,l-h}\\
P&Q&t\ (B_t)&j\ (Z_j)&\chi(j,t)\\
P&Z_l&h\ (P)&j\ (Z_j)&q(h)\chi(h,l-j)\\
Z_i&B_t&*&*&\chi(-i,t)\\
Z_i&P&k\ (Z_k)&h\ (P)&\chi(i-k,h)/(M q(h))\\
Z_i&Q&h\ (Q)&j\ (Z_j)&\delta_{h,j-i}\\
Z_i&Z_l&k\ (Z_k)&j\ (Z_j)&\delta_{k,i+l-j}.
\end{array}
\]
Here a repeated object name with an index $h$ means its root
multiplicity index.  Empty blocks are omitted, not set to a scalar.

For completeness the splitting vectors giving this table are as
follows.  The module $B_t$ has underlying sum $\oplus_a(a,t-a)$;
$P=\oplus_b(\rho,b)$, $Q=\oplus_a(a,\rho)$, and $Z_j=(\rho,\rho)$
with anti-diagonal right character $\chi(j,-)$.
The maps $L_\rho B_t\to P$ and $R_\rho B_t\to Q$ have coefficient one.
The maps $L_\rho Q\to Z_j$ and $R_\rho P\to Z_j$ have coefficients
$\chi(-a,j)$ and $\chi(b,j)$, respectively.
The maps $L_\rho Z_j\to Q$ and $R_\rho Z_j\to P$ in their pointed
coordinates have coefficients $\chi(j,a)$ and $\chi(-j,b)$.
The map $L_\rho Z_j\to Z_l$ has coefficient
$q(k)\chi(k,l-j)$ at first-root fusion coordinate $k$. The right-root
map is the coordinate vector at $k=l-j$.
Index the repeated copies of $P$ and $Q$ by the fusion basis $T_h$ at the repeated
root vertex and denote them by $P_h$ and $Q_h$. Finally $L_\rho P\to P_h$ is
supported at first-root fusion coordinate
$h+b$ in the summand with second charge $b$, with coefficient
$q(h+b)/q(h)$.  The map $R_\rho Q\to Q_h$ is supported at second-root
fusion coordinate $h$ in the summand with first charge $a$, with
coefficient $\chi(a,h)$.
The remaining maps $L_\rho P\to B_t$, $R_\rho Q\to B_t$ have
coefficient one.  Composing the two orders and applying Fourier
inversion gives each displayed block.  The normalized right odd
comparison has $\nu_\rho(P)=\nu_\rho(Z_j)=\Id$, so these are also
the transported fixed-model root--root blocks.

\paragraph{The two paths to each root translate}
We first record the entries of the interchange with a right charge needed for the
two charge-path
comparisons.  In the odd module, for $I=L_\rho R_g\to R_gL_\rho$,
the three possible input/output types have coefficients
\[
\begin{array}{c|c|c|c}
m&z&\text{left-first intermediate}&I\\\hline
u&v_l&v_{l-g}&\chi(g,g-l)\\
v_i&u&u&\chi(i,g)\\
v_i&v_l&v_{l-g}&\chi(g,i+g-l).
\end{array}
\]
The right-first intermediate is forced by the pointed action.
For example $R_g u\to u$ has splitting coefficient $\chi(g,b)$ at
final underlying charge $b$.  In the first row the original charge is
$b-g$, so the quotient of the two splitting paths is
$\chi(g,b)\chi(-b,l)/\chi(-(b-g),l-g)=\chi(g,g-l)$.
In the third row the seed associator shifts the root multiplicity
coordinate from $a$ to $a+g$ and contributes $q(a+g)/q(a)$ in the
inverse direction.  The two Gaussian vectors then give exactly
$\chi(g,i+g-l)$.  The middle row is the quotient
$\chi(i+g,a)/(\chi(i,a-g)\chi(g,a))=\chi(i,g)$.

For the balanced module, with the same local labels as above, the
fixed-model $I=L_\rho R_g\to R_gL_\rho$ is
\[
\begin{array}{c|c|c|c|c}
m&z&\text{row}&\text{column}&I\\\hline
B_t&P&*&*&q(g)^{-1}\\
Q&Z_l&Z_{l+g}&Q&1\\
P&B_t&*&*&q(g)\\
P&P&h_0&h&\delta_{h_0,h+g}\,q(h+g)/q(h)\\
Z_i&Q&*&*&1\\
Z_i&Z_l&Z_{l+g}&Z_{i-g}&1.
\end{array}
\]
Here $R_gZ_i=Z_{i-g}$.  The first and third entries include the
right odd comparison $\nu_g(P)=q(g)^{-1}$.  For the fourth entry,
the two underlying first-root fusion coordinates agree precisely when
$h_0=h+g$, and the splitting-vector quotient is $q(h+g)/q(h)$.
The $Q$ splitting under $R_g$ has coefficient $\chi(-a,g)$ at first
charge $a$. This cancels the change from $\chi(-a,l)$ to
$\chi(-a,l+g)$.  This also gives the last two entries.  In the $BB$
pair these fixed entries must, as always, be multiplied by the stated
object-cochain vertex ratio.

Write $b_m:T(m)\to S(m)$ for the component of the braid $\beta$ constructed in the
proof of Theorem~\ref{h3:natural:rt:uniqueness} in the chosen bases. Its unit
value is $b_1=\Id_{\oplus_j Z_j}$. Compatibility with the right action $r$
determines its value on $rm$ by
\[
 b_{rm}=\mathcal P_{r,m}(b_m)=\Gamma_S(r,m)^{-1}r(b_m)\Gamma_T(r,m).
\]

Set $C=1$ temporarily.  For a pointed action $R_g$ at the unit,
both compound $R_B^g$ interchanges have row index $k=j+g$ and
coefficient $q(g)\chi(g,j)$.  Thus propagation from $b_1$ along $R_B^g$ is
\begin{equation}\label{h3:gaussian:gs:unitB}
 b_{U_{0,g}}|_{Z_j}=1.
\end{equation}
For $R_A^g$, both row indices are $k=j-g$. The $T$ coefficient is one
and the $S$ coefficient is $q(g)\chi(-g,j)$.  Hence
\begin{equation}\label{h3:gaussian:gs:unitA}
 b_{U_{g,0}}|_{Z_j}=\chi(g,j)/q(g).
\end{equation}
These formulas include the fixed-model right odd comparison; omitting
it would give an erroneous extra factor $q(g)$.

The root interchanges at $U_{0,b}$ and $U_{a,0}$ on a long output
$Z_l$ are the same matrices as those at the unit displayed in the
next section.  Using \eqref{h3:gaussian:gs:unitB}, the first path to $A_b$ gives
\begin{equation}\label{h3:gaussian:gs:Ab}
 b_{A_b}|_{Z_l}[j,h]=\frac{\chi(h,j-l)}{M q(h)}.
\end{equation}
Using \eqref{h3:gaussian:gs:unitA}, the first path to $B_a$ gives
\begin{equation}\label{h3:gaussian:gs:Ba}
 b_{B_a}|_{Z_l}[h,j]
 =\frac{\chi(a,l)\chi(h,j-a)}{q(a)q(j)}.
\end{equation}
The two root paths are
$1\to U_{0,b}\to A_b$ and $1\to U_{a,0}\to B_a$.
The indices in \eqref{h3:gaussian:gs:Ab} are the $T$ path
$A_b\to (A_b)_h\to Q\to Z_l$ and the $S$ path
$A_b\to Q\to Z_j\to Z_l$.
Those in \eqref{h3:gaussian:gs:Ba} are the $T$ path
$B_a\to P\to Z_j\to Z_l$ and the $S$ path
$B_a\to (B_a)_h\to P\to Z_l$.

We verify the second routes independently from the table of interchanges with a
right charge.
At $A_0$, for $R_B^b$ and final output $Z_l$, the $T$ interchange is
$q(b)\chi(b,l)\Id$ on the root multiplicity $h$, and the $S$
interchange has the same coefficient and sends column $j$ to row
$j+b$.  The right-applied value of $b_{A_0}$ is taken at output
$Z_{l+b}$.  Its entry is
$\chi(h,(j+b)-(l+b))/(M q(h))$, proving \eqref{h3:gaussian:gs:Ab} on the second
route $1\to A_0\to A_b$.

At $B_0$, for $R_A^a$ and final output $Z_l$, the $T$ interchange
sends column $j$ to row $j-a$ with coefficient
$q(a)\chi(-a,j)$. The $S$ interchange is
$q(a)\chi(-a,l)\Id$ on $h$.  The right-applied $b_{B_0}$ is taken
at $Z_{l-a}$ and has entry $\chi(h,j-a)/q(j-a)$.
Their quotient gives
\[
 \chi(a,l-j)\frac{\chi(h,j-a)}{q(j-a)}
 =\frac{\chi(a,l)\chi(h,j-a)}{q(a)q(j)},
\]
proving \eqref{h3:gaussian:gs:Ba} on $1\to B_0\to B_a$.

\begin{lemma}[The two one-variable factors]\label{h3:gaussian:gs:uv}
For a full solution with $\kappa=1$ one has
$u(a)=v(b)=1$ for all $a,b\in\Ga$.
\end{lemma}
\begin{proof}
At the reference values the two paths to $A_b$ give the
same matrix \eqref{h3:gaussian:gs:Ab} on each long output,
and those to $B_a$ give \eqref{h3:gaussian:gs:Ba}. Both
matrices are invertible since they are Fourier matrices
with nonzero diagonal factors.

Restore $C u(a)v(b)$ in each path separately using
\eqref{h3:natural:rt:cell}. On the route through $U_{0,b}$
the pointed corners of the first $BB$ interchange contribute
$F(0,0)/F(0,b)=v(b)^{-1}$. Propagation uses its inverse,
so the matrix at $A_b$ is multiplied by $v(b)$. On the route
through $A_0$ there is no pointed $BB$ corner on a long
output. Naturality gives $v(b)=1$.

On the route to $B_a$ through $U_{a,0}$, the first $BB$
interchange uses the root summand of $\rho_B^2$. The pointed
summands have output $Q$. Thus the factor on the long block
after propagation is $(C u(a))^{-1}$. On the route through
$B_0$ the corresponding factor is $C^{-1}$, since the final
charge translation has no pointed corner on this block.
Equality of the two matrices gives $u(a)=1$.
\end{proof}

\paragraph{The first two propagated braid values}
Apply the propagation formula for $b_{rm}$ to the unit component $b_1$.
At $A_0=\rho_A1$ the $P$ blocks of the compound interchanges are
\[
 \Gamma_T[k,t]=M^{-1}\chi(-k,t),\qquad
 \Gamma_S[k,j]=\lambda^3M^{-1/2}q(k-j).
\]
Their $Z_l$ blocks are
\[
 \Gamma_T[k,h]=\delta_{k,l+h},\qquad
 \Gamma_S[k,j]=q(k-l)\chi(k-l,l-j).
\]
Consequently Fourier inversion gives
\begin{align}
 b_{A_0}|_P[j,t]&=\frac{q(j-t)}{M q(j)}
       =\frac{q(t)\chi(-j,t)}M,\label{h3:gaussian:gs:baP}\\
 b_{A_0}|_{Z_l}[j,h]&=\frac{\chi(h,j-l)}{M q(h)}.\label{h3:gaussian:gs:baZ}
\end{align}

At $B_0=\rho_B1$ the $Q$ blocks are
\[
 \Gamma_T[k,j]=\frac{\lambda^3q(k-j)}{\sqrt M q(j)},\qquad
 \Gamma_S[k,b]=\frac{C^2q(k)\chi(k,b)}M,
\]
and the $Z_l$ blocks are
\[
 \Gamma_T[k,j]=\frac{q(k-l)\chi(l-k,j-l)}{q(j)},\qquad
 \Gamma_S[k,h]=\frac{Cq(k)}{q(l)}\delta_{k,l-h}.
\]
Therefore
\begin{align}
 b_{B_0}|_Q[b,j]&=\frac{\lambda^3\sqrt M}{C^2}\delta_{b,-j},\\
 b_{B_0}|_{Z_l}[h,j]&=\frac{\chi(h,j)}{Cq(j)}.\label{h3:gaussian:gs:bbZ}
\end{align}

Propagate $b_{A_0}$ along $A_0\rho_B=P$.
The $Z_l$ output paths for $T(P)$ are $(h,j)$, meaning
$P\xrightarrow A P_h\xrightarrow B Z_j\xrightarrow A Z_l$.
For $S(P)$ they are $(i,k)$, meaning
$P\xrightarrow B Z_i\xrightarrow A Z_k\xrightarrow B Z_l$.
The compound $T$ interchange is
\[
 \Gamma_T[(h,s),(h',j)]
 =\delta_{h,h'}\frac{q(s-l)\chi(l-s,j-l)}{q(j)},
\]
and its $S$ counterpart is
\[
 \Gamma_S[(r,t),(i,k)]
 =\delta_{k,r+l-t}\frac{q(t)}{q(l)q(i)}\chi(l-t,i).
\]
The intermediate right-applied braid has entry
$\chi(h,r-s)/(M q(h))$ from $(h,s)$ to $(r,s)$.
Multiplying and Fourier-inverting gives
\begin{equation}\label{h3:gaussian:gs:bp}
 b_P|_{Z_l}[(i,k),(h,j)]
 =\delta_{i,j}\frac{\chi(h,k-l)}{M q(h)}.
\end{equation}
This block is independent of $C$.

Likewise propagate $b_{B_0}$ along $B_0\rho_A=Q$.
The $P$ output paths for $T(Q)$ are $(i,h)$, meaning
$Q\xrightarrow A Z_i\xrightarrow B P\xrightarrow A P_h$.
Those for $S(Q)$ are $(h_0,k)$, meaning
$Q\xrightarrow B Q_{h_0}\xrightarrow A Z_k\xrightarrow B P$.
At $C=1$ the two compound interchanges are
\[
 \Gamma_T[(j,s),(i,h)]
  =\frac{\lambda^3}{M\sqrt M q(h)}q(j-i)\chi(h,s-j),
 \qquad
 \Gamma_S[(h_0,s),(h,i)]
  =\delta_{h_0,h}\frac{\lambda^3}{\sqrt M}q(s-i).
\]
The right-applied braid has entry $\chi(h_0,j)/q(j)$ from $(j,s)$
to $(h_0,s)$.  Hence
\begin{equation}\label{h3:gaussian:gs:bq}
 b_Q|_P[(h_0,k),(i,h)]
  =\delta_{h_0,h+i}\frac{\lambda^3}{\sqrt M}q(i)\chi(k,h).
\end{equation}
At general $C$ this whole block is multiplied by $C^{-1}$.

\paragraph{The two sides of the last naturality square}
We now calculate the $P$ output of propagation from
$P\rho_A=\oplus_dZ_d$ and $Q\rho_B=\oplus_dZ_d$.
The columns of both results are indexed by $(d,i,h)$, the path
$Z_d\xrightarrow A Z_i\xrightarrow B P\xrightarrow A P_h$.
The rows are indexed by $(d',i',k')$, the path
$Z_{d'}\xrightarrow B Z_{i'}\xrightarrow A Z_{k'}\xrightarrow B P$.
Thus comparison of these two matrices uses identical initial-retract
and subsequent path labels, not an unspecified conjugation.

For the first propagation the compound $T$ interchange has entries
\begin{equation}\label{h3:gaussian:gs:gtD}
 \Gamma_T[(h_0,j,s),(d,i,h)]
 =\frac{\lambda^3}{M\sqrt M}
  \frac{q(h_0)}{q(h)}\chi(h_0,d-i)q(j-i)\chi(h,s-j).
\end{equation}
Here the row is the $Z_s$ path $(h_0,j)$ in $T(P)$, followed by
$R_A$ taking $Z_s$ to $P$.  The $S$ interchange is
\begin{equation}\label{h3:gaussian:gs:gsD}
 \Gamma_S[(a,b,s),(d',i',k')]
 =\frac{\lambda^2}{M}\delta_{b,a+k'-i'}
    \chi(a-i',i'-d')q(s-k').
\end{equation}
The row is the $Z_s$ path $(a,b)$ in $S(P)$ followed by the same
right action.  Combining \eqref{h3:gaussian:gs:bp} with \eqref{h3:gaussian:gs:gtD} gives
\begin{equation}\label{h3:gaussian:gs:BD}
 (R_A(b_P)\Gamma_T)[(a,b,s),(d,i,h)]
 =\frac{\lambda^3}{M\sqrt M q(h)}
   \delta_{s,b+d-i}q(a-i)\chi(h,s-a).
\end{equation}
Fourier inversion against \eqref{h3:gaussian:gs:gsD} now gives the full matrix
\begin{equation}\label{h3:gaussian:gs:D}
 D[(d',i',k'),(d,i,h)]
 =\delta_{d',d}\frac{\lambda}{M\sqrt M}
   \frac{q(i'-i)}{q(h)q(d-i)}
   \chi(h,k'-i'+d-i).
\end{equation}
One can verify this without division by any matrix entry: multiply
\eqref{h3:gaussian:gs:D} by \eqref{h3:gaussian:gs:gsD} and sum first in $k'$, then in $i'$.
The Fourier delta and the displayed Gaussian identity give
\eqref{h3:gaussian:gs:BD}.  Since the compound interchange is invertible, this
determines $D$.  In particular $D$ is block diagonal in $d$.

For the second propagation the two interchanges have the particularly
simple entries
\begin{align}
 \Gamma_T[(j,a,b),(d,i,h)]
    &=\delta_{a,h}\delta_{b,i-j}\chi(b,d),\label{h3:gaussian:gs:gtA}\\
 \Gamma_S[(a,j,b),(d',i',k')]
    &=\delta_{b,k'-j}\frac{q(a)q(d')}{q(i')}
       \chi(a,i'-d')\chi(b,i').\label{h3:gaussian:gs:gsA}
\end{align}
The row in each case records a $P$ path in $T(Q)$ or $S(Q)$,
followed by the right $B$ root multiplicity $b$.
Using \eqref{h3:gaussian:gs:bq} gives
\begin{equation}\label{h3:gaussian:gs:BA}
 (R_B(b_Q)\Gamma_T)[(a,j,b),(d,i,h)]
 =\delta_{a,h+i-b}\frac{\lambda^3}{\sqrt M}
     q(i-b)\chi(j,h)\chi(b,d).
\end{equation}

\begin{theorem}[Uniform scalar equality]\label{audit:scalar}
With the above elementary gauge, the matrices
$D=\mathcal P_{\rho_A,P}(b_P)|_P$ and
$A=\mathcal P_{\rho_B,Q}(b_Q)|_P$, both computed at $C=1$, satisfy
\[
 A=\lambda^2D.
\]
They are invertible $M^3\times M^3$ matrices.  Consequently the
necessary final naturality square in any full solution in this gauge
forces $C=\lambda^2$.  This conclusion has no exceptional seed or mass
at which its coefficient can vanish.
\end{theorem}
\begin{proof}
Substitute $\lambda^2D$ from \eqref{h3:gaussian:gs:D} into
$\Gamma_S A$, using \eqref{h3:gaussian:gs:gsA}.  The Kronecker constraints set
$d'=d$ and $k'=j+b$.  The only remaining sum is, up to the displayed
nonzero factors,
\[
 \sum_{i'}\frac{q(i'-i)}{q(i')}
       \chi(i',a+b-h)
 =M q(i)\delta_{a+b-h-i,0}.
\]
On this support $a=h+i-b$.  Now
\[
 \frac{q(a)}{q(h)}=q(i-b)\chi(h,i-b),\qquad
 \frac{q(d)q(i)}{q(d-i)}=\chi(d,i).
\]
The remaining characters cancel to $\chi(j,h)\chi(b,d)$,
so the result is exactly \eqref{h3:gaussian:gs:BA}.  Invertibility of
$\Gamma_S$ gives $A=\lambda^2D$.

Each propagation is an invertible input braid multiplied by two
invertible interchanges, restricted to a fixed output simple.
Thus $D$ and $A$ are invertible before imposing naturality.
By \eqref{h3:natural:rt:cell} and the list of corners above the first block
is independent of $C$ and the second becomes $C^{-1}A$.
Naturality therefore forces $D=C^{-1}\lambda^2D$, hence
$C=\lambda^2\ne0$.
\end{proof}

In particular $D[0,0]=\lambda/(M\sqrt M)$ and
$A[0,0]=\lambda^3/(M\sqrt M)$. These entries give the
same scalar at masses two and three as the exact calculations in \path{gaussian.py} of \cite{FlohrChecks}.
\endgroup

\subsubsection{The braid and its simple summands}\label{h3:part:prism}
\begingroup

\providecommand{\Id}{}\renewcommand{\Id}{\operatorname{Id}}

For two adjacent roots the braid is an isomorphism
between the two words of length three. Its naturality square
with a further action is often drawn as a prism. We shall
need both the sum of these squares and the square obtained
by projecting onto any prescribed $Z_d$ at the unit.
Use the first-coordinate module splitting bases, with
\[
 \theta(U_{a,b})=\lambda^2\chi(a,b)^{-1},\qquad
 \theta(Z_j)=q(j)^{-1},\qquad
 \theta(A_b)=\theta(B_a)=\theta(P)=\theta(Q)=1.
\]
The $AA,AB,BA$ pairs are the fixed elementary models and $BB$ has
this vertex cochain.  Write $T=ABA$, $S=BAB$ chronologically.
The canonical braid $b:T\to S$ is normalized to the identity on
$T(1)=S(1)=\oplus_dZ_d$.
In the regular action this map extends by tensoring on
the right. The preceding calculation has determined its
interchanges. We can therefore compute its value at each
$Z_d$ by following the successive right actions leading to
$Z_d$ from the unit.

For a long input $Z_d$ and long output $Z_l$, define the all-long
source path $(i,j)$ and target path $(e,t)$ by
\[
 Z_d\xrightarrow A Z_i\xrightarrow B Z_j\xrightarrow A Z_l,
 \qquad
 Z_d\xrightarrow B Z_e\xrightarrow A Z_t\xrightarrow B Z_l.
\]
These paths have no hidden root multiplicity indices: all indicated
fusion spaces are one dimensional.  Other paths through $P$ or $Q$
belong to different blocks and will be tracked separately below.

\begin{theorem}[Exact all-long block]\label{h3:prism:pr:block}
In the specified bases the canonical braid has entry
\begin{equation}\label{h3:prism:pr:E}
 b_{Z_d}|_{Z_l}[(e,t),(i,j)]
 =\delta_{e-t,\,j-i+d-l}\,
   \frac{E(e-j)}{\sqrt M}\chi(e-j,e-d).
\end{equation}
In particular every indicated nonzero entry is nonzero for the RW
seed.  The formula is uniform in the mass and the specified seed.
\end{theorem}

\paragraph{Paths through the intermediate objects}
Compute $b_{Z_d}$ by propagation along
$1\xrightarrow{\rho_A}A_0\xrightarrow{\rho_B}P$ and then
$P\rho_A=\oplus_dZ_d$.
The already computed long output of $b_P$ is
\begin{equation}\label{h3:prism:pr:bP}
 b_P|_{Z_s}[(a,b),(h,k)]
 =\delta_{a,k}\frac{\chi(h,b-s)}{M q(h)}.
\end{equation}
Here the $T(P)$ path $(h,k)$ is
$P\xrightarrow A P_h\xrightarrow B Z_k\xrightarrow A Z_s$.
The $S(P)$ path $(a,b)$ is
$P\xrightarrow B Z_a\xrightarrow A Z_b\xrightarrow B Z_s$.

Move $R_A$ through $T$ on the all-long source path.
The first $AA$ interchange contributes
$q(h)\chi(h,d-i)$.
The $BA$ interchange on the odd module contributes
$q(k-j)\chi(k-j,j-i)$.
The last $AA$ interchange on the balanced module imposes $s=k+l-j$.
Consequently
\[
 \Gamma_T[(h,k,s),(d,i,j)]
 =\delta_{s,k+l-j}\,q(h)\chi(h,d-i)
       q(k-j)\chi(k-j,j-i).
\]
Multiplication by the right-applied \eqref{h3:prism:pr:bP} sums the character
in $h$.  It gives
\begin{equation}\label{h3:prism:pr:B}
 (R_A(b_P)\Gamma_T)[(a,b,s),(d,i,j)]
 =\delta_{s,a+l-j}\delta_{b,s-d+i}
       q(a-j)\chi(a-j,j-i).
\end{equation}
There is no component in the pre-$R_A$ output $P$ for this all-long
source, because the first balanced tile already distinguishes the
$P$ and $Q$ intermediates.  Thus the next inverse odd tile uses its
column indexed by $Z_s$, not its star column.

Now move $R_A$ back through $S$ in reverse order.
The last $BA$ tile has initial object $Z_b$ and final object $Z_l$.
Its inverse $J=I^{-1}$ has, in its all-long block,
\[
 J_{b,l}[t,s]
 =\frac{q(t+s-b-l)E(t+s-b-l)}{\sqrt M}
      \chi(l-s,s-b).
\]
Under the two deltas in \eqref{h3:prism:pr:B}, put
\[
 r=t+d-i-l.
\]
Then $t+s-b-l=r$, $s-b=d-i$, and $l-s=j-a$.
The product of the character in $J$ with \eqref{h3:prism:pr:B} is exactly
\begin{equation}\label{h3:prism:pr:afterJ}
 \frac{q(r)E(r)}{\sqrt M}
       q(a-j)\chi(a-j,j-d).
\end{equation}
This is the first occurrence of $E$ in the calculation. It comes from
the specified $J$ entry, not an inferred change of basis.

The inverse middle $AA$ balanced tile is a permutation on this
all-long block.  It sets the next right-first long index to
\[
 e=a+t-b=t-l+j+d-i=j+r.
\]
The inverse first $BA$ odd tile is the inverse Gaussian/Fourier
matrix
\[
 I_{u,v_e}[a,d']=q(a-e)\chi(a-e,e-d'),\qquad
 I_{u,v_e}^{-1}[d',a]
 =\frac{\chi(a-e,d'-e)}{M q(a-e)}.
\]
Combining it with \eqref{h3:prism:pr:afterJ} gives
\[
 \frac{q(r)E(r)}{M\sqrt M}
 \sum_a\frac{q(a-j)}{q(a-e)}
      \chi(a-j,j-d)\chi(a-e,d'-e).
\]
Since $e=j+r$, write $x=a-e$.  The summand is
$q(r)\chi(r,j-d)\chi(x,d'-d)$.
The sum is therefore
$M\delta_{d',d}q(r)\chi(r,j-d)$.
The full answer is
\[
 \delta_{d',d}\delta_{e-t,j-i+d-l}
 \frac{q(r)^2E(r)}{\sqrt M}\chi(r,j-d).
\]
Finally $q(r)^2=\chi(r,r)$ and $r+j=e$, giving
\eqref{h3:prism:pr:E}.

The star row of the inverse odd tile does not add a term to this
block.  It passes through $R_AZ_b\to P$ and then the inverse balanced
tile has right-first intermediate $P$ with a root multiplicity index.
The resulting target path is
$Z_{d'}\to P\to P_h\to Z_l$, which is disjoint from the all-long
target paths in the theorem.  This accounts for the complete matrix
block, not only one selected contribution.

\paragraph{Individual channels and their charge marking}
Let $p_c\in\operatorname{End}(T)$ be the unique simultaneous
endomorphism whose unit evaluation is the coordinate projector onto
$Z_c\subset T(1)$.  Put $b_c=b p_c$.  Thus $b=\sum_cb_c$.
The total braid and an individual channel are different maps.
At the $P$ output of $T(A_0)$, use the charge paths
\[
 A_0\xrightarrow A U_{a,0}\xrightarrow B B_a\xrightarrow A P.
\]
The fixed $AA$ Gaussian comparison has entries
$M^{-1}\chi(-c,a)$, so propagation gives
\begin{equation}\label{h3:prism:pr:pc}
 p_c|_{A_0,P}[a,a']=M^{-1}\chi(c,a-a').
\end{equation}
These are exactly the primitive Fourier idempotents of the marked
cyclic charge coordinate $a$.  The bicharacter here is the fixed
central seed marking, with first-seed Fourier sign $(-p,-a)$ and
the inverse sign in the reversed second factor.  It is not a free
Fourier matrix chosen after the fact.  In particular
$\sum_c\chi(g,c)p_c$ acts on these charge paths by
$[a,a']\mapsto\delta_{a',a+g}$.  The possible simultaneous shift of
the long origin has already been fixed by the explicit origin
transport and first-coordinate normalization. Its entire effect on
the four pair models is recorded in that calculation.

At $A_0$ on output $Z_l$, the $T$ path has root multiplicity $h$, and
$p_c$ is the coordinate projector $h=c-l$.  Propagating to $P$ yields
\[
 p_c|_{P,Z_s}[(h,j'),(h,j)]
 =\frac{q(j')}{M q(j)}\chi(c-h-s,j'-j).
\]
Combining it with \eqref{h3:prism:pr:bP}, the individual channel there is
\begin{equation}\label{h3:prism:pr:bcP}
 (b_c)_P|_{Z_s}[(a,b),(h,k)]
 =\frac{q(a)}{M^2q(h)q(k)}
       \chi(h,b-s)\chi(c-h-s,a-k).
\end{equation}
Summing $c$ gives \eqref{h3:prism:pr:bP} by finite character orthogonality.

\begin{theorem}[The individual prism channel]\label{h3:prism:pr:individual}
For the same all-long source and target paths as in
Theorem~\ref{h3:prism:pr:block},
\begin{equation}\label{h3:prism:pr:bc}
 (b_c)_{Z_d}|_{Z_l}[(e,t),(i,j)]
 =\delta_{e-t,\,j-i+d-l}\,
   \frac{q(e)}{M\lambda q(j)}
     E(l-c-d)\chi(j-e,l-c).
\end{equation}
This has the prescribed nonzero $E$ coefficient in every channel,
with the exact evaluation and charge phases shown.
\end{theorem}
\begin{proof}
Repeat the propagation of the preceding section, replacing
\eqref{h3:prism:pr:bP} by \eqref{h3:prism:pr:bcP}.  Write $k=s-l+j$.
The intermediate right-applied braid becomes
\[
 \delta_{b,a+l-j-d+i}\,
 \frac{q(a)}{M q(j)}
       \chi(i,j-k)\chi(c-s,a-k).
\]
For the inverse last odd tile its argument is
$r'=e-j+k-a$, and its extra character is
$\chi(j-k,k-a+d-i)$.
The inverse middle balanced tile still forces
$e-t=j-i+d-l$.  The inverse first Gaussian tile contributes
$\chi(a-e,d'-e)/(M q(a-e))$.

Put $u=k-a$.  Using $q(a)/q(a-e)=\chi(a,e)/q(e)$, the full
character exponent, written additively relative to $\chi$, is
\[
 a(d'-d)+u(l-c-d)+jd-ed'+e^2.
\]
The sum over $a$ therefore gives $M\delta_{d',d}$.
With $x=e-j+u$, the remaining sum is
\[
 \sum_x q(x)E(x)\chi(x,l-c-d)
 =\frac{\sqrt M}{\lambda}E(l-c-d).
\]
This is the inverse Fourier form of the fixed RW identity
$\widehat E(x)=\lambda q(x)E(x)$.
The remaining phase is
$\chi(e,e)\chi(j-e,l-c)$, and
$\chi(e,e)/q(e)=q(e)$ gives \eqref{h3:prism:pr:bc}.
As before, the star branch goes to the disjoint target path through
$P$ and cannot contribute to the all-long block.
\end{proof}

\paragraph{The two routes around the prism}
There are now two completely labelled computations of the same
matrix coefficient.  The direct total-braid propagation gives
\eqref{h3:prism:pr:E}.  The charge-resolved propagation gives
$\sum_c$ of \eqref{h3:prism:pr:bc}.  Put $r=e-j$ and assume the common
Kronecker condition.  The latter sum is
\[
 \frac{q(e)}{M\lambda q(j)}\chi(-r,d)
       \sum_y\chi(-r,y)E(y)
 =\frac{q(e)}{\sqrt M\lambda q(j)}\chi(-r,d)\widehat E(r).
\]
Since $q(e)=q(j)q(r)\chi(j,r)$ and $q(r)^2=\chi(r,r)$, equality
with the direct coefficient is exactly
\[
 \widehat E(r)=\lambda q(r)E(r).
\]
After removing their common charge phase $\chi(r,e-d)$, the direct
route is $E(r)/\sqrt M$ and the resolved route is
$(\lambda q(r))^{-1}\widehat E(r)/\sqrt M$.
Thus the evaluation scalar $\lambda$ and the central quadratic phase
$q(r)$ are accounted for explicitly.  Reversing the charge orientation
replaces $r$ by $-r$.  The equality is not a numerically recognized
coefficient and is not inferred from a based ring.

Equivalently, take $d=i=j=l=0$.  The permitted target paths are
\[
 v_r:\quad Z_0\xrightarrow B Z_r\xrightarrow A Z_r\xrightarrow B Z_0,
 \qquad r\in\Gamma.
\]
The source is the all-zero long path.  Formula~\eqref{h3:prism:pr:E} gives
the vector with coordinates
$\chi(r,r)E(r)/\sqrt M$ in the path basis $v_r$.
With the explicit charge-normalized path basis
\[
 v_r^{\mathrm{ch}}=\chi(r,r)v_r
\]
its coordinates are exactly $E(r)/\sqrt M$.
The normalized Fourier comparison with kernel
$M^{-1/2}\chi(-d,r)$ gives coordinates
\[
 \frac{\widehat E(d)}{\sqrt M},\qquad
 \widehat E(d)=M^{-1/2}\sum_r\chi(-d,r)E(r).
\]
Thus the RW relation is precisely
\[
 \widehat E(d)=\lambda q(d)E(d).
\]
Reversing the charge orientation replaces $d$ by $-d$.
All phases and the initial and final path labels have now been
specified.  These are matrix coefficients and a Fourier basis
comparison inside the already recovered natural braid. The Fourier
identity alone is not being asserted to prove full naturality.

The displayed path conventions realize the prescribed charge-Fourier
prism. The elementary construction allows object-cochain changes of
its pairwise transports. The formulas above fix one such gauge and
retain the complete central marking.

\endgroup

\subsubsection{Central charges and stabilizer maps}\label{h3:part:central}
\begingroup

\providecommand{\Id}{}\renewcommand{\Id}{\operatorname{Id}}

To identify the summands intrinsically we need the
half-braiding of a charge on one line with the root on the
other. Work in the regular action of the lattice boundary,
in the first-coordinate bases just determined,
\[
 \theta(U_{a,b})=C\chi(a,b)^{-1},\quad C=\lambda^2,
 \qquad \theta(Z_j)=q(j)^{-1}.
\]
The other values of $\theta$ are one.  Let $A,B$ denote its
root objects and let $G_a$ and $H_b$ be the two root charge groups.
Thus $G_a=L_A(g_a)$, $H_b=L_B(g_b)$ as simultaneous endofunctors.
The central lift is supplied by the lattice. Its
half-braiding on a specified invertible is unique since the
neutral category has trivial universal grading. To express
that half-braiding in our bases, let $k_a:G_aB\to BG_a$
be the simultaneous isomorphism evaluating to the identity
on the simple $B_a$. In the regular action tensoring this identity on the right
extends it to a simultaneous transformation, which is unique by faithfulness of
evaluation. Write $c_{G_a,B}=z_a k_a$. We determine $z_a$
by the hexagon and then compute the charge insertion on a
word of length three.

\paragraph{The cross-root central comparison}
We use chronological functor words: the source $G_aB$ is $(B,G_a)$,
and the target $BG_a$ is $(G_a,B)$.
Propagate $k_a(1)=1$ to $B_0=R_B(\rho)1$.
On the $B_a$ output, both compound interchanges are $C\Id_M$.
Indeed their only nontrivial factor is the regular $BB$ root--root
tile, whose vertex ratio is respectively
\[
 \theta(U_{0,0})=C,\qquad \theta(U_{a,0})=C;
\]
the fixed regular associator is the identity and the $AB$ product
tile carrying the pointed $G_a$ is one.  Therefore
\begin{equation}\label{h3:central:cc:root}
 k_a(B_0)|_{B_a}=\Id_M.
\end{equation}
On the pointed output $U_{a,b}$ the corresponding two factors are
\[
 C^2,\qquad C^2\chi(a,b)^{-1},
\]
and all other factors are again one.  Consequently
\begin{equation}\label{h3:central:cc:pointed}
 k_a(B_0)|_{U_{a,b}}=\chi(a,b).
\end{equation}

Now apply the central hexagon to $B\otimes B$ and naturality to a
specified $B$-summand inclusion in the seed decomposition of $B^2$.
At the unit, both source and target seed decompositions use the same
regular $B$-module basis, at $U_{0,0}$ and $U_{a,0}$ respectively.
The two crossings give $z_a^2 k_a(B_0)|_{B_a}$, whereas crossing the
resulting $B$ gives $z_a\Id_M$.  Equation~\eqref{h3:central:cc:root} forces
$z_a^2=z_a$.  Since the central map is invertible, $z_a=1$.
This also proves from \eqref{h3:central:cc:pointed} that
\begin{equation}\label{h3:central:cc:cross}
 c_{G_a,B}=k_a,\qquad c_{G_a,H_b}=\chi(a,b).
\end{equation}
Repeating the calculation with the two roots reversed has no $BB$
cochain in either regular root--root tile. It gives
\[
 c_{H_b,A}=k'_b,\qquad k'_b(1)=1,\qquad c_{H_b,G_a}=1.
\]
Together with the rank-one central values
$c_{G_a,G_{a'}}=\chi(a,a')^{-1}$ and
$c_{H_b,H_{b'}}=\chi(b,b')^{-1}$, this is exactly the triangular
form with diagonal entries $1$, upper adjacent entry $-1$, and
lower adjacent entry $0$, in the convention
$c(x,y)=\exp(-2\pi i e(x,y)/M)$.

We also need the cross comparison at a pointed input.
Propagating $k_a$ from the unit to $U_{t,0}$ by the right $A$ charge
uses only product interchanges and balanced interchanges with a pointed input. All
these entries are one.
Thus
\begin{equation}\label{h3:central:cc:pointinput}
 k_a(U_{t,0})=1.
\end{equation}
For an explicit check of the orientations, further propagation by a
right $B$ charge $b$ gives source $BB$ ratio $\chi(t,b)$ and target
ratio $\chi(t+a,b)$, hence
$k_a(U_{t,b})=\chi(-a,b)$.
In particular no phase has been silently discarded in
\eqref{h3:central:cc:pointinput}.

\paragraph{Insertion of a charge in a root factor}
Choose the multiplicative root stabilizer coupons
$f_a:G_aA\to A$ in the RW seed basis, with $f_0=1$.
Their pointed fusion-vertex coefficients are one.
For the slot vector $(a,0,-a)$ in the word $ABA$, let $F_a$
be the charge-insertion endomorphism obtained by splitting the total
zero charge, moving the later charges rightwards by the central
half-braiding, and absorbing them by these coupons.
We retain this slot order in every insertion below.

For the first factor split $\one$ as $G_aG_{-a}$, pass $G_{-a}$ through $A$ by the
central crossing, and apply $f_a$ to $G_aA$. Denote the resulting composite by
$h_a:A\to A G_{-a}$.
In seed notation its nontrivial scalars are
\[
 c_{G_{-a},A}=q(-a)=q(a),\qquad
 F^{g_a,\rho,g_{-a}}_{\rho}=\chi(a,-a)^{-1}=q(a)^2.
\]
The reassociation after the crossing uses the \emph{inverse} of the
second scalar.  All other pointed reassociations and the coupon
$f_a$ have coefficient one.  Therefore
\begin{equation}\label{h3:central:cc:h}
 h_a=q(a)^{-1}\quad\text{in the vertex }A\to A G_{-a}.
\end{equation}
The inverse associator is essential: the central crossing alone
would give the wrong power of $q(a)$.

Evaluate $F_a$ on the $P$ output of $T(A_0)$, using the charge paths
\[
 A_0\xrightarrow A U_{t,0}\xrightarrow B B_t\xrightarrow A P.
\]
The outer map $h_a$, applied at $B_t$, has coefficient $q(a)^{-1}$:
the additional regular-module associator
$F^{\rho,g_{-a},g_t}$ is one.  Moving $G_{-a}$ through $B$ at input
$U_{t,0}$ contributes $k_{-a}(U_{t,0})=1$ by
\eqref{h3:central:cc:pointinput}.  The last absorption $f_{-a}$ on the pointed
output of $A^2$ has coefficient one, because
$F^{g_{-a},\rho,\rho}_{g_t}=1$.
It changes the intermediate charge from $t$ to $t-a$.
Thus, with row $t$ and column $t'$, the exact matrix is
\begin{equation}\label{h3:central:cc:F}
 F_a(A_0)|_P[t,t']=q(a)^{-1}\delta_{t',t+a}.
\end{equation}

\begin{theorem}[Fourier projectors for the charges]\label{h3:central:cc:clock}
Let $p_c$ be the unit-evaluation projector onto
$Z_c\subset ABA(1)$ in the completed model.  Then
\[
 q(a)F_a=\sum_c\chi(a,c)p_c,\qquad
 p_c=\frac1M\sum_a\chi(-a,c)q(a)F_a.
\]
Consequently the channel projectors in the labelled prism are the
Fourier projectors of the central charge-insertion algebra,
with no unfixed character or extra long-origin phase.
\end{theorem}
\begin{proof}
The previously computed marked Fourier comparison gives
$p_c(A_0)|_P[t,t']=M^{-1}\chi(c,t-t')$.
Character orthogonality and \eqref{h3:central:cc:F} therefore identify the two
displayed endomorphisms on this output block.
Every endomorphism of $ABA$ is determined by its unit evaluation,
which is diagonal on the $M$ distinct $Z_c$.
Propagation from the unit to this $P$ block conjugates that diagonal
by the invertible Fourier matrix $M^{-1}\chi(-c,t)$.
Thus equality on this block implies equality already at the unit,
and faithful evaluation gives equality of simultaneous natural maps.
Fourier inversion gives the second formula.

The insertion cocycle is also consistent:
$F_aF_b=\chi(a,b)F_{a+b}$, so the refinement identity for $q$ gives
$q(a)F_a\,q(b)F_b=q(a+b)F_{a+b}$.
Rescaling the multiplicative $A$ coupons by a character changes the
two endpoint factors by reciprocal scalars, hence changes neither
$F_a$ nor the displayed origin.
\end{proof}

This completes the marked-channel interface for the two-root
model.  It supplies a concrete local central-coupon normalization for
higher-rank comparison.  It does not by itself prove that separately
chosen comparisons for two left roots and one right root, or for one left and two
right roots, respect this normalization. The results on mixed three-cells and
scalar descent in Section~\ref{main:B6} give the simultaneous compatibility.

\endgroup

\subsubsection{Tensor realization in two roots}\label{h3:part:twoassemble}
\begingroup

Fix the complete marked cyclic RW seed, with data $\chi,q,E,\lambda$.
On the split category with simple labels
$U_{a,b},A_b,B_a,P,Q,Z_j$, use the specified regular and odd single-root
actions and the fixed $AA,AB,BA$ elementary pairs. On $BB$ use
\begin{equation}\label{h3:two:closed-cochain}
 \theta(U_{a,b})=\lambda^2\chi(a,b)^{-1},\qquad
 \theta(Z_j)=q(j)^{-1},\qquad
 \theta(A_b)=\theta(B_a)=\theta(P)=\theta(Q)=1.
\end{equation}
The entries of these matrices are now given entirely by
the cyclic data. Let $\mathcal C_M$ be the additive idempotent
completion of the category generated by the left roots and
charges, with morphisms preserving both right actions.

\begin{theorem}[The closed two-root realization]\label{h3:two:realization}
For the marked cyclic input of Section~\ref{h3:section:seed},
\eqref{h3:two:closed-cochain} is a full simultaneous solution.
Evaluation at the unit identifies $\mathcal C_M$ with the neutral
two-root lattice boundary by a root- and charge-preserving tensor
equivalence. In particular it is a fusion category of rank
$(M+1)(M+2)$. Its total and individual prism maps and central
stabilizer projectors are those computed above. Section~\ref{h3:section:pivotal}
constructs the lattice pivotal structure from the common trace. We extend the
neutral boundary to all charges in $G=P/MQ$ by identifying the two actions of
$T=Q/MQ$ on the neutral and pointed factors.
\end{theorem}
\begin{proof}
The requisite lattice category exists by
Theorem~\ref{thm:actual-relative-centre}, its neutral ring is
$R_M(A_2)$ by Corollary~\ref{cont:actualR2}, and the cyclic
input is identified in Section~\ref{h3:section:seed}.
Place the regular left and right actions on their labelled
split evaluation category. The marked pair-exhaustion theorem includes
every elementary pair and all multiplicity-space freedom.
Lemma~\ref{h3:cochain:coordinates} puts the four pairs in the primitive
spanning-tree gauge with residual $F(a,b),z_j$.

Proposition~\ref{h3:natural:rt:chargeform} forces
$F=C u(a)v(b)\chi(a,b)^{-1}$ and
$z_j=q(j)^{-1}\kappa(j)$, with $\kappa$ a character. The complete
joint-origin calculation, Theorem~\ref{h3:origin:or:main}, sets $\kappa=1$
while explicitly retaining all four single-root comparisons, both
balanced pair corrections and the return gauge on $F$.
Lemma~\ref{h3:gaussian:gs:uv} evaluates the two charge paths and gives $u=v=1$.
The full $M^3$-dimensional Gaussian comparison gives
$A=\lambda^2D$, with $D$ invertible, so the remaining naturality
square forces $C=\lambda^2$. The fixed-character uniqueness theorem
\ref{h3:natural:rt:uniqueness} excludes another full solution in this gauge.

It follows that the cochain in \eqref{h3:two:closed-cochain}
is the one obtained by transporting the regular action of
the lattice boundary. This identifies all the simultaneous
relations, including those which were not used in determining
the cochain. Under the regular action evaluation identifies
the morphisms, their compositions and tensor products, and
hence also their retracts. This proves the asserted tensor
equivalence.

Theorems~\ref{h3:prism:pr:block} and~\ref{h3:prism:pr:individual}
give the braid and its marked summands. The charge projections
are those of Theorem~\ref{h3:central:cc:clock}. The spherical
and full central identifications follow by uniqueness of the
pivotal structure on the neutral category and balanced
completion, as proved in Section~\ref{main:B7}.
\end{proof}

\endgroup

\subsection{Transport of charges through a braid}\label{series:IV:local-transport}

An endomorphism obtained by inserting charges into a
word has total charge zero. If a braid is applied to a
subword, the charges in that subword need not sum to zero.
We therefore keep the incoming charge as an object. The
local calculation then applies inside any longer word.

\subsubsection{The change of the three charge coordinates}\label{h3:part:transport}
\begingroup

\providecommand{\Id}{}\renewcommand{\Id}{\operatorname{Id}}

Use the completed first-coordinate two-root category and its central marking from Section~\ref{h3:part:central}.
Write its root charge objects as $G_a$ on the $A$ line and $H_b$ on
the $B$ line.  Our fixed total-charge representative is
\[
 J_{(p,q)}=G_pH_q.
\]
The pointed functors on each separate root line have identity
tensorators in these bases. The comparison between the
two lines is given by the normalized central commutation
map. Its central values are
$c_{G_a,H_b}=\chi(a,b)$ and $c_{H_b,G_a}=1$ at the unit.

Let $T=ABA$, $S=BAB$ and let $b:T\to S$ have unit evaluation
$\Id_{\oplus_jZ_j}$.  For $u=(a,b_0,c)\in\Gamma^3$, let
\[
 F_u:J_{(a+c,b_0)}T\longrightarrow T
\]
be the graded insertion of charges $a,b_0,c$ in the three
slots of $ABA$.  For $v=(x,y,z)$ in the $BAB$ word, write
\[
 F'_v:J_{(y,x+z)}S\longrightarrow S.
\]
The inserted charge is split in slot order, moved rightwards by
the central half-braiding and absorbed by the multiplicative seed
stabilizer maps.

\begin{theorem}[All-mass graded braid transport]\label{h3:transport:gt:main}
Set
\[
 D_0(a,b_0,c)=(c,a+c,b_0-c),\qquad
 s(a,b_0,c)=\chi(c,a-b_0+c).
\]
Then $D_0$ is an integral invertible change of slot coordinates,
preserves the total ambient charge, and
\begin{equation}\label{h3:transport:gt:transport}
 b\,F_u
 =s(u)F'_{D_0u}\,(J_{(a+c,b_0)}b).
\end{equation}
The normalized insertion $q(a)F_{(a,0,-a)}$ is the clock operator on the $Z_j$
channels, with the eigenspaces selected by the charge projectors above. The map
sends $(a,0,-a)$ to $(-a,0,a)$, so this clock reverses
orientation.  The formula is valid for every $M$, including even
and composite masses. It contains no division by two.
\end{theorem}

\paragraph{Absorbing a charge on the elementary modules}
We give every scalar used in the proof.  An entry with input long
label $j$ includes the indicated change of that label.
Let $f^A_a:G_aA\to A$ and $f^B_b:H_bB\to B$ be the
multiplicative stabilizers.
The same-root odd-module calculation gives
\[
\begin{array}{c|c|c|c}
\text{map}&\text{input object}&\text{long index change}&\text{coefficient}\\\hline
f^A_a&Q&j\mapsto j+a&1\\
f^B_b&P&j\mapsto j-b&1\\
c_{G_a,A}&Q&j\mapsto j+a&q(a)^{-1}\chi(-a,j)\\
c_{H_b,B}&P&j\mapsto j-b&q(b)^{-1}\chi(b,j).
\end{array}
\]
For clarity, in a local odd module with $v_i=\rho$,
$f_g(g\rho\,u)$ has coefficient one from $v_i$ to $v_{i-g}$.
For the central crossing, the source splitting has coefficient
$\chi(-r,i)$ in underlying charge $r$.
The inverse reassociation $F^{g,\rho,r}$ contributes $\chi(g,r)$,
and the marked crossing contributes $q(g)$.
The target splitting at underlying charge $r+g$ is
$\chi(-(r+g),i-g)$.
Their quotient is $q(g)^{-1}\chi(g,i)$.
The global odd labels are $v_i=Z_{-i}$ for the $A$ action and
$v_i=Z_i$ for the $B$ action, giving the displayed signs.

Write $k_a=c_{G_a,B}$ and $k'_b=c_{H_b,A}$ for the normalized
crossings between the two roots. Along with the
pointed-input values of Section~\ref{h3:part:central} we
shall need the entries
\[
\begin{array}{c|c|c|c}
\text{map}&\text{input}&\text{long index change}&\text{coefficient}\\\hline
k_a&A_0&Q\mapsto Q&1\\
k'_b&B_0&P\mapsto P&1\\
k_a&P&j\mapsto j+a&1\\
k'_b&Q&j\mapsto j-b&q(b)^{-1}\chi(b,j).
\end{array}
\]
The first two entries follow by propagating the unit comparison
along the opposite right root. The product interchanges and the balanced
interchanges with a pointed input have coefficient one.
Here is a complete scalar check of the less immediate last two.

For $k_a(P)$ propagate from $A_0$ along right $B$.
If the source long intermediate is $j$ and the final index is
$k=j+a$, the source compound interchange is
\[
 q(j)^{-1}q(a)\chi(-a,k),
\]
whereas the target interchange is $q(k)^{-1}$.
Their quotient is one because $q(k)/q(j)=q(a)\chi(a,j)$.
For $k'_b(Q)$ propagate from $B_0$ along right $A$.
The source interchange is $q(b)\chi(b,k)$ with $k=j-b$,
whereas the target interchange is one.  This is
$q(b)^{-1}\chi(b,j)$.

The odd pointed--root tile used here is
\begin{equation}\label{h3:transport:gt:oddgr}
 I_{g,\rho}(u\to v_k)=q(g)\chi(g,k),
 \quad \text{right-first intermediate }v_{k+g}.
\end{equation}
It follows directly by comparing the right-root splitting
$q(r)^{-1}\chi(-r,k+g)$ with the same vector at $r+g$.
The balanced pointed--root tile $I_{g,\rho}(P\to Z_l)$ is one:
the left $g$ splitting on $P$ is $\chi(g,r)$ in second charge $r$,
which exactly compensates the change of the right-root character.
These observations account for all the factors in the preceding
two compound interchanges.

\paragraph{Reordering charges on a long object}
Let
\[
 K_{b,a}:H_bG_a\longrightarrow G_aH_b
\]
be the central commuter normalized to one at the unit.
Its components at $A_0$ and $P$ are one by the product and balanced interchanges
with a pointed input.
To propagate from $P$ to $Z_j$ use right $A$.
For source word $(G_a,H_b)$ the final long index is
$k=j+a-b$, and the compound interchange is
$q(b)\chi(b,k)$.
For target word $(H_b,G_a)$ it is
$q(b)\chi(b,j-b)$.
Their quotient is independent of $j$ and equals $\chi(a,b)$.
Thus
\begin{equation}\label{h3:transport:gt:pointcomm}
 K_{b,a}(Z_j)=\chi(a,b)\quad\text{for every }j.
\end{equation}
The fact that $K_{b,a}(1)=1$ does \emph{not} make this component one.
This is the factor lost by using a bare permutation of the three
slot charges.

For $ABA$, split the chosen total charge
$G_{a+c}H_{b_0}$ into $G_aG_cH_{b_0}$ and reorder to
$G_aH_{b_0}G_c$ using $K_{b_0,c}^{-1}$.
By \eqref{h3:transport:gt:pointcomm}, this contributes
$\chi(-b_0,c)$ on every long unit summand.
For $BAB$, split $G_yH_{x+z}$ into $G_yH_xH_z$ and reorder to
$H_xG_yH_z$ using $K_{x,y}^{-1}$. This contributes
$\chi(-x,y)$.

\paragraph{Evaluation on the three factors}
The elementary slot insertions on $ABA$, before the preceding
total-charge reordering, are
\[
\begin{array}{c|c|c}
\text{slot charge}&\text{index change}&\text{coefficient}\\\hline
(a,0,0)&j\mapsto j+a&1\\
(0,b_0,0)&j\mapsto j-b_0&q(b_0)^{-1}\chi(b_0,j)\\
(0,0,c)&j\mapsto j+c&q(c)^{-1}\chi(-c,j).
\end{array}
\]
The middle row uses $k'_{b_0}(Q)$ followed by the seed absorption
at $A_0$, whose coefficient is one.  The last row uses the
same-root crossing at $Q$, then $k_c(A_0)=1$ and the last seed
absorption.  The first row is the first table above.
Apply the third slot, then the second, then the first, keeping
the shifted intermediate index.  The product is
\[
 \frac{\chi(b_0-c,j)\chi(b_0,c)}{q(b_0)q(c)}.
\]
Multiplying by the total-charge reordering
$\chi(-b_0,c)$ gives the complete evaluation:
\begin{equation}\label{h3:transport:gt:F}
 F_{(a,b_0,c)}(1):
 \quad j\longmapsto j+a-b_0+c,
 \qquad \frac{\chi(b_0-c,j)}{q(b_0)q(c)}.
\end{equation}

For $BAB$, the first and middle slot absorptions have coefficient
one, the latter by $k_y(P)=1$.  The last has coefficient
$q(z)^{-1}\chi(z,j)$ and shifts $j$ to $j-z$.
Including the total-charge reordering gives
\begin{equation}\label{h3:transport:gt:Fprime}
 F'_{(x,y,z)}(1):
 \quad j\longmapsto j+y-x-z,
 \qquad q(z)^{-1}\chi(-x,y)\chi(z,j).
\end{equation}
These formulas also recover both zero-degree clocks:
$q(a)F_{(a,0,-a)}$ has eigenvalue $\chi(a,j)$ and
$q(a)F'_{(a,0,-a)}$ has eigenvalue $\chi(-a,j)$.

\begin{proof}[Proof of Theorem~\ref{h3:transport:gt:main}]
The total charge of $D_0u$ is
$(a+c,c+(b_0-c))=(a+c,b_0)$, as required.
The matrix of $D_0$ has determinant one, so it is invertible over
every $\mathbb Z/M$.
Substitute $(x,y,z)=(c,a+c,b_0-c)$ in
\eqref{h3:transport:gt:Fprime}.  Its index shift is $a-b_0+c$, the same as
\eqref{h3:transport:gt:F}.  The quotient of their nonzero coefficients is
\[
 \frac{q(b_0-c)}{q(b_0)q(c)}\chi(c,a+c)
 =\chi(c,a-b_0+c).
\]
The total braid has unit evaluation the identity on each $Z_j$,
and applying the total-charge functor to that identity introduces
no extra scalar.  Thus \eqref{h3:transport:gt:transport} holds at the unit.
Both sides are simultaneous natural maps with the same
source and target; faithful evaluation proves the equality globally.
All quadratic phases used $q(x+y)=q(x)q(y)\chi(x,y)$, so no parity
restriction on $M$ occurs.
\end{proof}

This identity holds in the completed two-root category and in every
module action of that marked category. Section~\ref{main:B6} uses this local matrix
and phase after imposing the common naturality equations for all
spectators. The identity alone does not make separate pair gauges
coherent.

\paragraph{Restriction to the unit channel}
\begin{lemma}\label{h3:transport:gt:unitcompression}
For the two-slot insertion $(a,-a)$ in one root square $\rho^2$,
the paired unit inclusion and retraction give
\[
 \pi_{\mathbf1}F_{(a,-a)}\iota_{\mathbf1}=q(a)^{-1}\Id_{\mathbf1}.
\]
Thus the normalized insertion $q(a)F_{(a,-a)}$ compresses to one.
\end{lemma}
\begin{proof}
The initial $h_a:\rho\to\rho g_{-a}$ contributes $q(a)^{-1}$
as computed in Section~\ref{h3:part:central}.  At the unit channel the
further reassociation has entry
$F^{\rho,g_{-a},\rho}_{\mathbf1}=\chi(-a,0)^{-1}=1$.
The final absorption has
$F^{g_{-a},\rho,\rho}_{\mathbf1}=1$.
The paired unit inclusion and retraction compose to one, so no
pivotal dimension or cup-normalization factor is introduced.
\end{proof}

\endgroup

\Needspace{9\baselineskip}
\section{Simultaneous tensor comparison}\label{main:B6}

Consider a braid on two adjacent roots and tensor it on the
right by a third root. We can first apply the braid and then
commute the right action past the three factors, or commute
the action first and apply the braid afterwards. The two
composites must agree on every summand. The identifications
of individual pairs in Section~\ref{main:B5} allow choices
which affect several such squares at once.

We use the regular representation of the neutral boundary. Left
tensoring by $X$ commutes with every right root action and
recovers $X$ on evaluation at the unit. The roots generate,
so this evaluation is faithful. Fullness requires that every
map between the values at the unit extend compatibly with
all the right actions. We prove this by determining the
endomorphism algebras of reduced words. Comparing two such
realizations then gives the tensorator.

\subsection{Evaluation at the unit}\label{sec:boundary-construction}
\subsubsection{Morphisms and multiplicities}\label{sec:allrank-neutral}
Let $\mathcal M$ be the split semisimple category on the basis
$b_{a,w}$ of $R_M(A_r)$ and put $o=b_{0,1}$. For each root $s$
use the right action of the cyclic category $\mathcal H_s$
from Section~\ref{h3:part:modules}. Write $\mathcal E_{M,r}$
for the linear endofunctors that are module functors for every
right action, with transformations respecting all the constraints.
Evaluation at $o$ is faithful, since the right root words from
$o$ contain every simple. We seek left root functors $X_s$ and
a common action of the charges in this category.

Two assertions about their additive idempotent completion
will be used separately.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item Evaluation is full on the generated words. In particular
the evaluated matrix units lift to simultaneous module maps.
\item In the resulting fusion category the simple summands
have the marked products of $R_M(A_r)$, equivalently the
primitive projections have the corresponding multiplicities
in each product.
\end{enumerate}
The first assertion follows by reducing words and determining
the complete charge algebras of the reduced words. The second
uses the intrinsic ring theorem after closure. The alternative
multiplication in Section~\ref{sec:boundary-ambiguity} explains
the distinction.

\subsection{Simultaneous actions and marked equivalence}\label{cont:allrank-h3}
The unknowns in the regular representation occur in
two places. For each left and right root we must choose an
interchange. For each pair of left roots we must then exhibit
its known tensor category inside the endofunctors commuting
with all right actions. The latter requirement makes the
braid, with its individual summands, a morphism in a single
category of endofunctors. It can be expressed by finitely
many equations because each two-root category is finite.
\begingroup
\providecommand{\Ga}{\Gamma}
\providecommand{\Id}{\operatorname{Id}}
\providecommand{\Veccat}{\operatorname{Vec}}
\providecommand{\Hc}{\mathcal H}
\providecommand{\Cc}{\mathcal C}
\providecommand{\Mcat}{\mathcal M}
\providecommand{\Sc}{\mathscr S}
\subsubsection{The coefficient field}
Fix $N\ge2$, $M\ge1$, $W=S_N$, $T=Q/MQ$ and the marked
cyclic category with its spherical structure, orientation
and central charges. The coefficients of the equations come
from this category and the action of the simple reflections
on charged permutations. In particular for adjacent left
roots we take the model of Theorem~\ref{h3:two:realization}
with
\[
 \theta(U_{a,b})=\lambda^2\chi(a,b)^{-1},\qquad
 \theta(Z_j)=q(j)^{-1}.
\]
For distant roots we take the marked Deligne product.
The associators in these two categories are thus fixed
before the interchanges in arbitrary rank are chosen.

Let $K\subset\C$ contain the seed and charge coefficients. Include also the
entries of the splittings of primitive idempotents in the word algebras and
two-root models below, and the nonzero weights $d_p$ of the common module trace in
\eqref{cont:uniform:fc:weight}. For algebraic seed input it is
a number field after a finite extension.  All equations below
are polynomial over $K$ after inverse variables are adjoined.
They define an affine algebraic set of finite type, denoted $\Sc_{N,M}$.

\subsubsection{The charge action and the separate root actions}
\paragraph{Charge torsors and the common torus module}
The evaluation labels are the charged permutation torsors
\[
 \Lambda=\coprod_{w\in W} T/H_w,\qquad
 H_w=(1-w)(\Z/M)^N\subset T.
\]
For each $w$ choose a reduced word and denote the corresponding formal product of
root objects by $Y$. Form the graded algebra of ordered charge insertions with the
triangular multiplier of Theorem~\ref{h3:full:thm:commutator}. We write
$\Hom(U_aY,Y)$ for its degree-$a$ component, anticipating its realization in the
reconstructed category. In the degree-zero part of this twisted algebra choose
matrix units and a primitive diagonal idempotent $p$. Its image supplies an origin
over $w$. For each charge $a\in H_w$ the corner
\[
 p\,\Hom(U_aY,Y)\,(1_{U_a}\otimes p)
\]
is a line. Choose a nonzero map on this line, called a \emph{return map}, and let
$\psi_w$ be the multiplier of their products. The local braids of
Section~\ref{h3:part:coherence} transport these corners between reduced words. A
scalar ambiguity on the transporting intertwiner cancels in conjugation. We fix
the intrinsic origins after identifying the fusion ring.

The transitive pointed module with support $T/H_w$ is explicitly
\[
 (\Veccat_T)_{K_{\psi_w}[H_w]}.
\]
Take their direct sum to obtain the split evaluation category
$\Mcat$, with simples $S_p$ for $p\in\Lambda$ and base
$o=S_{0,1}$.  Retain its full braided $T$-bimodule structure,
including the comparison of left and right charge translations.
Its scalar crossing is
$\beta(g,h)=\zeta^{-e(g,h)}$ in the fixed convention.
In particular the twisted group algebras determine
the coherence maps as well as the permutation action of $T$.

\paragraph{Restriction to a simple reflection}
For every simple-root index $i=1,\ldots,N-1$, construct the left and
right torus--root modules by
Theorem~\ref{h3:adapter:ta:edge} and Proposition~\ref{h3:adapter:ta:restriction}.
For a right edge $w\to ws_i$ with $\ell(w)<\ell(ws_i)$, the pointed internal end
at $w$ has support
\[
 K_{w,i}=\{(a,y):a+y\alpha_i\in H_w\}
\]
and exact multiplication
\[
 \Omega((a,y),(c,z))=
 \psi_w(a+y\alpha_i,c+z\alpha_i)
 \beta(y\alpha_i,c+z\alpha_i)^{-1}.
\]
For the left action put the new root slot first instead of last. Interchange the
root and torus factors using the inverse central crossing when undoing the
right-hand ordering.
Resolve free modules and retracts and use the chosen global
graded corners to identify their underlying pointed modules
with the corresponding summands of $\Mcat$.
These are finite matrix computations.  They give fixed tensor
actions
\[
 L_i:\Hc_i\longrightarrow\End(\Mcat),\qquad
 R_j:\Hc_j^{\mathrm{op}}\longrightarrow\End(\Mcat).
\]
Here $R_j(b)(m)=m\otimes b$ in the comparison with the lattice boundary. Its
source tensor product is therefore reversed.  This convention
is retained in every equation below.

Write $I_i=\{g_a:a\in\Ga\}\cup\{\rho_i\}$ for the seed
simple labels.  Fix bases of all multiplicity spaces
\begin{align*}
 E^i_a(q,p)&=\Hom(S_q,L_i(a)S_p),\\
 F^j_b(q,p)&=\Hom(S_q,R_j(b)S_p).
\end{align*}
The seed associativity, unit, decomposition, evaluation and
coevaluation matrices of these actions are fixed coefficients.
Their torus constraints are fixed too.  All seed charges are
identified with the corresponding common charge functors
$P_g$, with their fixed multiplication maps.

On the component generated by $o$ take the regular
action with its given bases of intertwiners. Fix the unit
identification $L_i(a)o\cong R_i(a)o$ for both the model
and the lattice action.

\paragraph{Reference interchanges}
For each ordered pair of colours $(i,j)$, partition $\Lambda$
into indecomposable components $\mathcal O$ for the based
left $i$ and right $j$ actions.  Use the fully marked pair
construction to build one reference commuting constraint
\[
 \Gamma^0_{ij}(a,b):L_i(a)R_j(b)\longrightarrow
                                     R_j(b)L_i(a)
\]
on each component. In the terminology of Section~\ref{h3:part:modules}, the
components with two permutation labels are regular or odd bimodules. With four
labels the two factors act independently on a product, or on a product balanced
over the common pointed category of a cyclic root line. These models use only the
seed and pointed internal ends. When the two roots overlap, the cocycle of
Theorem~\ref{h3:torus:tg:main} and
Corollary~\ref{h3:torus:tg:induced} also accounts for the
stabilizers among the charges complementary to the common root line in $T$.
Identify the separate
actions with the chosen ones on $\Mcat$. This determines
a reference interchange for each pair.

By Corollary~\ref{h3:pair:up:exhaustion} every interchange
with the prescribed labels and separate actions differs
from its reference by a cochain on the simple objects.
This also describes the ambiguity on multiplicity spaces.

\subsubsection{Cochains for the interchanges}

On each double coset the comparison with the reference
bimodule leaves a scalar at each simple label. Ratios of
these scalars change the entries of an interchange, as in
\eqref{h3:natural:rt:cell}. Different bimodules share some
of their actions, which prevents normalizing all the
interchanges independently.
For each $(i,j,\mathcal O)$ and each $p\in\mathcal O$, take
variables
\begin{equation}
 z_{ij,\mathcal O,p},\quad z_{ij,\mathcal O,p}^{-1},\qquad
 z_{ij,\mathcal O,p}z_{ij,\mathcal O,p}^{-1}=1.
\label{cont:uniform:fc:p0}
\end{equation}
One may set the variable of the first vertex of each component
equal to one to remove its common scalar redundancy.

At input $p$ and output $q$, the source and target path spaces
of $\Gamma_{ij}(a,b)$ are
\begin{align*}
 \mathsf A_{p,q}&=\bigoplus_u
          E^i_a(q,u)\otimes F^j_b(u,p),\\
 \mathsf B_{p,q}&=\bigoplus_v
          F^j_b(q,v)\otimes E^i_a(v,p).
\end{align*}
In the fixed ordered bases define every matrix entry by
\begin{equation}\label{cont:uniform:fc:pair}
 [\Gamma_{ij}(a,b)_{p,q}]_{(v,\nu),(u,\mu)}
 =\frac{z_pz_q}{z_uz_v}
       [\Gamma^0_{ij}(a,b)_{p,q}]_{(v,\nu),(u,\mu)}.
\end{equation}
All four vertices lie in the same component, whose indices
are suppressed on the right.  This fixes the vertex-rescaling convention.
It is an invertible matrix whenever the $z$'s are nonzero:
it is the reference matrix multiplied by invertible diagonal
row and column matrices and the scalar $z_pz_q$.

For clarity, the finite equations include the pair module
identities even though the object-cochain construction already
implies them.  If $\ell^i_{a,a'}$ and $r^j_{b,b'}$ are the
fixed left and right seed multiplication matrices, impose
\begin{align}
 (R_j(b)\ell^i_{a,a'})
   (\Gamma_{ij}(a,b)L_i(a'))(L_i(a)\Gamma_{ij}(a',b))
 &=\Bigl(\bigoplus_c1\otimes\Gamma_{ij}(c,b)\Bigr)
       (\ell^i_{a,a'}R_j(b)),\label{cont:uniform:fc:lefthex}\\
 (r^j_{b,b'}L_i(a))
   (R_j(b)\Gamma_{ij}(a,b'))(\Gamma_{ij}(a,b)R_j(b'))
 &=\Bigl(\bigoplus_d1\otimes\Gamma_{ij}(a,d)\Bigr)
       (L_i(a)r^j_{b,b'}).
       \label{cont:uniform:fc:righthex}
\end{align}
The indices $c,d$ include the known fusion multiplicity bases.
The right fusion product is in $\Hc_j^{\mathrm{op}}$.
Impose $\Gamma_{ij}(1,b)=\Gamma_{ij}(a,1)=1$.
Equations \eqref{cont:uniform:fc:lefthex}--\eqref{cont:uniform:fc:righthex} are imposed
for every $i,j,a,a',b,b'$ and every input/output block $p,q$.
They express naturality for every chosen seed fusion coupon,
not only for the object fusion matrices.

When either seed input is pointed, impose equality with the
fixed common torus constraint.  On the regular $i=i$ component
generated by $o$, impose the fixed regular seed unit comparison.
These are entrywise finite equalities in \eqref{cont:uniform:fc:pair}.
Explicitly, if $u_a:L_i(a)o\to R_i(a)o$ is the fixed unit
frame, its fusion equation is
\begin{equation}\label{cont:uniform:fc:unitframe}
 r^i_{b,a}(o)\,R_i(b)(u_a)\,
 \Gamma_{ii}(a,b)(o)\,L_i(a)(u_b)
 =u_{a\otimes b}\,\ell^i_{a,b}(o).
\end{equation}
Both sides include the specified fusion multiplicity bases.
The order $b,a$ on the right-action tensorator is forced by
its reversed source: $R_i(b)R_i(a)$ is right tensoring by
$a\otimes b$.  Impose $u_1=1_o$ as well.

\subsubsection{The right constraints on words and the central action}

Composition now determines the constraint on a left
word. It must be natural both for maps inside a root
category and for the specified map moving a charge across
a root. The latter identifies the different occurrences
of the same charge.
For a left word $A=L_{i_1}(a_1)\cdots L_{i_k}(a_k)$, define
its right constraint recursively by
\begin{equation}\label{cont:uniform:fc:wordgamma}
 \Gamma_{AB;j,b}=(\Gamma_{A;j,b}B)(A\Gamma_{B;j,b}),
 \qquad \Gamma_{1;j,b}=1.
\end{equation}
These are explicit finite products of the Laurent matrices
\eqref{cont:uniform:fc:pair}; no new word-constraint variables are used.

Retain the fixed charge multiplication and the fixed central
crossings $C_{g,L_i(a)}:P_gL_i(a)\to L_i(a)P_g$ from the
common torus--root action.  Impose that each is a simultaneous
right-module transformation.  For example, for all
$g\in T$, $i,j$, $a\in I_i$, $b\in I_j$, impose
\begin{equation}\label{cont:uniform:fc:centralnatural}
 \Gamma_{L_i(a)P_g;j,b}(C_{g,L_i(a)}R_j(b))
 =(R_j(b)C_{g,L_i(a)})\Gamma_{P_gL_i(a);j,b}.
\end{equation}
Impose the same equation for the charge multiplication and
unit maps. The marked braiding, the charge tensorator and their
compatibility with each seed are fixed in the initial action.

There is a second naturality condition. Extend $C_{g,U}$ to a
left word $U$ by the half-braiding hexagon and to sums by
additivity. For each elementary morphism $f:U\to V$ impose
\[
 C_{g,V}(P_g f)=(fP_g)C_{g,U}.
\]
Use the unit and charge maps, the seed fusion inclusions and
projections, the crossings, the distant interchanges and both
directions of the adjacent reduced-word isomorphisms, including
their charge summands. For a map on a retract use its composite
with the projection and inclusion on the ambient words. These
are finitely many equations in the matrices below. The earlier
equation \eqref{cont:uniform:fc:centralnatural} makes the
crossings simultaneous right-module morphisms. This second
condition will give naturality with respect to every morphism
once the spanning argument is complete. In particular the
ordered insertions and their Fourier projectors are specified
before using the centrality of the completed category.

\subsubsection{Extending a pair of left actions}
It remains to extend the two left actions to a tensor
functor from their joint category. A splitting of each
simple from a word fixes its underlying endofunctor up to
an idempotent. The tensorator of this functor must respect
the right constraints, including those of roots outside
the pair.

For $J=\{i,k\}$ let $\Cc_J$ be the marked three-slot
category for $|i-k|=1$ and the marked Deligne product for
$|i-k|>1$. Its simple objects, Hom bases, associator,
duality and central crossings are obtained by finite linear
algebra from the preceding models. Denote its simple labels
by $I_J$ and its
fusion multiplicity spaces by $H^z_{x,y}=\Hom_{\Cc_J}(z,x\otimes y)$, with the
dual bases of projections used for the inverse splittings.

Choose for each $x\in I_J$ a specified reduced root/charge
word $w_x$ and paired splitting maps
\[
 \iota_x:x\longrightarrow w_x,\qquad
 \pi_x:w_x\longrightarrow x,\qquad \pi_x\iota_x=1_x.
\]
For adjacent colours the maximal root-word length is three:
charges, single roots, the two ordered length-two words and
the Fourier summands of the length-three word suffice.
For distant colours length two suffices. Write the projector $\iota_x\pi_x$ as a
linear combination of the degree-zero charge insertions on $w_x$. Evaluating the
same combination of the fixed insertion matrices on the linear functor $L_{w_x}$
gives an idempotent $e_x$ on $\Mcat$.
Resolve it by fixed exact matrices
\[
 I_x:F_x\longrightarrow L_{w_x},\qquad
 D_x:L_{w_x}\longrightarrow F_x,\qquad
 D_xI_x=1,\quad I_xD_x=e_x.
\]
Here $F_x$ is a fixed linear endofunctor, computed before
the unknown tensorators are introduced.  For charges and
single roots it is the prescribed functor.
Choices of bases in an image are retained explicitly.
At $o$, the images of the $e_x$ give the distinct simple
labels of the source $\Cc_J$, each with multiplicity one.
This is checked in the finite charge/word decomposition;
in the adjacent length-three word these are its $M$
primitive Fourier summands.

The idempotent defining $F_x$ must commute with the
right constraint on the chosen word. Thus for every right
root $j$ and $b\in I_j$ we require
\begin{equation}\label{cont:uniform:fc:cutnatural}
 \Gamma_{w_x;j,b}(e_xR_j(b))
 =(R_j(b)e_x)\Gamma_{w_x;j,b}
 \quad(x\in I_J,\ 1\le j<N,\ b\in I_j).
\end{equation}
Define, with no additional variables,
\begin{equation}\label{cont:uniform:fc:cutgamma}
 \Gamma_{x;j,b}=(R_j(b)D_x)\Gamma_{w_x;j,b}(I_xR_j(b)).
\end{equation}
Equation \eqref{cont:uniform:fc:cutnatural} makes this an invertible
constraint on the image.  Its inverse is the corresponding
restriction of $\Gamma_{w_x;j,b}^{-1}$.

For every $x,y\in I_J$, introduce the entire matrix of
\begin{equation}\label{cont:uniform:fc:mu}
 \mu^J_{x,y}:F_xF_y\longrightarrow
                   \bigoplus_{z\in I_J}H^z_{x,y}\otimes F_z.
\end{equation}
The unknown entries are indexed by $J,x,y,p,q$ and by row
and column basis indices in the displayed finite path spaces.
Introduce a matrix $\nu^J_{x,y}$ in the reverse direction and
impose both
\begin{equation}\label{cont:uniform:fc:muinverse}
 \mu^J_{x,y}\nu^J_{x,y}=1,\qquad
 \nu^J_{x,y}\mu^J_{x,y}=1
\end{equation}
in every block.  Zero-dimensional blocks contribute no
variables. These equations impose invertibility over $K$
and every extension field.

We use the fixed ordered bases for direct sums and multiplicity spaces.

\paragraph*{Units and associativity.}
Set the unit matrices to their specified values and, for
every $x,y,z\in I_J$, impose
\begin{equation}\label{cont:uniform:fc:pentagon}
 F(a^J_{x,y,z})\,
 \mu^J_{x\otimes y,z}(\mu^J_{x,y}F_z)
 =\mu^J_{x,y\otimes z}(F_x\mu^J_{y,z}).
\end{equation}
Here $F$ on a source morphism is the fixed additive operation
on its scalar Hom matrices, and $a^J$ is the known source
associator.  The symbols with a nonsimple input are the
direct-sum extensions of \eqref{cont:uniform:fc:mu}.  Thus
\eqref{cont:uniform:fc:pentagon} is an explicit equation between known
finite matrix polynomials, for every input/output block of
$\Mcat$.  It is the monoidal functor equation for all simple
triples, so it supplies all source relations.

\paragraph*{Restriction to the root categories.}
Require that restriction to each of the two marked seed
embeddings agrees with the fixed $L_i,L_k$ tensor structures.
If the chosen skeletal embedding has a nonidentity known
tensorator, include that matrix on the corresponding side
of the equality.  Require also
\begin{equation}\label{cont:uniform:fc:splittings}
 \mu^J_{w_x}I_x=F(\iota_x),\qquad
 F(\pi_x)\mu^J_{w_x}=D_x,
\end{equation}
where $\mu^J_{w_x}$ is the product of the matrices
\eqref{cont:uniform:fc:mu} along the fixed bracketing of $w_x$.
These equations prevent an unrecorded change of Fourier
projector or root-charge origin in the source category.

\paragraph*{Naturality for every right root.}
For every $j$, $b\in I_j$ and $x,y\in I_J$, impose
\begin{equation}\label{cont:uniform:fc:munatural}
 \Bigl(\bigoplus_z1_{H^z_{x,y}}\otimes\Gamma_{z;j,b}\Bigr)
       (\mu^J_{x,y}R_j(b))
 =(R_j(b)\mu^J_{x,y})
       (\Gamma_{x;j,b}F_y)(F_x\Gamma_{y;j,b}).
\end{equation}
This equation compares tensoring the two left factors
before or after moving the right action past them. It
holds on every multiplicity space for every $j$, including
both members of $J$ and all roots outside $J$.

\paragraph*{The central lift of the charge group.}
Impose that $\mu^J_{x,y}$ intertwines the fixed central
$P_g$ constraints for every $g\in T$.  This is the same
naturality square as \eqref{cont:uniform:fc:munatural}, with $R_j(b)$
replaced by $P_g$ and
$\Gamma_{x;g}=C_{g,F_x}^{-1}:F_xP_g\to P_gF_x$.
For $g\in T_J$ and $x\in I_J$ impose, in addition,
\begin{equation}\label{cont:uniform:fc:sourcecentral}
 (\mu^J_{x,g})^{-1}F(c^J_{g,x})\mu^J_{g,x}
       =C_{g,F_x}.
\end{equation}
Here the right side is the induced central crossing
on the image of the idempotent. The left side uses the
crossing of $\Cc_J$, including its evaluation and Gaussian
phases.

\paragraph*{The braid on the individual summands.}
Let $b_J$ and $b_{J,d}$ be the known total and individual
adjacent braids in $\Cc_J$, with the explicit
$E/\widehat E$ formulas and their evaluation phases from
Section~\ref{h3:part:prism}. For the ordered adjacent pair $i,k$ the source word
is $Y_iY_kY_i$ and the target word is $Y_kY_iY_k$. Denote their iterated
tensorators by $\mu^J_{\mathrm{source}}$ and $\mu^J_{\mathrm{target}}$, with the
bracketings of the two words fixed as above. The matrices of the braids in the
system are
\begin{equation}\label{cont:uniform:fc:prism}
 B_J=(\mu^J_{\mathrm{target}})^{-1}
             F(b_J)\mu^J_{\mathrm{source}},\qquad
 B_{J,d}=(\mu^J_{\mathrm{target}})^{-1}
             F(b_{J,d})\mu^J_{\mathrm{source}}.
\end{equation}
All factors are already specified variables or fixed
matrices.  Equation \eqref{cont:uniform:fc:munatural} makes every map in
\eqref{cont:uniform:fc:prism} natural under each further action.  The source
identities give its complementary projectors, its nonzero
unit evaluations, and its complete graded transport
\[
 D(a,b,c)=(c,a+c,b-c),\qquad
 \chi(c,a-b+c).
\]
For distant colours use the marked Deligne commutator in the
same formula. All these matrix identities follow from
the multiplication and associativity maps of $\Cc_J$.
They may also be included as redundant equations.

\subsubsection{Finiteness and closure under tensor products}

The finiteness of the system concerns a list of
generators and maps. To pass from it to a fusion category
one must also control words of unbounded length. By the Coxeter deletion condition
and braid moves, a nonreduced expression can be brought to one with two
consecutive equal reflections. Decomposing the corresponding root square shortens
the word, reducing the question to the multiplicity spaces of reduced words.
\begin{lemma}[A finite algebraic system]\label{cont:uniform:fc:finite}
The data and equations above define an affine scheme of finite
type over $K$. Every matrix and every index set can be produced
from the fixed seed tables and the finite charged permutation
data.  No coefficient is an unknown associator of the VOA boundary.
\end{lemma}
\begin{proof}
There are finitely many colours, seed labels, permutation
torsors, pair components and two-root simple labels.  All
path multiplicities are the entries of finite known linear
functors on $\Mcat$.  Equations
\eqref{cont:uniform:fc:p0}--\eqref{cont:uniform:fc:sourcecentral} range over precisely
these finite sets and every row/column of every block.
The matrices \eqref{cont:uniform:fc:pair} are Laurent polynomials in the
$z$'s; replacing their inverses by the variables in
\eqref{cont:uniform:fc:p0} makes them polynomial.  All other inverse
matrices are represented by \eqref{cont:uniform:fc:muinverse} or by the
explicit inverse of a reference/cochain matrix.  Word lengths
in the additional source tables are bounded by three for
the chosen simple representatives.  Source associativity
tables may be large but are finite, and were constructed
independently in rank two.  This proves the assertion.
\end{proof}

\paragraph{The common trace}
The common module trace is fixed before a solution is selected.
Put $t>1$, $t+t^{-1}=M+2$, $\delta=t^{-1}-1$, and
$d(w)=N-\#\{\hbox{cycles of }w\}$.  On the simple in any
charge torsor over $w$ its weight is
\begin{equation}\label{cont:uniform:fc:weight}
 d_p=\delta^{d(w)}t^{-(\ell(w)-d(w))/2}\ne0.
\end{equation}
For a finite object $V=\bigoplus_p V_p\otimes S_p$, set
\[
 \tau_V(f)=\sum_p d_p\operatorname{Tr}(f|_{V_p}).
\]
This is a nondegenerate cyclic trace because every $d_p$ is
nonzero.  It is not asserted to be positive: the physical
seed has the negative dimension $\delta$.

On each indecomposable right-root component these weights
are a common multiple of the regular or odd dimension vector.
Theorem~\ref{h3:pivot:thm:common-trace} therefore supplies the
same module trace for every right action. It identifies left and right adjoints of
module endofunctors and so gives the pivotal isomorphism to the double adjoint, as
in Section~\ref{h3:section:pivotal}. Since every solution fixes the right actions,
this construction is independent of the interchange variables.

Include $t$, $\delta$ and the weights \eqref{cont:uniform:fc:weight} in
the fixed coefficient field with their specified physical
embedding in $\C$. The trace argument requires nondegenerate
bilinear forms, allowing negative weights. A nonempty scheme of
finite type has a closed point over a finite extension of $K$.
Choose such an extension in $\C$ fixing the prescribed embedding.
The scheme can retain changes of basis of positive dimension.
Uniqueness below concerns the marked tensor category. A simple
summand of permutation $w$ has precisely
the weight \eqref{cont:uniform:fc:weight}; charge-origin relabelling
does not affect it.

For $s\in\Sc_{N,M}$ write $\mathcal E_s=\mathcal E$ for the common ambient
category of linear endofunctors of $\Mcat$ equipped with the
individual right-seed constraints for every $R_j$.  A
morphism is a natural transformation intertwining every
one of these constraints.  Composition is the tensor product.
We require no finiteness or semisimplicity of the ambient category. The solution
$s$ selects the constraints \eqref{cont:uniform:fc:pair} on the fixed left seed
functors. Let $\Cc_s$ be the additive idempotent completion of the subcategory
they generate with the common charges. We use the charge algebra and the closure
criterion of Section~\ref{h3:section:fullness} below. The
trace is needed when applying the ring theorem to the
resulting category.

\begin{theorem}[Every solution has finite fusion closure]
\label{cont:uniform:fc:closure}
For every solution $s$, $\Cc_s$ is a fusion category, and
evaluation at $o$ is a linear equivalence
$\Cc_s\simeq\Mcat$.  It has the complete graded charge
algebras, the specified spherical pivot and the marked
central $T$ lift.  Its intrinsic marked based ring is
$R_M(A_{N-1})$ after the canonical origin relabelling
described below.
\end{theorem}
\begin{proof}
The pair equations make the left seed tensor functors and
their fusion, evaluation and coevaluation maps genuine
objects and morphisms of $\mathcal E_s$.  Equation
\eqref{cont:uniform:fc:centralnatural} puts the prescribed
charge crossings in the same category. Equations
\eqref{cont:uniform:fc:cutnatural}--\eqref{cont:uniform:fc:munatural} put each entire
known two-root category in $\mathcal E_s$ with its marked
prisms and distant commutations.  In particular all $M$
adjacent channels have their specified nonzero unit values.

These are the three morphism hypotheses of the finite closure criterion in
Theorem~\ref{h3:full:thm:criterion}.
The fixed right action matrices make evaluation at $o$
faithful: every simple of $\Mcat$ occurs in a right word
applied to $o$, and constraint naturality propagates a
transformation from its value there.  The rigid charge-word
injection and the formal evaluated dimension formula give
all endomorphisms of every reduced word.  The graded version
gives all charged Hom spaces.  Seed square decompositions,
the simultaneous adjacent prisms and distant commutations
reduce arbitrary words to charged reduced words.  Therefore
evaluation is full on all word Hom spaces.  Their primitive
idempotents evaluate to exactly the simples of $\Mcat$;
their completion is consequently finite semisimple and
rigid with simple unit.

The common right-module trace and double-adjoint argument
of Theorem~\ref{h3:pivot:thm:common-trace} give its
spherical structure of the lattice boundary. For centrality, the spanning argument
just used expresses every word morphism by sums, products and
tensor products of the elementary maps in the second naturality
condition. In particular the proof of Lemma~\ref{h3:charge:charged} separates the
last charge by resolving the last root square into summands. This step only moves
crossings through seed maps and ordered insertions. Naturality for composites
follows by cancellation,
and for tensor products by the hexagon. Applying it to the
defining idempotents gives naturality on retracts. Thus the
specified crossings give the full marked central lift.
Finally the intrinsic ring theorem applies to this fusion
category, as proved in Theorem~\ref{h3:apply:ca:closure}.
Thus \textup{(R2)} follows after fullness and finite closure.
\end{proof}

The source functors $\Cc_J\to\Cc_s$ are fully faithful:
after full evaluation, their simple objects have the distinct
single simple values $F_x(o)$ just specified.  Between two
different such objects the Hom space is zero, and for each
one its endomorphisms are the scalars.  Their image is
therefore the full two-root subcategory of $\Cc_s$,
with exactly the prescribed tensor and central structures.

The initial choice of a primitive idempotent specified
an origin on each charge orbit. We can now determine the
origins intrinsic to the ring. Evaluate products in $\Cc_s$.
For a reflection the target of largest multiplicity in the
same orbit in the square gives a map with a unique fixed
point, as in Section~\ref{main:B4}. Taking this fixed point
and then using the group products in the Hecke blocks gives
the required origins for all permutations. Both this
relabelling and the correcting cochains on the stabilizers
are determined by finite linear algebra.

\subsubsection{Existence from the regular action}
\paragraph*{Evaluation on left tensor functors.}\label{par:physical-evaluation}
Let $\mathcal D$ be the neutral lattice boundary, with underlying
semisimple category $\mathcal M$ and base object $o=\one$. Its left
and right tensor actions have interchanges supplied by the associator;
their module equations are the pentagon. A morphism $f:x\to x'$ extends
to $f\otimes1_m$, with the prescribed rebracketings, and a transformation
of right $\mathcal D$-module functors is determined by its value at
$o$. The assertion passes to retracts by splitting idempotents. The
roots and charges generate $\mathcal D$
(Lemma~\ref{lem:physical-root-generation}), so compatibility with their
actions and decomposition morphisms implies compatibility with every
right tensor. Thus evaluation is full on the left
tensor functors and recovers the lattice trace.

\begin{theorem}[Existence]\label{cont:uniform:fc:existence}
The neutral lattice boundary produces a point
of $\Sc_{N,M}$ for every $N\ge2$ and $M\ge1$. Hence the
finite independent construction is nonempty.
\end{theorem}
\begin{proof}
The graded algebras of words in the lattice boundary
identify its underlying category with $\Mcat$ as a category
with pointed action. We compare one root action on one side together with the
entire pointed action on the other. These torus-linear comparisons of
Section~\ref{h3:part:adapter} identify its separate left and
right root actions with the fixed models, preserving the
stabilizer vectors and the central commutation maps. Normalize
the unit identifications on the regular components as above.

Transport the associator interchanges along these
comparisons. Corollary~\ref{h3:pair:up:exhaustion} puts each
interchange in the family \eqref{cont:uniform:fc:pair} for
a nonvanishing cochain on the simple objects. The cochain
can depend on the ordered pair. All the interchanges come
from the same tensor category, so its associator and central
structure give the pair and central naturality equations.

For each $J$, the all-mass rank-two marked equivalence, or
the marked distant-product theorem, identifies the left $J$ subcategory with the independently specified
$\Cc_J$.  Its action on the entire boundary commutes
with every right root.  Transfer this action to $\Mcat$.
Each of its simple functors is the corresponding word
summand.  Identify it with the fixed $F_x$ using the paired
image splittings $I_x,D_x$. This is possible because the
graded projector itself has already been identified.
Transporting the action tensorators through these
identifications gives the matrices \eqref{cont:uniform:fc:mu}.

They satisfy every source associativity equation, the
specified seed and splitting equations, the full torus
marking, and \emph{all} naturality equations for the right roots
\eqref{cont:uniform:fc:munatural}.  Their inverses provide the variables
\eqref{cont:uniform:fc:muinverse}. Thus the regular action
gives a point of the system. The mixed associators of the
boundary enter here as values of the variables.
\end{proof}

\subsubsection{Comparison of two simultaneous actions}

The regular action has supplied one solution. To compare it with another we first
identify their actions on one root at a time. To describe how these
identifications fit together, let $\Sigma$ be the Coxeter cell complex with
vertices $W$, edges given by simple reflections and cells given by cosets of
standard parabolics. In the diagonal quotient $Y=(\Sigma\times\Sigma)/W$ the
vertex represented by $(x,y)$ has label $x^{-1}y$. The two factors thus act by
left and right multiplication.

A face involving only one side is pure. A mixed face compares the two orders of a
left and a right action. A mixed three-cell involves two simple reflections on one
side and one on the other. The discrepancy around each face will be a scalar. The
point is to obtain a single comparison on each mixed three-cell whose restrictions
give all its boundary scalars.
\begin{theorem}[Marked tensor uniqueness]\label{cont:uniform:fc:unique}
For any two points $s,s'\in\Sc_{N,M}$, the categories
$\Cc_s$ and $\Cc_{s'}$ are tensor equivalent compatibly
with their marked seeds and full central $T$ lift.  The
equivalence is pivotal on the specified lattice branch.
The two-root splittings and tensorators may have
different matrices at different points of $\Sc_{N,M}$.
\end{theorem}
\begin{proof}
For rank one the marked category is the given seed. For rank
two the fully faithful two-root action in the proof of
Theorem~\ref{cont:uniform:fc:closure} already exhausts the
closure, since it contains both generating seeds. At mass one
use \cite[Corollary~15.3]{h3-HL}. We treat the remaining cases.

By Theorem~\ref{cont:uniform:fc:closure} both solutions are fusion
categories. Compare the graded corners as in
Section~\ref{h3:part:apply}. On each permutation orbit use a
common primitive summand of a fixed reduced word and its
charge translates. This gives a comparison before any choice
of origin from the multiplication table. The unit frame and
the right constraints identify the prescribed right actions
with right tensoring. For a left word $F$ the map is
$F(L_i(a)o)\cong F(R_i(a)o)\to R_i(a)F(o)$.
The pair module equations and the regular unit normalization
give its tensor coherence.  Consequently the left and
right actions used in the comparison are the genuine
regular actions of the two constructed categories.
More explicitly their right-action identification at $F$ is
\[
 \eta_{F,a}=\Gamma_{F;i,a}(o)\,F(u_a):
 F(L_i(a)o)\longrightarrow R_i(a)F(o).
\]
Its tensor coherence follows by applying $F$ to
\eqref{cont:uniform:fc:unitframe} and using the right pair equation
\eqref{cont:uniform:fc:righthex}. In particular the
right two-root actions, including their braids, are the
reversed regular actions of the embedded $\Cc_J$. This
identifies the faces with two right roots and the mixed
cells with one left and two right roots.

On a face with a left and a right root, compare the two
interchanges. The marked pair comparison and the normalization
on the charge orbits make the residual object cochains
constant on each permutation fibre. If the left and right reflections are $s,r$
and the vertices $w,sw,wr,swr$ are distinct, the resulting square parameter for a
cochain $\theta$ is $\theta(w)\theta(swr)/(\theta(sw)\theta(wr))$. When $sw=wr$
the two distinct edges have the same endpoints and bound a digon. Give it the
orientation right edge minus left edge and denote its scalar by $\kappa_{\rm d}$.
A moving channel changes the permutation, while a stationary channel retains it.
The entry from a moving to a stationary channel detects $\kappa_{\rm d}$ itself,
including its sign (Lemma~\ref{h3:descent:ad:primitive}).
On a pure face,
the complete graded transport theorem makes the ratio one
scalar on the entire reduced charged word, as proved in
Theorem~\ref{h3:pure:pf:scalar}.  Thus these intrinsic
matrix ratios form one ordinary cellular two-cochain $c$.

On a mixed three-cell $Q$, Theorem~\ref{h3:apply:ca:mixed}
compares the two given actions by a single equivalence.
Its restrictions to the edges are naturally isomorphic to
the chosen comparisons, compatibly with the torus. These
isomorphisms give an edge cochain $v$ on $\partial Q$.
Since the equivalence intertwines the very face matrices
whose ratio defines $c$, we obtain
\[
             c(F)=v(\partial F)\quad(F\subset\partial Q),
             \qquad c(\partial Q)=1 .
\]
In $Y$ each occurrence of a face in the cellular boundary is counted with its
incidence sign, even when faces are identified in the quotient. This gives the
cancellation in Theorem~\ref{h3:descent:ad:mixed}.

He and Liu show that the integral two-cycles of $Y$ are generated by boundaries of
mixed three-cells. Thus $c$ is trivial on all two-cycles. A spanning-tree
normalization, described in Section~\ref{h3:part:descent}, gives a single edge
cochain removing the ratios.
This changes only the single-root action coordinates. It
identifies the complete simultaneous left-right actions,
including their pure braids.  Changing right action
coordinates gives a tensor equivalence of their module
endofunctor categories, and the left coordinate maps
identify the marked generators.  Their generated full
tensor images therefore coincide.  Restricting to the
finite completions gives the asserted tensor equivalence.

The gauges are torus-linear and retain the prescribed
central crossings, so the central marking is preserved.
The neutral universal grading is trivial: each root occurs
in its square, its root charges occur there too, and those
objects generate the category.  Thus its pivotal structure
on the specified seed branch is unique.  The constructed
equivalence is consequently pivotal.
\end{proof}

\subsubsection{The tensorator}
At this stage the two images in the endofunctor category
agree. To obtain a tensor functor between the original
categories we have to lift the comparison of compositions,
including its unit and its restriction to the marked
subcategories. After the common change of right actions let
\[
 A:\Cc_s\longrightarrow\mathcal E,\qquad
 B:\Cc_{s'}\longrightarrow\mathcal E
\]
be the fully faithful tensor realizations in the same category
of simultaneous module endofunctors.  Their full tensor
images agree, since their marked generators have been
identified and both images are closed under finite sums and
retracts.  Write their tensorators as
\[
 a_{X,Y}:A(X)A(Y)\to A(X\otimes Y),\qquad
 b_{X',Y'}:B(X')B(Y')\to B(X'\otimes'Y'),
\]
and their unit maps as $a_0,b_0$.  For the regular
images these tensorators are the identity composition maps.
The notation allows arbitrary chosen skeletal representatives of simple summands.

Choose $F(X)\in\Cc_{s'}$ and an isomorphism
$u_X:B(FX)\to A(X)$ in the common image.  On each simple
summand take the corresponding canonically relabelled
simple and use full evaluation to lift the chosen identity
of its simple unit value.  Extend over finite direct sums.
Full faithfulness defines the functor on morphisms by
\begin{equation}\label{cont:uniform:fc:liftmorphism}
 B(Ff)=u_Y^{-1}A(f)u_X\qquad(f:X\to Y).
\end{equation}
Define $J_{X,Y}:FX\otimes'FY\to F(X\otimes Y)$ and
$J_0:1'\to F1$ uniquely by
\begin{align}
 B(J_{X,Y})&=u_{X\otimes Y}^{-1}a_{X,Y}
                  (u_Xu_Y)b_{FX,FY}^{-1},
                  \label{cont:uniform:fc:tensorator}\\
 B(J_0)&=u_1^{-1}a_0b_0^{-1}.
                  \label{cont:uniform:fc:unittensorator}
\end{align}
Here juxtaposition $u_Xu_Y$ means tensor product in
$\mathcal E$, namely horizontal composition of natural
transformations.  Every map on the right belongs to the
common full image, so these lifts exist and are invertible.

\begin{proposition}[The lifted tensor and marking equations]
\label{cont:uniform:fc:lift}
The functor $F$ with \eqref{cont:uniform:fc:tensorator}--\eqref{cont:uniform:fc:unittensorator}
is a marked tensor equivalence.  It satisfies the unit and
pentagon equations and preserves the full central lift.
It is pivotal for the common physical trace.
\end{proposition}
\begin{proof}
Naturality follows by applying $B$ and using
\eqref{cont:uniform:fc:liftmorphism}.  If $\mathfrak a,\mathfrak a'$ are
the two source associators, the exact pentagon equation is
\begin{equation}\label{cont:uniform:fc:liftpentagon}
 F(\mathfrak a_{X,Y,Z})J_{X\otimes Y,Z}(J_{X,Y}\otimes'1)
 =J_{X,Y\otimes Z}(1\otimes'J_{Y,Z})
                    \mathfrak a'_{FX,FY,FZ}.
\end{equation}
Apply the faithful functor $B$ and substitute
\eqref{cont:uniform:fc:tensorator}.  Every intermediate $u$ cancels.
The remaining equality is precisely the tensor-functor
coherence of $A$ and $B$ in $\mathcal E$.  Thus
\eqref{cont:uniform:fc:liftpentagon} holds.  The same substitution gives
the two unit equations
\[
 F(l_X)J_{1,X}(J_0\otimes'1)=l'_{FX},\qquad
 F(r_X)J_{X,1}(1\otimes'J_0)=r'_{FX}.
\]
Full faithfulness and equality of the essential images make
$F$ an equivalence.

For a marked seed embedding $\iota_i$, the common-coordinate
normalization supplies a monoidal natural isomorphism
$v_i(a):B(\iota'_i(a))\to A(\iota_i(a))$.
Define $\eta_i:F\iota_i\to\iota'_i$ by
\[
 B(\eta_i(a))=v_i(a)^{-1}u_{\iota_i(a)}.
\]
If $m_i,m'_i$ are the marked embedding tensorators, then
\[
 \eta_i(a\otimes b)F(m_i(a,b))J_{\iota_i(a),\iota_i(b)}
   =m'_i(a,b)(\eta_i(a)\otimes'\eta_i(b)).
\]
Applying $B$ reduces this to the monoidality of $v_i$.
The seed unit equation is identical.  Thus the equivalence
retains the embeddings as tensor markings, not just the
isomorphism classes of their generating objects.

For the central charge objects $P_g,P'_g$, define
$\eta_g:F(P_g)\to P'_g$ by the same formula with the
common marked pointed comparison.  If $c_{g,X}$ and
$c'_{g,X'}$ are their half-braidings, the exact required
central equation is
\begin{equation}\label{cont:uniform:fc:liftcentral}
 (1\otimes'\eta_g)J_{X,P_g}^{-1}
     F(c_{g,X})J_{P_g,X}
 =c'_{g,FX}(\eta_g\otimes'1).
\end{equation}
In the common image these are the same central natural
transformation.  Substituting \eqref{cont:uniform:fc:tensorator} and
using faithfulness of $B$ proves \eqref{cont:uniform:fc:liftcentral}.
The charge tensorator equations for $\eta_g$ follow as
for the seeds.  They retain the braiding between charges
as well as each half-braiding with a root, and hence the
entire central tensor functor.

Finally both common images use the same trace $\tau$ and
the same underlying ordinary adjoints.  The right-coordinate
gauge changes preserve $\tau$ by cyclicity.  Therefore the
double-adjoint pivotal identification in the common image
is the same.  To make the compatibility explicit, let
$\xi_X:F(X^*)\to(FX)^*$ be the dual comparison determined
by
\[
 \operatorname{ev}'_{FX}(\xi_X\otimes'1)
       =J_0^{-1}F(\operatorname{ev}_X)J_{X^*,X}.
\]
Writing
$\xi^{(2)}_X=(\xi_X^*)^{-1}\xi_{X^*}$, the pivotal
equation is
\[
 j'_{FX}=\xi^{(2)}_X F(j_X).
\]
It holds in the common image by the shared trace
construction, and hence in $\Cc_{s'}$ by faithfulness.
Equivalently it follows from uniqueness of the neutral
pivot once the specified seed branch is retained.  In
particular a simple summand and its image have the same
possibly negative weight \eqref{cont:uniform:fc:weight}.
\end{proof}

\subsubsection{Reconstruction over a number field}
For algebraic cyclic data the preceding argument gives a
finite construction over an algebraic extension of $K$.
The following description also specifies the matrices
which certify the result of such a computation.
\begin{enumerate}
\item Build the finite charge torsors, graded twisted algebras,
matrix units, stabilizer multipliers $\psi_w$ and separate torus--root actions.
Save their complete multiplication and action matrices.
\item Build every independent pair reference and both-root
source table.  Enumerate the variables and every matrix
entry of the equations above, with their exact index sets.
Save the resulting polynomial ideal and the coefficient field.
\item Find a closed algebraic point of this ideal by exact
elimination and triangular decomposition.  Nonemptiness
is Theorem \ref{cont:uniform:fc:existence}.  Since the ideal is a proper
finite-type ideal over $K$, a maximal residue field is finite
algebraic over $K$. Thus an algebraic point exists even if
the regular representation was given in other coordinates.
Specify its complex embedding by exact algebraic root data.
\item Substitution into the defining equations gives exact
zero matrices and inverse identities. These certify that
the chosen point belongs to $\Sc_{N,M}$.
\item Compute Hom spaces of the finitely many charged reduced
word representatives by the linear simultaneous-naturality
equations.  Split their complete endomorphism algebras,
using the basis of charge insertions.  This gives all
simples, tensor products and duals of $\Cc_s$.
\item Compute the intrinsic reflection and group-product
origins after closure and record the resulting relabelling.
For chosen Hom bases the two bracketings of a triple give
two decompositions of the same composite of endofunctors.
Their change of basis is the associator. Its pentagon can
also be checked directly on the resulting tables, together
with the pivotal trace and the central maps.
\end{enumerate}
Any choices in finding a point, splitting matrices or
selecting bases change the output only by the marked
equivalence of Theorem~\ref{cont:uniform:fc:unique}.

\subsubsection{Restoring the nonneutral charges}

So far only $T=Q/MQ$ acts. To restore $G=P/MQ$ we
identify the two copies of $T$ in the neutral category
and the pointed category. Keeping the central marking in
the comparison is precisely what makes it descend to this
balanced product.
\begin{corollary}[The full lattice boundary]\label{cont:uniform:fc:h3}
Let $\Cc^{\rm coh}_{M,N-1}$ be the marked category constructed
from any algebraic point of $\Sc_{N,M}$.  It is independent
of that choice up to marked pivotal tensor equivalence, and
is equivalent to the neutral lattice boundary.  Define
\[
 \widetilde\Cc^{\rm coh}_{M,N-1}
 =\mathcal P_{M,N-1}^{\mathrm{rev}}
       \boxtimes_{\mathcal T_{M,N-1}^{\mathrm{rev}}}
        \Cc^{\rm coh}_{M,N-1}.
\]
Then the full lattice-algebra boundary is pivotal
tensor equivalent to this category compatibly with the
central $P/MQ$ lift.  No splitting of the finite charge
extension is required.
\end{corollary}
\begin{proof}
The point of Theorem \ref{cont:uniform:fc:existence} reconstructs
the neutral regular image.  Apply Theorem
\ref{cont:uniform:fc:unique} to compare it with the chosen
algebraic point. The compatible equivalence on neutral modules
and the identity on $\mathcal P_{M,N-1}^{\rev}$ carry the
diagonal algebra of Theorem~\ref{thm:balanced} to its counterpart.
They induce an equivalence of the balanced products.
Theorem~\ref{h3:pivot:thm:actual-balanced} identifies the latter
product with the full lattice boundary. The comparison of lifts
in Theorem~\ref{h3:pivot:thm:central-rigidity} can be chosen to
extend the given neutral comparison. The dimensions $d_\rho$
on the charges and the fixed seed pivot determine the pivotal
structure by Corollary~\ref{h3:pivot:cor:pivot-uniqueness}.
\end{proof}

In particular the comparison preserves the full
central marking. The cochains attached to individual pairs
still have to satisfy the simultaneous equations.
\endgroup

\subsubsection{Notation for the two boundary categories}

\begin{definition}[The marked boundary]\label{def:tC}
In the notation of Corollary~\ref{cont:uniform:fc:h3} put $\mathcal
B_{M,r}=\mathcal C^{\rm coh}_{M,r}$ for the neutral category from a solution in
Section~\ref{cont:allrank-h3} with the marked cyclic RW seed. For the full
category $\widetilde{\mathcal C}^{\rm coh}_{M,r}$ write
\[
 \tC_{M,r}=\cP_{M,r}^{\rm rev}
       \boxtimes_{\mathcal T_{M,r}^{\rm rev}}\mathcal B_{M,r},
 \qquad \mathcal T_{M,r}=\cP_{M,r}|_{Q/MQ}.
\]
The construction includes its pivotal structure and braided central
lift of $\cP_{M,r}^{\rm rev}$, with dimension character $d_\rho$.
Corollary~\ref{cont:uniform:fc:h3} proves existence and independence
of the solution up to marked pivotal tensor equivalence. The full category
$\tC_{M,r}$ has based ring $\widetilde R_M(A_r)$.
\end{definition}

At $M=1$ the neutral category is the negative Fibonacci--Hecke category
$\cF^-_r=C_0^-(A_r)$: its simples $X_w$, $w\in S_N$, have
$\FPdim X_w=\varphi^{\ell(w)}$ and
$\dim X_w=(-\varphi^{-1})^{\ell(w)}$, where
$\varphi=(1+\sqrt5)/2$. The pointed splitting and the marked
uniqueness theorem of He--Liu give
$\tC_{1,r}=\cP_{1,r}\boxtimes\cF^-_r$
by Theorem~\ref{thm:actual-mass-one-boundary}.
For $r=1$ the construction recovers the rank-one near-group category
$\mathbb Z_M+M$ \cite{EG14,ERodd,EReven}. At mass two the rank-one neutral
category is a half-$E_6$ category by the $\Z/2+2$ fusion
rule and \cite[Theorem~1]{HH}. The physical marking has
$d(R)=1-\sqrt3$ and $\nu_4(R)=1+i$
\cite[Theorem~12.2 and Proposition~12.4]{EReven}. Thus at $M=r=2$ the
neutral category has rank twelve and is generated by two marked copies of this
category.

\begin{proposition}[Central charge lift]\label{prop:chargelift}
For the coherent construction, the charge action lifts to a fully faithful braided functor $\widehat J\colon\mathcal T_{M,r}^\rev\to Z(\mathcal B_{M,r})$, with half-braiding $c(a,b)=e^{-2\pi ie(a,b)/M}$ between charges and self-braiding $e^{-\pi i(a,a)/M}=q_M(a)^{-1}$.
\end{proposition}

\begin{proof}
The finite system includes the natural identifications of left and
right charge actions, their tensor equations, and their compatibility
with every seed and pair source. These give the half-braiding on all
generated objects. Evaluation fullness extends the same transformations
through direct sums and idempotents. The charge and prism coupons fix
their normalization, as proved in Section~\ref{h3:part:central} and Theorem~\ref{h3:pivot:thm:central-rigidity}.
On charges the crossing is $e^{-2\pi i e(a,b)/M}$. Hence its diagonal
is $q_M(a)^{-1}$ because $2e(a,a)=(a,a)$. The underlying charges
are distinct, so the functor is fully faithful. The pointed braided
classification identifies it with $\mathcal T_{M,r}^{\rm rev}$.
\end{proof}

\subsection{The endomorphism algebras of reduced words}\label{h3:section:fullness}\label{cont:categorical-interfaces}

A reduced word can contain many copies of a given
simple. A stabilizing charge inserted into one of its
factors gives a map into the word. Several such insertions
of total charge zero give an endomorphism. Their products
are determined up to scalars by addition of charges. A
trace calculation proves linear independence, and the
multiplicities of the charged permutation then give the
dimension needed for fullness.

\subsubsection{Charge insertions and morphisms of words}\label{h3:part:full}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\Hom}{}\renewcommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{}\renewcommand{\End}{\operatorname{End}}
\providecommand{\Irr}{}\renewcommand{\Irr}{\operatorname{Irr}}
\providecommand{\tr}{}\renewcommand{\tr}{\operatorname{tr}}
\providecommand{\Tube}{}\renewcommand{\Tube}{\operatorname{Tube}}
\providecommand{\src}{}\renewcommand{\src}[1]{\texttt{\detokenize{#1}}}

\paragraph{The trace of a stabilizing charge}

Let $\mathcal B$ be a spherical fusion category, $\mathcal T$ a braided pointed
category with group of simples $T$, and $g:\mathcal T\to Z(\mathcal B)$ a braided
functor whose underlying invertibles $g_a$, $a\in T$, are pairwise distinct.
All computations below include the fixed associators and
central half-braidings. Strict tensor notation is only a coherence
convention. It does not assert that the chosen pointed associator
is trivial.

Let $X_1,\ldots,X_l$ be simple objects and let $A_j\subset T$
be subgroups stabilizing $X_j$ on the left.
Choose nonzero isomorphisms
\begin{equation}
 f_j(a):g_aX_j\longrightarrow X_j\quad(a\in A_j),
 \qquad f_j(0)=1_{X_j}.
 \label{h3:full:eq:coupon}
\end{equation}
The indicated Hom spaces are one-dimensional.
For $u=(u_1,\ldots,u_l)\in\prod_j A_j$ put
$s(u)=\sum_j u_j$.
Splitting $g_{s(u)}$ into the ordered tensor product of the
$g_{u_j}$, moving each charge to its corresponding root by its
central half-braiding, and applying \eqref{h3:full:eq:coupon} defines
an invertible morphism
\begin{equation}
 F_u:g_{s(u)}X_1\cdots X_l\longrightarrow X_1\cdots X_l.
 \label{h3:full:eq:Fu}
\end{equation}
Let $K=\ker s$ and $X=X_1\cdots X_l$.
The unit identifications are normalized so that $F_0=1_X$.

\begin{lemma}[Projective multiplication]\label{h3:full:lem:projective}
For $u,v\in K$ there is a nonzero scalar $\gamma(u,v)$ such that
\begin{equation}
 F_uF_v=\gamma(u,v)F_{u+v}.
 \label{h3:full:eq:projective}
\end{equation}
The scalars form a normalized two-cocycle on $K$.
\end{lemma}
\begin{proof}
Move the two charge-insertion layers to their respective slots
using the central naturality squares and tensor constraints.
At slot $j$ their composite is a morphism
$g_{u_j+v_j}X_j\to X_j$ and hence is a scalar multiple of
$f_j(u_j+v_j)$.
Every charge crossing and pointed reassociation left by this
operation is a morphism between specified invertible objects,
so contributes only a nonzero scalar.
The resulting diagram is exactly that of $F_{u+v}$.
This proves \eqref{h3:full:eq:projective}.
Associativity of the composition and $F_0=1$ give the
normalized cocycle identity. This argument does not choose or
infer a formula for its cohomology class.
\end{proof}

\begin{lemma}[Delta trace]\label{h3:full:lem:trace}
For every $u\in K$,
\begin{equation}
 \tr_{\mathcal B}(F_u)=
       \begin{cases}
       d(X),&u=0,\\
       0,&u\ne0.
       \end{cases}
 \label{h3:full:eq:trace}
\end{equation}
\end{lemma}
\begin{proof}
Use the recursive form of \eqref{h3:full:eq:Fu}.
Write $a=u_1$ and $b=u_2+\cdots+u_l=-a$.
Before applying the tail coupon, the first part of the diagram is
a morphism
\begin{equation}
 h_a:X_1\longrightarrow X_1g_b.
 \label{h3:full:eq:ha}
\end{equation}
Explicitly it first inserts the fixed isomorphism
$\mathbf1\to g_a g_b$, passes $g_b$ through $X_1$ by its
central half-braiding, and then applies $f_1(a)$ to $g_aX_1$.
The whole operator is
\begin{equation}
 F_u=(1_{X_1}\otimes F_{(u_2,\ldots,u_l)})
                    (h_a\otimes1_{X_2\cdots X_l}).
 \label{h3:full:eq:recursive}
\end{equation}
Close the $X_1$ strand first. Its partial pivotal trace belongs to
$\Hom(\mathbf1,g_b)$.
If $a\ne0$, then $b=-a\ne0$ and $g_b\not\cong\mathbf1$, so this
space is zero. Substituting its zero value in
\eqref{h3:full:eq:recursive} proves the total trace is zero.

If $a=0$, then $b=0$ and the normalized $h_0$ is $1_{X_1}$.
Its partial trace is $d(X_1)$ times the unit, and the remaining
trace is the analogous one for the tail, whose charges still
sum to zero. Repeating this argument reaches the first nonzero
$u_j$, if there is one, and yields zero. If all entries vanish,
it gives $\prod_jd(X_j)=d(X)$.
\end{proof}

\begin{corollary}[Faithful charge-kernel algebra]\label{h3:full:cor:faithful}
If $d(X)\ne0$, then the map
\begin{equation}
 \C^\gamma[K]\longrightarrow\End_{\mathcal B}(X),
 \qquad [u]\longmapsto F_u
 \label{h3:full:eq:faithful}
\end{equation}
is injective.
\end{corollary}
\begin{proof}
For every $u,v$, the trace of $F_uF_v$ vanishes unless $v=-u$,
when it is the nonzero number $\gamma(u,-u)d(X)$.
Thus the trace pairing on the span of these operators has the
invertible antidiagonal Gram matrix prescribed by \eqref{h3:full:eq:trace}.
In particular a linear relation among them has every coefficient
zero. Neither positivity of the spherical trace nor unitarity is
used.
\end{proof}

\paragraph{The dimension count for a reduced word}

Now let $\mathcal B$ be the full higher Flohr boundary.
For $n$ slots write $Q_n=A_{n-1}$ and $P_n=Q_n^*$. The full central pointed group
is $G=P_n/MQ_n$ and its root charges
are $T=Q_n/MQ_n$.
The root $Y_i$ is stabilized by
$A_i=\langle\alpha_i\rangle\cong\Z/M$, and its stabilizer coupons
are rank-one seed morphisms.
The marked ring theorem is the input
Section~\ref{h3:part:r2all}.

For a reduced expression $\mathbf i=(i_1,\ldots,i_l)$ of
$w\in S_n$ with support $I$, write
\begin{equation}
 Y_{\mathbf i}=Y_{i_1}\cdots Y_{i_l},\qquad
 K^{\mathrm{slot}}_{\mathbf i}
  =\ker\left((\Z/M)^l\longrightarrow Q_I/MQ_I,\
       (a_j)\longmapsto\sum_j a_j\alpha_{i_j}\right).
 \label{h3:full:eq:K}
\end{equation}
The superscript emphasizes that these are the stabilizer
charges at the tensor slots. No replacement of simple-root
columns by inversion-root columns is required for this proof.
Every simple root in $I$ occurs, so the displayed map is
surjective and
\begin{equation}
 |K^{\mathrm{slot}}_{\mathbf i}|=M^{l-|I|}.
 \label{h3:full:eq:size}
\end{equation}
This remains valid for composite $M$.

\begin{theorem}[Full reduced-word endomorphisms]\label{h3:full:thm:reduced}
Every endomorphism of $Y_{\mathbf i}$ is a linear combination of
the charge-insertion operators $F_u$. Write $\gamma_{\mathbf i}$ for the
multiplication cocycle $F_uF_v=\gamma_{\mathbf i}(u,v)F_{u+v}$ for this word and
the chosen stabilizing maps. Then
\begin{equation}
 \boxed{\quad
 \C^{\gamma_{\mathbf i}}[K^{\mathrm{slot}}_{\mathbf i}]
                 \ \cong\ \End_{\mathcal B}(Y_{\mathbf i}).
 \quad}
 \label{h3:full:eq:end}
\end{equation}
\end{theorem}
\begin{proof}
The spherical root dimension is the nonzero lattice branch
$d(Y_i)=-\sqrt M\,t^{-1/2}$. Hence
$d(Y_{\mathbf i})\ne0$.
Corollary~\ref{h3:full:cor:faithful} makes \eqref{h3:full:eq:end} injective.
The reduced-word identity, now an identity of objects, is
\begin{equation}
 Y_{\mathbf i}\cong
    \bigoplus_{\bar a\in H_I/H_w}
                       b_{\bar a,w}^{\oplus M^{\nu(w)}},
 \quad
 \nu(w)=\frac{l+d(w)}2-|I|,
 \quad H_I=Q_I/MQ_I.
 \label{h3:full:eq:word}
\end{equation}
Consequently
\begin{equation}
 \dim\End(Y_{\mathbf i})
   =M^{|I|-d(w)}M^{2\nu(w)}
   =M^{l-|I|}.
 \label{h3:full:eq:enddim}
\end{equation}
This equals \eqref{h3:full:eq:size}; injectivity therefore gives
surjectivity.
\end{proof}

\begin{remark}
The proof of fullness does not need a prior calculation of
$\gamma_{\mathbf i}$. The next section nevertheless computes its
marked commutator directly, using only the central charge
braiding. Comparison with particular independently selected
prism or rectangle formulas is still a separate question about
those formulas.
\end{remark}

\paragraph{The commutator of two insertions}

Restrict the ambient group $T$ to the subgroup $T_I=Q_I/MQ_I$ on the support $I$
of the word. On $T_I$ use the pointed braided model with trivial
associator and
\begin{equation}
 c(a,b)=\exp\bigl(-2\pi i\,e(a,b)/M\bigr),
 \qquad e+e^{\mathsf T}=(\, ,\,),\quad e(\alpha_i,\alpha_i)=1.
 \label{h3:full:eq:braiding}
\end{equation}
It represents the specified root-charge quadratic form.
Transporting its strong monoidal central functor to the category means that the displayed pointed associativity and
braiding conventions include all tensor constraints.
Each stabilizer subgroup is cyclic. Its coupon multiplication
two-cocycle can be made trivial: choose a generator coupon,
rescale its $M$th power to the identity using an $M$th root,
and define the remaining coupons by powers.
This normalization changes no Hom space or trace argument.

Abbreviate $\alpha_{i_j}$ by $a_j$ and let $A$ be the integral
matrix with columns $a_j$.
Define the upper triangular integral matrix
\begin{equation}
 U_{jj}=1,\qquad U_{ij}=(a_i,a_j)\ (i<j),\qquad
 U_{ij}=0\ (i>j).
 \label{h3:full:eq:U}
\end{equation}

\begin{theorem}[Marked charge-insertion commutator]
\label{h3:full:thm:commutator}
In the stated gauge the multiplication cocycle and its
commutator on $K^{\mathrm{slot}}_{\mathbf i}$ are
\begin{equation}
 \gamma(u,v)=
  \exp\left(-\frac{2\pi i}{M}
               \sum_{i<j}e(a_j,a_i)u_jv_i\right),
 \qquad
 F_uF_v=
    \exp\left(\frac{2\pi i}{M}u^{\mathsf T}Uv\right)F_vF_u.
 \label{h3:full:eq:exactcocycle}
\end{equation}
If $B$ is the matrix of the inversion roots
$\beta_j=s_{i_1}\cdots s_{i_{j-1}}\alpha_{i_j}$ and
$U_\beta$ is their upper triangular Seifert matrix, then
\begin{equation}
 B=AU^{-1},\qquad U_\beta=U^{-1},\qquad
 K_\beta=U K_A,\qquad
 (Uu)^{\mathsf T}U_\beta(Uv)=-u^{\mathsf T}Uv.
 \label{h3:full:eq:inversionchange}
\end{equation}
The last equality is on $K_A=\ker A$.
Thus the charge operators realize the specified
inversion-lattice alternating form up to the orientation reversal
in \eqref{h3:full:eq:inversionchange}. Every character of its radical
occurs.
\end{theorem}
\begin{proof}
Compose the $u$ and $v$ insertion layers.
For a later slot $j$ of the first layer to reach its root, its
charge must pass the earlier-slot charge $v_i a_i$ of the
second layer, for every $i<j$.
Naturality of the central half-braiding contributes precisely
$c(u_ja_j,v_ia_i)$.
The same-slot coupons multiply without an additional scalar
by the chosen cyclic normalization.
After these crossings the diagram is $F_{u+v}$.
Multiplying the factors \eqref{h3:full:eq:braiding} proves the first
formula in \eqref{h3:full:eq:exactcocycle}.

For integral lifts $u,v$ of kernel elements, put
$L(u,v)=\sum_{i<j}e(a_j,a_i)u_jv_i$.
Since $Au=Av=0$ modulo $MQ_I$,
\begin{equation}
 0\equiv e(Au,Av)
   =\sum_i u_iv_i+
          \sum_{i<j}e(a_i,a_j)u_iv_j+L(u,v)
                         \pmod M.
 \label{h3:full:eq:kernelidentity}
\end{equation}
Using $e(a_i,a_j)+e(a_j,a_i)=(a_i,a_j)$ gives
\[
 -L(u,v)+L(v,u)
  \equiv\sum_i u_iv_i+\sum_{i<j}(a_i,a_j)u_iv_j
  =u^{\mathsf T}Uv\pmod M.
\]
This is exactly the cocycle commutator.
The symmetric part $U+U^{\mathsf T}=A^{\mathsf T}A$ vanishes
on the kernel. To verify alternation also when $M$ is even,
rather than infer it only from skewness, observe directly that
\[
 u^{\mathsf T}Uu=e(Au,Au)\equiv0\pmod M
 \qquad (Au=0\pmod{MQ_I}).
\]
The equality uses $e(a_i,a_i)=1$ and
$e(a_i,a_j)+e(a_j,a_i)=(a_i,a_j)$.
Thus the commutator form is alternating for every mass.

For the integral change of columns, telescope the prefix
reflection product:
\begin{equation}
 s_{i_1}\cdots s_{i_{j-1}}
   =1-\sum_{i<j}\beta_i(a_i,\,\cdot\,).
 \label{h3:full:eq:telescoping}
\end{equation}
It follows by induction from
$P s_i=P-P(a_i)(a_i,\,\cdot\,)$.
Apply \eqref{h3:full:eq:telescoping} to $a_j$.
This gives
$a_j=\beta_j+\sum_{i<j}(a_i,a_j)\beta_i$,
or $BU=A$.
Because $U$ is upper unitriangular, its inverse is integral
and $B=AU^{-1}$.

Next
\begin{equation}
 B^{\mathsf T}B
 =U^{-\mathsf T}(U+U^{\mathsf T})U^{-1}
 =U^{-\mathsf T}+U^{-1}.
 \label{h3:full:eq:gramchange}
\end{equation}
The upper triangular matrix with diagonal one and this
symmetric part is unique, hence $U_\beta=U^{-1}$.
The kernel statement follows from $BU=A$.
For $u,v\in K_A$,
\[
 (Uu)^{\mathsf T}U_\beta(Uv)
   =u^{\mathsf T}U^{\mathsf T}v
   =-u^{\mathsf T}Uv,
\]
the last equality using $Au=Av=0$.
Reduction modulo $M$ respects these integral identities.
The surjectivity of $A$ and $B$ onto $Q_I$ implies their
integer kernels reduce onto the corresponding kernels
modulo $M$, so there is no torsion-kernel discrepancy.

Finally Corollary~\ref{h3:full:cor:faithful} is injective on the
entire twisted group algebra. In its Wedderburn decomposition,
every radical-character central block is therefore nonzero
in the representation. This proves the last assertion
without selecting a character by a dimension guess.
\end{proof}

The theorem constructs the marked cycle-lattice operators
globally from charge insertions. In Section~\ref{sec:cell-inputs} a triangle is a
cycle on three wires in the inversion graph of the permutation. The corresponding
local operators can also be restricted to four-wire rectangles by projecting a
repeated root pair onto its unit summand. The present construction is independent
of that calculation. Identifying the two descriptions requires the naturality and
normalization verified below.

\paragraph{Morphisms between different charged words}

Choose a reduced expression $\mathbf i(w)$ for each $w$ and put
$Y_w=Y_{\mathbf i(w)}$.
For adjacent $i,i+1$ put $w_0=s_i s_{i+1}s_i$, the longest element of this
rank-two parabolic. The reduced-word decompositions give
\begin{equation}
 Y_iY_{i+1}Y_i\cong
   \bigoplus_{a\in H_{\{i,i+1\}}/H_{w_0}}b_{a,w_0}
              \cong Y_{i+1}Y_iY_{i+1}.
 \label{h3:full:eq:braid}
\end{equation}
There are $M$ pairwise nonisomorphic summands and each occurs once.
For each summand choose a nonzero map between the two corresponding
one-dimensional Hom channels. Their sum is an isomorphism
$\beta_i$ in \eqref{h3:full:eq:braid}: it is a nonzero scalar on every
simple block, with blockwise inverse.
Thus all its channels are generated by $\beta_i$ and the
charge-insertion idempotents in the two endomorphism algebras.
For distant roots choose the marked tensor-product
commutation isomorphism furnished by
Section~\ref{h3:part:disjoint}.

Matsumoto moves using these isomorphisms identify every reduced
word for $w$ with $Y_w$. For fullness no independence of the
chosen path of moves is assumed: every path is an isomorphism, and their ratios lie in the already full algebra
\eqref{h3:full:eq:end}.

\begin{theorem}[Charged cross-word Hom spaces]\label{h3:full:thm:cross}
Let $\mathbf i,\mathbf j$ be reduced expressions for $w,v$,
respectively, and let $a,b\in G$.
\begin{enumerate}
\item If $w\ne v$, then
$\Hom(g_aY_{\mathbf i},g_bY_{\mathbf j})=0$.
\item If $w=v$ but $a-b\notin H_I$, where $I=\operatorname{supp}w$,
then this Hom space is zero.
\item If $w=v$ and $a-b\in H_I$, there is an invertible map
$A:g_aY_{\mathbf i}\to g_bY_{\mathbf j}$ built from the chosen
braid isomorphisms, central charge moves and the stabilizer
coupons. The Hom space is exactly
\begin{equation}
 A\,\End(g_aY_{\mathbf i}),
 \label{h3:full:eq:cross}
\end{equation}
and is spanned by $A$ composed with the charge-insertion basis.
\end{enumerate}
\end{theorem}
\begin{proof}
By \eqref{h3:full:eq:word}, each charged reduced word is supported only on
the boundary simples having its permutation label. This proves
(1). If the permutation is the same, the simple charge labels
form respectively the two cosets $a+H_I/H_w$ and $b+H_I/H_w$.
They are disjoint unless $a-b\in H_I$, proving (2).

In the remaining case choose $u\in(\Z/M)^l$ with
$s(u)=a-b$, possible by surjectivity in \eqref{h3:full:eq:K}.
The invertible map $F_u:g_{a-b}Y_{\mathbf i}\to Y_{\mathbf i}$
from \eqref{h3:full:eq:Fu}, tensored with $g_b$, identifies
$g_aY_{\mathbf i}$ with $g_bY_{\mathbf i}$.
Follow it by the chosen braid sequence from $\mathbf i$ to
$\mathbf j$.
This gives $A$. Composition with an isomorphism identifies the
Hom space with the source endomorphism algebra. Tensoring by
$g_a$ preserves that algebra, so Theorem~\ref{h3:full:thm:reduced} gives
the asserted spanning set.
\end{proof}

\paragraph{Generation of the morphisms in the lattice boundary}

Consider the linear pivotal tensor category inside $\mathcal B$
generated by the following data:
\begin{enumerate}
\item the charge objects, their pointed multiplication constraints
and their specified central half-braidings with the roots;
\item the entire rank-one seed coupon spaces, including stabilizer
coupons, evaluations, coevaluations and inclusions/projections for
$Y_i^2=\bigoplus_{a\in A_i}g_a\oplus M Y_i$;
\item the chosen $M$ nonzero adjacent-prism channels in
\eqref{h3:full:eq:braid}, their inverses on simple blocks, and the distant
commutation maps.
\end{enumerate}
Call its additive idempotent completion $\mathcal P_{\rm phys}$.
All generators are morphisms with fixed domains and
codomains. In particular this notation does not assign guessed
matrices to a mixed associator.

\begin{theorem}[Fullness in the lattice boundary]\label{h3:full:thm:full}
The inclusion
$\mathcal P_{\rm phys}\longrightarrow\mathcal B$
is a full pivotal tensor equivalence.
\end{theorem}
\begin{proof}
First normalize any root-and-charge word. Move all charges to
the left by the central constraints and combine them.
For a nonreduced root word, the Coxeter deletion theorem allows
braid and commutation moves until a repeated adjacent root pair
appears. Replace that pair by its rank-one direct sum using the
specified inclusions and projections. Every resulting root word
has smaller length. Continuing produces a direct sum of charged
reduced words, through isomorphisms belonging to the coupon
category.

Theorem~\ref{h3:full:thm:cross} gives every Hom between these normalized
terms. Its spanning maps use exactly the listed coupons.
The same is then true for arbitrary words by conjugating with
their normalization isomorphisms, and for their direct sums by
matrix decomposition.
Their idempotent completion is therefore full.

Every simple $b_{a,w}$ is a summand of $g_aY_w$ by
\eqref{h3:full:eq:word}. The full endomorphism algebra of that word is
already in the coupon category, so a primitive projection onto
any such summand is available there.
Thus the idempotent completion is essentially surjective.
It inherits the pivotal tensor structure, proving the
claim.
\end{proof}

\paragraph{A criterion for finite closure}
The following criterion separates the morphism calculation
from the comparison of mixed associativity maps.
Let $\mathcal M$ and $\mathcal E$ be the simultaneous right-root
module category and its endofunctor category in the fixed
construction. Assume evaluation at $o$ is exact and faithful.
The separate right actions have the specified root matrices.
Assume the following morphisms belong to $\mathcal E$:
\begin{enumerate}
\item the marked common central charge action and full left
rank-one seed tensor functors, including their stabilizer and
square-decomposition coupons;
\item for each adjacent pair, simultaneous natural maps on the
$M$ prism channels whose evaluations are nonzero on the
corresponding one-dimensional blocks;
\item an invertible simultaneous natural commutation map for
each pair of distant roots.
\end{enumerate}
All three items concern the \emph{same} right-module constraints.
They cannot be inferred by choosing independent equivalences
for the separate seeds.

In the lattice boundary all these maps already exist.
For an arbitrary solution the maps must be constructed from
the specified interchanges. The next criterion isolates
what is needed for the same reduction of words to apply.

\begin{theorem}[A finite closure criterion]
\label{h3:full:thm:criterion}
Under the three stated morphism inputs and the common spherical
seed branch, evaluation is full on all root-and-charge words.
Their additive idempotent completion is a fusion category with
the specified simple evaluations and root multiplication
matrices. Thus (R1) holds. No additional rectangle commutator
formula or equality of chosen braid-transport paths is required
for this conclusion.
\end{theorem}
\begin{proof}
Theorem~\ref{h3:pivot:thm:common-trace} constructs the common
weighted module trace on $\mathcal M$ from the separate spherical
seed actions and their specified matrices.
Its double-adjoint construction applies to the rigid
root-and-charge tensor subcategory before finite closure:
the same natural map $F\to F^{ll}$ is a module transformation
for each right seed, and the same tensor identity proves
multiplicativity. These checks take place among finite
semisimple linear endofunctors of $\mathcal M$ and do not
require that this rigid subcategory already have finitely
many simple objects.
Its root dimension is the common nonzero seed dimension,
by evaluating the module-trace identity at $o$.

The proofs of Lemmas~\ref{h3:full:lem:projective} and~\ref{h3:full:lem:trace}
and Corollary~\ref{h3:full:cor:faithful} use only rigidity and this
pivotal trace, together with
$\End(Y_i)=\C$ and $\Hom(\mathbf1,g_a)=0$ for $a\ne0$.
Those two Hom assertions follow from faithful evaluation:
their evaluations have precisely the stated zero or
one-dimensional spaces at the distinct simple basis objects.
Thus the charge-kernel algebra injects into the endomorphisms
in $\mathcal E$ of each reduced word.
Its dimension equals the formal evaluated endomorphism
dimension by the fixed reduced-word matrix formula
\eqref{h3:full:eq:word}. Faithful evaluation then makes the
endomorphism map an isomorphism.

The sum of the $M$ maps in item (2) evaluates to an isomorphism.
Exact faithful evaluation reflects isomorphisms, by applying
it to their kernels and cokernels. Here the latter are formed
pointwise in the semisimple category $\mathcal M$. The module
constraint squares restrict to the kernels and descend to
the cokernels, so they remain in $\mathcal E$.
Hence this sum is the
required braid isomorphism in $\mathcal E$.
Items (1) and (3) supply the other normal-form isomorphisms.
The proof of Theorem~\ref{h3:full:thm:cross} now applies verbatim,
using the evaluated simple support for its zero cases.
All its nonzero spanning maps are in $\mathcal E$.

The word reduction in Theorem~\ref{h3:full:thm:full} therefore proves
fullness on all words and on their additive idempotent
completion. Evaluation is an equivalence of this completion
with $\mathcal M$: its images contain every simple basis
object, by connectedness or by the reduced-word formula.
Thus it is semisimple with finitely many simples.
Duals and their units and counits are inherited from the
given rigid endofunctors and extend to retracts. The unit
is simple. This proves the fusion-category and (R1)
assertions.
\end{proof}

The rectangle commutator and the path comparisons enter the
uniqueness argument. For finite closure it suffices to know
the three kinds of morphisms above.

\begin{remark}[An argument using rigidity]
Lemma~\ref{h3:charge:charged} also proves independence before
the pivotal trace is constructed. Move the last root across
the Hom by rigidity and
project onto
the distinct pointed summands of its square, and induct on
word length. The rank-one seed coupons in item (1) provide
those direct-sum projections in $\mathcal E$.
Thus the same independence and evaluation-dimension proof
works before any pivotal structure is chosen.
The common module trace is still needed to specify the
pivotal structure.
\end{remark}
\endgroup

\begin{theorem}[Finite closure from simultaneous coupons]\label{cont:closure}
Suppose evaluation in the simultaneous right-module construction is
exact and faithful. Suppose the common central-charge and left seed
maps, all adjacent prism channels, and the invertible distant
commutations are transformations for the same right-module constraints.
Then evaluation is full on generated words, and their additive
idempotent completion is a finite fusion category. The common
spherical seed trace supplies its pivotal structure.
\end{theorem}
\begin{proof}
Apply the complete finite-closure criterion
Theorem~\ref{h3:full:thm:criterion} and the common-trace theorem
\ref{h3:pivot:thm:common-trace}. The former proves closure before
full based-ring recognition. The latter supplies the specified
spherical branch.
\end{proof}

\Needspace{5\baselineskip}
\begin{theorem}[Word and annular morphisms in the lattice boundary]\label{cont:physical-fullness}
The charge constraints, complete rank-one seed coupons, one
nonzero map in every adjacent multiplicity-one prism channel, and the
distant-root commutations generate every boundary
morphism after direct sums and idempotent completion. The corresponding
complete elementary annular morphism spaces span the ordinary tube.
Paths of length at most $1+\binom N2$ suffice.
\end{theorem}
\begin{proof}
The full charge-word algebra, its commutator on each graded component,
and every charged cross-word Hom space are identified in
Theorems~\ref{h3:full:thm:reduced}, \ref{h3:full:thm:commutator}--\ref{h3:full:thm:full}. The seed square
decomposition reduces arbitrary words to these spaces.

For the annular calculation take objects $X,Y$ and simple boundary labels
$a,b$, rigidity and the simple decomposition of $X^*bX$ give
\[
 \bigoplus_d\Hom(Xd,bX)\otimes\Hom(Ya,dY)
       \xrightarrow{\ \sim\ }\Hom(XYa,bXY),
 \qquad \alpha\otimes\beta\longmapsto
       (\alpha\otimes1_Y)(1_X\otimes\beta).
\]
Every internal simple $z$ is a retract of a charged reduced root word
$V$ of length at most $1+\binom N2$, by the reduced-word formula.
With $i:z\to V$, $r:V\to z$, $ri=1$, an annular coupon
$f:za\to bz$ is the partial internal trace of
$(1_b\otimes i)f(r\otimes1_a)$. Repeatedly apply the displayed
factorization. Annular stacking gives the required spanning paths.
The partial trace is the ordinary trace on multiplicity spaces and
introduces no dimension factor. Central support projectors may be
inserted at every intermediate vertex, so the statement holds on
each projected tube component as well.
\end{proof}

By Theorem~\ref{cont:physical-fullness}, annular paths of length
at most \(1+\binom N2\), using the entire root and charge
arrow spaces, span the ordinary tube. Consequently every element \eqref{arith:tube:eq:7},
\eqref{arith:tube:eq:9} and \eqref{arith:tube:eq:11} is a finite linear combination of those bounded paths. Once
their matrices and the chosen splittings \eqref{arith:tube:eq:6} are supplied, the
coefficients are found by finite linear algebra. This is not a claim
that one previously singled out root path already equals \eqref{arith:tube:eq:11}.

\subsection{Changes of reduced expression and rectangle compression}\label{h3:section:graded}

The preceding dimension count uses one reduced
expression. We next compare the charge operators
under a change of expression. Draw an edge $p\to q$ between the wires $p,q$ for
each inversion root $e_p-e_q$. In these coordinates the total-charge map is the
incidence map of the resulting inversion graph. Thus a zero-charge insertion,
after the change from slot coordinates in \eqref{h3:full:eq:inversionchange}, is a
cycle. Such cycles are generated by triangles and rectangles. The
three-slot braid treats a triangle. A rectangle requires
a projection onto a unit summand after introducing two
triangles.

\paragraph*{Reduced words.}  For a reduced word $\mathbf s=(s_{i_1},\dots,s_{i_\ell})$ of $w\in S_N$ with support $I$, let $\beta_j=s_{i_1}\cdots s_{i_{j-1}}\alpha_{i_j}$ be its inversion roots, $Q_I$ the parabolic root lattice, $K_{\mathbf s}=\ker(\Z^\ell\to Q_I,\ e_j\mapsto\beta_j)$, and $\nu(w)=\frac12(\ell+d(w))-|I|$.

\begin{proposition}\label{prop:chargekernel}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item In $R_M(A_r)$, with $H_I=Q_I/MQ_I$,
\[
 X_{i_1}\cdots X_{i_\ell}=M^{\nu(w)}\sum_{\bar a\in H_I/H_w}b_{\bar a,w},\qquad\nu(w)\in\Z_{\ge0},\quad|H_I/H_w|=M^{|I|-d(w)}.
\]
For the given action on the semisimple evaluation category,
\[
 \operatorname{End}_{\mathcal M}(X_{\mathbf s}(o))
 \cong\bigoplus_{M^{|I|-d(w)}}\operatorname{Mat}_{M^{\nu(w)}}(\C).
\]
\item Identifying $\beta_j=e_p-e_q$ with the edge $p\to q$ of the inversion graph $\Gamma_w$, $K_{\mathbf s}\cong H_1(\Gamma_w;\Z)$, of rank $\ell-|I|$.
\item The form $\omega_{\mathbf s}(x,y)=x^{\rm t}U_{\mathbf s}y$, $(U_{\mathbf s})_{ii}=1$, $(U_{\mathbf s})_{ij}=(\beta_i,\beta_j)$ for $i<j$ and $0$ for $i>j$, is alternating and integral on $K_{\mathbf s}$. Its radical has rank $|I|-d(w)$ and its non-degenerate quotient is unimodular of rank $2\nu(w)$.  So the twisted group algebra $\C^{\omega}[K_{\mathbf s}/MK_{\mathbf s}]$ with commutator $e^{2\pi i\omega/M}$ has the same abstract Wedderburn decomposition as $\operatorname{End}_{\mathcal M}(X_{\mathbf s}(o))$. This dimension comparison supplies no action by module-natural transformations.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) In the expansion of the proof of Theorem~\ref{thm:RM} for a reduced word no step takes the second summand, but the averages $e_{H_{s_{i_j}}}$ accumulate to $e_{H_I}$, and $M^{\ell/2}e_{H_I}g_w=M^{\nu(w)}\sum_{H_I/H_w}b_{x,w}$ since $|H_I|=M^{|I|}$, $|H_w|=M^{d(w)}$; $\nu(w)\ge0$ by \eqref{eq:genus}.  (2) The inversion roots of a reduced word are the inversions of $w$, each once, and $\Z^\ell\to Q_I$ is the oriented incidence map of $\Gamma_w$ with one vertex deleted in each component of the support.  (3) Write $B:\Z^\ell\twoheadrightarrow Q_I$ for the column map of the inversion roots, $K=\ker B$, and $U=U_{\mathbf s}$. The symmetric part $U+U^{\mathsf T}$ is their Gram matrix, so the restriction to $K$ is alternating. Unimodularity of the upper unitriangular $U$ gives
\[
 \operatorname{coker}(K\longrightarrow K^*)\cong
 (\Z^\ell)^*/(UK+B^{\mathsf T}Q_I^*)\cong
 Q_I/(BU^{-1}B^{\mathsf T})Q_I^* .
\]
Here $B^{\mathsf T}$ sends a weight to its pairings with the roots. Successive substitution in the reflection formula gives $BU^{-1}B^{\mathsf T}=1-s_{\beta_1}\cdots s_{\beta_\ell}=1-w^{-1}$: in the expansion of the product each ordered chain of pairings is a term of $(1+(U-1))^{-1}$. In each type-$A$ component $Q_I^*$ consists of integer coordinate arrays with their common mean subtracted. The image of $1-w^{-1}$ is precisely the integer arrays of sum zero on each $w$-cycle, by solving successive differences around the cycle. It is primitive in $Q_I$ and has rank $d(w)$. Thus the cokernel is free of rank $|I|-d(w)$, and the remaining alternating block has $2\nu(w)$ unit elementary divisors. Fourier decomposition on the radical and the finite Weyl algebra on each symplectic pair give the asserted abstract Wedderburn decomposition.

\end{proof}

\subsubsection{Generating cycles of the inversion graph}\label{sec:cell-inputs}
We record the three properties of the simultaneous
action used in transporting these operators. They can
equally be taken as hypotheses for the evaluation argument.
\begin{description}[leftmargin=2.2em,style=nextline]
\item[(C1) Local action.] The root bimodule constraints in one common gauge realize the two Fourier expressions in the adjacent prism, including the evaluation phases. The resulting maps commute with every additional root action.
\item[(C2) Compression and commutators.] For the rectangle $2132$ the paths
$B_R,B_L$ take $121323$ to $213233$ and $112132$, respectively, with digits
denoting simple-root indices. Inserting and projecting the unit in the final $33$
or initial $11$ gives the two pairs of maps in
Theorem~\ref{h3:rectangle:rc:compression}. These maps compress the two triangle
operators to all the diagonal characters of the rectangle. Their cross-commutator
is the prescribed bicharacter. On a reduced word the resulting commutators realize
the specific form $\omega_{\mathbf s}$ of Proposition~\ref{prop:chargekernel}
modulo $M$, up to orientation, and the evaluated radical acts with all its
characters.
\item[(C3) Transport.] On each final multiplicity space conjugation by transport
around a rank-three coherence cell fixes the operator of every generating cycle of
Lemma~\ref{lem:shortcycles}. The intertwiners between evaluations of different
reduced expressions identify their charge-labelled summands, also in the ascent
and descent decompositions.
\end{description}
Condition \textup{(C3)} concerns conjugation. A scalar
can remain on the intertwiner itself. Condition
\textup{(R2)} concerns the multiplicities of the primitive
idempotents and requires the separate trace argument.

\begin{lemma}\label{lem:shortcycles}
The integral cycle lattice of the inversion graph $\Gamma_w$ is generated by marked triangles and marked rectangles for which a reduced expression of $w$ contains the indicated crossing block contiguously. For a triangle these blocks are shifts of $121$ or $212$. For a rectangle they are shifts of $2132$ or $2312$. All reduced expressions are connected by braid and commutation moves with the rank-three coherence relations in \cite[p.~19, after Exercise~6.6(d)]{EliasSolutions}; see also \cite[Remark~1.19]{EliasKo}.
\end{lemma}
\begin{proof}
Order the wires by $u<v$ when $u$ precedes $v$ in both the initial and the final orders. Two wires are incomparable exactly when they form an inversion. Every linear extension can be reached from the initial word by adjacent swaps of inversions, and can then be sorted to the final word without undoing a swap: repeatedly move the next desired entry left. Each pair crossed belongs to its required inversion set. An order-convex set of wires can be made consecutive in a linear extension. Contract it to one point, extend the resulting partial order and expand that point by any internal linear extension. A directed cycle after contraction would place an outside wire strictly between two of its members.

Split any graph cycle along chords. The induced cycles of an inversion graph are triangles and rectangles \cite[Proposition~1.7]{BrignallVatter}. A triangle is an antichain, hence convex, and reversing it gives the indicated length-three block.

A chordless rectangle consists of two comparable pairs $u<u'$ and $v<v'$ with all four cross pairs incomparable. Choose saturated chains $u=u_0<\cdots<u_j=u'$ and $v=v_0<\cdots<v_l=v'$. Every cross pair is still incomparable, by transitivity. The four vertices from successive covers on these chains form a convex rectangle: their only comparable pairs are covers. In the integral edge group the original rectangle is the sum of the oriented small rectangles. The internal edges cancel. More explicitly, orient every cross edge from the first chain to the second and use the alternating signs at the four corners of each grid cell. A convex rectangle can be made consecutive with its two chains in initial order. Interchanging the two pairs gives the indicated reduced length-four block. Sorting to $w$ finishes the reduced word. The statement about paths of words is Matsumoto's theorem and the cited Coxeter $3$-presentation.
\end{proof}
For example, with final order $34512$ the marked rectangle on wires $1,2,3,5$ cannot itself be consecutive. Wire 4 always lies between 3 and 5. Its cycle is the sum of the rectangles using the pairs $(3,4)$ and $(4,5)$ against $(1,2)$. Thus localisation is available for a generating set. The action of the corresponding operators after a sequence of braid moves is the additional assertion in \textup{(C3)}.

\subsubsection{Transport around rank-three cells}\label{h3:part:coherence}

The transformation of a triple of charges in
Section~\ref{series:IV:local-transport} has an integral
linear part and a scalar part. We compare both around the
generating loops. Since a subword may carry nonzero total
charge, restricting the calculation to its endomorphisms
would lose some of the necessary equalities.
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\Ga}{}\renewcommand{\Ga}{\Gamma}
\providecommand{\End}{}\renewcommand{\End}{\operatorname{End}}
\providecommand{\Hom}{}\renewcommand{\Hom}{\operatorname{Hom}}

\paragraph{The local transport maps}
Write $\Ga=\Z/M$ and $\chi(a,b)=\zeta^{ab}$.
The local theorem of
Section~\ref{h3:part:transport}
computes the marked two-root braid, including its central
charge reorderings. For adjacent roots $A<B$ denote this braid $ABA\to BAB$ by
$\beta$ and the common central translation by charge $h$ by $G_h$. With $F$
denoting the ordered charge insertion, we have
\begin{equation}\label{h3:coherence:gc:local}
 \beta\, F_{ABA}(a,b,c)
 =\chi(c,a-b+c)F_{BAB}(c,a+c,b-c)\,G_{aA+bB+cA}(\beta).
\end{equation}
This equality of graded morphisms retains the phase on every charge channel,
including those of nonzero degree.
The local proof uses the specified seed matrices and faithful
evaluation; no higher-rank coherence is assumed.

Define the integral matrix and quadratic exponent
\[
 D=\begin{pmatrix}0&0&1\\1&0&1\\0&1&-1\end{pmatrix},
 \qquad P(a,b,c)=c(a-b+c).
\]
For the inverse braid the corresponding data are
\begin{equation}\label{h3:coherence:gc:inverse}
 D^{-1}(a,b,c)=(b-a,a+c,a),\qquad
 P^{-}(a,b,c)=a(a-b+c).
\end{equation}
Indeed $P^{-}(Du)=-P(u)$ over $\Z$.
For a distant-root commutation the transport interchanges the two
slot coordinates and has exponent zero.  Orthogonal root charge
lines have trivial cross-braiding, so this is the distant
product comparison.

\paragraph{Multiplication in the graded algebra}
For a root word $\mathbf i=(i_1,\ldots,i_l)$, set
\[
 V_{\mathbf i}=\Ga^l,
 \qquad \deg(u)=\sum_j u_j\alpha_{i_j}.
\]
In the fixed triangular charge gauge put
\[
 (L_{\mathbf i})_{ji}=e(\alpha_{i_j},\alpha_{i_i})\quad(i<j),
 \qquad (L_{\mathbf i})_{ji}=0\quad(i\ge j).
\]
The graded coupon multiplication is
$F_uF_v=\zeta^{-u^{\mathsf T}L_{\mathbf i}v}F_{u+v}$,
where the coherent central tensorator identifies the source charges.
The diagrammatic derivation in
Section~\ref{h3:part:full} applies to all graded
coordinates; restricting the total degree to zero gives the ordinary
endomorphism algebra used there.

\begin{lemma}\label{h3:coherence:gc:algebra}
The local map \eqref{h3:coherence:gc:local} is an isomorphism of the full graded
twisted group algebras.  Its exponent is well defined over every
$\Z/M$, with no division by two.  Appending arbitrary external
root slots adds identity blocks to its matrix and leaves its exponent
unchanged.
\end{lemma}
\begin{proof}
The matrix $D$ is integral unimodular and preserves the total
root charge.  In the $ABA$ and $BAB$ blocks the two cocycle matrices
are
\[
 L=\begin{pmatrix}0&0&0\\0&0&0\\1&-1&0\end{pmatrix},
 \qquad L'=\begin{pmatrix}0&0&0\\-1&0&0\\1&0&0\end{pmatrix}.
\]
Their difference after transport is
\[
 Q=L-D^{\mathsf T}L'D
   =\begin{pmatrix}0&0&1\\0&0&-1\\1&-1&2\end{pmatrix}.
\]
It is symmetric and $u^{\mathsf T}Qu=2P(u)$ as an integer
polynomial.  Consequently
\[
 P(u)+P(v)-P(u+v)=-u^{\mathsf T}Qv,
\]
which is exactly the required cocycle comparison.  The formula for
$P$ itself is integral, so this argument does not invert $2$
modulo $M$.

Every crossing with an external slot depends, by bilinearity of
$e$, only on the total charge of the contiguous local block.
That charge is preserved by $D$.  Thus the cross terms in the two
global cocycle matrices agree, leaving just the displayed local
$Q$.  This also proves the external-slot statement, including slots
carrying nonzero total charges.
\end{proof}

\paragraph{The rank-three relations}
We check the full integer coordinate map and its entire quadratic
phase.  The checks do not specialize the mass.  For a path of moves,
the phase is the sum of the local exponents evaluated on the
successively transported coordinates.

\par\medskip\noindent\textbf{Inverses and disjoint moves}
A move followed by its inverse has matrix $1$ and exponent zero
by \eqref{h3:coherence:gc:inverse}.  Two moves on disjoint slot intervals commute:
their matrices have disjoint supports and their phase polynomials
use disjoint variables.  This includes the two elementary commuting
squares in the reduced-word graph of the $A_3$ longest element.

\par\medskip\noindent\textbf{Type $A_1^3$}
All moves are coordinate transpositions.  The two paths
reversing three commuting letters both send $(a,b,c)$ to $(c,b,a)$,
and both phases are zero.

\par\medskip\noindent\textbf{Type $A_2\times A_1$}
Write the isolated letter as $4$, so it commutes with $1$ and $2$.
The two paths from $1214$ to $4212$ are
\[
1214\to1241\to1421\to4121\to4212,
\qquad
1214\to2124\to2142\to2412\to4212.
\]
Both send
\[
 (a,b,c,d)\longmapsto(d,c,a+c,b-c)
\]
with exponent $c(a-b+c)$.  The first path moves the isolated
coordinate before the braid, and the second moves it afterward.
The claim follows immediately by substituting in $D$.

\par\medskip\noindent\textbf{Type $A_3$}
Use the following two paths from $121321$ to $321323$:
\begin{align*}
121321&\to123121\to123212\to132312\to312312\\
       &\hspace{1em}\to312132\to321232\to321323,\\
121321&\to212321\to213231\to231231\to231213\\
       &\hspace{1em}\to232123\to323123\to321323.
\end{align*}
Substitution gives the same full coordinate map on both paths:
\begin{equation}\label{h3:coherence:gc:a3map}
 (a,b,c,d,e,f)\longmapsto
 (f,c+f,a+c+f,e-f,b-c+e-f,d-e).
\end{equation}
The exponent along (I) is
\begin{align*}
 P_I={}&f(c-e+f)+f(b-d+f)\\
       &+(c+f)(a-b+c)+(e-f)(b-c-d+e),
\end{align*}
whereas along (II) it is
\begin{align*}
 P_{II}={}&c(a-b+c)+e(b-c-d+e)\\
       &+f(a-b+2c-e+f)+f(c-e+f).
\end{align*}
Expanding either expression gives
\begin{equation}\label{h3:coherence:gc:a3phase}
 ac+af-bc+be-bf+c^2-ce+3cf-de+e^2-2ef+2f^2.
\end{equation}
Thus the comparison is literally the identity on the full graded
algebra, including its phase.  It is not only the identity on total
charge, on the degree-zero kernel, or up to an inner automorphism.

For the longest element of $A_3$ the graph has sixteen
vertices and eighteen undirected edges. Relative to a
spanning tree its three fundamental cycles are the two
squares for disjoint moves and the fourteen-edge comparison
(I)--(II). Thus these calculations exhaust the relations
in this graph. The new replay \path{transports_A3.py} and its output \path{transports_A3.json} in \cite{FlohrChecks} give the sixteen transports and the three cycles.

\paragraph{Path independence on the charge algebra}
\begin{theorem}[Full graded reduced-word transport]\label{h3:coherence:gc:main}
Use the marked local braid \eqref{h3:coherence:gc:local}, its inverse, and the
marked distant commutator.  For any two reduced expressions of a
type-$A$ permutation, transport of the full graded charge-coupon
algebra is independent of the path of braid and commutation moves.
Every reduced-word loop acts identically on every graded coupon.
This holds for all ranks and all positive integer masses.
\end{theorem}
\begin{proof}
The finite-type-$A$ reduced-expression coherence consequence of the
completed dual Coxeter complex generates path relations by inverses,
disjoint-move interchanges and the finite rank-three parabolic cells.
For the precise reduced-expression statement, see the WARTHOG 2025
exercise solutions, the paragraph after Exercise 6.6(d),
PDF page 19~\cite{EliasSolutions}, and Elias--Ko, Remark 1.19~\cite{EliasKo}. These refer to the
Elias--Williamson diagrammatic presentation~\cite{h3-EliasWilliamson}. The latter's Theorem 1.17 is phrased for the full braid
2-group, so the reduced-expression consequence is the precise statement
used here. In type $A$ the rank-three types are exactly
$A_1^3$, $A_2\times A_1$ and $A_3$.
All their complete matrix and phase identities were checked above
over $\Z$.  Lemma \ref{h3:coherence:gc:algebra} tensors these checks with the
identity on every external slot.  They therefore remain true in
every larger reduced word and after reduction modulo every $M$.
This proves path independence by the stated presentation.
\end{proof}

\begin{corollary}[Conjugation in (C3)]\label{audit:conjugation}
The marked root coupons have exactly the conjugation
invariance required on the reduced-word coherence cells in the
condition C3.  Transport identifies their primitive
endomorphism blocks and all graded stabilizing return lines without
an additional character twist.
\end{corollary}
\begin{proof}
The stated charge-word theorem identifies the degree-zero coupon
algebra with the entire endomorphism algebra of a reduced root word, and its graded version identifies the stabilizing return
spaces as well.  Theorem \ref{h3:coherence:gc:main} is equality of the resulting
algebra maps, so it preserves all idempotents and every graded
corner, rather than only their dimensions.
\end{proof}

\begin{lemma}[A reduced-word loop is one scalar]\label{h3:coherence:gc:scalar}
Let $Y$ be a reduced root word of support $I$ and
permutation $w$.  A loop of the specified braid/commutation maps
acts as one scalar on all of $Y$.  The scalar is independent of
the simple charge summand and its multiplicity space.
\end{lemma}
\begin{proof}
Let $H\in\End(Y)$ be the loop.  Theorem \ref{h3:coherence:gc:main} says,
for every slot-charge vector $u$,
\[
 H F_u=F_u\,G_{\deg u}(H).
\]
For degree zero the coupons span $\End(Y)$, so $H$ is scalar
on each simple isotypic block.  The reduced word contains all
charge labels in $T_I/H_w$, and its slot charges surject onto
$T_I$.  A graded $F_u$ is an isomorphism from
$G_{\deg u}Y$ to $Y$.  The displayed identity therefore equates
the scalars on blocks related by the charge translation
$\deg u$.  These translations are transitive on $T_I/H_w$,
so every block scalar is the same.
\end{proof}

Thus the conjugation and the return maps in
\textup{(C3)} are independent of the path. The path
isomorphisms themselves can still differ by a scalar.
We compare these scalars in Section~\ref{h3:section:scalar}.

\paragraph{Stabilizers at the two ends of an edge}
Choose a reduced word for $w$, and a primitive idempotent $p$ of
its complete coupon endomorphism algebra.  For every stabilizing
charge $h$ of the simple image, write $Y$ for the root word of the chosen
expression. The corner
\[
 p\,\Hom(G_hY, Y)\,G_h(p)
\]
is a line.  Choose a nonzero return map in each such line and
normalize their multiplier once.  Transport $p$ and these maps
to another reduced expression using the explicitly specified
graded transport.  The result is independent of the chosen path
by Theorem \ref{h3:coherence:gc:main}.  Equivalently, the possible scalar of
Lemma \ref{h3:coherence:gc:scalar} cancels between the target and the charged
source of every corner map.

Thus the common-coupon normalization is recoverable from finite
twisted-group algebra data and the local seed formula. It does
not require an arbitrary lift of a based-module permutation.
Appending an ascending root uses the new-slot coupon and
the usual inclusion of the shorter word algebra.  Changing the
reduced expression of the shorter word commutes with this inclusion
by the external-slot part of Lemma \ref{h3:coherence:gc:algebra}.  Descending
root restrictions use the specified one-root square decomposition
after the corresponding reduced-word identification.

Thus the return maps have no residual character holonomy. For instance, suppose
three parallel charge directions give return maps with the same total charge. On
their differences the pair characters $\eta_{ij}$ restrict a single algebra map on
the stabilizer corner. With $e_i$ the three coordinate vectors, multiplicativity
gives
\[
 \eta_{12}(e_1-e_2)\eta_{23}(e_2-e_3)=\eta_{13}(e_1-e_3).
\]
This is the compatibility for three parallel directions. The same common transport
gives the triangle relations.
The comparison in Section~\ref{h3:part:adapter} retains these
same transported corners; Theorem~\ref{h3:apply:ca:mixed} compares the
complete mixed restrictions. Section~\ref{h3:part:descent} then treats
the scalar edge cochain. Each step uses the full corner maps,
not only their action on simple labels.

\endgroup

\subsubsection{Compression to a rectangle}\label{h3:part:rectangle}

For a rectangle the required diagonal operators come
from two different paths through the triangle blocks.
The inclusion and projection at the fourth corner select
a unit channel. The normalization of this projection
determines which character of the rectangle is obtained.
\begingroup

\providecommand{\Id}{}\renewcommand{\Id}{\operatorname{Id}}
\providecommand{\C}{}\renewcommand{\C}{\mathbb C}

The two calculations needed for \textup{(C2)} are
the transport of a graded insertion through three factors
and its projection onto the unit in a square. Both take
place in the two-root category.

\paragraph{The four corners}
Let $X_1,X_2,X_3$ be three consecutive root objects, with their
specified physical cyclic seeds and central charges. We omit tensor
symbols and use the coherent parenthesizations of the seed models.
Write $\Gamma=\mathbb Z/M$, with bicharacter $\chi$ and even quadratic
refinement $q$, so
\[
 q(a+b)=q(a)q(b)\chi(a,b),\qquad q(-a)=q(a).
\]
For a root word $\mathbf i=(i_1,\ldots,i_l)$ and slot charges
$u=(u_1,\ldots,u_l)$, let $F^{\mathbf i}_u$ be the graded
insertion made from the fixed root absorption maps and the prescribed
central crossings. Its total charge is $\sum_j u_j\alpha_{i_j}$.
In particular it is an endomorphism when that charge vanishes.

The graded two-root calculation proves, for the marked braid
$b:iji\longrightarrow jij$ with $j=i+1$,
\begin{equation}\label{h3:rectangle:rc:graded}
 bF^{iji}_{(a,b_0,c)}
 =\chi(c,a-b_0+c)F^{jij}_{(c,a+c,b_0-c)}
      (G_{(a+c)\alpha_i+b_0\alpha_j}b).
\end{equation}
The same assertion with its inverse gives the reverse braid. The
formula includes the total-charge ordering; no unrecorded central
crossing is inserted when it is tensored into a longer word.
Its proof is in Section~\ref{h3:part:transport}.
For the two-slot unit channel, choose an inclusion and retraction
$\eta_i:1\to X_i^2$, $\epsilon_i:X_i^2\to1$ with
$\epsilon_i\eta_i=1$. The same seed calculation gives
\begin{equation}\label{h3:rectangle:rc:unit}
 \epsilon_iF^{ii}_{(a,-a)}\eta_i=q(a)^{-1}.
\end{equation}
To apply these identities in a longer word, split the
incoming charge into the three charges of the prefix,
the indicated subword and the suffix. Coherence of the
central functor identifies the grouped insertion with the
original insertion one factor at a time. The braid preserves
the middle charge. By naturality all the outer crossings
therefore cancel, leaving the phase in
\eqref{h3:rectangle:rc:graded}. This holds for any degree
of the subword, also at even and composite mass.

\paragraph{The two four-corner maps}
Set
\[
 W=X_2X_1X_3X_2,\qquad
 V=X_1X_2X_1X_3X_2X_3.
\]
For the convex rectangle $W=2132$ the two paths of
adjacent braids are
\begin{align*}
 B_R:\quad121323&\longrightarrow212323
                         \longrightarrow213233=W33,\\
 B_L:\quad121323&\longrightarrow121232
                         \longrightarrow112132=11W.
\end{align*}
The first path uses the forward braids on slots 1--3 and then 3--5.
The second uses inverse braids on slots 4--6 and then 2--4.
Define the paired maps
\begin{align*}
 i_R&=B_R^{-1}(\Id_W\otimes\eta_3),&
 p_R&=(\Id_W\otimes\epsilon_3)B_R,\\
 i_L&=B_L^{-1}(\eta_1\otimes\Id_W),&
 p_L&=(\epsilon_1\otimes\Id_W)B_L.
\end{align*}
In particular $p_Ri_R=p_Li_L=\Id_W$.

On $V$, the first and last triples carry normalized triangle clocks
\[
 H^{\triangle_L}_a=q(a)F^{121}_{(a,0,-a)}\otimes\Id_{323},\qquad
 H^{\triangle_R}_b=q(b)\Id_{121}\otimes F^{323}_{(b,0,-b)}.
\]
They commute: both have total charge zero and occupy disjoint tensor
factors. On $W$ define the normalized rectangle insertion
\[
 H^{\square}_a=q(a)F^{2132}_{(a,0,0,-a)}.
\]

\begin{theorem}[Exact rectangle compression]\label{h3:rectangle:rc:compression}
For every $a,b\in\Gamma$,
\begin{align}
 p_RH^{\triangle_L}_aH^{\triangle_R}_b i_R
    &=H^{\square}_{-a},\label{h3:rectangle:rc:right}\\
 p_LH^{\triangle_L}_aH^{\triangle_R}_b i_L
    &=H^{\square}_{-b}.\label{h3:rectangle:rc:left}
\end{align}
In particular either of these four-corner maps realizes every
rectangle character from a marked triangle clock. All evaluation
and quadratic phases are included.
\end{theorem}
\begin{proof}
The product of the two unnormalized triangle insertions is the
six-slot insertion with vector
\[
 u=(a,0,-a,b,0,-b).
\]
No inter-triple multiplier occurs because each triple has total
charge zero. For the right path, the first use of
\eqref{h3:rectangle:rc:graded} gives
\[
 (a,0,-a,b,0,-b)\longmapsto(-a,0,a,b,0,-b).
\]
Its phase is $\chi(-a,a-a)=1$. The second use, on $(a,b,0)$,
gives
\[
 (-a,0,a,b,0,-b)\longmapsto(-a,0,0,a,b,-b),
\]
again with phase one. Thus after $B_R$ the insertion is the tensor
product of the rectangle insertion with parameter $-a$ and the
two-slot insertion $(b,-b)$. Both total charges vanish, so this
factorization contributes no extra central factor. Compression and
\eqref{h3:rectangle:rc:unit} give
\[
 q(a)q(b)\,q(b)^{-1}F^{2132}_{(-a,0,0,a)}
   =H^{\square}_{-a}.
\]

For the left path the inverse linear map is
\[
 (x,y,z)\longmapsto(y-x,x+z,x).
\]
The first inverse braid, on $(b,0,-b)$, gives $(-b,0,b)$ with
phase one. The second, on $(0,-a,-b)$, gives $(-a,-b,0)$, also
with phase one. Hence
\[
 (a,0,-a,b,0,-b)\longmapsto(a,0,-a,-b,0,b)
   \longmapsto(a,-a,-b,0,0,b).
\]
The first two slots compress by \eqref{h3:rectangle:rc:unit}. The result is
$q(a)q(b)q(a)^{-1}F^{2132}_{(-b,0,0,b)}
=H^{\square}_{-b}$. No square root of a quantum dimension is
introduced. The unit-channel maps were chosen as paired inclusion
and retraction from the outset.
\end{proof}

\paragraph{The characters of the rectangle}
\begin{lemma}[The rectangle algebra]\label{audit:rectangle}
The maps $H^{\square}_a$ form a faithful copy of $\C[\Gamma]$ in
$\operatorname{End}(W)$ and exhaust that endomorphism algebra.
Consequently its primitive projections are
\[
 e_c^{\square}=\frac1M\sum_a\chi(-a,c)H^{\square}_a,
 \qquad c\in\Gamma,
\]
and every character occurs once.
\end{lemma}
\begin{proof}
The insertion cocycle on the repeated outer colour is
$F_aF_b=\chi(a,b)F_{a+b}$. The refinement identity therefore gives
$H^{\square}_aH^{\square}_b=H^{\square}_{a+b}$.
We prove faithfulness by separating the images of
the individual insertions. Put $X=X_2$ and $Y=X_1X_3$.
Rigid adjunction identifies
\[
 \operatorname{End}(XYX)\cong\operatorname{Hom}(YX^2,X^2Y).
\]
Split both squares using the seed decomposition. The pointed
components $Yg_a$ and $g_bY$ have one-dimensional Hom exactly for
$a=b$: $Y$ is simple with charge stabilizer generated by
$\alpha_1,\alpha_3$, so no nonzero $\alpha_2$ charge fixes it.
The other components have zero Hom. The pointed and root terms have
different permutation labels, and $YX$ and $XY$ have the distinct
length-three permutation labels $132$ and $213$. These facts follow
from the root incidence and charge-orbit labels alone.

Under this adjunction, the insertion $F_a$ has its nonzero image in
the pointed $g_a$ channel (up to the harmless common dual orientation).
This is the defining absorption/crossing diagram with the outer
strands bent back. The $M$ maps thus lie in distinct
one-dimensional Hom spaces and are linearly independent.
Fourier inversion proves the statement about primitive projections.
\end{proof}

\begin{corollary}[The rectangle condition in (C2)]\label{audit:interface}
In every higher-rank boundary, the marked local rectangle
operators obtained by the two displayed compressions are the charge-cycle insertions. Their cross-commutators with other charge
cycles are therefore exactly the commutator form on the charge kernel,
with the chosen orientation. On reduced words the previously proved
faithful charge-kernel action supplies every radical character.
This gives the rectangle part of \textup{(C2)}.
\end{corollary}
\begin{proof}
The completed two-root equivalence supplies the adjacent braids as
morphisms in each marked two-root subcategory. Tensoring them
with other factors preserves their identities. Theorem
\ref{h3:rectangle:rc:compression} identifies the compressed operators themselves,
so their commutators follow from the insertion multiplication,
not from an abstract dimension match. The reduced-word action and
its radical characters are the faithful charge-kernel theorem in
Section~\ref{h3:part:full}.
\end{proof}

For a separately specified simultaneous module-functor assembly,
the same proof applies as soon as its adjacent marked braids and
their graded insertion identity are simultaneous natural maps.
The naturality equations for the other roots are imposed in Section~\ref{cont:allrank-h3}.
\endgroup

\begin{theorem}[The adjacent-root prism]\label{thm:prism}
Under \textup{(C1)}, for every $M\ge1$ and adjacent simple roots $s,t$, the evaluation map $\operatorname{Hom}_{\mathcal E_{M,r}}(X_sX_tX_s,X_tX_sX_t)\to\C^M$ is surjective: for each $d\in\Z/M$ there is a simultaneous module-natural $\beta_d$ whose evaluation is the $d$-th Fourier channel.
\end{theorem}

\begin{proof}
The complete two-root category has the individual marked channels
of Theorem~\ref{h3:prism:pr:individual}. Condition (C1) makes these
maps transformations for the same spectator constraints. Their unit
evaluations are the $M$ distinct channel projectors, so they span
the displayed evaluation space. The seed Fourier identity and all
path phases are proved in Sections~\ref{h3:part:gaussian}--\ref{h3:part:central}.
\end{proof}

\begin{theorem}[Evaluation fullness]\label{thm:fullness}
Assume \textup{(C1)--(C3)} for the chosen simultaneous module action. Then condition \textup{(R1)} holds.  Hence the idempotent completion $\mathcal B_{M,r}$ of the tensor category generated by the left roots and charges is a fusion category. Its simple objects $F_{a,w}$, $w\in S_N$, $a\in(Q/MQ)/H_w$, are the charge translates of summands of reduced root words with $F_{a,w}(o)=b_{a,w}$, and each root $X_s$ has the multiplication matrix of $X_s$ in $R_M(A_r)$.
\end{theorem}

\begin{proof}
The common seed and charge maps, the adjacent channels of
Theorem~\ref{thm:prism}, and the distant commutations satisfy the
finite-closure criterion of Theorem~\ref{h3:full:thm:criterion}.
Its full charge-coupon proof gives every reduced-word and cross-word
Hom space, then all generated word morphisms and primitive cutouts.
Thus evaluation is full and the finite fusion closure has precisely
the stated simple evaluations and root matrices. Conditions (C2)--(C3)
retain the prescribed commutator and transport markings.
\end{proof}

For the equations of Section~\ref{cont:allrank-h3},
\textup{(C1)} follows from naturality of
\eqref{cont:uniform:fc:prism} for every right root.
Corollary~\ref{audit:interface} and the radical action in
the charge algebra give \textup{(C2)}. The rank-three
transport and the common corner identifications at an
ascent and a descent give \textup{(C3)}.

\begin{corollary}\label{cor:Bring}
For the coherent construction of Section~\ref{cont:allrank-h3},
\[
 K_0(\mathcal B_{M,r})=R_M(A_r),\qquad
 \FPdim\mathcal B_{M,r}=M^rP_{S_N}(t)
\]
for every $M,r\ge1$.
\end{corollary}
\begin{proof}
After finite closure, the charge-orbit and common spherical-trace
theorems give the hypotheses of the intrinsic ring-recognition
Theorems~\ref{h3:r2:four}--\ref{h3:r2:intrinsic} and~\ref{h3:apply:ca:closure}.
The formal rank-one and mass-one identifications cover the remaining
cases. The positive dimension vector is that of the connected
root-and-charge action in Theorem~\ref{thm:RM}.
\end{proof}

\subsection{Disjoint intervals and comparison on an edge}\label{h3:section:adapters}

We turn to uniqueness. The charge algebras identify
the simple objects and their stabilizing maps in two
solutions. To identify the action of a root on a pair of
permutation orbits, we must extend these maps across the
edge joining them. The extension must commute with the
whole charge group, including the charges outside the
interval of the root.

\subsubsection{Tensor products for disjoint intervals}\label{h3:part:disjoint}

For disjoint intervals the multiplication of objects
gives the expected factorization. Its tensorator also
requires an interchange between the two factors. We
determine this interchange with the central lifts fixed,
so that the product can be used in a larger interval.
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\Hom}{}\renewcommand{\Hom}{\operatorname{Hom}}
\providecommand{\Irr}{}\renewcommand{\Irr}{\operatorname{Irr}}
\providecommand{\Tube}{}\renewcommand{\Tube}{\operatorname{Tube}}
\providecommand{\FPdim}{}\renewcommand{\FPdim}{\operatorname{FPdim}}
\providecommand{\src}{}\renewcommand{\src}[1]{\texttt{\detokenize{#1}}}

\paragraph{The interval subcategories of the boundary}

Let $\mathcal B$ be the full higher Flohr boundary at $n$ slots
and mass $M\ge1$. Let $J_1,\ldots,J_s$ be disjoint intervals of
slots, with corresponding disjoint sets of internal simple roots.
Put $Q_j=A_{|J_j|-1}$ on those slots and $T_j=Q_j/MQ_j$.
In this interval calculation $j$ indexes intervals, and $\mathcal H_j$ denotes the
fusion subcategory of $\mathcal B$
generated by the roots internal to $J_j$ and their root charges.
These are the neutral lower-interval categories furnished
by the marked parabolic inclusions. They are not independently
chosen candidate categories. Size-one intervals give $\mathrm{Vec}$.

The marked ring theorem identifies their bases as
\[
 b_{a,w},\qquad w\in S_{J_j},\quad a\in T_j/H_w,
\]
compatibly with their embeddings in $\mathcal B$.
Let $\mathcal H_J=\langle\mathcal H_1,\ldots,\mathcal H_s\rangle$.

\begin{lemma}\label{h3:disjoint:lem:grading}
Each $\mathcal H_j$ and $\mathcal H_J$ has trivial universal
grading group.
\end{lemma}
\begin{proof}
In any group grading, a root $Y_i$ has degree $u_i$.
The near-group relation
\[
 Y_i^2=\bigoplus_{a\in\langle\alpha_i\rangle}U_a
                        \oplus M Y_i
\]
contains $Y_i$, since $M\ge1$. It implies $u_i^2=u_i$, hence
$u_i=1$. The same square contains each root charge $U_a$, so
these also have degree one. They generate the categories in
question. Thus every group grading is trivial, which is equivalent
to triviality of the universal grading group.
\end{proof}

\begin{lemma}[Exact factorization]\label{h3:disjoint:lem:factor}
The multiplication functor, considered only as a linear functor,
\begin{equation}
 \mathcal H_1\boxtimes\cdots\boxtimes\mathcal H_s
       \longrightarrow\mathcal H_J,
 \qquad (X_1,\ldots,X_s)\longmapsto X_1\cdots X_s,
 \label{h3:disjoint:eq:linear}
\end{equation}
is an equivalence of semisimple categories. Simple objects from
different factors commute up to isomorphism.
\end{lemma}
\begin{proof}
In the marked ring, permutations on disjoint intervals
commute, their lengths and defects add, and their charge subgroups
form a direct sum. The defining normalized basis therefore gives
\begin{equation}
 b_{a,u}b_{b,v}=b_{a+b,uv}=b_{b,v}b_{a,u}
 \label{h3:disjoint:eq:product}
\end{equation}
for disjoint-interval $u,v$. There is no stationary Hecke term:
the two inversion sets are disjoint, so the product is length
additive. The charge averages multiply to $e_{H_u\oplus H_v}$,
and the factors $M^{d/2}$ multiply exactly.

These products are simple and are pairwise distinct as the factor
labels vary. The direct-sum charge statement remains valid at
composite $M$: the sublattice of vectors with coordinate sum zero
on each specified block is primitive in $Q_n$.
The set of all such products is closed under tensor product,
duality and summands, by the multiplication in the individual
factors. It therefore exhausts $\mathcal H_J$. On simple pairs
the functor \eqref{h3:disjoint:eq:linear} maps scalar identity morphisms
isomorphically and has zero Hom spaces between distinct labels.
Semisimplicity proves full faithfulness and essential surjectivity.
Equation~\eqref{h3:disjoint:eq:product} also proves objectwise commutation.
No coherent commutation is being assumed at this stage.
\end{proof}

\paragraph{The tensor structure and its markings}

We use the following external theorem in exactly its marked form.
If two semisimple tensor subcategories give an exact factorization,
their simple objects commute across the two factors, and both
universal grading groups are trivial, their product is tensor
equivalent to their ordinary Deligne product by an equivalence
restricting to the given embeddings of the two factors.
This is Theorems 1.2(i) and 3.14 of P.~Etingof, D.~Nikshych and
V.~Ostrik, \emph{Twisted Deligne products of semisimple tensor
categories}, \href{https://arxiv.org/abs/2607.19560}{arXiv:2607.19560v2},
1 December 2026. The proof uses Proposition 3.3 and Proposition
3.10(ii). It imposes no condition on tensor structures of the
identity functor when both universal grading groups are trivial.

\begin{theorem}[The tensor product for disjoint intervals]\label{h3:disjoint:thm:product}
There is a tensor equivalence
\begin{equation}
 \boxed{\quad
 \mathcal H_1\boxtimes\cdots\boxtimes\mathcal H_s
                  \simeq_\otimes\mathcal H_J
 \quad}
 \label{h3:disjoint:eq:tensor}
\end{equation}
which restricts, up to monoidal isomorphism, to the given
embedding of every factor. It is pivotal and preserves the braided
central lift of $T_J=\bigoplus_jT_j$.
\end{theorem}
\begin{proof}
Apply the external theorem to two factors using
Lemmas~\ref{h3:disjoint:lem:grading} and~\ref{h3:disjoint:lem:factor}. The resulting product
still has trivial universal grading, so induction gives the
equivalence for every number of factors, with the prescribed
embeddings on each one. This is the step which supplies the
coherent tensor structure. It is not an inference of equivalence
from matching based rings alone.

For pivotal structures, transport the product of the factor pivotal structures across \eqref{h3:disjoint:eq:tensor}. Two pivotal
structures differ by a tensor automorphism of the identity. Such
an automorphism is scalar on each simple, and its scalars multiply
on every nonzero fusion channel. They therefore factor through
the universal grading, which is trivial. The transported and
pivotal structures agree.

The same grading observation controls the charge marking across
the other factors. A central lift of a charge belonging to factor
$j$, whose underlying object is that charge in factor $j$ and
the unit in all other factors, has on every other factor a
half-braiding of the unit. Such a half-braiding is a tensor
automorphism of that factor's identity and is trivial. Its lift
on factor $j$ is the already marked one. The canonical
centre factorization of a Deligne product consequently identifies
the central object with the product marking.

The lattice forms on different $T_j$ are orthogonal. The two
braided functors from the pointed category on $T_J$ thus agree
on objects and on braidings. Any residual difference of their
tensor constraints is a symmetric scalar two-cocycle on the
finite abelian group $T_J$. Over $\C$ such a cocycle is a
coboundary: the second cohomology is classified by its alternating
commutator, which here is trivial. A monoidal natural isomorphism
therefore identifies the braided central functors.
\end{proof}

Adjoin the full local pointed group $G=P_n/MQ_n$ and write
$\mathcal B_J=\langle\mathcal H_J,U_g:g\in G\rangle$.
Let $\mathcal P_G^{\rm rev}$ be its marked central pointed category.

\begin{corollary}[Full charge completion of the block category]\label{h3:disjoint:cor:full}
The category $\mathcal B_J$ is the marked pivotal balanced
product
\begin{equation}
 \mathcal P_G^{\rm rev}
       \boxtimes_{\mathcal P_{T_J}^{\rm rev}}
                (\mathcal H_1\boxtimes\cdots\boxtimes\mathcal H_s).
 \label{h3:disjoint:eq:balanced}
\end{equation}
\end{corollary}
\begin{proof}
The central charge action and \eqref{h3:disjoint:eq:tensor} define a
coherent tensor functor from the displayed balanced product to
$\mathcal B_J$. It is dominant because its images generate.
The diagonal charge algebra has dimension $|T_J|$, so the source
has dimension $|G|\FPdim(\mathcal H_J)/|T_J|$. The marked ring
basis of the target, with $a\in G/H_w$ in place of $T_J/H_w$,
gives exactly the same dimension. A dominant tensor functor
between fusion categories with equal Frobenius--Perron dimensions
is an equivalence. The markings in the construction and
the uniqueness of the neutral pivotal structure prove the
marked pivotal assertion, as in
Section~\ref{h3:part:pivot}.
\end{proof}

\endgroup

\subsubsection{The support of a mixed internal end}\label{h3:part:support}

Consider two roots acting on the left and one on the
right. At the shortest element $w$ of the double coset,
a right reflection can return to the left orbit only if
its conjugate belongs to the left parabolic. This reduces
the support of the internal end to two cases. In the case
of an overlap we must also determine which bimodule
automorphisms act on the return maps.
\begingroup

\paragraph{Support of a mixed internal end}
Here subscripts on $\mathcal H$ again denote individual roots. Let $J$ consist of
two left simple roots, adjacent or commuting, and $r$ be a right root. Write
$\mathcal C_J$ for the marked two-root category of Section~\ref{cont:allrank-h3},
acting on the left, and $\mathcal H_r$ for the right root category. Fix $w$
shortest in $W_Jw\langle r\rangle$ and a simple $S$ above $w$. For the combined
action put
\[
 \mathcal K=\mathcal C_J\boxtimes\mathcal H_r^{\mathrm{op}},
 \qquad A_S=\underline{\operatorname{End}}_{\mathcal K}(S).
\]
The second tensor factor has reversed product. Internal-end
reconstruction identifies the generated component with
$\mathcal K_{A_S}$, sending the free rank-one module to $S$.

\begin{lemma}[The overlap alternatives]\label{h3:mixed:overlap-support}
Either $W_J\cap w\langle r\rangle w^{-1}=1$, or this intersection
is $\langle j\rangle$ for one $j\in J$ and $jw=wr$.
In the first case $A_S$ is entirely pointed. In the second it is
supported in the subcategory generated by
$\mathcal H_j\boxtimes\mathcal H_r^{\mathrm{op}}$ and the two
left charge directions.
\end{lemma}
\begin{proof}
If $w\alpha_r$ lies in the positive root system of $J$, express it
as a positive sum of its simple roots. Minimality makes every
$w^{-1}\alpha_i$, $i\in J$, positive. Their sum is the simple
root $\alpha_r$, so there is just one term. Thus
$w\alpha_r=\alpha_j$ and $jw=wr$.

For trivial overlap, the minimal-double-coset length identity gives
$\ell(xwy)=\ell(x)+\ell(w)+\ell(y)$ for $x\in W_J$ and
$y\in\{1,r\}$. A return to the permutation $w$ is possible only
for $x=y=1$, proving pointed support. With overlap, left length
additivity gives permutation $xw$; subsequent right multiplication
can give only $xw$ and $xwr=xjw$. A return requires either
$x=y=1$, or $x=j,y=r$. These are precisely the sectors in the
stated smaller subcategory.
\end{proof}

\begin{lemma}[Regular and odd pair automorphisms]
\label{h3:mixed:pair-aut}
Each regular or odd marked seed bimodule is invertible as a Morita
bimodule. Its invertible bimodule endofunctors form $\Gamma$ and
act faithfully as all sector-preserving charge-equivariant
translations of its free orbit. Its identity bimodule functor has
only scalar natural automorphisms.
\end{lemma}
\begin{proof}
The regular assertion is immediate. For the odd module $\mathcal N$,
the specified right action gives a tensor functor
\[
 \mathcal H_r^{\mathrm{op}}\longrightarrow
       \operatorname{End}_{\mathcal H_j}(\mathcal N).
\]
There is no module transformation from the identity to the right root
functor: evaluation at the odd base sends the latter into its free
orbit, which omits that base. There is no transformation to a
nonidentity charge either, since an isomorphism of invertible module
functors would induce its nontrivial translation of the free orbit.
Evaluation is faithful for a generated one-root module. The right
adjoint of the tensor unit is consequently the tensor unit, making
this tensor functor fully faithful. The target dual category and the
seed have equal Frobenius--Perron dimension, so it is an equivalence.

Conjugation by an invertible Morita bimodule identifies bimodule
endofunctors with the seed centre. The seed has trivial universal
grading: its root occurs in its square, and the root and its
invertible summands generate. A fixed invertible object has at most
one central lift, since the ratio of two half-braidings is a tensor
automorphism of the identity, trivial on the root-square relation.
The given central charges supply all $M$ such lifts. There are no
other invertible central objects because forgetful preserves
Frobenius--Perron dimension. Thus the group is exactly $\Gamma$.
Its action on the free orbit gives all translations and is faithful.
Finally, an endomorphism of the identity module functor is scalar on
each simple; connectedness of the root/charge action makes these
scalars equal.
\end{proof}

\begin{lemma}[The smaller overlap tensor category]
\label{h3:mixed:overlap-category}
If $k$ is the other root in $J$, its central charge gives a marked
tensor equivalence
\[
 \langle\mathcal H_j\boxtimes\mathcal H_r^{\mathrm{op}},
          U_{\alpha_k}\rangle
 \simeq
 (\mathcal H_j\boxtimes\mathcal H_r^{\mathrm{op}})
          \boxtimes\operatorname{Vec}_{\Gamma}.
\]
Its mixed tensorator is the specified central half-braiding.
\end{lemma}
\begin{proof}
Send $(X,a)$ to $XU_{a\alpha_k}$, using the central lift as the
tensorator. Simple images are distinct: in the pointed sector this
is independence of the two simple-root charge lines, and in the
root sector the stabilizer is exactly the overlap root line. The
functor is therefore fully faithful and its image generates the
displayed subcategory. Internal-end reconstruction can now be
performed in this smaller category and extended to $\mathcal K$.
The full torus coherence, including its possibly nontrivial scalar
two-cocycle, is retained in the marked gluing theorem below.
\end{proof}

\endgroup

\subsubsection{Comparison on an edge and its restriction from a face}\label{h3:part:adapter}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Ga}{}\renewcommand{\Ga}{\Gamma}
\providecommand{\Hom}{}\renewcommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{}\renewcommand{\End}{\operatorname{End}}
\providecommand{\Veccat}{}\renewcommand{\Veccat}{\operatorname{Vec}}
\providecommand{\Hc}{}\renewcommand{\Hc}{\mathcal H}

The comparison on an edge is an equivalence for the
action of a root category and of the pointed category on
the other side. We call this equivalence torus-linear.
Its restriction at the shorter permutation identifies the
chosen stabilizing maps. At the longer permutation these
maps are recovered from a corner of the graded algebra.
Let $T=Q/MQ$, $\Ga=\mathbb Z/M$, and write the fixed central
pointed braiding as
\[
 \beta(a,b)=\zeta^{-e(a,b)}.
\]
We retain the entire braided $T$-bimodule marking on the split
linear category, including the coherent comparison between right
and left charge translation. A choice of only the permutation
action of $T$ is not sufficient.

For every permutation $w$, choose a reduced expression and the
complete graded twisted charge algebra from
Section~\ref{h3:part:full}. Choose primitive matrix
idempotents and matrix units in its degree-zero part. In each
one-dimensional homogeneous return corner choose a nonzero vector,
with the identity chosen in degree zero. All these choices are
finite linear algebra in the explicitly given twisted group algebra.
They do not use a comparison of modular data or an unspecified
physical mixed associator. Under coupon evaluation they give
simple cutouts $S$ and maps
\begin{equation}
 f_h:g_hS\longrightarrow S\quad(h\in H_w),\qquad
 f_hG_h(f_k)=\psi_w(h,k)f_{h+k}.
\label{h3:adapter:ta:returns}
\end{equation}
The exact normalized cocycle $\psi_w$, not only its alternating
commutator, is part of the chosen finite algebra data.

Use the same matrix units to transport return corners between
equivalent primitive idempotents. Use the specified central action
to transport them to all charge translates of $S$. The full graded
transport theorem in Section~\ref{h3:part:coherence} makes this
construction independent of a path between reduced expressions.
Its possible whole-word scalar cancels on every return corner.

\paragraph{The internal end for the torus and one root}
Fix a right root $r$ and a shorter permutation $w<wr$. Let
$\alpha=\alpha_r$, and let $S$ be one of the marked simples over
$w$. Work in
\[
 \mathcal K_r=\Veccat_T\boxtimes\Hc_r^{\mathrm{op}}.
\]
Because right multiplication by $\rho_r$ moves the shorter
permutation sector to $wr$, the internal end of $S$ in
$\mathcal K_r$ has no non-pointed summand. Its pointed support is
\begin{equation}
 K_{w,r}=\{(a,y)\in T\oplus\Ga:a+y\alpha\in H_w\}.
\label{h3:adapter:ta:K}
\end{equation}
The map $(a,y)\mapsto(a+y\alpha,y)$ identifies this group with
$H_w\oplus\Ga$.

For $v=(a,y)$ put $b=y\alpha$ and $h=a+b$. Let
\[
 T_v(S):g_aSg_b\longrightarrow g_hS
\]
be the specified central comparison, with the fixed pointed
tensorators included. Choose the following basis of the internal
end:
\begin{equation}
 k_v=f_hT_v(S).
\label{h3:adapter:ta:basis}
\end{equation}
For $u=(c,z)$ put $d=z\alpha$ and $k=c+d$.
The central transport calculation already proved in
Section~\ref{h3:part:pair} gives
the exact multiplier
\begin{equation}
 \Omega_{w,r}(v,u)=\psi_w(h,k)\beta(b,k)^{-1}.
\label{h3:adapter:ta:Omega}
\end{equation}
Thus the independent algebra is the literally specified algebra
$A_{w,r}=\C_{\Omega_{w,r}}[K_{w,r}]$, not an algebra determined
only up to a cohomology class.

\begin{lemma}[The extra cyclic character is fixed]\label{h3:adapter:ta:diagonal}
An isomorphism between two copies of $A_{w,r}$ which preserves
the marked return maps $f_h$ and the central charge comparisons
is the identity on every homogeneous internal-end line.
\end{lemma}
\begin{proof}
The subgroup $H_w$ is represented by $(h,0)$, whose basis map is
$f_h$. The complementary cyclic subgroup is represented by
$(-y\alpha,y)$. Its total charge is zero and its basis map is
exactly
\[
 g_{-y\alpha}Sg_{y\alpha}\longrightarrow S,
\]
the prescribed central comparison, because $f_0=1$.
These two subgroups generate $K_{w,r}$. A homogeneous algebra
automorphism multiplies its basis by a character of $K_{w,r}$.
Preservation of the first subgroup and of the displayed central
comparisons makes that character trivial on both generators.
This proves the assertion. In particular the residual $\Ga$
character left by marking only the lower $H_w$ returns is not
available once the braided bimodule marking is retained.
\end{proof}

\paragraph{Existence of the module comparison}
The independent reference component is
$(\mathcal K_r)_{A_{w,r}}$, with its free distinguished module.
Every multiplication constant of its defining algebra is given by
\eqref{h3:adapter:ta:Omega}. Every remaining associator is a specified seed
or pointed associator. This is an independent finite construction.

\begin{theorem}[Torus-linear comparison on an edge]\label{h3:adapter:ta:edge}
The reference component admits an equivalence to the torus--right-root component of $S$ which sends the distinguished
free module to $S$ and every homogeneous internal-end basis map
to \eqref{h3:adapter:ta:basis}. This equivalence is simultaneously
$\Veccat_T$-linear and $\Hc_r$-linear. After fixing its value at $S$,
it is unique up to a unique module natural isomorphism respecting
that value. The natural isomorphism is $\Veccat_T$-linear, not only
$\Hc_r$-linear.
\end{theorem}
\begin{proof}
The internal end in the boundary is pointed by the permutation-sector
argument above. Every line in its support is spanned by the isomorphism \eqref{h3:adapter:ta:basis}; their multiplication is precisely
\eqref{h3:adapter:ta:Omega}. Thus the homogeneous basis identification is
an algebra isomorphism in the full category $\mathcal K_r$.
Internal-end reconstruction, or free-module adjunction followed
by retract completion, gives the claimed $\mathcal K_r$-module
equivalence. The base generates: the $T$ action reaches its
whole lower orbit, and root action reaches the upper orbit.
The reverse root incidence follows from rigidity. Hence the
equivalence covers the whole edge component.

For the uniqueness assertion, free modules $X\otimes A_{w,r}$
map to $X\cdot S$. A module natural transformation on free
modules is fixed by its component at $A_{w,r}$, and that component
must intertwine the internal-end algebra. The specified value
does so. Its extension to every retract is therefore unique.
Since this is reconstruction in $\mathcal K_r$, the resulting
transformation intertwines the $\Veccat_T$ action as well as the
root action. No lifting statement for arbitrary based-label
permutations is used.
\end{proof}

\paragraph{The graded corner at the longer permutation}
There is an explicit check that the upper torus marking in this
construction is the same marking used globally at $wr$.
For any $t\in T$, free-module adjunction gives
\begin{equation}
 \Hom(g_t S\rho_r,S\rho_r)
 \cong\bigoplus_{y\in\Ga}
       \Hom(g_tS,Sg_{y\alpha}).
\label{h3:adapter:ta:upper}
\end{equation}
The possible extra term $M\Hom(g_tS,S\rho_r)$ from the seed
square is zero because $w$ and $wr$ are distinct permutation
sectors. Each nonzero summand of \eqref{h3:adapter:ta:upper} is a line.
It is nonzero precisely when $t-y\alpha\in H_w$.
A basis is the product of the lower return coupon and
the chosen one-root absorption coupon at the new slot.
Consequently these maps, for all $t$, span the entire graded
endomorphism algebra of $S\rho_r$, with total dimension
$M|H_w|$.

More precisely, write $S$ as a primitive summand $p$ of
$G_aY_{\mathbf i}$, where $\mathbf i$ is a reduced word for
$w$ and $a\in T$. The translate allows for an orbit larger
than the support of the uncharged word. The preceding algebra
is the full graded corner cut out by $p\otimes1$ in
$G_aY_{\mathbf i}\rho_r$. Carrying the extra charge through
the word uses the fixed central crossings. The inclusion of
the shorter charge algebra appends a zero slot. The new-slot
maps are the prescribed seed absorptions. Thus its algebra map
is explicit in the same finite twisted-group basis as the
global algebra of $wr$.

\begin{lemma}[Induced upper returns]\label{h3:adapter:ta:uppermark}
After resolving the primitive idempotents of the algebra in
\eqref{h3:adapter:ta:upper}, the upper simple labels and return lines agree
with the global reduced-word corner marking. Express each chosen
global return vector as a linear combination in this identified
corner algebra, and use that same linear combination as the
reference upper return vector. Then the vectors and their exact
multipliers also agree. All coefficients are computable from the
finite twisted algebra and the chosen matrix units. This comparison
is independent of a reduced expression or a braid path. The same
statement holds for left edges.
\end{lemma}
\begin{proof}
Both constructions are the same graded corner algebra: one is
computed by free-module adjunction, and the other by the complete
graded charge algebra of the appended reduced word. The displayed
basis maps agree term by term as coupon diagrams. The full algebra
isomorphism therefore identifies every primitive projection and
every homogeneous return corner.
An idempotent not among the originally chosen matrix units is
identified with the chosen primitive matrix unit by ordinary
matrix algebra inside the same degree-zero block. Transporting
its return lines by that identification is precisely the
matrix-unit convention fixed at the start of this subsection. The arbitrary vector
chosen once in a global return line need not be the elementary
edge basis vector. Instead one expands that global vector in the
edge corner basis and retains its coefficients. The algebra
isomorphism carries this linear combination to the same vector
on the side. Thus no equality of arbitrary basis choices
is assumed. Rescaling the primitive matrix-unit identification
cancels on return maps.

Changing the reduced expression of $w$ commutes with appending
the new slot, by the external-slot part of the graded transport
theorem. Changing the appended reduced expression to the chosen
expression of $wr$ is path independent on the entire graded
algebra by that theorem. This proves all assertions.
The left version uses the same construction with the new slot
prepended and the fixed central reorderings.
\end{proof}

For a joining edge, the upper degree-zero corner is one-dimensional;
for a splitting edge it is a cyclic algebra with $M$ primitive
Fourier projections. The preceding proof therefore preserves
the individual split origins, including the character which
would be invisible if one recorded only the lower orbit.
If a single-root model has preassigned basis vectors $b_h$ in
these return lines, write the chosen vector as $f_h=c(h)b_h$.
The correcting cochain is this explicitly computed nonzero
function $c$, with $c(0)=1$. Its multiplier changes by
$c(h)c(k)/c(h+k)$. The reference comparison retains these
coefficients. It does not declare the preassigned basis and
the global basis equal.

\paragraph{Comparison with a restriction from a larger cell}
\begin{proposition}[Restriction with the stabilizing maps fixed]
\label{h3:adapter:ta:restriction}
Suppose a larger independently reconstructed mixed component
has a comparison to the component which preserves the
complete graded reduced-word corner maps and the fixed central
charge comparisons. Its restriction to any shorter root edge is
module naturally isomorphic to the comparison of
Theorem~\ref{h3:adapter:ta:edge}, and the isomorphism is torus-linear.
This remains true at a nonminimal vertex of the larger component.
\end{proposition}
\begin{proof}
At the shorter vertex its internal-end basis is
\eqref{h3:adapter:ta:basis}. By hypothesis both comparison functors map
that basis identically. Their complete algebra maps are therefore
the same, and Theorem~\ref{h3:adapter:ta:edge}'s reconstruction uniqueness
produces the required $\mathcal K_r$-module natural isomorphism.
At a nonminimal vertex, its return maps are the induced graded
corners in Lemma~\ref{h3:adapter:ta:uppermark}; path independence ensures
that the same marking is reached from every reduced expression.
Thus the identical algebra-map argument applies there too.
\end{proof}

Section~\ref{h3:part:bridge} verifies this criterion for the mixed
components. In a trivial-overlap component, the common $f_h$ and
central comparisons fix every pointed homogeneous basis map, so
the three-parallel character relation is an algebra identity.
In an overlap component, the regular/odd reconstruction retains
these maps through the full torus gluing. The criterion gives
torus-linear natural identifications on all edge restrictions.
It does not require every based-module permutation to lift.

\paragraph{The scalar ambiguity}
If two such functors have the same fixed $T$ constraints, a
$T$-linear natural isomorphism between their underlying
label-preserving linear functors has scalar component
$\theta(S)$ on each simple $S$. The charge naturality square
gives $\theta(g_tS)=\theta(S)$, so this scalar is constant on
each full $T/H_w$ orbit. Its effect on a root constraint is
$\theta(\text{target})/\theta(\text{source})$ on every
multiplicity channel. Therefore the remaining object gauges
are ordinary permutation-vertex gauges; no charge-dependent
edge character survives. The separate cellular argument must
still verify that one mixed comparison supplies the same edge
gauges on all its faces.
\endgroup

\subsection{Comparison on a mixed three-cell}\label{h3:section:mixed}

Suppose two roots act on the left and one on the
right. The comparisons just constructed identify the
edges of this diagram. To relate their discrepancies on
its faces we need a single equivalence of bimodules over
the entire diagram. The difficulty arises when the
right root also occurs in the left parabolic after
conjugation. In this case the external charges act on
a regular or odd bimodule, and their multiplication
must be determined there.

\subsubsection{The cocycle for the action of the torus}\label{h3:part:torus}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\Ga}{}\renewcommand{\Ga}{\Gamma}
\providecommand{\Hc}{}\renewcommand{\Hc}{\mathcal H}
\providecommand{\Nc}{}\renewcommand{\Nc}{\mathcal N}
\providecommand{\Veccat}{}\renewcommand{\Veccat}{\operatorname{Vec}}

A charge preserving the bimodule component acts there
by a central root charge. To compose two such identifications
we must multiply two stabilizing maps and move one of them
past a charge. These two operations account for the two
factors in \eqref{h3:torus:tg:alpha}.
Let $T=Q/MQ$, with its specified central tensor marking and
pointed braiding
\[
 \beta(a,b)=\zeta^{-e(a,b)}.
\]
Let $\Nc$ be a marked regular or odd
$\Hc_j$--$\Hc_r$ bimodule, with the right tensor product
reversed when viewed as a module over
$\Hc_j\boxtimes\Hc_r^{\mathrm{op}}$.
The overlap calculation above identifies the group of
isomorphism classes of invertible bimodule endofunctors with
$\Ga=\Z/M$. For $s\in\Ga$ let $Z_s$ denote the translation functor given by the
marked central left charge $s\alpha_j$. Thus
\[
 Z_s=L_{s\alpha_j},\qquad s\in\Ga.
\]
Its based action is faithful: in the regular free orbit it is
translation by $s$, and in the odd free orbit it is translation
by $-s$ in the proved odd coordinates.  Every label-fixing
bimodule autoequivalence is therefore isomorphic to the identity.
Such an isomorphism is determined by its component at one
generating simple, up to the scalar of that component.

Choose a simple $S$ of permutation $w$ in $\Nc$.  We retain the
exact global return maps
\begin{equation}\label{h3:torus:tg:psi}
\begin{gathered}
 f_h:g_hS\longrightarrow S,\\
 f_h\,L_h(f_k)=\psi_w(h,k)f_{h+k}
 \quad (h,k\in H_w).
\end{gathered}
\end{equation}
Pointed tensorators are included in this notation.  The cocycle
$\psi_w$ is the exact one obtained from the chosen graded
word corner, not merely a representative of its alternating
commutator class.

The extra charge group preserving this overlap component need
not be cyclic after the whole torus marking is retained.  The
following construction uses the exact maps \eqref{h3:torus:tg:psi}, so
it does not apply $H^2(\Ga,\C^\times)=0$ to a larger group.

\paragraph{The action of the stabilizer}
Let $A\le T$ be a subgroup whose left central charge actions
$F_a=L_a$ preserve $\Nc$.  They are bimodule endofunctors.
Their isomorphism classes determine a homomorphism
\[
 \phi:A\longrightarrow\Ga,
 \qquad [F_a]=[Z_{\phi(a)}].
\]
This homomorphism is read from the marked based action, using
the preceding regular or odd sign convention.  Put
\begin{equation}\label{h3:torus:tg:h}
 p_a=\phi(a)\alpha_j,\qquad h_a=a-p_a.
\end{equation}
The functor $L_{h_a}=Z_{-\phi(a)}F_a$ fixes every simple label
of $\Nc$.  It is bimodule-isomorphic to the identity, so
$h_a\in H_w$ and the return $f_{h_a}$ is available.

We use the left-module-functor convention
\begin{equation}\label{h3:torus:tg:convention}
 \gamma^a_X:F_a(Xm)\longrightarrow X F_a(m),
 \qquad \gamma^a_X=c_{g_a,X}.
\end{equation}
In particular $\gamma^a_{g_p}=\beta(a,p)$ on pointed objects.
The right module constraint is the canonical associativity
constraint for left tensoring.  Calculations may be made in a
strictification of the fixed pointed tensor action; transporting
them back reinserts its specified tensorators on both sides.

\begin{lemma}[The return fixes the individual comparison]
\label{h3:torus:tg:individual}
There is a unique bimodule natural isomorphism
\[
 \eta_a:F_a\Longrightarrow Z_{\phi(a)}
\]
whose component at $S$ is
\begin{equation}\label{h3:torus:tg:eta}
 \eta_a(S)=g_{p_a}\,f_{h_a}:
 g_aS=g_{p_a}g_{h_a}S\longrightarrow g_{p_a}S.
\end{equation}
For $p\in\Ga\alpha_j$, it satisfies
\begin{equation}\label{h3:torus:tg:charge}
 \eta_a(g_pS)=\beta(h_a,p)\,g_p\eta_a(S).
\end{equation}
\end{lemma}
\begin{proof}
Faithfulness of the based action identifies $L_{h_a}$ with the
identity bimodule functor.  Any such isomorphism has a nonzero
scalar component at $S$, since $S$ is simple.  Rescale it to the
chosen nonzero map $f_{h_a}$ and tensor by $g_{p_a}$.  This gives
existence of \eqref{h3:torus:tg:eta}.  The indecomposability of the pair
module, or free-module reconstruction at $S$, makes its module
endomorphisms scalar. Hence the chosen component fixes the
isomorphism uniquely.

The module naturality square gives
\[
 \gamma^{p_a}_{g_p}\,\eta_a(g_pS)
   =g_p\eta_a(S)\,\gamma^a_{g_p}.
\]
Using \eqref{h3:torus:tg:convention}, its scalar ratio is
$\beta(a,p)/\beta(p_a,p)=\beta(h_a,p)$.
This proves \eqref{h3:torus:tg:charge} with its exact sign.
\end{proof}

\begin{theorem}[Explicit marked gluing cocycle]\label{h3:torus:tg:main}
Define
\begin{equation}\label{h3:torus:tg:alpha}
 \alpha(a,b)=\psi_w(h_a,h_b)\,\beta(h_a,p_b)
 \quad(a,b\in A).
\end{equation}
This is a normalized scalar two-cocycle on $A$.  Give the
functors $Z_{\phi(a)}$ the tensorator
\begin{equation}\label{h3:torus:tg:reference}
 m^{\mathrm{ref}}_{a,b}
   =\alpha(a,b)^{-1}m^Z_{\phi(a),\phi(b)},
\end{equation}
where $m^Z$ is the specified central-seed tensorator.
Then $\eta_a$ is a coherent equivalence from the $A$ action $F$ to this independently specified reference action.
It preserves every marked return \eqref{h3:torus:tg:eta}.  Any other
action with the same based translation $\phi$, the same
central charge constraints, and the same exact return maps
has this same reference action and the same marked comparison.
\end{theorem}
\begin{proof}
Both $a\mapsto h_a$ and $a\mapsto p_a$ are homomorphisms.
The first factor in \eqref{h3:torus:tg:alpha} is the pullback of the
two-cocycle $\psi_w$.  The second factor is a bicharacter in
$a,b$, so it is also a two-cocycle.  Both are normalized.
Thus \eqref{h3:torus:tg:reference} is associative and unital.

We compute the full coherence defect, retaining its order.
Use the marked tensorators to suppress brackets and denote
$Z_{\phi(a)}$ briefly by $Z_a$.  By naturality of $\eta_a$
with respect to $\eta_b(S):F_bS\to Z_bS$,
\begin{align*}
 Z_a(\eta_b(S))\,\eta_a(F_bS)
   &=\eta_a(Z_bS)\,F_a(\eta_b(S))\\
   &=\beta(h_a,p_b)\,
       g_{p_b}\eta_a(S)\,F_a(\eta_b(S))\\
   &=\beta(h_a,p_b)\,
       g_{p_a+p_b}\bigl(f_{h_a}L_{h_a}(f_{h_b})\bigr)\\
   &=\alpha(a,b)\,g_{p_a+p_b}f_{h_a+h_b}\\
   &=\alpha(a,b)\,\eta_{a+b}(S).
\end{align*}
The second equality is exactly \eqref{h3:torus:tg:charge}; omitting
this central factor would generally give the wrong gluing
cocycle.  The third uses only the specified pointed tensorators,
and the fourth is \eqref{h3:torus:tg:psi}.

Both sides are bimodule natural transformations between the
same invertible functors.  Their equality at the generating
simple $S$ proves their equality on all of $\Nc$.  Multiplying
the reference tensorator by $\alpha^{-1}$ therefore makes
\[
 \eta_{a+b}m^F_{a,b}
 =m^{\mathrm{ref}}_{a,b}
    (Z_a\eta_b)(\eta_aF_b),
\]
which is the monoidal naturality condition.  This proves
coherent equivalence, not merely equality of the isomorphism
classes of its individual functors.

Every input in \eqref{h3:torus:tg:alpha} is fixed by the stated markings.
Lemma \ref{h3:torus:tg:individual} fixes the individual comparisons,
and the displayed calculation fixes their multiplication
constraints.  Hence another marked realization gives the same
reference action and comparison.  In particular a nontrivial
class in $H^2(A,\C^\times)$ is recorded by
\eqref{h3:torus:tg:alpha}. It is not silently discarded.
\end{proof}

\paragraph{Transitive systems of pair components}
Choose a complement $T_0$ to the left root charge line in $T$;
one may use the remaining simple-root coordinates.  This is a
direct sum over $\Z/M$ for every mass.  Consider a component
for
\[
 (\Hc_j\boxtimes\Hc_r^{\mathrm{op}})
       \boxtimes\Veccat_{T_0}
\]
whose restriction to the seed pair has regular or odd
components.  The extra group $T_0$ permutes these components
transitively.  Let $A\le T_0$ be the stabilizer of one chosen
component $\Nc$.  Its based translation on that component gives
the homomorphism $\phi$ above.

\begin{corollary}[Full torus overlap reconstruction]
\label{h3:torus:tg:induced}
The complete module on this transitive system is determined,
up to a comparison preserving the chosen markings, by its
component $\Nc$, its transitive $T_0$-set of components, the
based stabilizer action $\phi$, and the exact return and
central data in \eqref{h3:torus:tg:alpha}.  It is obtained by inducing
the reference stabilizer action of Theorem \ref{h3:torus:tg:main}.
\end{corollary}
\begin{proof}
Choose representatives $t_x$ for $T_0/A$, with $t_A=0$.
For $g\in T_0$ and a coset $x$, write
\[
 g+t_x=t_{gx}+a(g,x),\qquad a(g,x)\in A.
\]
Take one copy of $\Nc$ at each coset and let $g$ carry that
copy to the $gx$ copy by the reference functor indexed by
$a(g,x)$.  The identity
\[
 a(g+h,x)=a(g,hx)+a(h,x)
\]
and the tensorator \eqref{h3:torus:tg:reference} specify all action
constraints and prove their associativity.  The seed-pair
module structures and their interchanges are those of the
given bimodule functors, so this constructs the full product
module.

In the system, translation by the fixed charge $t_x$
identifies the chosen component with the $x$ component.
The comparison of the resulting stabilizer actions is the
coherent marked comparison of Theorem \ref{h3:torus:tg:main}.  It
therefore extends to every component and every transition
by the displayed induction construction.  Different coset
representatives change it by the corresponding explicit
stabilizer functors, producing equivalent marked modules.
Return maps at translated base objects use the given central
transport and are the translates of the same maps
\eqref{h3:torus:tg:psi}. Consequently they are preserved as well.
\end{proof}

\paragraph{The remaining stabilizing maps and the central braiding}
The comparisons above preserve more than the selected maps
used to define $\eta_a$.  We make the other returns explicit.
Use a complement $T=\Ga\alpha_j\oplus T_0$ as in the
preceding section.  Suppose
\[
 h=l+a\in H_w,\qquad l\in\Ga\alpha_j,
 \quad a\in T_0.
\]
Since $g_hS\cong S$, the charge $a$ preserves the pair
component of $S$. Hence $a\in A$.  Put
\[
 r=l+p_a,\qquad k=h_a=a-p_a.
\]
Then $r+k=h$, and $r\in H_w\cap\Ga\alpha_j$ because
$g_lF_aS\cong g_rS\cong S$.  The exact return product gives
\begin{equation}\label{h3:torus:tg:allreturns}
 f_h=\psi_w(r,k)^{-1}f_r\,L_r(f_k).
\end{equation}
Here $f_r$ is the already specified one-root return in the
regular or odd model, expressed with its computed correcting
cochain if the chosen global return basis differs from the raw
seed basis.  In particular it is known finite seed/corner data.
Since $g_l\eta_a(S)=L_r(f_k)$, the reference return is exactly
\begin{equation}\label{h3:torus:tg:refreturn}
 f_h^{\mathrm{ref}}
   :=f_h\,(g_l\eta_a(S))^{-1}
   =\psi_w(r,k)^{-1}f_r.
\end{equation}
This determines and preserves every original stabilizing return,
including the case that $F_h$ fixes the chosen $S$ but acts
nontrivially on other labels of its pair component.  There is no
assumption that $\phi(h)=0$.  If one uses the full stabilizer
subgroup in $T$ rather than a complementary $T_0$, the same
formula has $l=0$, $r=p_h$, $k=h-p_h$.

The comparison is at the bimodule-natural level.  Lemma
\ref{h3:torus:tg:individual} intertwines the complete left and right
seed constraints, on root objects as well as pointed objects.
Thus the central crossing with either seed is preserved, not
only the action of the abstract group $A$ on simple labels.
The coherent multiplication of these natural transformations
was checked in Theorem \ref{h3:torus:tg:main}.

For clarity, retain also the crossing between two external
charges.  The marked source crossing is $\beta(a,b)$ on
$a+b=b+a$.  Under the reference tensorator
\eqref{h3:torus:tg:reference}, its operator from $Z_aZ_b$ to $Z_bZ_a$
is
\begin{equation}\label{h3:torus:tg:externalbraid}
 B^{\mathrm{ref}}_{a,b}
 =\beta(a,b)\frac{\alpha(b,a)}{\alpha(a,b)}
       (m^Z_{b,a})^{-1}m^Z_{a,b}.
\end{equation}
Indeed it is, by definition,
$(m^{\mathrm{ref}}_{b,a})^{-1}\beta(a,b)m^{\mathrm{ref}}_{a,b}$.
Substitution of \eqref{h3:torus:tg:alpha} gives the completely explicit
coefficient
\[
 \beta(a,b)
 \frac{\psi_w(h_b,h_a)}{\psi_w(h_a,h_b)}
 \frac{\beta(h_b,p_a)}{\beta(h_a,p_b)}.
\]
Its hexagons follow from the marked source braiding and the
coherent reference tensorator. Equivalently, the commutator of
a scalar two-cocycle on an abelian group is a bicharacter.
We do not replace \eqref{h3:torus:tg:externalbraid} by the seed's raw
crossing of $p_a,p_b$ unless those coefficients are separately
shown equal.  Formula \eqref{h3:torus:tg:externalbraid}, together with
the bimodule naturality squares, records the complete transported
central marking required for the torus comparison.

\paragraph{Normalization on a cyclic subgroup}
On a cyclic return subgroup the correcting cochain
can be calculated explicitly. Suppose the initial basis
of stabilizing maps in the seed has
multiplier $\mu(a,b)$, while the formal global corner has
multiplier $\psi(a,b)$ on this cyclic line.  An algebra map
$f_a\mapsto c_a f_a^{\rm raw}$ is obtained by setting
\begin{equation}\label{h3:torus:tg:correction}
\begin{gathered}
 c_0=1,\qquad
 c_{a+1}=c_a c_1\frac{\mu(a,1)}{\psi(a,1)},\\
 c_1^M=\prod_{a=0}^{M-1}\frac{\psi(a,1)}{\mu(a,1)}.
\end{gathered}
\end{equation}
The generator and its cyclic relation determine the whole
twisted cyclic algebra, so these equations give every required
multiplication identity.  The $M$ choices differ by the
characters $c_a\mapsto\chi(k,a)c_a$.
In the odd module the induced upper endomorphism algebra has
$M$ distinct primitive Fourier projections.  Matching one
specified global upper projection with its labelled initial seed
projection fixes the character choice. The marked charge
translation fixes the others.  This is finite diagonalization
in the complete graded corner algebra.  For the lower regular
base the root-line stabilizer is trivial.  Thus the return
$f_r$ in \eqref{h3:torus:tg:refreturn}, including its origin, is
computable from the fixed seed and formal corner data.

The construction can be performed before any module
equivalence is chosen.  Take the specified regular or odd pair
model, the finite based permutation action of the external charges,
and the exact cocycle $\psi_w$ computed from the formal graded
word algebra and its chosen primitive corner.  Compute $A$ and
$\phi$ from that finite based action. The odd sign is the one
specified in the overlap input above.  Formula \eqref{h3:torus:tg:alpha} then gives the
reference tensorator by finite scalar arithmetic in the seed and
charge field.  The coset formula in Corollary \ref{h3:torus:tg:induced}
gives all remaining component transitions.  In particular no
given mixed associator is an input to this algorithm.

To prove that the construction gives the action on the lattice boundary,
use any already established fully labelled pair equivalence of
the given overlap module with the specified regular or odd
pair model.  Transporting the given torus functors along it
gives the $F_a$ used in the proof. The induced map
$\phi$, the multiplier $\psi_w$ of the stabilizing maps and
the central braiding $\beta$ agree with the prescribed data.
Theorem \ref{h3:torus:tg:main} compares these transported functors with
the previously constructed reference action.  Its $\eta_a$
are bimodule natural transformations, so this step preserves
the fixed left and right root actions of the pair model.

The remaining scalar on a root comparison is the
primitive edge parameter $k$ of
Section~\ref{h3:part:descent}. It does not enter the torus
action or the comparisons \eqref{h3:torus:tg:eta}.

\paragraph{Restriction to the root edges}
For an overlap mixed cell, the internal end is supported in
the overlap seed pair together with the complementary charges.
The corollary reconstructs this supporting module with its
complete torus action and exact return normalization.  Internal-end
reconstruction and induction to the two-root source then give
the full mixed module, retaining this marked supporting algebra.

The normalization \eqref{h3:torus:tg:eta} identifies the
stabilizing maps at the shorter permutation and the central
comparisons. The graded corner at the longer permutation
then gives the pointed-linear isomorphisms on all root
edges by Section~\ref{h3:part:adapter}.
\endgroup

\subsubsection{Reconstruction of the mixed bimodule}\label{h3:part:bridge}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Ga}{}\renewcommand{\Ga}{\Gamma}
\providecommand{\Veccat}{}\renewcommand{\Veccat}{\operatorname{Vec}}
\providecommand{\Hc}{}\renewcommand{\Hc}{\mathcal H}
\providecommand{\Cc}{}\renewcommand{\Cc}{\mathcal C}
\providecommand{\Hom}{}\renewcommand{\Hom}{\operatorname{Hom}}

By Lemma~\ref{h3:mixed:overlap-support} the internal end $A_S$ is supported either
on the pointed subcategory or on the pair of root categories corresponding to the
overlap $jw=wr$. We first recover the module over the appropriate subcategory,
including the action of the torus, and then induce to the
two-root category. The effect of this induction on the
stabilizing maps will be needed on every edge.
We use the proved charge-orbit/ring theorem, the marked
two-root tensor comparison, the full graded charge algebra, and
the uniform path-independent transport proved in
Section~\ref{h3:part:coherence}. The latter is an algebra-map
statement, including nonzero-degree return maps. It is stronger
than a permutation of simple labels.

The split reference torus category, its primitive matrix units,
and its chosen return vectors $f_h$ are exactly those of
Section~\ref{h3:part:adapter}. Their exact multipliers are
$\psi_w(h,k)$. The central pointed braiding is
$\beta(a,b)=\zeta^{-e(a,b)}$. These are independently computable
finite algebra data. For a preassigned seed basis, every comparison
below retains the coefficients expressing these chosen vectors
in that basis. Arbitrary nonzero vectors in a return line are
never silently declared equal.

Let $J$ consist of two left simple roots, and let $r$ be a right
root. The specified left category $\Cc_J$ is the completed
marked $A_2$ model when the roots are adjacent and the proved marked product when they commute. Fix $w$ shortest in
$W_Jw\langle r\rangle$ and a marked simple $S$ over $w$.
For each of two simultaneous solutions the following
construction identifies its mixed module with the same
reference module. Composing these equivalences therefore
compares the prescribed face maps of the two solutions.
This is where coherence of each solution is used.

\paragraph{Trivial overlap}
Suppose $W_J\cap w\langle r\rangle w^{-1}=1$.
It is useful to include the full external torus from the outset:
\[
 \mathcal L=\Veccat_T\boxtimes\Cc_J\boxtimes\Hc_r^{\mathrm{op}}.
\]
Its physical action is $(g_t,X,Y)\cdot S=g_tXSY$.
Its mixed tensorator moves the next external charge $g_s$ to
the left of $X$ by $c_{g_s,X}^{-1}$, using the specified central
lift. In the pointed sector $X=g_a$ this factor is
$\beta(s,a)^{-1}$.

Write $a,c\in T_J$ and $b,d\in\Ga\alpha_r$.
The complete internal end of $S$ in $\mathcal L$ is pointed,
with support
\begin{equation}
 K^{\rm ext}_{w,J,r}
 =\{(t,a,b)\in T\oplus T_J\oplus\Ga\alpha_r:
                         t+a+b\in H_w\}.
\label{h3:bridge:mt:K}
\end{equation}
Indeed an external charge changes no permutation sector, and
minimal-double-coset length additivity excludes every nonpointed
return exactly as in the pointed internal-end computation below.

For $v=(t,a,b)$ put $h=t+a+b$. Its chosen basis map is
\begin{equation}
 k_v:g_tg_aSg_b\xrightarrow{\ T_v\ }g_hS
                               \xrightarrow{\ f_h\ }S,
\label{h3:bridge:mt:basis}
\end{equation}
where $T_v$ is the fixed central comparison. For
$u=(s,c,d)$ put $k=s+c+d$. The exact multiplication is
\begin{equation}
 \Omega^{\rm ext}(v,u)
   =\psi_w(h,k)\,\beta(b,k)^{-1}\,\beta(s,a).
\label{h3:bridge:mt:omega}
\end{equation}
The first two factors are the two-sided central
transport formula. The last factor is the inverse of the
$\mathcal L$ action tensorator $\beta(s,a)^{-1}$ just specified.
This records the convention rather than treating the external
torus as though it had no crossings with the left factor.

\begin{theorem}[Reconstruction for trivial overlap]
\label{h3:bridge:mt:trivial}
The independently specified module category
\[
 \mathcal L_{\C_{\Omega^{\rm ext}}[K^{\rm ext}_{w,J,r}]}
\]
is equivalent to the full torus--mixed component generated
by $S$. There is an equivalence preserving every map
\eqref{h3:bridge:mt:basis}, and this equivalence is linear over all three
factors of $\mathcal L$. Its restriction to every shorter root
edge is naturally isomorphic to the fixed edge comparison of
Section~\ref{h3:part:adapter}, with a torus-linear natural
isomorphism. This includes edges at nonminimal vertices.
\end{theorem}
\begin{proof}
All homogeneous return lines are one-dimensional and contain the
isomorphisms \eqref{h3:bridge:mt:basis}. Their multiplication is
\eqref{h3:bridge:mt:omega}. Thus the basis identification is an
algebra isomorphism, and internal-end reconstruction gives the
$\mathcal L$-module equivalence. The subgroup $(h,0,0)$ carries
the fixed $f_h$. The diagonal subgroups $(-a,a,0)$ and
$(-b,0,b)$ carry the fixed comparisons between the external and
embedded charges. Together they generate \eqref{h3:bridge:mt:K}, so no
character can be inserted while preserving these maps.

For any free object $X S Y$, a charge coupon in an outer root
slot is a specified morphism of the acting factor; a coupon
inside a reduced word representing $S$ is, after taking the
primitive corner, a known linear combination of the $f_h$ and
the fixed charge translation maps. The module equivalence
therefore preserves all such coupons and their products.
If the entire base word is needed, first express it as a direct
sum of charge translates of $S$ with its known multiplicities.
The chosen base-word matrix units identify all its multiplicity
copies, and arbitrary scalar matrices between those copies are
already morphisms in the additive module category. Thus this
step recovers the full base-word graded algebra, not only a
single primitive corner of it.
When the outer objects are primitive summands of a rank-two
root word, the same statement follows by taking their specified
primitive idempotents. The total word is reduced by the
minimal-double-coset identity. Hence its entire graded
endomorphism and return algebra is the known charge algebra.

Passing to a global canonical primitive corner uses the chosen
degree-zero matrix units. If the global return vector is a
linear combination of the induced edge basis, use that same
combination on both sides. Changing a matrix-unit identification
by its scalar has no effect on conjugated return maps. Changing
the reduced expression has no effect either, by full graded
path independence, including all external slots.

Thus at every shorter edge the two comparisons have exactly
the same normalized internal-end map, including the central
diagonal maps. The reconstruction uniqueness in the edge
comparison theorem gives a natural isomorphism over
$\Veccat_T\boxtimes\Hc_r^{\mathrm{op}}$, or its left analogue.
In particular that natural isomorphism is torus-linear.
\end{proof}

This gives an action on the module category. For three parallel charge directions,
restrict the resulting algebra map to the differences of the $i$th and $j$th
directions and call the characters $\eta_{ij}$. Since all three restrictions come
from the same map,
\[
 \eta_{12}(e_1-e_2)\eta_{23}(e_2-e_3)=\eta_{13}(e_1-e_3).
\]
Independent choices of origins for the pairs would leave this identity to be proved.

\paragraph{Overlap in one root}
For $jw=wr$, Lemma~\ref{h3:mixed:overlap-support} confines the internal end to the overlap
seed pair together with the complementary left charge. The
explicit theorem in Section~\ref{h3:part:torus}
compares the remaining full torus action with its complete
return maps. If $A$ stabilizes one pair component and
$\phi:A\to\Ga$ is its based translation, put
$p_a=\phi(a)\alpha_j$ and $h_a=a-p_a$. Its exact gluing
cocycle is
\begin{equation}
 \alpha(a,b)=\psi_w(h_a,h_b)\beta(h_a,p_b),
\label{h3:bridge:mt:alpha}
\end{equation}
and the reference tensorator on the central seed translations
$Z_{\phi(a)}$ is $\alpha(a,b)^{-1}$ times the specified seed
tensorator. Both factors of \eqref{h3:bridge:mt:alpha} are explicitly
known; neither is discarded by a cohomology vanishing assertion.

This construction also specifies every original stabilizer
return, not only those used to normalize the individual
comparisons. Decompose $h\in H_w$ as $h=l+a$, with
$l\in\Ga\alpha_j$ and $a$ in the fixed complementary torus
$T_0$. Then $a$ stabilizes the pair component, so $a\in A$.
Set $r=l+p_a$ and $k=a-p_a$. Both stabilize the base:
$k$ does so by the gluing theorem, and $r=h-k$ does so as well.
In a regular lower orbit $r=0$; in an odd lower orbit the whole
left root line fixes the base. The full comparison has value
$G_l(\eta_a(S))=G_r(f_k)$, while
\[
 f_h=\psi_w(r,k)^{-1}f_rG_r(f_k).
\]
Consequently the reference return vector is exactly
\begin{equation}
 f_h^{\rm ref}=\psi_w(r,k)^{-1}f_r.
\label{h3:bridge:mt:allreturns}
\end{equation}
Here $f_r$ is the already specified one-root return vector,
including its computed correcting cochain if the initial seed
basis was preassigned. Formula \eqref{h3:bridge:mt:allreturns} is finite
scalar arithmetic in the common marking.
The transported crossing of two external charges $a,b$ has
factor $\beta(a,b)\alpha(b,a)/\alpha(a,b)$ relative to the
canonical $Z$ tensorators. Thus the construction retains the
braided bimodule marking as well as the associative torus action.

\begin{theorem}[Reconstruction for a one-root overlap]
\label{h3:bridge:mt:overlap}
The one-root-overlap mixed component has an independently
specified reference module over
$\Veccat_T\boxtimes\Cc_J\boxtimes\Hc_r^{\mathrm{op}}$
and a comparison to the given module preserving every global
return map and central charge comparison. Its restriction to
every shorter edge is naturally isomorphic to the fixed edge
comparison by a torus-linear natural isomorphism.
\end{theorem}
\begin{proof}
First we restrict the internal end to its support.
We next compare the stabilizing maps there and show that
their extensions to the other permutation orbits are
forced. This last step is needed to identify the edge
restrictions of the induced equivalence.

Let $k$ be the other root of $J$, and write
$\mathcal H=\Hc_j\boxtimes\Hc_r^{\mathrm{op}}$.
Lemma~\ref{h3:mixed:overlap-support} proves that the internal end without the external torus
is supported in
$\mathcal D\simeq\mathcal H\boxtimes\Veccat_{\Ga\alpha_k}$,
with its specified central tensorator. Retaining the external
torus adds only pointed factors to this support.

Choose the complement $T_0$ to $\Ga\alpha_j$ given by the
other simple-root coordinates. In the supported action, an
external charge $t=t_j\alpha_j+t_0$ may be moved to the left
overlap seed and the extra torus as
$(g_{t_j\alpha_j},g_{t_0})$. The embedded complementary charge
$g_{a\alpha_k}$ is added to $t_0$. These operations define a
tensor functor from $\Veccat_T\boxtimes\mathcal D$ to
$\mathcal H\boxtimes\Veccat_{T_0}$, whose tensorator consists
of the specified central comparisons. This functor
identifies the two copies of a charge, so we use it
only to pull back a module structure.

On $\mathcal H\boxtimes\Veccat_{T_0}$ take the module
given by \eqref{h3:bridge:mt:alpha} and the coset induction
of Corollary~\ref{h3:torus:tg:induced}. Its pullback is
determined by the regular or odd bimodule, the translation
$\phi$, the multipliers $\psi_w$, the braiding $\beta$ and
the coset representatives. Form its internal end at the
chosen simple over $w$ in $\Veccat_T\boxtimes\mathcal D$.
Regarding this algebra in the larger acting category and
taking its modules gives the reference mixed module. Thus
the construction uses only the given fusion matrices and
the marked tensor data.

For the comparison take the labelled regular or odd pair
equivalence of Theorem~\ref{h3:pair:up:main} on the supported
component. The marked gluing theorem identifies the external
torus action with the one just constructed. Formula
\eqref{h3:bridge:mt:allreturns} retains the specified returns,
including the correcting cochain of the seed. The left copy of
the overlap charge is thus identified with the external action.
In the regular model fix the translation by the chosen free
lower vertex. In the odd model fix a free upper vertex. In
the latter case a character change of the lower cyclic returns
translates the primitive Fourier projections of the upper edge,
so fixing the projection fixes this character.

We detail the comparison for the right copy of a charge, since
the external action alone does not specify a right absorption.
Write $X_j,X_r$ for the two noninvertible generators and
$g_b=b\alpha_r$. As $jw=wr$ is longer than $w$, one has
$w\alpha_r=\alpha_j$ and
$\alpha_j-\alpha_r\in H_w$. The products $X_j S$ and $S X_r$
have the same multiplicity-free support. Indeed on appending
this root one either joins two cycles, giving one simple,
or splits a cycle, giving the $M$ translates above the lower
label. The same alternatives hold on the left. The two
descriptions of the upper projections are identified by the
graded transport between the reduced words $j\mathbf i$ and
$\mathbf i r$, with the prescribed charge translate for $S$.
The left description fixes the external returns on the upper
simples by Lemma~\ref{h3:adapter:ta:uppermark}.

Write $a_b:G_{g_b}X_r\to X_r$ for the fixed seed absorption.
The right comparison $u_b:G_{g_b}S\to S G_{g_b}$ is recovered
by the linear map
\[
 \begin{aligned}
 \Hom(G_{g_b}S,S G_{g_b})&\longrightarrow
       \Hom(G_{g_b}(S X_r),S X_r),\\
 u_b&\longmapsto R_b=(1_S\otimes a_b)(u_b\otimes 1_{X_r}).
 \end{aligned}
\]
Here the source is a line, and the map is injective since a
nonzero source vector is an isomorphism. The map itself uses
only the right module constraint of the pair and the external
torus constraint, already transported above. Its value at the
required comparison is the last-slot absorption coupon.
In the joining case this is a return on the single upper simple.
Its coefficient in the left description is fixed by the graded
transport of the last-slot coupon. The scalar in the identification
of the two upper simples cancels on a return. In the splitting
case $g_b\in H_w$. The map
$R_b(f_{g_b}\otimes1)^{-1}$ is a degree-zero endomorphism of
$S X_r$. Its eigenvalues on the specified upper projections are
computed from that same last-slot coupon and the fixed lower
return in the full graded algebra. Any change of intertwiner
between the two decompositions is diagonal on this multiplicity-free
object and leaves these eigenvalues unchanged. In either case
this determines a nonzero coefficient of $R_b$ in the
reference module. Dividing by the same coefficient for any
trial isomorphism recovers the scalar multiplying that trial
isomorphism. This prescription agrees with the transported
comparison in every realization. Naturality under the left
action and charge translation extends the identification
from $S$ to the supported component.

The internal-end algebras on the supported category now agree
with both charge comparisons. Lemma~\ref{h3:mixed:overlap-support}
places every return sector there. Reconstruction in the full
acting category gives the desired mixed equivalence.

Every permutation vertex of this overlap component has the
form $xw$, $x\in W_J$, and this expression is length additive.
Represent it by a reduced left word followed by the chosen
base word. The comparison preserves all outer seed coupons
and all inner base returns, so the full graded corner argument
in Theorem~\ref{h3:bridge:mt:trivial} applies. For a shorter right edge,
appending its root is again length additive; left edges use
the analogous prepending. If an induced idempotent differs
from the global primitive matrix idempotent, use the known
degree-zero matrix units to identify their cutouts and express
the global return vector as the same linear combination in
both corners. Its scalar ambiguity cancels on return maps.
Full graded path independence supplies the same identification
from every reduced expression.

Thus every edge has exactly the same normalized internal-end
map as its fixed one-root comparison. Reconstruction uniqueness
gives a torus-linear natural identification on every edge,
including those at nonminimal vertices.
\end{proof}

Two pieces of the marking have different effects here.
The stabilizer multiplier enters \eqref{h3:bridge:mt:alpha}
and determines the action of the torus. Conjugation on
the stabilizing maps still leaves a scalar on the
noninvertible root. For $jw=wr$ orient the digon from $w$ to $jw$ along the right
edge and back along the left. The ratio of the right to the left edge comparison
is its parameter $\kappa_{\rm d}$, as in \eqref{h3:descent:ad:digon}.

\paragraph{The remaining scalar}
Between two coherent simultaneous solutions, both kinds of
mixed comparison have the stated marking, and their
restrictions to every single-root edge are related by
torus-linear natural isomorphisms. Components of these
isomorphisms are constant on each $T/H_w$ orbit. The proof in
Section~\ref{h3:part:descent} then yields
one ordinary edge cochain on the entire mixed three-cell and
the exact identity $c(\partial Q)=1$.
The overlap face contributes its primitive factor $\kappa_{\rm d}$ with exponent
one. The seed's moving and stationary channels distinguish
these at every positive mass, retaining the even-mass sign.
The integral cellular argument of He--Liu applies only after
this bridge, not in place of it. An arbitrary initial assembly
of independent pair gauges is not declared coherent by this
argument.
\endgroup

\subsubsection{Application to two simultaneous solutions}\label{h3:part:apply}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Ga}{}\renewcommand{\Ga}{\Gamma}
\providecommand{\End}{}\renewcommand{\End}{\operatorname{End}}
\providecommand{\Hom}{}\renewcommand{\Hom}{\operatorname{Hom}}

The comparisons above were made after identifying the
graded charge algebras and choosing the same primitive
corners. For two arbitrary solutions these identifications
must be made before one can use their common multiplication
table. We give the argument in this order.
Use the split evaluation category and the separate right
near-group actions of the construction of Section~\ref{sec:boundary-construction}. They
have the specified root and charge matrices. A coherent
solution provides, in the same simultaneous module-endofunctor
category, the following data:
\begin{enumerate}
\item the fixed full left seed tensor functors and the common
marked central torus action, including seed absorption,
square, evaluation and coevaluation maps;
\item for every adjacent pair, all $M$ simultaneous
module-natural prism channels, with their prescribed nonzero
evaluations on the $M$ distinct simple channels at the unit;
\item for every distant pair, an invertible simultaneous
module-natural commutation map;
\item the same specified spherical seed branch and marked
rank-two tensor comparisons, with their graded charge
transport as matrix identities for every right root.
\end{enumerate}
These conditions hold for every point of $\mathscr S_{N,M}$.

\paragraph{The charge algebras before ring recognition}
\begin{theorem}[Ring recognition after finite closure]\label{h3:apply:ca:closure}
Every coherent solution has finite fusion closure with the
prescribed simple evaluations and root matrices. Its reduced
root words have the full graded charge-coupon algebra with
the explicitly given triangular multiplier. It has the common
spherical pivot and faithful marked central torus. The intrinsic
all-rank recognition theorem then gives its marked ring
$R_M(A_r)$. This ring conclusion is subsequent to finite
closure and is not an input to the charge-algebra argument.
\end{theorem}
\begin{proof}
Evaluation at the unit is exact and faithful for the fixed
simultaneous module-endofunctor category. The evaluated
decomposition of every reduced root word is already fixed by
its multiplication matrices. This is the formal reduced-word
formula of Lemma~\ref{h3:charge:formalword}.
It uses only root and charge multiplication, not products of
arbitrary simple labels.

The charge-word injection is valid before finite closure.
The stated rigid proof moves the final root across a Hom
space and projects onto the distinct pointed summands of its
square. The seed square maps in item 1 are genuine simultaneous
transformations, so the same induction works inside the
endofunctor category. Alternatively the common weighted
module trace gives the diagonal charge-pairing proof. The
number of independent degree-zero coupons is exactly the
evaluated endomorphism dimension. Faithful evaluation therefore
makes this injection an isomorphism. The same graded induction,
or direct adjunction followed by the distinct square channels,
gives the full algebra of all charged Hom spaces.

The sum of the nonzero prism channels is an isomorphism at the
unit and hence an isomorphism in the simultaneous category.
Together with the distant commutation maps and seed squares,
it reduces every word to a direct sum of charged reduced
words. Complete reduced-word endomorphisms and the charged
cross-word isomorphisms then give every Hom between all words.
Their primitive idempotents evaluate to all the simple labels,
so their additive idempotent completion is a fusion category.
This is exactly the smaller finite-closure theorem in
Section~\ref{h3:part:full}; no additional trace
condition (R2) was used.

The common right-module trace gives the spherical pivotal
structure, by the proved double-adjoint construction, and
the common charge action gives its faithful central lift
after full evaluation. Thus the hypotheses of the intrinsic
ring-recognition Theorem~\ref{h3:r2:intrinsic} apply for $r\ge3$ and $M\ge2$.
For $r=2$ the nonzero prism isomorphism gives the nonzero
six-point coupling needed in the spherical two-root theorem.
Rank one is the prescribed seed, and mass one is the fixed
Fibonacci--Hecke case. This proves the asserted ring
recognition in all cases.
\end{proof}

\paragraph{Charge translates, origins and return vectors}
We distinguish the matching of simple summands from the
normalization of the based ring. For each $w$ fix a reduced
word $\mathbf i$ and a primitive degree-zero idempotent $p$ in
its graded algebra. In the two closures match the images of $p$
and extend by $G_a$, taking representatives of $T/H_w$. This
is a bijection because the stabilizer of either image is $H_w$.
For another primitive summand the translate is detected by a
nonzero homogeneous corner between the two projections. Its
possible degrees form one coset of $H_w$. The same test, after
moving a charge by its prescribed crossing, works on a translated
word. Degree-zero matrix units identify different copies of one
simple. Their scalar ambiguity cancels on endomorphisms and on
returns. Transport of the full graded algebra makes the test
independent of the chosen braid path.

For an adjacent step append or prepend the new slot to the
chosen projection, and decompose that corner. Thus the matching
preserves the labelled root incidences including the Fourier
projections on a splitting edge. Descending incidences follow
by adjunction. In the fixed action presentation the same
conclusion follows by evaluating the ordered coupons at $o$,
where the left functors, absorption maps and charge crossings
are fixed. This argument uses no prior identification of the
origins in the two multiplication tables.

Independently, each ring can be normalized by
Theorem~\ref{h3:r2:intrinsic}. Its square-maximal target map
has a unique fixed point on each reflection orbit. The
colour-Hecke construction then determines the other origins.
After the marked tensor comparison this intrinsic normalization
is respected, because its defining operations use only products,
charge translations and the marked roots.

Choose homogeneous return vectors in the common corners and
keep the coefficients of their products. If a basis of seed
returns was prescribed in advance, the change of basis is a
cochain in the finite twisted algebra. Its character ambiguity
is fixed by the projections to the simple summands over the longer endpoint of the
root edge, as follows.

On a cyclic root line the recipe is particularly explicit.
If $\mu(a,b)$ is the initial seed return multiplier and
$\psi(a,b)$ is the chosen common multiplier, set $c(0)=1$
and solve
\[
 c(a+1)=\frac{c(a)c(1)\mu(a,1)}{\psi(a,1)},\qquad
 c(1)^M=\prod_{a=0}^{M-1}\frac{\psi(a,1)}{\mu(a,1)}.
\]
The $M$ solutions differ by cyclic characters. Match one
primitive upper Fourier projection with its already chosen
global label to select the character, then use charge
translation for the rest. This determines the correcting
cochain without an unknown physical isomorphism.

\paragraph{Comparing the two mixed bimodules}
\begin{theorem}[Complete mixed comparison between two solutions]
\label{h3:apply:ca:mixed}
Take two coherent solutions with the common graded corners and
return normalizations just described. Their mixed
$|J|=2$ left, $|I|=1$ right module components admit a full
torus-linear equivalence preserving the specified seed
categories, central comparisons and global graded return
maps. Its restriction to every single-root edge is naturally
identified with the chosen edge comparison by a torus-linear
natural isomorphism. The complete pair constraints on each
face are those of the two given coherent solutions.
\end{theorem}
\begin{proof}
Theorem~\ref{h3:apply:ca:closure} puts both solutions within the scope
of the given mixed internal-end theorems: each is now a
spherical fusion category with the same marked ring and
complete charge algebra. The proof of those theorems never
uses a VOA realization. In a trivial-overlap component, both
full-torus internal ends are the same explicitly normalized
pointed algebra of Section~\ref{h3:part:bridge}.
In an overlap component, both supported internal ends are
computed from the same regular/odd seed pair and the same
explicit gluing cocycle
$\psi_w(h_a,h_b)\beta(h_a,p_b)$.
The formula for all reference returns, including the cyclic
one-root correcting cochain, identifies their full markings.
Internal-end reconstruction therefore gives an equivalence
of the entire mixed module, retaining the acting rank-two
category and its braid.

At a nonminimal vertex, primitive cutouts and all their
return vectors are compared inside the full graded word
algebra. Use the chosen matrix units and the same computed
linear combinations of edge-corner vectors. Full graded
path independence makes the result independent of reduced
expression. Each edge restriction consequently induces the
same normalized torus--root internal-end map as its chosen
comparison. The uniqueness clause of the torus-linear comparison
theorem gives a torus-linear natural identification.

Finally, a module equivalence over the entire acting category
restricts to a module equivalence over each pair subcategory,
including all of its action constraints. Here those actions
are literally the restrictions of the two already coherent
solutions. Thus the same comparison intertwines the two face
constraints used in the scalar equation on each mixed cell.
\end{proof}
Applying Section~\ref{h3:part:descent}
to Theorem~\ref{h3:apply:ca:mixed} makes the intrinsic ratio of the
two solutions' face matrices an ordinary two-cochain.
The equivalence on a mixed three-cell gives one set
of edge comparisons on its whole boundary. To use the
integral calculation of He and Liu we must show that the
remaining freedom is a scalar on each ordinary edge and
that a digon detects this scalar with multiplicity one.
In particular its sign must be retained when $M$ is even.
\endgroup

\subsection{Scalar comparisons and global coherence}\label{h3:section:scalar}

A comparison on each edge determines two maps around
a face. For a pair of roots acting on the same side, the
maps involve a whole reduced word and may a priori differ
on its different summands. For opposite sides, two edges
may have the same endpoints. We show that the former
discrepancy is a single scalar and that the latter is
measured on the digon itself. The mixed bimodule
equivalence then makes the product around every mixed
three-cell equal to one.

\subsubsection{A single scalar on a pure face}\label{h3:part:pure}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\End}{}\renewcommand{\End}{\operatorname{End}}

The two maps on a pure face induce the same conjugation
on the graded charge algebra. Its degree-zero part detects
the individual multiplicity spaces. The other degrees
relate the scalars on distinct translates.
Fix a pure two-root face with colours $J=\{s,t\}$ and a
shortest left-coset representative $w$ for $W_Jw$.
Choose a reduced word $\mathbf i$ for $w$, and let $Y$ be its
root-word object.  For adjacent colours put
\[
 U=X_sX_tX_sY,\qquad V=X_tX_sX_tY.
\]
Both full words are reduced.  For distant colours use
$U=X_sX_tY$, $V=X_tX_sY$ instead.
The right-face version puts $Y$ on the left.

Suppose two comparisons $b,b':U\to V$ are expressed in the
same common-coupon gauge.  Here $b$ can be the braid
and $b'$ the braid of the independent two-root category in a
reconstructed module.  The required gauge assertion is precise:
both preserve the marked central action, the same seed
absorption coupons and the same graded return corners of $Y$.
They are natural in the spectator object, rather than merely
linear maps on an arbitrarily chosen output channel.

\begin{lemma}[The full graded transport agrees]\label{h3:pure:pf:transport}
Under these markings, $b$ and $b'$ induce the same transport on
every graded insertion coupon of the complete words $U,V$.
For an adjacent face this is the local map
\[
 (a,b,c)\longmapsto(c,a+c,b-c),\qquad
 F_u\longmapsto\chi(c,a-b+c)F_{Du},
\]
on the three face slots, with the identity on all spectator
coordinates.  For a distant face it swaps the two face slots
with phase one.
\end{lemma}
\begin{proof}
On the face slots this is the marked two-root theorem
Section~\ref{h3:part:transport}. It holds for the
two-root category and for the independent seed
construction identified by the all-mass three-slot theorem.
It is an identity of morphisms in that marked two-root
category, so every module action preserves it.

On the spectator slots, naturality carries a graded map
$g_hY\to Y$ through either comparison.  Moving its source
charge to the same side uses the fixed central module
constraint, which is identical for $b,b'$.  Finally the source
tensorator combining face charges with spectator charges is
also the fixed one.  The only possible external crossing
terms depend on the total face charge, and the local matrix
preserves that charge.  Hence the local identity extends to
every full slot vector, including nonzero total degree.
This is the categorical, not only matrix, content of the
external-slot calculation in
Section~\ref{h3:part:coherence}.
\end{proof}

\begin{theorem}[A pure face has one complete scalar]
\label{h3:pure:pf:scalar}
There is one number $c\in\C^\times$ such that $b'=cb$ on
all of $U$.  It is independent of the simple charge label,
of the root multiplicity space and of the choice of a
primitive cutout of the spectator word.  Central translation
also makes the same scalar valid on the entire charge fibre
of the ordinary pure face.
\end{theorem}
\begin{proof}
Put $L=b^{-1}b'\in\End(U)$.  Lemma \ref{h3:pure:pf:transport} gives,
for every full slot vector $u$,
\[
 L F_u=F_u\,G_{\deg u}(L).
\]
The degree-zero insertions span the full endomorphism algebra
of the reduced word $U$.  Thus $L$ is scalar on each of its
simple isotypic blocks.  The full graded insertions are
invertible, and their degree group acts transitively on the
simple charge labels of this reduced word.  The displayed
identity equates the scalars on all these blocks.  Hence
$L=c\,1_U$.  This is exactly the complete reduced-word
scalarity lemma, with its full graded hypothesis verified
here.

If a spectator simple is the image of a primitive idempotent
$p\in\End(Y)$, naturality restricts both maps to
$1\otimes p$.  The same equality $b'=cb$ restricts to that
cutout, so neither a different primitive matrix idempotent
nor a multiplicity basis creates another parameter.
Charges in the support of $U$ are already covered by the
full graded argument.  For any remaining global central
charge, pointed linearity transports the whole comparison
and its scalar identity.  The scalar is therefore constant
on the full global charge fibre of this ordinary face.
\end{proof}

\paragraph{Rescaling the boundary edges}
The theorem supplies exactly one pure-face value for the
ordinary Coxeter two-cochain.  If its single-root comparisons are
rescaled by numbers on ordinary ascending edges, each
reduced path around the pure face is multiplied by the
product along that path.  Since this is a scalar on the
entire path object, the pure-face parameter changes by the
edge cochain evaluated on the polygon boundary.

This argument applies to the reduced word of the face
and its restrictions under further root actions. On a
general product with several permutation sectors the same
scalarity need not follow. The scalar on the face will be
removed together with the mixed face scalars.
\endgroup

\subsubsection{From charge orbits to cellular cochains}\label{h3:part:descent}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\T}{}\renewcommand{\T}{\mathsf T}
\providecommand{\Ga}{}\renewcommand{\Ga}{\Gamma}
\providecommand{\End}{}\renewcommand{\End}{\operatorname{End}}

\paragraph{The fixed stabilizer maps}
Put $\T=Q/MQ$.  In the neutral lattice boundary the simples of
permutation $w$ form one transitive $\T$-set, written $\T/H_w$.
All statements below retain the specified central tensor functor
from $\mathrm{Vec}_{\T}$, its tensorator, and the same nonzero
stabilizing maps $f_h:g_hS\to S$ on both sides of a comparison.
Their multiplier need not be trivial.  Only its equality on the
two sides is required.

By Theorem~\ref{h3:apply:ca:mixed} the actions on the
edges admit comparisons compatible with the torus and
with the mixed three-cells. Transitivity first reduces
the freedom in these comparisons to scalars on ordinary
Coxeter edges. We then compute the change on each type
of face.

\paragraph{Normalization on a transitive orbit}
\begin{lemma}[An explicit pointed gauge]\label{h3:descent:ad:groupoid}
Let a finite group $T$ act transitively on a set $X$, with base
point $x_0$ and stabilizer $H$.  Suppose two labelled identity
functors between the same pointed module categories have scalar
comparison ratio $r(g,x)\in\C^\times$.  Thus
\begin{equation}\label{h3:descent:ad:cocycle}
 r(gh,x)=r(g,hx)r(h,x),\qquad r(1,x)=1.
\end{equation}
Its isomorphism class under vertex rescaling is determined exactly
by the character $h\mapsto r(h,x_0)$ of $H$.  If this character is
trivial, choose $t_xx_0=x$, $t_{x_0}=1$, and put
\[
 b(x)=r(t_x,x_0).
\]
Then $b$ is independent of the choices of $t_x$, and
\begin{equation}\label{h3:descent:ad:coboundary}
 r(g,x)=b(gx)b(x)^{-1}.
\end{equation}
Every other such $b$ differs by one constant on $X$.
\end{lemma}
\begin{proof}
Equation \eqref{h3:descent:ad:cocycle} restricted to $H$ gives a character.
A vertex rescaling cancels at a stabilizing arrow and hence does
not change it.  If $t'_x=t_xh$, the triviality of the character
and \eqref{h3:descent:ad:cocycle} imply
$r(t'_x,x_0)=r(t_x,hx_0)r(h,x_0)=r(t_x,x_0)$.
Write $gt_x=t_{gx}h$ and evaluate the cocycle in these two ways.
It gives $r(g,x)b(x)=b(gx)$, proving
\eqref{h3:descent:ad:coboundary}.  The quotient of two solutions is invariant
under the transitive action and therefore constant.

For completeness, every character of $H$ occurs.  Given such a
character $\eta$ and representatives $t_x$, write
$gt_x=t_{gx}h(g,x)$ and set $r(g,x)=\eta(h(g,x))$.
The identity for $h(g,x)$ gives \eqref{h3:descent:ad:cocycle}.
This also proves the stated classification, rather than only the
trivial-character implication.
\end{proof}

In our application the pointed associator and the projective
multiplier of $f_h$ are present on each side.  They cancel in the
ratio, which is why \eqref{h3:descent:ad:cocycle} is an ordinary cocycle.
Agreement on the maps $f_h$ gives $r(h,x_0)=1$.
Thus the hypothesis fixing common stabilizer coupons removes the
entire pointed obstruction, including finite-order characters.
No divisibility assumption on $M$ is involved.

\begin{corollary}[Residual vertex scalars]\label{h3:descent:ad:vertices}
After the explicit normalization in Lemma \ref{h3:descent:ad:groupoid}, two
pointed-linear natural identifications of labelled comparison
functors differ by scalars $b_w$ depending only on the permutation
label $w$.  They do not depend on the charge in $\T/H_w$.
\end{corollary}
\begin{proof}
A natural transformation on a labelled simple is scalar.
Pointed linearity equates its scalars on $S$ and $gS$ for every
$g\in\T$.  The charge orbit for fixed $w$ is transitive.
\end{proof}

\paragraph{Rescaling a single root action}
Fix a left or right root colour $s$.  Let $w$ be the lower of the
two permutation labels in one root block; write its upper label
as $sw$ for a left action and $ws$ for a right action.  Include the
entire $\T$-orbit of that block.  This is important: the statement
concerns a $(\mathrm{Vec}_{\T},\mathcal H_s)$-linear comparison,
not only one of its separate regular or odd seed components.

\begin{lemma}[One scalar per ordinary edge]\label{h3:descent:ad:edge}
Suppose a labelled single-root comparison exists with the common
pointed and stabilizer marking.  After pointed normalization, its
remaining vertex rescaling changes every ascending root channel
by
\[
 A_s(w)=b_{sw}/b_w
 \quad\hbox{or}\quad B_s(w)=b_{ws}/b_w,
\]
every corresponding descending channel by the inverse, and every
stationary channel by one.  The factor is the same on every charge
label and on the entire multiplicity space of each such channel.
\end{lemma}
\begin{proof}
The change of a module constraint under a scalar natural
identification is the scalar on its target divided by the scalar
on its source.  Corollary \ref{h3:descent:ad:vertices} makes these $b$'s
constant on permutation fibres.  This proves all three assertions
simultaneously.  The tensor product of a scalar identity with a
root identity is still a scalar identity, so a root multiplicity
of $M$ introduces no matrix-valued freedom here.
\end{proof}

We orient each ordinary colored edge upward in length.  An
independent choice of the comparison on each single-root block
therefore gives one nonzero scalar on each such edge.  Conversely,
any chosen edge scalar is realized by setting the lower vertex
scalar to one and the upper vertex scalar to that number on the
corresponding block.  These are changes of the single-root comparison,
so different colours need not choose the same vertex normalization.
This is precisely an ordinary edge cochain, rather than a
function on charged edges.

\paragraph{Mixed squares, primitive digons and pure polygons}
All matrix formulas in this section describe changes of a fixed
reference interchange. They do not assert that the reference
matrix itself is scalar.

For a square with distinct permutation vertices
$w,sw,wr,swr$, orient its boundary as right-then-left minus
left-then-right. Write $h$ for the relative scalar of the two interchanges in this
orientation, and $A_s(w),B_r(w)$ for the changes of left and right edge
comparisons. Lemma~\ref{h3:descent:ad:edge} gives
\begin{equation}\label{h3:descent:ad:square}
 h\longmapsto h\,
 \frac{B_r(w)A_s(wr)}{A_s(w)B_r(sw)}.
\end{equation}
Equivalently, an object cochain $\theta$ constant on permutation
fibres changes an interchange entry, with source $m$, target $z$
and the two intermediate objects $v,u$, by
\begin{equation}\label{h3:descent:ad:vertexratio}
 \frac{\theta(m)\theta(z)}{\theta(v)\theta(u)}.
\end{equation}
The primitive square parameter is
$\theta(w)\theta(swr)/(\theta(sw)\theta(wr))$.
All entries, including moving/stationary channels and their
multiplicities, follow this same vertex-ratio rule.

If $sw=wr=y$, the quotient face is a digon.  Its primitive
boundary is the right edge minus the left edge. Hence its parameter $\kappa_{\rm
d}$, the right-to-left ratio, changes by
\begin{equation}\label{h3:descent:ad:digon}
 \kappa_{\rm d}\longmapsto \kappa_{\rm d}\,B_r(w)/A_s(w).
\end{equation}
The orientation determines $\kappa_{\rm d}$ itself, including the sign lost in
$\kappa_{\rm d}^2$.
In \eqref{h3:descent:ad:vertexratio}, the lower-to-lower all-moving entry
has factor $(\theta(w)/\theta(y))^2$, whereas a lower-to-upper
entry with one moving and one stationary step has factor
$\theta(w)/\theta(y)$.  Thus the latter detects the primitive
digon parameter itself.

\begin{lemma}[The primitive digon is detected]\label{h3:descent:ad:primitive}
For every $M>0$ the marked regular and odd overlap models have a
nonzero moving/stationary interchange channel.  Consequently the
full overlap comparison detects $\kappa_{\rm d}$ in \eqref{h3:descent:ad:digon}, with no
lost sign or root-of-unity ambiguity.
\end{lemma}
\begin{proof}
For the regular seed bimodule take the interchange
$\rho(\one\rho)\to(\rho\one)\rho$ with output $\rho$.
Both paths go from the lower unit through the upper root to the
upper root. The block is invertible of size $M$ since
$[\rho^2:\rho]=M$. Hence some entry is nonzero and has the
single factor $\theta(w)/\theta(y)$ of \eqref{h3:descent:ad:vertexratio}.  For the odd bimodule, the proved uniform block
$I_{u,v_l}[k,j]$ is
\[
 q(k-l)\chi(k-l,l-j),
\]
which is nonzero for all indices.  Its two paths likewise have
one moving and one stationary step.  These are blocks
from Section~\ref{h3:part:odd}; no
nonvanishing of a general entry of $E$ is being assumed.
Tensoring with the remaining pointed charge orbit does not
change their nonvanishing.  The argument includes $M=1$ and
even or composite mass.
\end{proof}

For a pure finite two-root polygon, take a shortest parabolic
coset representative and compare the two reduced paths to its
longest vertex.  Every step is ascending and each path has one
permutation label at every stage.  Lemma \ref{h3:descent:ad:edge} multiplies
the whole path map by the product of its edge scalars, including
all its charge and multiplicity channels.  The normalized braid
therefore changes by the product along the source path divided
by the product along the target path.  This is the evaluation of
the edge cochain on the polygon boundary.  The statement applies
also to the commuting two-root polygon.

\paragraph{The boundary of a mixed three-cell}
Recall the diagonal quotient $Y=(\Sigma\times\Sigma)/W$ with vertex labels
$x^{-1}y$. In its cellular boundary each identified face is counted with its
incidence sign.

\begin{theorem}[Scalar descent and the mixed cocycle equation]
\label{h3:descent:ad:mixed}
Assume that the reference single-root actions and given actions
have been compared by labelled
$(\mathrm{Vec}_{\T},\mathcal H_s)$-linear comparisons, with their
common stabilizer maps fixed.  On every elementary pair cell
assume a labelled pointed-linear pair-module comparison whose
single-root restrictions are identified with these comparisons by
pointed-linear natural isomorphisms.  Assume also that on every mixed
three-cell there is one labelled pointed-linear equivalence of
the entire $(\mathcal C_J,\mathcal H_r)$ or
$(\mathcal H_r,\mathcal C_J)$ bimodule, whose restrictions are
identified with those comparisons through pointed-linear natural
isomorphisms.  Here $|J|=2$, and $\mathcal C_J$ retains its
marked tensor equivalence and normalized braid.

Then the residual comparison parameters descend to a
multiplicative ordinary cellular two-cochain
\[
 c:C_2(Y;\Z)\longrightarrow\C^\times.
\]
Changing the comparisons by an ordinary edge cochain $u$ sends
$c$ to $c\,\delta u$.  For every mixed three-cell $Q$,
\begin{equation}\label{h3:descent:ad:three}
 c(\partial Q)=1.
\end{equation}
\end{theorem}
\begin{proof}
The stabilizing maps agree on the two sides. Thus
Lemma~\ref{h3:descent:ad:groupoid} removes the pointed
groupoid cocycles, and Corollary~\ref{h3:descent:ad:vertices}
leaves scalars constant on the fibres. By
Lemma~\ref{h3:descent:ad:edge} and the formulas for the
three kinds of face there is one parameter per ordinary
face. Rescaling the edges by $u$ replaces $c$ by
$c\,\delta u$. In particular
Lemma~\ref{h3:descent:ad:primitive} gives its value on
the primitive digon in the quotient, including the sign.

Fix a mixed three-cell $Q$ and an equivalence of its two
bimodules. Identify its restrictions to the edges with the
chosen torus-linear comparisons. The resulting edge cochain
$v$ has the same value on an edge in every incident face
of $\partial Q$, since both the restriction and its
identification have been fixed on that edge. On a mixed
face \eqref{h3:descent:ad:square} or
\eqref{h3:descent:ad:digon} gives $c(F)=v(\partial F)$.
On a pure face bimodule linearity preserves the braid in
the marked category $\mathcal C_J$, so the polygon
calculation gives the same equality with the same $v$.
Consequently
\[
 c(\partial Q)=v(\partial\partial Q)=1.
\]
Each occurrence of a face enters with its integer
incidence coefficient. This includes repeated faces and
faces identified by stabilizers, even when the scalar
has finite order.
\end{proof}

The hypotheses explicitly require simultaneous pointed-linear
edge identifications.  Merely having separate unlabelled
module equivalences would not justify the common edge cochain
$v$.  For example, three parallel stabilizer directions impose
$\eta_{12}\eta_{23}=\eta_{13}$ on their restricted characters.
The shared marking and graded corner transport ensure this relation
before the present scalar comparison is applied.

\paragraph{A simultaneous normalization}
By He and Liu \cite[Lemma~11.2, Theorem~13.1, Corollary~13.3 and
Theorem~14.1]{h3-HL}, mixed three-cell boundaries generate the integral two-cycles
of $Y$ and $H_1(Y;\Z)=0$. Thus Theorem~\ref{h3:descent:ad:mixed} and
\eqref{h3:descent:ad:three} give $c=1$ on every two-cycle. Choose a spanning tree
in the one-skeleton and set $u=1$ on its edges. Close each remaining edge $e$ by
the tree path to a cycle $z_e$. Choose a two-chain $D_e$ with $\partial D_e=z_e$
and put $u(e)=c(D_e)$, independently of the filling. Expanding each face boundary
in these fundamental cycles gives $\delta u=c$. Rescaling by $u^{-1}$ therefore
removes all face parameters simultaneously.

The resulting simultaneous module isomorphisms of the left root functors identify
the two full tensor images in Theorem~\ref{cont:uniform:fc:unique}. The lift to
the tensorator thus respects the central marking.
\endgroup

\clearpage
\section{Pivotal structure and ribbon recognition}\label{main:B7}

To recover the ribbon category of representations of the vertex algebra we need
the pivotal structure of the boundary and the central lifts of the lattice
modules. The neutral category has very little freedom.
Each root occurs in its square, so a tensor automorphism
of the identity fixes every root, hence every object it
generates. On the full boundary there remains a character
of $P/Q$. The dimensions of the lattice modules determine
this character.

The charges also specify how to recover the full boundary from its neutral
component. The neutral and pointed factors each contain a copy of the charge group
$Q/MQ$. The diagonal algebra pairs a charge in one copy with its dual in the
other. Its central structure makes the category of modules over the underlying
algebra a tensor category, whether or not $P/MQ\to P/Q$ splits.

\subsection{The diagonal algebra and the full charge group}\label{sec:allrank-balanced}

Let $\mathcal T_{M,r}\subset\cP_{M,r}$ be the pointed subcategory on $Q/MQ$.
For the structural completion theorems below, fix a neutral fusion
category $\mathcal B_{M,r}$ with marked based ring $R_M(A_r)$ and a
fully faithful braided central lift
\[
 \widehat J:\mathcal T_{M,r}^{\mathrm{rev}}
           \longrightarrow Z(\mathcal B_{M,r})
\]
whose underlying objects are the distinct marked
charges. The reversed braiding lets us identify these
objects with the corresponding pointed objects in the
balanced product.

\begin{theorem}[The balanced boundary]\label{thm:balanced}
For the given neutral category and every $M,r\ge1$,
\[
 \tC^{\rm bal}_{M,r}=\cP_{M,r}^\rev\boxtimes_{\mathcal T_{M,r}^\rev}\mathcal B_{M,r}
\]
is a fusion category. As a linear category it is a sum of $N$
copies of $\mathcal B_{M,r}$ indexed by $P/Q$. It has rank
$N\prod_{i=1}^r(M+i)$, Frobenius--Perron dimension $NM^rP_{S_N}(t)$
and marked based ring
\[
 K_0(\tC^{\rm bal}_{M,r})=
 \Z[P/MQ]\otimes_{\Z[Q/MQ]}K_0(\mathcal B_{M,r})
 \cong\widetilde R_M(A_r).
\]
\end{theorem}

\begin{proof}
Put $D=\cP_{M,r}^{\rev}$, $\mathcal T=\mathcal T_{M,r}^{\rev}$
and $B=\mathcal B_{M,r}$. For the two embeddings into $Z(D)$
write $i_+(x)=(x,c_{x,-})$ and $i_-(x)=(x,c_{-,x}^{-1})$.
Consider the central diagonal algebra
\[
 E=\bigoplus_{a\in\Irr\mathcal T} i_-(a^*)\boxtimes\widehat J(a)
        \quad\text{in } Z(D)\boxtimes Z(B).
\]
Its multiplication is that of the canonical diagonal algebra of
$\mathcal T^{\rev}\boxtimes\mathcal T$. On diagonal simples the
self-braidings cancel. The diagonal pointed subcategory therefore
has the trivial quadratic form and admits the ordinary symmetric
graded model. In that model the multiplication is the group
multiplication and its separability section is the normalized
sum over factorizations. Thus $E$ is commutative and separable,
even for degenerate $\mathcal T$.

Let $J:\mathcal T\to B$ be the composite of $\widehat J$ with the forgetful
functor $Z(B)\to B$. The underlying algebra of $E$ in $D\boxtimes B$ is
$E_f=\bigoplus_{a\in\Irr\mathcal T}a^*\boxtimes J(a)$. Since only $a=\one$
contributes to $\Hom(\one,E_f)$, the free unit is simple. The
half-braiding of $E$ gives a tensor product over $E_f$ for which
free induction $F$ is tensor. Separability makes the module
category finite semisimple and every module a summand of a free
module. Free objects have duals by tensoriality, and taking the
dual idempotent gives a dual of each summand. This proves rigidity.

To see the balancing directly, free adjunction gives
\[
 \Hom(Fx,Fy)=\bigoplus_{a\in\Irr\mathcal T}
 \Hom_{D\boxtimes B}\bigl(x,y(a^*\boxtimes J(a))\bigr).
\]
The diagonal summands identify $F(pa,b)$ with $F(p,J(a)b)$.
A balanced functor acts on the displayed spaces by moving $a$
between the factors. The two-step balancing relation is precisely
composition by diagonal multiplication. This constructs its
factorization on free objects and hence on their idempotent
completion. The inverse crossing in $i_-$ gives the right action
on the first factor.

Choose one representative $p$ in each coset of $G/T$. In the
displayed formula the Homs between different representatives
vanish and for a fixed representative only $a=\one$ contributes.
Every free object is a sum of objects of this form. This proves
the linear decomposition. The balancing relation gives the
asserted ring. Each copy has the same dimensions, since it is
obtained by tensoring with an invertible, proving both numerical
formulas without splitting the charge sequence.
\end{proof}

The diagonal algebra identifies the underlying charges.
To retain their central lifts we use the other embedding
of the pointed category in its centre. Its image centralizes
the first embedding and hence descends through the diagonal
algebra.

\begin{proposition}[The full central lift]\label{prop:fullcentral}
For this balanced completion, the full pointed category $D=\cP_{M,r}^{\rev}$ embeds braidedly in $Z(\tC^{\rm bal}_{M,r})$ for every $M,N$. It extends the charge lift on $T=\mathcal T_{M,r}^{\rev}$. Its centraliser is nondegenerate of Frobenius--Perron dimension $NM^rP_{S_N}(t)^2$.
\end{proposition}
\begin{proof}
Use $D,B,E,F,i_\pm$ from the proof of Theorem~\ref{thm:balanced}.
By \cite[Theorem~3.20]{DMNO}, the centre of the balanced product $(D\boxtimes
B)_{E_f}$ is the category of local $E$-modules in $Z(D)\boxtimes Z(B)$. The
objects $i_+(p)\boxtimes\one$ centralise $E$ since $i_+(D)$ centralises
$i_-(D^\rev)$. Their free modules therefore give a braided tensor functor from all
of $D$. Its underlying functor is fully faithful: free adjunction gives
\[
 \bigoplus_{a\in \Irr\mathcal T}\operatorname{Hom}_D(p,p'a^*)
       \otimes\operatorname{Hom}_B(\one,J(a))
       =\operatorname{Hom}_D(p,p').
\]
Here the underlying charges $J(a)$ are distinct, as can be seen by evaluation at the base object. To check the marking, identify $F(a,\one)$ with $F(\one,J(a))$ by the summand indexed by $a$ (or its inverse for the reverse identification). Passing this identification through $F(\one,b)$ is precisely the half-braiding of $\widehat J(a)$ with $b$ in the central algebra. These free objects and the pointed objects generate the balanced category. This verifies the extension on the specified charges.

The category $D$ is nondegenerate. Under $Z(D)=i_+(D)\boxtimes i_-(D^\rev)$ the algebra $E$ belongs to the last two factors of $D\boxtimes D^\rev\boxtimes Z(B)$. Hence the complementary factor in the centre is $(D^\rev\boxtimes Z(B))^0_E$. Dividing $\FPdim Z(\tC^{\rm bal}_{M,r})$ by $\FPdim D=NM^r$ gives the asserted dimension. In the coprime case $D=\mathcal A'^\rev\boxtimes T$ splits orthogonally, and the answer simplifies to $\mathcal A'\boxtimes\Cent_{Z(B)}(\widehat J(T))$.
\end{proof}
The common spherical trace and marked pivotal uniqueness are proved in Section~\ref{h3:section:pivotal}.

\subsection{The pivotal structure and the central lift}\label{h3:section:pivotal}

A module trace for one right root is determined up to
a factor on each indecomposable component. To make the
traces agree on intersecting components, we use the
dimension character of the same charged permutation ring
on all of them.

\subsubsection{A common trace for the root actions}\label{h3:part:pivot}
\begingroup

\providecommand{\C}{}\renewcommand{\C}{\mathbb C}
\providecommand{\Z}{}\renewcommand{\Z}{\mathbb Z}
\providecommand{\one}{}\renewcommand{\one}{\mathbf1}
\providecommand{\id}{}\renewcommand{\id}{\mathrm{id}}
\providecommand{\Hom}{}\renewcommand{\Hom}{\operatorname{Hom}}
\providecommand{\End}{}\renewcommand{\End}{\operatorname{End}}
\providecommand{\Fun}{}\renewcommand{\Fun}{\operatorname{Fun}}
\providecommand{\FPdim}{}\renewcommand{\FPdim}{\operatorname{FPdim}}
\providecommand{\Dim}{}\renewcommand{\Dim}{\operatorname{Dim}}
\providecommand{\Irr}{}\renewcommand{\Irr}{\operatorname{Irr}}
\providecommand{\Aut}{}\renewcommand{\Aut}{\operatorname{Aut}}

Put $n=r+1$, $t>1$, $t+t^{-1}=M+2$, and choose one common branch
$q\in\{t,t^{-1}\}$. Here $q$ denotes the scalar branch
parameter. The quadratic refinement of Section~\ref{h3:part:seedF}
will play no role in this trace calculation. Write
$\delta=q-1$, so
\begin{equation}\label{h3:pivot:eq:root-dimension}
             \delta^2=M(1+\delta)=Mq.
\end{equation}
For $w\in S_n$ write $d(w)=n-c(w)$ and let $\ell(w)$ be Coxeter
length. On the formal simple set of $R_M(A_r)$ define
\begin{equation}\label{h3:pivot:eq:weights}
    v_{a,w}=\delta^{d(w)}q^{(\ell(w)-d(w))/2}.
\end{equation}
The exponent is a nonnegative integer: reflection length $d(w)$ is
at most Coxeter length and has the same parity. The positive branch
is the stated Frobenius--Perron character, and the other is its field
conjugate. Consequently both are real nowhere-zero ring characters,
and $v_o=1$ for $o=b_{0,1}$.

\begin{theorem}[Simultaneous trace and spherical structure]
\label{h3:pivot:thm:common-trace}
Let $\mathcal M$ be the split semisimple category on the formal basis
$b_{a,w}$. For each simple root $s$, suppose $\mathcal M$ has the
specified right action of a spherical near-group seed $\mathcal H_s$
of type $\Z/M+M$, with charge dimensions one and root dimension
$\delta$. Its simple-object action matrices are those prescribed by
$R_M(A_r)$. Let $\mathcal E$ be the category of endofunctors carrying
separate module constraints for every such action, with transformations
preserving all constraints.

The weighted ordinary trace
\begin{equation}\label{h3:pivot:eq:Theta}
 \Theta_m(f)=\sum_{b\in\Irr\mathcal M}
                  v_b\operatorname{Tr}(f_b)
\end{equation}
is simultaneously a module trace for every right root action. It gives
a pivotal structure on every rigid fusion subcategory of $\mathcal E$
closed under the ordinary adjoints. If a subcategory $\mathcal B$ has
simple tensor unit and acts on $\mathcal M$ by the prescribed roots and charges
with connected action graph, that pivotal structure is spherical. Here the
vertices are the simple labels $b_{a,w}$, and two vertices are joined when one
occurs in the action of a root or charge on the other.
If additionally its simple functors $F_b$ satisfy $F_b(o)=b$, then
\begin{equation}\label{h3:pivot:eq:category-dimensions}
      \dim(F_b)=v_b,\qquad
      \Dim(\mathcal B)=M^rP_{S_n}(q).
\end{equation}
The conclusions apply to any finite fusion closure satisfying these
explicit action and adjoint hypotheses, on the specified common
spherical seed branch.  No identification of all products of simple
objects with the formal based ring is required.
\end{theorem}

\begin{proof}
Fix a root $s$. For a seed simple $u$ let
$N_u(b,c)=[b\mathbin{\triangleleft}u:c]$. The ring-character identity gives
\[
         \sum_cN_u(b,c)v_c=\dim_{\mathcal H_s}(u)v_b.
\]
The dimension matrix of this module category is
$Q_s=\sum_u\dim(u)N_u$, up to the transpose convention for right
actions. Rigidity and sphericality make this matrix symmetric, so the
transpose convention has no effect. Hence
\[
 Q_s v=\Bigl(\sum_u\dim(u)^2\Bigr)v
       =\Dim(\mathcal H_s)v.
\]
All entries of $v$ are nonzero. For each indecomposable
component restrict the eigenvector identity to its block of
$Q_s$ and apply \cite[Proposition~5.4]{h3-Schaumann} to the
corresponding left action of the opposite spherical seed.
The direct sum of these module traces has the prescribed
weights. A trace on a split semisimple category is determined
by its weights on simple identities, so it is precisely
\eqref{h3:pivot:eq:Theta}. This argument applies separately to every root action
and gives the same trace, including its scale on every component.

For clarity the two indecomposable root-module shapes can also be
checked directly. The regular component has weight vector
$(1,\ldots,1,\delta)$ and dimension matrix $vv^{\mathsf T}$.
The group-algebra module has one fixed object and $M$ freely permuted
objects, and has weight vector $(M,\delta,\ldots,\delta)$ and dimension
matrix $vv^{\mathsf T}/M$. Identity \eqref{h3:pivot:eq:root-dimension} verifies
both formulas. Every occurrence in $\mathcal M$ has a nonzero scalar
multiple of the corresponding vector. Positivity of the weights is
not needed.

Choose ordinary adjoints in the finite semisimple category
$\mathcal M$. Each adjoint has its canonical module constraints for
each right action, since units and counits determine them. For
$F\in\mathcal E$ the single trace pairing defines the natural map
$a_F:F\longrightarrow F^{ll}$ through the chain
\[
 \Hom(n,Fm)\simeq\Hom(F^ln,m)
 \simeq\Hom(m,F^ln)^*
 \simeq\Hom(F^{ll}m,n)^*
 \simeq\Hom(n,F^{ll}m).
\]
This is the double-adjoint construction of \cite[Theorem 4.5]{h3-Schaumann}.
Its underlying linear map uses the same ordinary adjunctions and the
same $\Theta$ for every root. Applying that theorem to each seed
therefore proves that this one map preserves every module constraint.
There is no choice of different maps to reconcile. Naturality and
multiplicativity under composition likewise hold for the same map.
It restricts to a pivotal structure on $\mathcal B$.

The trace $\Theta$ is compatible with the resulting endofunctor action
by \cite[Corollary 4.6]{h3-Schaumann}. The assertion can be checked in any
one seed endofunctor category and then restricted. The joint action is
indecomposable because its specified root-and-charge graph is connected.
All simple weights in \eqref{h3:pivot:eq:Theta} are real, so
\cite[Proposition 5.10(iii)]{h3-Schaumann} makes the resulting pivotal
structure spherical. Equivalently, that proposition applies directly
to this $\mathcal B$-module trace.

Compatibility on the identity of $F_b(o)$ gives
$\Theta_{F_b(o)}(\id)=\dim(F_b)\Theta_o(\id)$, proving the first
formula in \eqref{h3:pivot:eq:category-dimensions}. Since
$\delta^2=Mq$, $v_{a,w}^2=M^{d(w)}q^{\ell(w)}$.
There are $M^{r-d(w)}$ charges above $w$. Summing the squares yields
$M^r\sum_wq^{\ell(w)}$ as asserted.
\end{proof}

\begin{remark}[The two dimension characters]
The positive and negative branches generally have
different associators. The choice of spherical cyclic
categories, with the tensor and central data of
Section~\ref{h3:part:seedF}, precedes the trace construction.
The theorem extends that choice to higher rank once the
simultaneous action has finite fusion closure. A field
automorphism transports the associators, the module
constraints and the central maps along with the dimensions.
\end{remark}

\begin{lemma}[Spherical descent along a dominant tensor functor]
\label{h3:pivot:lem:spherical-descent}
Let $F:\mathcal S\to\mathcal C$ be a dominant tensor functor of
fusion categories, with $\mathcal S$ spherical. Suppose a ring
character $v:K_0(\mathcal C)\to\mathbb R$ is nonzero on every simple,
satisfies $v(\one)=1$, and satisfies $v(Fs)=\dim_{\mathcal S}(s)$
for every $s$. Then $\mathcal C$ has a spherical structure whose
simple dimensions are $v$.
\end{lemma}

\begin{proof}
Use $F$ to regard the underlying semisimple category of $\mathcal C$
as a right $\mathcal S$-module. The dimension-matrix criterion used
above shows that the weighted trace with weights $v$ is an
$\mathcal S$-module trace: multiplication by each $F(s)$ has the
required eigenvalue on $v$, and summing with coefficients $\dim(s)$
gives the dimension-matrix eigenvalue $\Dim(\mathcal S)$.
Dominance makes this module category indecomposable.

Left tensoring gives a fully faithful tensor functor
\[
 L:\mathcal C\longrightarrow\Fun_{\mathcal S}(\mathcal C,\mathcal C).
\]
Indeed an $\mathcal S$-module transformation $L_x\to L_y$ is
determined on $F(s)=\one\mathbin{\triangleleft}s$ by its component
at $\one$. Every object is a retract of some $F(s)$ by dominance,
so naturality determines it everywhere. Conversely a map $x\to y$
extends by tensoring with the identity. Ordinary adjoints of these
left tensors are again left tensors, with the rigid duals in
$\mathcal C$; their units and counits preserve the right action.
The pivotal structure of \cite[Theorem 4.5]{h3-Schaumann} therefore
restricts to $L(\mathcal C)$. The trace remains a module trace for
this left action by its Corollary 4.6. Evaluating at $\one$ gives
dimensions $v$, and Proposition 5.10(iii) makes this pivotal
structure spherical since the trace weights are real.
\end{proof}

\begin{corollary}[The balanced candidate has its specified pivotal branch]
\label{h3:pivot:cor:balanced-pivot}
Let $\mathcal B_{M,r}$ be a finite fusion closure satisfying
Theorem~\ref{h3:pivot:thm:common-trace}, with simple evaluations
$F_{a,w}(o)=b_{a,w}$ and a fully faithful marked central lift of
$\mathcal T_{M,r}^{\mathrm{rev}}$. On its specified common spherical
seed branch, the balanced category
\[
 \widetilde{\mathcal C}^{\rm bal}_{M,r}
    =\mathcal P_{M,r}^{\rm rev}
        \boxtimes_{\mathcal T_{M,r}^{\rm rev}}\mathcal B_{M,r}
\]
has a spherical structure with root dimension $q-1$, charge dimension
$d_\rho(p)$, and the following dimensions. As in Theorem~\ref{thm:balanced} put
$[p,b]=F(p,b)$ for the free module, with $[pa,b]\simeq[p,J(a)b]$ for a charge
$a\in Q/MQ$. Then
\[
 \dim([p,b_{a,w}])=d_\rho(p)v_{a,w},\qquad
 \Dim(\widetilde{\mathcal C}^{\rm bal}_{M,r})
           =nM^rP_{S_n}(q).
\]
This assertion uses the given finite closure and its dimensions, without a full based-ring recognition hypothesis.
\end{corollary}

\begin{proof}
The relative tensor-product construction for fusion categories over
the given braided torus supplies a dominant tensor functor from
$\mathcal S=\mathcal P_{M,r}^{\rm rev}\boxtimes\mathcal B_{M,r}$.
Its existence uses the central lift, not the additional based-ring
identification used for the rank formulas in Theorem~\ref{thm:balanced}.
Its underlying linear category consists of one copy of $\mathcal B$
per coset of $Q/MQ$ in $P/MQ$. Thus the stated dimension function
is nonzero on simples. It is well defined under the balancing
relation because $d_\rho$ and the pivotal dimensions of the neutral
charges are both one on $Q/MQ$. The multiplication law in the
balanced Grothendieck ring shows it is a ring character, and its
pullback is the spherical dimension character of $\mathcal S$.
Apply Lemma~\ref{h3:pivot:lem:spherical-descent}. Finally $d_\rho(p)^2=1$,
so summing squared dimensions gives the displayed global dimension.
\end{proof}

\paragraph{The universal grading and uniqueness}

\begin{lemma}[Root squares determine the universal grading]
\label{h3:pivot:lem:universal-grading}
Suppose a fusion category $\mathcal C$ is generated under sums,
tensor products and subobjects by an abelian group $G$ of distinct
invertibles and self-dual simples $X_1,\ldots,X_r$. Suppose
\[
 X_i^2=\bigoplus_{a\in T_i}g_a\oplus M X_i,\qquad M>0,
\]
and let $T$ be the subgroup generated by the $T_i$. If $\mathcal C$
has a faithful grading by $H=G/T$ for which $g$ has degree $gT$,
then its universal grading group is exactly $H$. Its neutral component
$\mathcal B$ has trivial universal grading whenever it is generated by
the roots and $T$.
\end{lemma}

\begin{proof}
In every grading, simplicity makes each $X_i$ homogeneous and the
summand $X_i\subset X_i^2$ forces $\deg X_i=e$. Every member of
$T_i$ also has degree $e$. As the stated objects tensor-generate,
the universal grading group is generated by the images of $G$ and is
a quotient of $G/T$. The given faithful $H$-grading supplies an inverse
quotient map, so both are isomorphisms. Apply the same argument within
$\mathcal B$, where all generating invertibles belong to $T$.
\end{proof}

\begin{corollary}[Pivotal uniqueness]
\label{h3:pivot:cor:pivot-uniqueness}
The neutral category in Lemma~\ref{h3:pivot:lem:universal-grading} has at most
one pivotal structure. On the full category pivotal structures form,
when nonempty, a torsor for $\widehat H$. Prescribing the pivotal
dimensions of the marked charges $G$ selects at most one. In the
Flohr case $H=P/Q\cong\Z/n$, a spherical structure has at most two
spherical alternatives. There is only one when $n$ is odd.
Every charge-preserving tensor equivalence between two such spherical
categories with the same prescribed charge dimensions is pivotal.
\end{corollary}

\begin{proof}
The ratio of two pivotal structures is a tensor automorphism of the
identity. On a simple $X_i$ its scalar $z_i$ satisfies both
$z_i^2=z_i$ and $z_i\ne0$, so $z_i=1$. The root squares then force
the scalar one on $T$. On a simple of degree $h$, the remaining
scalar is a character $\chi(h)$, and every character occurs. Charge
objects realize all degrees, proving the marked uniqueness. For two
spherical structures the dimensions of a simple and its dual agree
and are nonzero, hence $\chi(h)=\chi(h)^{-1}$. Thus spherical changes
are precisely the order-at-most-two characters. Pulling back a pivotal
structure along a tensor equivalence and using this uniqueness proves
the last assertion.
\end{proof}

The same grading controls the ambiguity in a lift of an
invertible to the centre. We first compare the half-braidings
on a fixed underlying object. For a group of such objects
we must also compare the tensorators.

\begin{lemma}[Differences of lifts of an invertible]
\label{h3:pivot:lem:lift-difference}
If an invertible $g\in\mathcal C$ has two half-braidings, their ratio
is a character of the universal grading group. In particular the
forgetful map on invertible isomorphism classes
$\Irr Z(\mathcal B)_{\rm pt}\to\Irr\mathcal B_{\rm pt}$ is injective
when $\mathcal B$ has trivial universal grading.
\end{lemma}

\begin{proof}
For a simple $X$, $g\otimes X$ and $X\otimes g$ are simple, so the
two half-braidings differ by a scalar $\lambda_X$. Naturality extends
these scalars to a natural automorphism of the identity. The two
half-braiding hexagons give $\lambda_Z=\lambda_X\lambda_Y$ for every
simple summand $Z\subset X\otimes Y$. These are exactly the relations
of a character of the universal grading group. Conversely such a
character multiplies any half-braiding to another.
\end{proof}

\begin{theorem}[Rigidity of the marked central lift]
\label{h3:pivot:thm:central-rigidity}
Use the hypotheses of Lemma~\ref{h3:pivot:lem:universal-grading}, and suppose
$H=G/T$ is cyclic. Let $\mathcal D$ be a braided pointed category
on $G$. Any two braided central lifts
\[
       J,J':\mathcal D\longrightarrow Z(\mathcal C)
\]
which forget to the same labels $g\in G$ are braided tensor naturally
isomorphic. In particular, a tensor equivalence preserving the marked
charge labels automatically intertwines the two prescribed central
lifts, up to braided tensor natural isomorphism.
\end{theorem}

\begin{proof}
Choose isomorphisms of the underlying invertibles. By
Lemma~\ref{h3:pivot:lem:lift-difference}, the ratio of the half-braidings on
the object $g$ is a character of $H$. Write its value at degree $h$
as $\beta(g,h)$. Compatibility with tensor products in $J,J'$ makes
$\beta:G\times H\to\C^\times$ a bicharacter; scalar tensorators
cancel in this equation. Since both functors are braided from the same
source, their self-braidings agree. Therefore
\begin{equation}\label{h3:pivot:eq:diagonal-beta}
                     \beta(g,gT)=1\quad(g\in G).
\end{equation}
For $a\in T$, apply \eqref{h3:pivot:eq:diagonal-beta} to $ga$ and to $g$.
It gives $\beta(a,gT)=1$. Surjectivity $G\to H$ implies that
$\beta$ is trivial on $T\times H$ and hence descends to
$H\times H$. Equation \eqref{h3:pivot:eq:diagonal-beta} says that this
bicharacter is alternating. An alternating bicharacter on a cyclic
group is trivial. Thus the chosen underlying isomorphisms already
intertwine the half-braidings.

The discrepancy between their tensorators is now a scalar normalized
$2$-cocycle on $G$. Braidedness makes it symmetric. A symmetric
$2$-cocycle on a finite abelian group over $\C^\times$ is a coboundary:
its associated abelian central extension splits because
$\C^\times$ is divisible, or equivalently
$H^2(G,\C^\times)$ is detected by the alternating commutator.
Rescaling the chosen isomorphisms by the splitting cochain makes them
monoidal. They are then automatically braided. Applying this to the
transported lift under a charge-preserving tensor equivalence proves
the last assertion.
\end{proof}

\begin{remark}
The isomorphisms of the two lifts form a torsor for
$\widehat G$. If an isomorphism is prescribed on $T$, its
ratio with the restriction of a chosen comparison is a
character of $T$. Extend it to $G$ by divisibility of
$\C^\times$ and correct the comparison by that extension.
The remaining choices form a torsor for $\widehat{G/T}$.
For a noncyclic quotient the alternating bicharacter in the
proof can itself be nontrivial.
\end{remark}

\paragraph{Reconstruction from central invertibles}

The balanced construction has a converse. If the
chosen invertibles meet every homogeneous component, each
object can be translated into the neutral category. Two
choices of translation differ by a neutral invertible,
which is exactly the relation imposed by balancing.

\begin{theorem}[Central invertibles reconstruct the full category]
\label{h3:pivot:thm:actual-balanced}
Let $\mathcal C=\bigoplus_{h\in H}\mathcal C_h$ be faithfully graded,
put $\mathcal B=\mathcal C_e$, and suppose a braided pointed category
$\mathcal D$ on $G$ has a fully faithful underlying central lift into
$\mathcal C$. Suppose $G\to H$ is onto, with kernel $T$, and the
underlying objects of $\mathcal D$ lying in $\mathcal B$ are exactly
those of $T$. Restrict the lift to $T$ to make $\mathcal B$ a category
over $\mathcal T=\mathcal D|_T$. Then the multiplication functor gives
a canonical central tensor equivalence
\begin{equation}\label{h3:pivot:eq:actual-balanced}
          \mathcal D\boxtimes_{\mathcal T}\mathcal B
                       \simeq\mathcal C.
\end{equation}
No splitting of $0\to T\to G\to H\to0$ is required.
\end{theorem}

\begin{proof}
Write $c_{d,b}:db\to bd$ for the given half-braiding. The
tensorator of $(d,b)\mapsto db$ is, up to reassociation,
\[
      dbd'b'\xrightarrow{\,1_d\otimes c_{d',b}^{-1}\otimes1_{b'}\,}
      dd'bb'.
\]
Its pentagon is the central hexagon with the associativity
constraints restored. The balancing $((da),b)\mapsto(d,ab)$
is reassociation. In the diagonal model of
Theorem~\ref{thm:balanced} it evaluates $a^*a$ at the unit.
On a product of two diagonal summands this evaluation agrees
with their multiplication by monoidality of the given lift.
Moving a diagonal summand across $b$ uses $c_{a,b}$ and the
inverse crossing in the tensorator, which cancel. This gives
a tensor functor on the balanced product. The same computation
on $(d,\one)$ identifies its central structure with the given
one on $\mathcal C$.

Choose representatives $g_h\in G$ only to check that this functor
is an equivalence. As a right $\mathcal T$-module category,
$\mathcal D$ is a direct sum of its regular coset module categories.
Consequently the relative product is, as a linear category, one copy
of $\mathcal B$ for each $h$, represented by $(g_h,b)$. Images of
different copies have different grades, so their Hom spaces vanish.
On one copy, tensoring with $g_h$ is an equivalence
$\mathcal B\to\mathcal C_h$, with inverse tensoring with $g_h^{-1}$.
It is fully faithful and essentially surjective there. Thus the
factored tensor functor is an equivalence on every component and on
the whole category. The choices of representatives played no role
in its construction.
\end{proof}

\begin{corollary}[The full Flohr boundary]
\label{h3:pivot:cor:physical-completion}
Take the lattice boundary $\mathcal C=(\operatorname{Rep}V_{n,M+2})_A$
and its neutral component $\mathcal B$. The marked lattice algebra of
Corollary~\ref{cor:H2fromH1}, the $P/Q$-grading of the boundary by monodromy with
the simple currents in Section~\ref{detail:paired-fundamental-grading}, and
Lemma~\ref{lem:physical-root-generation} give, for every $n\ge2$, $M\ge1$,
\[
 \mathcal C\simeq
 \mathcal P_{M,r}^{\rm rev}
       \boxtimes_{\mathcal T_{M,r}^{\rm rev}}\mathcal B.
\]
This is an equivalence of the tensor categories with their
central pointed lift. The universal grading is $P/Q$ and the
neutral universal grading is trivial. In particular, once a
charge-preserving tensor equivalence of the neutral physical category
with an independent neutral candidate has been proved, its full
central completion introduces no new associator, central-lift or
pivotal-marking obstruction. The prescribed lattice dimensions
$d_\rho$ determine the full pivotal marking.
\end{corollary}

\begin{proof}
Use the local-module central lift supplied by
Corollary~\ref{cor:H2fromH1} and the full-weight-current grading
in Lemma~\ref{lem:physical-root-generation}, with
$G=P/MQ$, $T=Q/MQ$, $H=P/Q$. Each grading component contains
a local invertible. The neutral component is generated by the roots
and $T$, by Lemma~\ref{lem:physical-root-generation}. Apply
Theorem~\ref{h3:pivot:thm:actual-balanced}, Lemma~\ref{h3:pivot:lem:universal-grading},
Corollary~\ref{h3:pivot:cor:pivot-uniqueness} and
Theorem~\ref{h3:pivot:thm:central-rigidity}. The equivalence can be equipped
with the pulled-back spherical structure. When compared with
an independently supplied spherical structure having the same
$d_\rho$ values, pivotal uniqueness makes that comparison pivotal.
\end{proof}

\endgroup

\subsection{Recognition by the marked relative centre}

The reconstructed full boundary $\tC_{M,N-1}$ is now pivotally equivalent to the
category of all right $A$-modules in $\Rep(V_{N,M+2})$, with the central lifts of
each $U_g$ identified.
The corresponding functor on centres therefore identifies
the centralizers of the same pointed subcategory, with
their twists.

\begin{theorem}[Relative-centre recognition]\label{thm:relcentre}
Let $\widetilde{\mathcal C}_{M,N-1}$ be the coherent
boundary constructed in this paper, with its physical pivotal
structure and marked central lift of $\cP_{M,N-1}^{\rev}$.
The marked pivotal equivalence
\[
 E:\widetilde{\mathcal C}_{M,N-1}\longrightarrow
       \Rep(V_{N,M+2})_A
\]
induces a ribbon equivalence
\begin{equation}\label{eq:relcentre}
 \Rep(V_{N,M+2})\simeq_\rib
 \Cent_{Z(\widetilde{\mathcal C}_{M,N-1})}
                   (\cP_{M,N-1}^{\rev}).
\end{equation}
\end{theorem}
\begin{proof}
Theorem~\ref{cont:uniform:fc:unique},
Proposition~\ref{cont:uniform:fc:lift}, and
Corollary~\ref{cont:uniform:fc:h3} provide $E$, its tensorator,
its pivotal comparison, and its compatibility with the complete
central marking. Thus $Z(E)$ is a ribbon equivalence preserving
the indicated pointed subcategory. Compose it with the boundary equivalence of
Theorem~\ref{thm:actual-relative-centre} in this paper.
The composite identifies the two centralizers, proving
\eqref{eq:relcentre}. The Frobenius--Perron dimension is given by \eqref{eq:FPdim}.
\end{proof}

Under the induced equivalence of the full Drinfeld centres, the forgetful functor
in the coordinates of Theorem~\ref{thm:actual-relative-centre} still has the form
$(X,g)\mapsto F_A(X)\otimes_A U_g$.

\subsection{Simple objects under the equivalence}\label{sec:recognition-summary}
In the centre the induced unit distinguishes the
pairs $(X,g)$ for which $X$ occurs in $U_{-g}|_V$.
Part~I identifies these constituents by their principal
traces (Section~\ref{detail:full-bulk}) and gives their
multiplicities in Theorem~\ref{cont:lb:lb:branch}. To
find the image of an arbitrary simple under the forgetful
functor it remains to match these constituents with the
irreducible representations of the boundary ring. Restriction to the maximal
parabolic obtained by separating the last slot removes a box from one partition.
This operation distinguishes their Young labels.

\Needspace{32\baselineskip}
\section{Restriction and the tube algebra}\label{main:B8}

For $V_{3,4}$ the $39$ simples absent from the lattice
restrictions have free images supported entirely on the
nonlocal boundary objects. Which of these objects occur,
and with what multiplicities? More generally, for a simple
$V_{N,k}$-module $X$ and a simple boundary object $b$ we
seek
\[
                 n_X(b)=[F_A(X):b].
\]
The class of $F_A(X)$ is central in the boundary ring.
Its scalar on each irreducible representation is a quotient
of two entries of the modular $S$-matrix of Part~I.
The induced unit identifies the column in this quotient.
Character inversion then gives all the $n_X(b)$, and
adjunction gives the sizes of the matrix blocks of the
tube algebra.

\subsection{Restriction to the boundary}

A character of the lattice charges specifies a point $X$ of the weight torus
$M^{-1}P/Q$. The Weyl group permutes its coordinates. Over a point of the orbit
there can be several irreducible representations of the boundary ring. They are
indexed by partitions, one for each symmetric group in the stabilizer of $X$.
Restriction along the marked parabolics will identify those partitions.
\subsubsection{The weight torus and the Young labels}

Put $D=V_{N,M+2}$, $\mathcal C=\Rep D$, $A=U_{M,N-1}|_D$ and $\mathcal B=\mathcal
C_A$. Write $\Phi:Z(\mathcal B)\to\mathcal B$ for the forgetful functor. As before
$G=P/MQ$ and $D_e=M^{-1}P/Q$.
For $\delta\in G$ the lattice label of $U_\delta$ is
$y_\delta=\rho-\delta/M+Q$. The corresponding Fourier coordinate
is $X_\delta=-y_\delta$. The sign is relevant even when the
two scalar theta series coincide.
Characters of $G=P/MQ$ are indexed by $X\in D_e=M^{-1}P/Q$,
where $X=x+Q$ and $\chi_X(p)=e^{2\pi i(x,p)}$.
For each colour $C\in\R/\Z$ let $m_C$ be the number of coordinates of $x$ with
residue $C$. The stabilizer of $X$ is the Young group $H_X=\prod_C S_{m_C}$
permuting equal colours.

\begin{lemma}\label{lem:Rtblocks}
The group $G$ is central in $\widetilde R_M(A_{N-1})$. If $E_X$
is the Fourier idempotent of $\chi_X$, then
\[
 \widetilde R_M(A_{N-1})\otimes\mathbb C
       =\bigoplus_{X\in D_e}E_X\widetilde R_M(A_{N-1}),
 \qquad
 E_X\widetilde R_M(A_{N-1})
       \cong\bigotimes_C H_{m_C}(t).
\]
The block has basis $E_Xg_w$, $w\in H_X$. Its irreducibles are
$E=(X,\boldsymbol\lambda)$, where $\lambda_C\vdash m_C$, with
\[
 \dim E=\prod_Cf^{\lambda_C},\qquad
 f_E=NM^{N-1}\prod_Cs_{\lambda_C}(t).
\]
Here $s_\lambda$ is the Schur element of Proposition~\ref{prop:blocks},
with $s_{(m)}(t)=P_{S_m}(t)$ for $g_s\mapsto t^{1/2}$.
For the coefficient trace $\tau$ and primitive central idempotent
$e_E$, the normalization is
\[
 \tau(e_Ea)=\frac{\chi_E(a)}{f_E},\qquad
 \tau(e_E)=\frac{\dim E}{f_E}.
\]
\end{lemma}
\begin{proof}
In the weight-lattice Yokonuma--Hecke realization of
Section~\ref{paperII:sec:boundary-ring} the ring lies in the centralizer of the
torus algebra $\C[G]$ generated by the charges. Indeed
$E_Xg_w=g_wE_{w^{-1}X}$, and $E_Xe_{H_w}$ is $E_X$ or zero
according as $\chi_X$ is trivial on $H_w=(1-w)G$ or not.
This is exactly the condition $wX=X$. The surviving basis is
therefore $E_Xg_w$, $w\in H_X$, and its multiplication is the
Hecke algebra of the Young subgroup \cite{JPdA}.
The trace on this block is $|G|^{-1}$ times the canonical Hecke
trace because $\tau(E_X)=|G|^{-1}$. Its irreducible trace weights
are consequently $1/(|G|\prod_Cs_{\lambda_C}(t))$, proving the
codegree formulas.
\end{proof}

Corollary~\ref{cont:actualR2} identifies this ring with the marked boundary ring independently of labelled Levi branching.
To use its characters in the central action, we next fix the
partition names in the induced-unit representation spaces.

Removing the last slot leaves the other colours
unchanged. In the colour of the removed slot the stabilizer
loses one letter. It is important to identify this operation
on the lattice summands themselves, since the list of block
sizes is unchanged by transposing the partitions.

Let $E$ denote for the moment the intermediate vertex algebra obtained by
separating the last coordinate, as in Section~\ref{main:B2}. Put $m=N-1$ and embed
$S_m$ as the permutations fixing this coordinate. For $w\in S_N$ write
\[
 K_w=M+2-w-w^{-1},\qquad D_w=K_w^{-1}P/Q,\qquad Q_w(y)=\tfrac12(y,K_wy)\pmod{\Z}.
\]
In the character description of Part~I a simple $D$-module $X$ has an array
$m(X)$ of principal trace coefficients indexed by $(w,y)$ with $y\in D_w$. Write
$R$ for the restriction of an array to $w\in S_m$. Its adjoint $R^*$ takes a
parabolic array back to the full set of components.

\begin{lemma}[One-box restriction]\label{lem:actual-onebox}
For the last-coordinate parabolic $D\subset E\subset U_{M,N-1}$ the matrix of $R$
in the simple character bases is the one-box matrix of
Proposition~\ref{prop:parabolic}. Its entry $R_{Y,X}$ is the multiplicity of $X$
in $Y|_D$. These restrictions induce the
ordinary one-box restriction on the induced-unit boundary
representations, with the same colour marking.
\end{lemma}
\begin{proof}
Put $p=(1,\ldots,1,-m)$, and
$Q'=A_{N-2}\perp\mathbb Zp\subset Q$.
The marked maximal-parabolic construction gives the extension
of $V_{m,M+2}\otimes V_{\sqrt M\mathbb Zp}$ by the $m$ current
sectors with transverse cosets $jp/m+\mathbb Zp$.
Its containment of $D$ follows from the cyclic averaging and
outer-fibre argument of Corollary~\ref{cor:allparabolic-gram}.
The mass-one case is included on p.~\pageref{par:mass-one-maximal}.
The principal map has nonnegative outer charge and zero sheet the
ordered Miura composition, by the marked cut square
\eqref{eq:marked-cut-square}. The Hamiltonians agree in $L_0$ and
translation, so every parabolic simple has finite energy spaces
and semisimple transverse charge. A term of nonzero transverse charge shift takes
each eigenspace into a different one and has zero trace. All shifts in a principal
insertion are nonnegative. Hence in any product only terms from the zero sheet
contribute to the trace.

For a simple $E$-module $Y$, take the array of its character coefficients in the
product theory of the first $m$ slots and the transverse lattice. The group
$I=Q/Q'$ of extension currents acts by translation. The transverse sectors are
distinct, so the action is free. For $v\in S_m$,
Proposition~\ref{prop:parabolic}(3) identifies the quotient of the local labels by
$I$ with $D_v$. Write $f=m^E(Y)$ for the array on this quotient, with coefficient
$f_{v,y}$ at $(v,y)$. The $m$ cosets in a
free orbit partition $y+Q$ once. There is no extra factor of $m$.
To recover the principal traces, put $C_v=(v-t)/\sqrt t$ as in Part~I. Write
$y_m$ for the component in the first $m$ slots of sum zero and $ap$ for the
perpendicular component. Then $\rho_N=\rho_m+p/2$ and $C_v(y_m+ap)=C_vy_m-\sqrt
M\,ap$. If $[S]$ denotes the sum of point masses at the momenta in $S$, the
measure representing the complete principal traces of $Y|_D$ before Weyl averaging
is
\[
 \nu_Y=\frac1{m!}\sum_{v\in S_m}\sum_{y\in D_v}
                     f_{v,y}[C_v(y+Q)].
\]
All background shifts are included. Fock--Verma comparison at
singular parameters again follows by polynomial continuation.
With the array inner products normalized by $1/N!$ and $1/m!$,
the adjoint of the component restriction $R:m(X)\mapsto (m(X)_{v,y})_{v\in
S_m,\,y\in D_v}$ is
\[
 (R^*f)_{w,y}=\frac1{m!}
     \sum_{\substack{g\in S_N\\g^{-1}wg\in S_m}}
                  f_{g^{-1}wg,g^{-1}y}.
\]
Its measure is $N!^{-1}\sum_g g_*\nu_Y$, because
$C_{gvg^{-1}}g=gC_v$. Complete principal injectivity identifies
$[Y|_D:X]=\langle m(X),R^*f\rangle=R_{Y,X}$.
Since $v$ fixes the last slot, its residue $u$ gives the ordered pair $(u,u)$ in
the record of consecutive residues along cycles. If this fixed state occurs $a$
times, distinguishing the last copy reduces its stabilizer from $S_a$ to
$S_{a-1}$. The other factors are unchanged. Ordinary restriction of the
symmetric-group character gives one-box removal with multiplicity one.

For the tower $D\subset E\subset U_{M,N-1}$, restriction gives naturally
\[
 \Hom_D(X,U_g|_D)=
 \bigoplus_{Y\in\Irr E}
 \Hom_D(X,Y|_D)\otimes\Hom_E(Y,U_g|_E).
\]
Let $b$ be a boundary object local over $E$, thus an $A$-module in $\Rep E$.
Closing the $b$-strand around the central object defines the action of its class
on the multiplicity space on the left. For $f:X\to Y|_D$ let $\pi$ denote the balanced quotient over $E$ in either order. After the free-module identifications, passage of $f$ through the $b$-strand is the identity
\[
 c^E_{Y,b}\,\pi(f\otimes1_b)=\pi(1_b\otimes f)c^D_{X,b}.
\]
Indeed $Y,b$ are local over $E$, so their braiding descends through $\pi$, and naturality before projection only requires $D$-linearity of $f$. The inverse crossing follows in the same way. The lattice strand is unchanged, and closing the loop uses the same pivotal trace since the dimension factors for the tower multiply. Hence on the summand indexed by $Y$ this
operator is the identity on the first factor tensored with the corresponding
action of $b$ on $\Hom_E(Y,U_g|_E)$.
This proves the assertion about induced-unit representations.
Further singleton cuts are compatible by
\eqref{eq:marked-cut-square}, so the argument iterates.
\end{proof}

We return to the boundary ring. Let $I$ be right adjoint to $\Phi$. For an
irreducible representation $E$ of the complexified boundary ring let $Z_E$ denote
the corresponding simple summand of $I(\one)$. At the unit the annular algebra has one loop per simple $u$, from $\operatorname{End}(u)$. Stacking and splitting the product gives the fusion algebra by the ordinary multiplicity trace. Its simple spaces are $\operatorname{Hom}_{Z(\mathcal B)}(Z_E,I(\one))\cong\operatorname{Hom}_{\mathcal B}(\Phi Z_E,\one)$. For a central strand $\Phi Z$, sliding the half-braiding past the map to the unit evaluates the loop as the monodromy trace divided by the column dimension, in the orientation specified below. With \cite[Theorem~2.13]{h3-Ostrik} this gives
\begin{equation}\label{eq:actual-induced-unit}
 I(\one)=\bigoplus_E(\dim E)Z_E,
 \qquad
 \dim Z_E=\frac{\Dim\mathcal B}{f_E},
 \qquad
 \frac{S^{Z(\mathcal B)}_{Z,Z_E}}
      {S^{Z(\mathcal B)}_{\one,Z_E}}
     =\frac{\chi_E(\Phi Z)}{\dim E}.
\end{equation}
On the other hand free--forgetful adjunction gives
\[
 I(\one)=\bigoplus_{\delta\in G}
                  (U_{-\delta}|_D)\boxtimes U_\delta.
\]
Here we take the column character in the inverse-monodromy
convention of \eqref{eq:weil}. Equivalently, if the trace of
positive monodromy defines the column character, the indexing
object in that convention is the dual one. The multiplicities
and dimensions at $I(\one)$ are unchanged by this relabelling.
Write $z^p=[U_p]$ for $p\in G$. For a representation in the $X$-block the scalar of $z^p$
is $\chi_E(z^p)/\dim E=\chi_X(p)$.
For $Z=\one\boxtimes U_p$ the left side of
\eqref{eq:actual-induced-unit} on the summand at $\delta$ is
$d_\rho(p)e^{2\pi i(p,\delta)/M}$, so its block is
$X=X_\delta$. Thus for $E=(X_\delta,\boldsymbol\lambda)$ write $Z_E=Y_E\boxtimes
U_{g_E}$ in the coordinates of Theorem~\ref{thm:actual-relative-centre}. Here
$g_E=\delta$ and $Y_E$ is a constituent of $U_{-\delta}|_D$. The bulk record of
$Y_E$ is
$y_{-\delta}=X_\delta$, since $2\rho\in Q$. The lattice module
$U_\delta$ itself has the opposite record $y_\delta=-X_\delta$.
This distinction fixes the full charge marking, not just the
ordinary theta character.

As a calibration, the negative diagonal ground gives
$F_A(M_a)=U_{-M\omega_a}$. On the block at $X_\delta$ its scalar is
\[
 \chi_{X_\delta}(-M\omega_a)
 =e^{-2\pi i(\omega_a,\delta-M\rho)}
 =\frac{S_{M_a,Y_E}}{S_{0,Y_E}}.
\]
The last equality is the current row of the negative Fourier kernel,
because $Y_E$ has record $X_\delta$. Thus the inversion below is
free induction, not its composition with duality.

\begin{lemma}[The coloured Young marking]\label{lem:actual-young}
In the preceding induced-unit identification, the Hecke partition
$\boldsymbol\lambda$ is exactly the resolved partition at $X_\delta$.
No ambiguity among equal-dimensional
representations remains.
\end{lemma}
\begin{proof}
The marking of Corollary~\ref{cont:actualR2} fixes each ordered-colour Fourier algebra and
its root inclusions. Lemma~\ref{lem:actual-onebox} identifies the
restriction to a smaller colour block with the one-box predecessors
of its resolved partition. A partition with at least two removable corners
is the union of its predecessors. A partition with only one is a
rectangle, determined by its predecessor except for the two
successors $(2)$ and $(1,1)$ of $(1)$.

That sole ambiguity is fixed by the rank-one trace. Put $q=t^{-1}$.
In a fixed-state record all cycles of consecutive residues are constant, so every
ordered pair is of the form $(u,u)$. Write $s_\mu$ for the Schur function of shape
$\mu$. Up to a nonzero common factor and the known pointed sign, the resolved
vacuum Fourier coefficient is the product of principal specializations
$\prod_Cs_{\lambda_C'}(1,q,q^2,\ldots)$. Indeed the vacuum contributes $\sgn(w)$
and the cycle determinants contribute the power sums $(1-q^j)^{-1}$. The two newly
born partitions have weight ratio
\[
 s_{(1,1)}(1,q,q^2,\ldots):s_{(2)}(1,q,q^2,\ldots)
       =q:1=1:t.
\]
The induced-unit trace in
\eqref{eq:actual-induced-unit} identifies these weights with
$f_E^{-1}$. In the marked rank-one Hecke algebra the trace weights
of $T=t$ and $T=-1$ are respectively $1/(1+t)$ and $t/(1+t)$.
Thus $(2)$ is the first and $(1,1)$ the second. This is also the
physical normalization $g_s\mapsto-t^{-1/2}$ for the vacuum
dimension character. Induction through the one-box
restrictions now fixes each colour partition. Common recentering
of the transverse glue moves the colours together and does not
permute their partition factors.
\end{proof}

\subsubsection{The identity sector and its Hecke algebras}

We call the simple constituents of the restricted lattice modules the
\emph{identity sector}. They correspond to the identity permutation $e$ in the
lattice branching of Theorem~\ref{cont:lb:lb:branch}.
The multiplicity of a constituent of $U_\delta|_D$ is
the degree of its stabilizer representation. Its categorical
dimension involves the corresponding Hecke character. With
the Young labels fixed, the two dimension formulas can
be read in the same basis.

\begin{theorem}\label{thm:identitysector}
Let $H_\delta=\prod_C S_{m_C}$ be the stabilizer of the lattice label and
$\pi=\boxtimes_C\pi_{\lambda_C}$ an irreducible representation. Write
$Y_{\delta,\pi}$ for the constituent $X_{\delta,\pi}$ of $U_\delta|_D$ labelled by
$\pi$ in Theorem~\ref{cont:lb:lb:branch}. Then
\begin{enumerate}[label=\textup{(\arabic*)}]
\item
$\End_D(U_\delta)\cong\bigotimes_C H_{m_C}(t)\cong\mathbb C[H_\delta]$,
and
$U_\delta|_D\cong\bigoplus_\pi(\dim\pi)Y_{\delta,\pi}$.
The simple constituents and their Young labels are those of
Theorem~\ref{cont:lb:lb:branch} and Lemma~\ref{lem:actual-young}.
\item
$\theta_{Y_{\delta,\pi}}=e^{2\pi i(Q_e(y_\delta)-M(\rho,\rho)/2)}$, where
$Q_e(y)=M(y,y)/2\bmod\Z$.
\item Their categorical dimensions are
\[
 \dim Y_{\delta,\pi}
 =d_\rho(\delta)\frac{P_{S_N}(t^{-1})}
                         {\prod_Cs_{\lambda_C}(t)}
 =d_\rho(\delta)
   \frac{P_{S_N}(t^{-1})}{\prod_CP_{S_{m_C}}(t^{-1})}
                      \prod_CG_{\lambda_C'}(t^{-1}),
\]
and their Frobenius--Perron dimensions are
\[
 \FPdim Y_{\delta,\pi}
   =\frac{P_{S_N}(t)}{\prod_CP_{S_{m_C}}(t)}
                         \prod_CG_{\lambda_C'}(t).
\]
Here $G$ is the generic-degree polynomial of
Corollary~\ref{cor:latticealgebra}. These are the corresponding
resolved column ratios, including their signs.
\item The simple of least conformal weight, denoted by $X_{\min}$, is
$Y_{\delta,\mathrm{triv}}$ at $y_\delta=Q$. With $0$ denoting the vacuum, $\FPdim
Z=S_{Z,X_{\min}}/S_{0,X_{\min}}$ for every simple $Z$.
\item For every $\gamma\in G$,
\[
 \sum_{\delta\in G}\dim\Hom_D(U_\delta,U_{\delta+\gamma})
   =\#\{(w,\delta)\in W\times G:w\delta=\delta+\gamma\},
\]
and $\sum_{\delta,\delta'}\dim\Hom_D(U_\delta,U_{\delta'})=|W||G|$.
\end{enumerate}
\end{theorem}
\begin{proof}
The branching theorem gives the endomorphism blocks, and
Lemmas~\ref{lem:Rtblocks} and~\ref{lem:actual-young} identify them
with the specified Hecke blocks. They are abstractly the group
algebras because $t$ is not a root of unity. All weights in a lattice
coset agree modulo one, giving (2).

The dimension character of the lattice boundary is in the block
$X_0=\rho+Q$, and sends $g_s$ to $-t^{-1/2}$. Its codegree is
therefore
\[
 \Dim\mathcal B=NM^{N-1}P_{S_N}(t^{-1}).
\]
Equation~\eqref{eq:actual-induced-unit} and $\dim U_\delta=d_\rho(\delta)$
give the first categorical dimension formula. The identity
$s_\lambda(t)=t^{n(\lambda')}\prod_{\square\in\lambda}
[h(\square)]_{t^{-1}}$ gives its generic-degree form.
For comparison with Part~I, the vacuum coefficient at an identity record
is proportional to
$\prod_Cs_{\lambda_C'}(q,q^2,\ldots)$, $q=t^{-1}$.
The principal specialization
\[
 s_\nu(q,q^2,\ldots)
   =\frac{q^{|\nu|+n(\nu)}}
           {\prod_{\square\in\nu}(1-q^{h(\square)})}
\]
gives exactly the displayed expression after division by the
vacuum entry. The constant phase is $d_\rho(\delta)$ by the charge action above
and the normalization of Part~I. The positive $X_{\min}$-column gives the same
specialization at $t$ for the
Frobenius--Perron formula.

Alternatively, the boundary Frobenius--Perron character is
$z^p\mapsto1$, $g_s\mapsto t^{1/2}$, in the trivial-colour,
trivial-partition block. The central-action formula then gives
$S_{Z,X_{\min}}/S_{0,X_{\min}}=\FPdim Z$, proving (4) and fixing this positive
column intrinsically. Finally, the number of $w$ taking $\delta$
to $\delta+\gamma$ is $|H_\delta|$ or zero according as the two
points lie in the same orbit or not. The Gram formula proves (5).
Equivalently the boundary count is
$\sum_{w:\gamma\in H_w}|G|/|H_w|$, since those are precisely
the charge translates fixed by $z^\gamma$.
\end{proof}

\subsubsection{The central character of a free module}

A simple central object acts on the induced unit by
a Hopf link. For the object $(X,0)$ the pointed factor of
that link is trivial. This reduces its evaluation to a
single column of the modular matrix of $D$.

Retain the notation $Z_E=Y_E\boxtimes U_{g_E}$ of \eqref{eq:actual-induced-unit},
with $Y_E$ the constituent of $U_{-g_E}|_D$ just identified. Choose the unitary
star realization
of the based-ring character, so
$\chi_E(b^*)=\overline{\chi_E(b)}$.

\begin{proposition}\label{prop:restriction}
For every simple $X\in\mathcal C$, $[F_A(X)]$ is central in
$K_0(\mathcal B)$ and
\[
 \frac{S_{X,Y_E}}{S_{0,Y_E}}
      =\frac{\chi_E(F_A(X))}{\dim E},\qquad
 [F_A(X):b]=\sum_E\frac{S_{X,Y_E}}{S_{0,Y_E}}
                         \frac{\overline{\chi_E(b)}}{f_E}.
\]
A simple $X$ is absent from all lattice restrictions exactly when
$[F_A(X):U_p]=0$ for every $p\in G$. For the forgetful functor
one also has
\begin{equation}\label{eq:tube}
 \sum_{Z\in\Irr Z(\mathcal B)}[\Phi Z:b][\Phi Z:b']
       =\sum_E\chi_E(b)\overline{\chi_E(b')}.
\end{equation}
\end{proposition}
\begin{proof}
The half-braiding of $X\boxtimes\one$ makes its forgetful class
central, and \eqref{eq:actual-induced-unit} gives its scalar on $E$.
Expand it in primitive central idempotents and use
$[a:b]=\tau(ab^*)$ and
$\tau(e_Eb^*)=\chi_E(b^*)/f_E$. This proves the inversion with
coefficient $1/f_E$, rather than an additional dimension factor.
The support assertion is the adjunction
$\Hom_{\mathcal B}(F_A(X),U_p)=\Hom_D(X,U_p|_D)$.

The left side of \eqref{eq:tube} is
$\dim\Hom(I(b),I(b'))
=\sum_c\dim\Hom(cb,b'c)$.
For the orthonormal based trace,
$\sum_c c a c^*=\sum_E f_E\chi_E(a)e_E$.
Applying $\tau(-b'^*)$ gives the asserted right side.
Here the sum over $Z$ is over all central pairs, not just the
bulk factor to which $F_A$ applies.
\end{proof}

\begin{proposition}[Uniform exact restriction classes]
\label{prop:Fcheck}\label{cont:lb:lb:Fcheck}
For every $N\ge2$, $M\ge1$ and resolved label $X$, the expression
\begin{equation}\label{cont:lb:lb:inversion}
 n_X(b)=\sum_E\frac{S_{X,Y_E}}{S_{0,Y_E}}
                      \frac{\overline{\chi_E(b)}}{f_E}
\end{equation}
is the multiplicity $[F_A(X):b]$. It is a nonnegative integer,
and $\FPdim F_A(X)=\FPdim X$. The vacuum maps to the boundary unit.
A label outside the identity sector has no invertible in its free
image. The free image of $X_{\delta,\pi}$ contains exactly the
$|W\delta|$ distinct local invertibles $U_\gamma$, $\gamma\in W\delta$,
each with multiplicity $\dim\pi$.
\end{proposition}
\begin{proof}
Theorem~\ref{cont:h4:thm:recognition} gives the labelled $S$ matrix, and the preceding Young
identification supplies the representation $E$ in every term.
Proposition~\ref{prop:restriction} therefore identifies
\eqref{cont:lb:lb:inversion} with the multiplicity. Free
induction is strong tensor with unit $A$ and preserves
Frobenius--Perron dimension. Adjunction and
Theorem~\ref{cont:lb:lb:branch} give the stated invertible support.
\end{proof}

\begin{corollary}[All bulk invertibles]\label{cont:lb:lb:invertibles}
The invertible objects of $\mathcal C$ are exactly the $N$
simple currents of Theorem~\ref{thm:KL}.
\end{corollary}
\begin{proof}
An invertible bulk object has invertible free image. In the marked
boundary ring every nonidentity permutation stratum has
Frobenius--Perron dimension $M^{d(w)/2}t^{\ell(w)/2}>1$, so all
boundary invertibles are charges. Adjunction and the branching
theorem put the bulk object in the identity sector. In its dimension
formula the Gaussian multinomial
$P_{S_N}(t)/\prod_CP_{S_{m_C}}(t)$ exceeds one unless $H_\delta=W$.
Moreover
$G_\nu(t)=\sum_{T\in\mathrm{SYT}(\nu)}t^{\mathrm{maj}(T)}$
equals one only for the one-row partition, and exceeds one otherwise.
Thus dimension one forces $H_\delta=W$ and $\pi=\sgn$. The $N$
fixed cosets are $P/Q\subset D_e$, and their sign labels are the
simple currents of Theorem~\ref{thm:KL}.
\end{proof}

\subsubsection{The canonical lattice algebra}

The zero charge is fixed by the whole Weyl group.
The preceding calculation at this charge therefore gives
a decomposition of the algebra $A$ itself, with the vacuum
distinguished among its two one-dimensional stabilizer
representations.
\begin{corollary}[The lattice algebra]\label{cor:latticealgebra}
For the canonical marked extension,
$\FPdim A=P_{S_N}(t)$, the number of simple $A$-modules is
$N\prod_{i=1}^{N-1}(M+i)$, and
$\dim\End_{V_{N,k}}(U_{M,N-1})=N!$.
The lattice algebra decomposes with regular-representation
multiplicities,
\begin{equation}\label{eq:Adecomp}
 U_{M,N-1}|_{V_{N,k}}
   \cong\bigoplus_{\pi\in\Irr S_N}(\dim\pi)Y_\pi,
 \qquad Y_{\sgn}=V_{N,k}.
\end{equation}
Here $Y_\pi$ is the resolved label $(\rho+Q,\pi)$, and the
constituents are simple and pairwise non-isomorphic. If $\pi$
corresponds to $\lambda$ with transpose $\lambda'$, then
\[
 \FPdim Y_\pi=G_{\lambda'}(t),\qquad
 \dim Y_\pi=G_{\lambda'}(t^{-1}),\qquad
 G_\mu(u)=u^{n(\mu)}
       \frac{\prod_{j=1}^N[j]_u}
            {\prod_{\square\in\mu}[h(\square)]_u}.
\]
In particular $\FPdim Y_{\mathrm{triv}}=t^{N(N-1)/2}$.
\end{corollary}
\begin{proof}
The marked ring theorem gives
$\FPdim\mathcal C_A=NM^{N-1}P_{S_N}(t)$ and
$\operatorname{rank}\mathcal C_A=N\prod_{i=1}^{N-1}(M+i)$.
Equation~\eqref{eq:FPdim} and
$\FPdim A=\FPdim\mathcal C/\FPdim\mathcal C_A$ give the first
formula. The complete lattice branching theorem
\ref{cont:lb:lb:branch}, at $\delta=0$, gives
\eqref{eq:Adecomp} and
$\dim\End_D(U_{M,N-1})=\sum_\pi(\dim\pi)^2=N!$.
Its vacuum constituent is the sign label by
Proposition~\ref{prop:labelfacts}(2).

For clarity, the induced-unit block at $\delta=0$ is
$X_0=-\rho+Q=\rho+Q$. A charge $z^p$ acts there by the scalar
$d_\rho(p)$, which need not be one. The normalization is
$\chi_E(z^p)/\dim E=d_\rho(p)$.
The dimension formulas are the $H_0=S_N$, $d_\rho(0)=1$
specialization of Theorem~\ref{thm:identitysector}(3).
The generic-degree identity
$\sum_\pi(\dim\pi)G_{\lambda'}(t)=P_{S_N}(t)$ also checks
the dimension of the full algebra.
\end{proof}

For $N=2$ this is $A=V\oplus Y_{\rm triv}$ with $\FPdim Y_{\rm triv}=t$; for $N=3$ it is $A=V\oplus Y_{\rm triv}\oplus2Y_{\rm std}$ with Frobenius--Perron dimensions $1$, $t^3$, $t(1+t)$ (Section~\ref{sec:N3}).  For $N$ odd, $Y_{\rm triv}$ is the module $o$ of minimal conformal weight (Remark~\ref{rem:minimal}).

\begingroup
\let\mathscr\mathcal
\subsubsection{One-box branching and the parabolic modular category}\label{detail:parabolic-branching}
\label{ho2:sec:numerical-parabolic}

The one-box rule also has a realization in the
representation categories. Separating one slot introduces
a transverse lattice. The original lattice is an overlattice
of the orthogonal sum, so the rank change is accompanied by
a cyclic extension. We describe the corresponding local
modules and compute its branching matrix.
Put $n=r+1$, $r\ge2$, and let $p=(1,\ldots,1,-r)$, so that
$(p,p)=rn$. The lattice $Q'=Q(A_{r-1})\perp\mathbb Zp$ has index $r$
in $Q(A_{n-1})$. The quotient is cyclic, generated by
$b=e_1-e_n=(\omega_1,p/r)$ in these orthogonal coordinates.
Write $\mathcal C_{j,M+2}=\Rep(V_{j,M+2})$ for $j\ge2$. Consider the modular category
\[
 \mathcal D=\mathcal C_{r,M+2}\boxtimes \mathcal P_{\sqrt M\mathbb Zp},
\]
where the transverse pointed category has background $\sqrt M p/2$.
Choose the diagonal group of currents that translates centred labels by
$\mathbb Zb/Q'$. Equivalently use the old fundamental current paired with
the transverse physical charge $M p/r$, reversing both generators if
required by the common translation convention. On its generator the
self-braiding is $\exp(\pi i M[(r-1)/r+n/r])=1$ and its pivotal
dimension is $(-1)^{M(r-1+n)}=1$. The subgroup is Tannakian. Its regular
algebra $A_I$ gives the modular category of parabolic modules $\mathcal
B_I=(\mathcal D_{A_I})^{\rm loc}$ in every size and mass.
The transverse coordinate makes the action on simple labels free.

\paragraph*{The Fourier transform after condensation.}
Write $W'=S_r\subset W=S_n$ for the subgroup fixing the last index.
For $v\in W'$ and a $v$-stable lattice $L$ in this calculation, put
$D_v(L)=K_v^{-1}L^*/L$, with $K_v=(M+2)-v-v^{-1}$. The pairing on $D_v(L)$ is
$B_v(x,y)=(x,K_vy)\bmod\Z$.
On $\mathbb Rp$ this operator is $M$, so
\[
 D_v(Q')=D_v(Q(A_{r-1}))\oplus (Mnr)^{-1}\mathbb Zp/\mathbb Zp.
\]
With the centred labels, its finite Fourier transform and quadratic phase
are those of the product theory. In particular
$\rho_n=\rho_r+p/2$ makes both least-energy shifts and the central charges
add. Put $I=Q(A_{n-1})/Q'\subset D_v(Q')$. Its pairing is integral, as
$(b,K_vb)/2=M(b,b)/2+(b,b-vb)\in\mathbb Z$ and every power obeys the
same identity. The marked-current monodromy says that locality is exactly
$(K_vy,b)\in\mathbb Z$, and the current acts by translation by $b$.
Thus
\[
 I^\perp/I=K_v^{-1}Q(A_{n-1})^*/Q(A_{n-1})=D_v(Q(A_{n-1})).
\]
The character arrays of the free current-orbit labels descend to this
quotient. Fourier transforms descend too: for the indicator of an
$I$-orbit in $I^\perp$ the Fourier sum over that orbit vanishes off
$I^\perp$ and gives the factor $|I|$ there, precisely the normalization
of its quotient Fourier transform. This is the usual free simple-current
condensation with no fixed-point resolution.

Recall the description by ordered states in Part~I. For $y\in D_w$ the
coordinates of $K_wy$ have a common residue $\delta$ modulo one. Here $\delta$ is
a scalar. Consecutive states $(y_i,(wy)_i)$ read modulo one along a cycle of $w$
follow the map
\[
 \Phi_\delta(a,b)=(b,(M+2)b-a-\delta).
\]
A record $p_0$ consists of the multiset of these ordered states and the residue
$\delta$. For each primitive orbit $o$ write $l_o$ for its length and $r_o$ for
its multiplicity, so $\sum_o l_or_o=n$. A resolved label
$X_{p_0,\boldsymbol\lambda}$ specifies in addition a partition $\lambda_o\vdash
r_o$ at each orbit.

For $v\in W'$ the last coordinate $u$ is distinguished. Since $v$ fixes that
coordinate, $(u,u)$ is a fixed state of $\Phi_\delta$ and $Mu=\delta\bmod1$.
At any chosen lift to the product discriminant, the old $r$ coordinates
are recentered by subtracting their common mean. Their simultaneous-pair
partition is obtained by deleting the distinguished copy of $(u,u)$.
Changing the lift only translates the old labels by the distinguished
current and the transverse centred coordinate by $p/r$, with consistent signs. Thus a local simple has the character
of $S_{r_o-1}$ at the distinguished fixed state $o=(u,u)$ and of
$S_{r_a}$ at each other state orbit $a$. Here $r_a$ is the $n$-slot
multiplicity of $a$. This parametrization is bijective: taking any lift
to $I^\perp$ recovers the old record and transverse coordinate, and the
full ambiguity is exactly $I$.

\paragraph*{The invariant for consecutive ranks.}
Restrict a bulk array from all $v\in W$ to the $v\in W'$; on each retained
summand both lattices are $D_v(Q(A_{n-1}))$. The resulting operator $R$
intertwines the modular matrices for $\mathcal C_{n,M+2}$ and $\mathcal B_I$
with coherent Fourier signs. For a resolved label $X_{p_0,\boldsymbol\lambda}$ use every
length-one state orbit $o$ in its record in turn. Place a copy in the
parabolic simple with distinguished $o$ for each removable box of
$\lambda_o$, deleting that box and leaving the other partitions alone.
These are all its coefficients in $R$. Indeed the return permutation on the $r_o$
copies of the fixed state $o$ fixes the copy in the last slot. Ordinary
restriction from $S_{r_o}$ to $S_{r_o-1}$ is exactly this multiplicity-one
branching.
The resulting matrix has only zeroes and ones.

For the parabolic vacuum, the common centred label is $\rho_n+Q$ and
the old partition is $(1^r)$. Its induction corresponds to the two
partitions obtained by adding a box to this column. Consequently the
canonical rank-step algebra has underlying object
\[
 R^*\mathbf1_{\mathcal B_I}=\mathbf1\oplus
 X_{\rho_n,(2,1^{n-2})},\qquad
 \operatorname{FPdim}(R^*\mathbf1)=1+t+\cdots+t^{n-1}.
\]
Write $P_j(t)=P_{S_j}(t)$ for the length polynomial of $S_j$. The second identity
follows from the bulk hook formula. It also agrees with the index computed from
the lattice category dimensions $\operatorname{FPdim}\mathcal
B_I=nM^{n-1}P_r(t)^2$ and
$\operatorname{FPdim}\mathcal C_{n,M+2}=nM^{n-1}P_n(t)^2$.
Lemma~\ref{lem:actual-onebox} identifies $R$ with restriction for the
canonical inclusion $D\subset E\subset U_{M,n-1}$. Thus
$R^*\mathbf1_{\mathcal B_I}=E|_D$ has the inherited connected \'etale
multiplication, and its local category is $\mathcal B_I$ by the extension
correspondence. This gives the Witt equivalence at each step. The same
cyclic condensation identifies the successive orthogonal lattice
discriminants with that of $Q(A_{n-1})$. The extension supplies
the multiplication and local-category comparison, beyond the
genus-one branching calculation.

\paragraph*{Weakly integral subcategories.}\label{paperIII:par:weak-integrality}
Let $X=X_{p_0,\boldsymbol\lambda}$ be any simple of $\mathcal C_{n,M+2}$, with
orbit lengths $l_o$, multiplicities $r_o$ and partitions $\lambda_o$ as above.
Write $d_X=\FPdim X$ as in the positive hook formula of
Proposition~\ref{prop:hook}, and let $\sigma(t)=t^{-1}$ on the real quadratic
field. Put $n(\lambda)=\sum_i(i-1)\lambda_i$ as in Section~\ref{main:B3}. The
identity $\sum_{z\in\lambda}h(z)=|\lambda|+n(\lambda)+n(\lambda')$ gives
\[
 \sigma(d_X)=(-1)^{n-\sum_o r_o}t^{-D_X}d_X,\qquad
 D_X=\binom n2+\sum_o l_o\{n(\lambda_o')-n(\lambda_o)\}.
\]
Since $n(\lambda)\le\binom{|\lambda|}2$ and
$\sum_o l_o\binom{r_o}2\le\binom n2$, one has $D_X>0$ unless the label
is a single fixed state with the column partition. For the latter $D_X=0$
and $X$ is one of the distinguished currents. Thus every object containing
a noninvertible summand has $|\sigma(\operatorname{FPdim}X)|<\operatorname{FPdim}X$.
The objects of rational Frobenius--Perron dimension are exactly direct
sums of currents. If a fusion subcategory contains any such noninvertible simple, its
positive global Frobenius--Perron dimension, a sum of squared simple
dimensions, strictly decreases under $\sigma$. Thus every weakly integral
fusion subcategory is pointed. This includes all symmetric fusion
subcategories, by the super-Tannakian classification in characteristic
zero. For $(n,M)=1$ the centralizer of the full pointed factor has no
nontrivial symmetric fusion subcategory.

\paragraph*{Two blocks of arbitrary sizes.}
More generally choose $n=a+b$ and $d=\gcd(a,b)$. Use
$p=(b\mathbf1_a,-a\mathbf1_b)/d$ of norm $abn/d^2$ and
$Q'=Q(A_{a-1})\perp Q(A_{b-1})\perp\mathbb Zp$. Now
$Q(A_{n-1})/Q'$ is cyclic of order $ab/d$. Its generator is
$e_1-e_n=(\omega_1^{(a)},-\overline e_n^{(b)},dp/(ab))$, where
$\overline e_n^{(b)}=e_n-\mathbf1_b/b$. In centred labels take the
diagonal translates by this generator, omitting the rank-zero factor
if a block has size one. The backgrounds decompose as
$\rho_n=\rho_a+\rho_b+dp/2$. Self-braiding and pivotal dimension on
the glue group are both one: on every root-lattice glue representative
they are respectively $\exp(\pi iM(\beta,\beta))$ and
$\exp(2\pi iM(\rho_n,\beta))$. Its action is again free on the
transverse discriminant. The same orthogonal-complement computation
therefore identifies the local category's arrays with those
for $S_a\times S_b$ on the full $n$-slot lattice. To restrict any
character, allocate $a_o$ copies of each primitive orbit to the first
block and $b_o=r_o-a_o$ to the second, with $\sum_o l_oa_o=a$.
For this allocation the coefficient for partitions
$\mu_o\vdash a_o$, $\nu_o\vdash b_o$ is the product of ordinary
Littlewood--Richardson coefficients $\prod_o c^{\lambda_o}_{\mu_o\nu_o}$.
This follows by restricting each holonomy character to
$S_{a_o}\times S_{b_o}$. The parabolic vacuum thus induces the sum
of bulk simples with centred label $\rho_n+Q(A_{n-1})$ and partitions
$(2^j,1^{n-2j})$, $0\le j\le\min(a,b)$, each once, by the vertical
Pieri rule. Its positive dimension is the Gaussian binomial
$P_n(t)/(P_a(t)P_b(t))$: in the hook specialization its symmetric
function is $s_{(1^a)}s_{(1^b)}$, and the two sign partitions have
unit positive dimension in their respective block sizes. More generally
for every local label $Z$ one has
$\operatorname{FPdim}(R^*Z)=P_n(t)\operatorname{FPdim}(Z)/(P_a(t)P_b(t))$.
Indeed summing the same hook specializations over $\lambda_o$ with
Littlewood--Richardson coefficients gives the product of the two Schur
specializations at each orbit. The common numerator factors give exactly
the displayed index. Iterated cuts
have compatible matrices by transitivity of symmetric-group restriction.

\paragraph*{A positivity test for nonlocal induction.}
Return to the one-slot cut. On the complexified fusion spaces the branching matrix
$R$ maps the bulk basis of $\mathcal C_{n,M+2}$ into the parabolic space for
$\mathcal B_I$. Put $K=R^*R$ and $A_{\rm par}=R^*\mathbf1_{\mathcal B_I}=E|_D$.
Write $N_{A_{\rm par}}$ for its bulk fusion matrix. Since $R$ takes the bulk unit
to the parabolic unit, $K\mathbf1=A_{\rm par}$. Let $S$ be the bulk modular matrix
with the unitary Fourier normalization of Part~I. The two Fourier matrices are
unitary and $R$ intertwines them, so $K$ commutes with $S$. Put
$a_Z=S_{Z,\mathbf1}$. In the Fourier basis the Verlinde formula gives
\[
 S(N_{A_{\rm par}}-K)S^{-1}=\operatorname{diag}((Ka)_Z/a_Z)-K.
\]
Here $A_{\rm par}=A_{\rm par}^*$ and its fusion eigenvalues are real. On each
conserved record all $a_Z$ have the same phase. Indeed the identity for
$\sigma(d_X)$ on p.~\pageref{paperIII:par:weak-integrality} gives the sign
$(-1)^{n-\sum_o r_o}$. The other factor is the simple-current phase of the fixed
charge of the record, independent of the resolving partitions. Replacing $a$ by
$d_Z=|a_Z|$ on that block leaves the displayed ratios unchanged. Since
$K$ is symmetric and entrywise nonnegative, the quadratic form of
$\operatorname{diag}((Ka)_Z/a_Z)-K$ on that block is
\[
 \frac12\sum_{Z,L}K_{ZL}d_Zd_L
 \left|x_Z/d_Z-x_L/d_L\right|^2 .
\]
Thus $N_{A_{\rm par}}-K$ is positive semidefinite, the Gram-positivity condition
that a collection of nonlocal induced simples would impose. Its kernel
dimension can be read exactly. The graph of $K$ on a record effects
ordinary remove-and-add-a-box moves on one fixed-state partition at a
time. This graph connects all partitions of a fixed size (move a
removable box of a nonfirst row to the first row until only the first
row remains). The partitions on primitive state orbits of length above
one cannot change. The kernel dimension on that Fourier block is
therefore $\prod_{l_o>1}p(r_o)$, including records with no fixed
states, on which $K$ vanishes identically. This calculation is a
necessary positivity check. It does not construct nonlocal modules.

\endgroup

\paragraph*{Characters when one residue occurs once.}\label{par:singleton-characters}
There is a useful consequence for individual characters in more than three slots.
Let $M\ge2$ and suppose one coordinate residue of $\delta$ differs from all the
others. By Weyl branching we may put it last. Return to the intermediate algebra
$E$ of Lemma~\ref{lem:actual-onebox}, with $m=N-1$ and $p=(1,\ldots,1,-m)$. Use
units of $\sqrt M$ for the transverse lattice, so $K=\Z p$ and $V_{K+d}$ here
denotes $V_{\sqrt M(K+d)}$. Choose a representative of $\delta/M+Q$ and let $d$ be
its orthogonal projection to $\R p$ modulo $K$. The first $m$ coordinates after
removal of this projection give the old lattice coset $\delta'/M+Q(A_{m-1})$.
Write $U'_{\delta'}$ for the corresponding $m$-slot lattice module. One
rectangular sheet is $T=U'_{\delta'}\otimes V_{K+d}$. Write $J_j$ for the old
simple current paired in $E$ with transverse shift $jp/m$. Then
\[
 \End_E U_\delta=\End_{V_{m,M+2}} U'_{\delta'}
                  =\End_{V_{N,M+2}} U_\delta
\]
as endomorphism spaces under induction and restriction. Indeed adjunction gives the first equality and all three dimensions are $|\operatorname{Stab}(\delta)|$ by Corollary~\ref{cor:allparabolic-gram}: removing the singleton preserves the stabilizer. The last equality uses the inclusion of the left space in the right. Thus each simple summand $X$ of $U'_{\delta'}$ gives a simple of $V_{N,M+2}$ in $U_\delta$, with precisely its old multiplicity. Distinct old summands stay inequivalent. Explicitly its character is
\[
     \sum_{j=0}^{m-1}\ch(J_j\boxtimes X)\,
                 \ch V_{K+d+jp/m}
\]
with the marked signs of the gluing and the transverse shifted Hamiltonian. All transverse cosets here are distinct, so induction of each old simple is simple over $E$. Trading the rectangular sheet shifts all old residues by the same scalar, so distinctness is preserved. Recursively one may remove all singleton residues. In particular the characters are determined whenever the remaining block has at most three coordinates (and also when every coordinate residue is distinct). The one-dimensional endomorphism algebra in the latter case gives the lattice character itself. This argument identifies summands, including their multiplicities, without comparing full modular matrices.

\subsubsection{Positivity of the restriction coefficients}
\label{cont:arith:positive-restriction}

In \eqref{cont:lb:lb:inversion} positivity follows from
the interpretation as a multiplicity. There is also an
arithmetic description using the Fourier matrix and the
marked based ring alone. It is particularly useful for
computing the annular multiplicities. Let $X=X_{p,\boldsymbol\pi}$
have primitive ordered-state orbits $o$, of lengths $l_o$,
multiplicities $r_o$, and partitions
$\pi_o\vdash r_o$. Write $c_p=K_{g_p}y+Q\in P/Q$ for its charge,
using a representative $p=(y,g_py)$, and let $\sigma_o\in\Q/\Z$ be
the sum of the first coordinates around $o$.
For $a\in G/H_w$ write $n_X(a,w)=n_X(b_{a,w})$ for the coefficient of the boundary
simple $b_{a,w}$ in \eqref{cont:lb:lb:inversion}.

\begin{theorem}[Positive restriction, cf.\ Theorem~\ref{arith:positive-restriction}]
\label{cont:arith:restriction-positive}
For every $N\ge2$, $M\ge1$ and formal label $X$, the coefficients
$n_X(a,w)$ are nonnegative integers,
and at least one is positive. If $w$ is a product of Coxeter cycles on
disjoint consecutive intervals $B$ of lengths $L_B$, then
\begin{equation}\label{cont:arith:allocation}
 n_X(a,w)=\sum_{\mathbf m\in\mathcal A_{p,a,w}}
       \prod_o\dim\!\left((S^{\pi_o})^{\prod_BS_{m_{B,o}}}\right).
\end{equation}
Here $\mathcal A_{p,a,w}$ consists of nonnegative integer matrices
$(m_{B,o})$ satisfying
\begin{equation}\label{cont:arith:allocation-constraints}
 \begin{gathered}
 \sum_Bm_{B,o}=r_o,\qquad \sum_o l_om_{B,o}=L_B,\\
 a+c_p-M\rho=0\quad\text{in }P/Q,\\
 M^{-1}\sum_{i\in B}a_i-\sum_{i\in B}\rho_i
       +\sum_o m_{B,o}\sigma_o=0\quad\text{in }\Q/\Z
       \quad\text{for every }B.
 \end{gathered}
\end{equation}
The intervals are distinguished, even when their lengths agree.
The formulas retain the full charge $a\in G/H_w$ and its central torsion.
\end{theorem}
\begin{proof}
The complete argument is Lemma~\ref{arith:source-trace} and Theorems~\ref{arith:minimal-restriction}, \ref{arith:positive-restriction}.
Ram's Hecke character formula cancels the cycle determinants in the
Fourier expression. Orthogonality on $G$ gives exactly
\eqref{cont:arith:allocation-constraints}. On a surviving allocation,
the return operator of Lemma~\ref{arith:source-trace} acts by cycling the
identical copies of each Specht invariant space. The trace of the cyclic
permutation on a tensor power is the dimension of one copy, giving
\eqref{cont:arith:allocation}.

For general $w$, the same Fourier expression defines a central trace
on the weight-lattice Yokonuma--Hecke algebra of
Section~\ref{paperII:sec:boundary-ring}, whose torus is $G=P/MQ$. In this
realization $b_{a,w}=M^{d(w)/2}z^a e_{H_w}g_w$, where $e_{H_w}$ averages the
stabilizer. In the quotient by commutators,
the charged reduction is
\begin{equation}\label{cont:arith:charged-reduction}
 \begin{aligned}
 [b_{a,w}]&=[b_{sa,sws}]&&\text{if }\ell(sws)=\ell(w),\\
 [b_{a,w}]&=[b_{sa,sws}]
       +\sum_{x\in H_\Pi/H_{sw}}[b_{sa+x,sw}]
       &&\text{if }\ell(sws)=\ell(w)-2,
 \end{aligned}
\end{equation}
where $H_\Pi=H_{sws}+H_s$ and $H_v=(1-v)G$.
Every coefficient is one. The extra sum has one or $M$ terms.
The nonincreasing simple-conjugation theorem reduces to the minimal
classes of \eqref{cont:arith:allocation}; apply this reduction also to
the involuted basis element in the trace
Lemmas~\ref{arith:central-trace}--\ref{arith:cocenter}. Taking cycle lengths
$l_o$ repeated $r_o$ times supplies a positive coefficient.
\end{proof}

Thus every formal label determines a genuine nonzero underlying object
in any fusion category with this marked based ring. This independent
restriction theorem does not construct its half-braiding or give a
positive inverse restriction map; independent bulk fusion positivity
remains a separate assertion.

\subsection{The tube algebra and its matrix blocks}\label{arith:sec:tube}\label{cont:arith:actual-tube}
The tube algebra records the restrictions of all central
simples at once. Put $n=N$, $D=V_{n,M+2}$, $L=V_{\sqrt M Q}$, $A=L|_D$, $\mathcal
C=\Rep D$ and $G=P/MQ$. We return to the full lattice boundary $\mathcal
B=\mathcal C_A$. With $\mathcal P_G=\cP_{M,r}$ we have $Z(\mathcal
B)\simeq\mathcal C\boxtimes\mathcal P_G^{\rm rev}$.
For $Z=(X,g)$ put $n_Z(b)=n_X(b\otimes U_{-g})$ and
$r_Z=\sum_{b\in\Irr\mathcal B}n_Z(b)$. With the stacking convention
$\operatorname{Tube}(\mathcal B)=\End_{Z(\mathcal B)}I(\bigoplus_b b)$,
semisimplicity and Proposition~\ref{prop:Fcheck} give the complete blocks
\begin{equation}\label{cont:arith:full-tube-blocks}
 \operatorname{Tube}(\mathcal B)\cong
       \bigoplus_{Z}\operatorname{Mat}_{r_Z}(\C),\qquad
 \operatorname{Tube}(\mathcal B)_{b',b}\cong
       \bigoplus_Z\operatorname{Mat}_{n_Z(b')\times n_Z(b)}(\C).
\end{equation}
The two indices of a matrix unit thus have a
representation-theoretic meaning. They record copies of
the same central simple in two induced objects. For the
Hecke and cyclic actions we must choose splittings of
these copies. The multiplicities are given by
Proposition~\ref{prop:restriction} and the minimal-cycle
formula~\eqref{cont:arith:allocation}.

\subsubsection{Simple modules of an annular corner}\label{actual-inputs-and-the-point-of-the-construction}

Fixing both boundary labels to be $b$ replaces the
full algebra by the endomorphism algebra of $I(b)$.
Fixing a periodic record and a pointed charge, while allowing the partitions
resolving that record to vary, separates the choices of cycle assignment from the
choices of tableaux.
The stated marked extension gives the ribbon equivalence
\[
 Z(\mathcal B)\simeq_{\mathrm{rib}}
 \mathcal C\boxtimes\mathcal P_G^{\mathrm{rev}}.
\]
Write \(I:\mathcal B\to Z(\mathcal B)\) for induction. Fix the stacking
convention \[
 \operatorname{Ann}(b)=\operatorname{End}_{Z(\mathcal B)}I(b).
\tag{\thesubsection.1}\label{arith:tube:eq:1}
\] Write $[\lambda]$ for the symmetric-group Specht module of shape $\lambda$ and
$d_\lambda=f^\lambda$ for its dimension. For a periodic record \(p\), let its
primitive state orbits be \(o\),
of lengths \(l_o\), occurring with multiplicities \(r_o\). Put \[
 n=\sum_o l_or_o,\qquad
 \Gamma_p=\prod_o S_{r_o},\qquad
 D_{\boldsymbol\lambda}=\prod_o d_{\lambda_o},\qquad
 d_\lambda=\dim[\lambda]=f^\lambda.
\tag{\thesubsection.2}\label{arith:tube:eq:2}
\] Theorem~\ref{cont:h4:thm:recognition} identifies the central simples
\(Z_{\boldsymbol\lambda}=(X_{p,\boldsymbol\lambda},g)\), for a fixed
pointed charge \(g\), and supplies their central projectors. The tube decomposition~\eqref{cont:arith:full-tube-blocks}
and the restriction formula of Theorem~\ref{cont:arith:restriction-positive}
give the following facts, using the central-action identification.

Choose a permutation \(w\) which is a product of Coxeter cycles on
consecutive intervals, with lengths \(l_o\) repeated \(r_o\) times.
Assign one copy of an orbit of length $l_o$ to each cycle of that length, using
each orbit $r_o$ times. For this assignment choose a boundary charge $a$
satisfying \eqref{cont:arith:allocation-constraints}, whose existence follows from
Theorem~\ref{cont:arith:restriction-positive} and its allocation construction.
Then $b=b_{a+g,w}$
satisfies \[
 \dim\operatorname{Hom}_{Z(\mathcal B)}
       (Z_{\boldsymbol\lambda},I(b))
   =\kappa D_{\boldsymbol\lambda},\qquad \kappa>0.
\tag{\thesubsection.3}\label{arith:tube:eq:3}
\] The same integer \(\kappa\) works for every tuple of partitions.
Explicitly, let \(\sigma_o\in\mathbb Q/\mathbb Z\) be the sum of the
first coordinates around orbit \(o\), and put \[
 R_{l,\sigma}=\sum_{o:(l_o,\sigma_o)=(l,\sigma)}r_o.
\] Then \[
 \kappa=\prod_{l,\sigma}
    \frac{R_{l,\sigma}!}
         {\prod_{o:(l_o,\sigma_o)=(l,\sigma)}r_o!}.
\tag{\thesubsection.4}\label{arith:tube:eq:4}\equationalias{cont:arith:collision-count}{arith:tube:eq:4}
\] We call a coincidence of length and cycle sum for distinct primitive orbits a
\emph{collision}. The multinomial factors retain all assignments of copies of the
orbits to the distinguished cycles in each such class.

For fixed pointed charge $g$, let $P_p$ be the sum of the central projectors of
the $Z_{\boldsymbol\lambda}$. On $I(b)$ it projects onto the sum of their isotypic
components. Equation \eqref{arith:tube:eq:3} identifies the block sizes of
\[
 A_{p,b}=P_p\operatorname{Ann}(b)P_p.
\tag{\thesubsection.5}\label{arith:tube:eq:5}
\] We now specify operators, rather than conclude a proposed
operator identification from those sizes. The choices made below are
part of the presentation.

\subsubsection{Matrix units and collision projectors}\label{actual-matrix-units-and-collision-projectors}
The two indices on a multiplicity space are an assignment of the orbit copies to
cycles of the given lengths and sums, and a tuple of standard tableaux for the
resolving partitions. By splitting the corresponding summands of $I(b)$ we can
vary either index while keeping the other fixed.

Choose a set \(\mathcal A\) of cardinality \(\kappa\), for example the
finite set of cycle assignments counted by \eqref{arith:tube:eq:4}. This only fixes an
indexing set. The counting proof of \eqref{arith:tube:eq:3} does not by itself identify an
individual assignment with a vector in a multiplicity space.

For each \(\boldsymbol\lambda\), let \(\mathcal T_{\boldsymbol\lambda}\)
be the product of its standard tableau sets. Choose inclusions
and projections \[
 \begin{split}
 i^{\boldsymbol\lambda}_{a,T}&:
       Z_{\boldsymbol\lambda}\longrightarrow I(b),\\
 r^{\boldsymbol\lambda}_{a,T}&:
       I(b)\longrightarrow Z_{\boldsymbol\lambda},
 \end{split}
 \qquad a,a',c,d\in\mathcal A,\quad
 T\in\mathcal T_{\boldsymbol\lambda},
\] with \[
 r^{\boldsymbol\lambda}_{a,T}
 i^{\boldsymbol\mu}_{a',U}
   =\delta_{\boldsymbol\lambda,\boldsymbol\mu}
      \delta_{a,a'}\delta_{T,U}\,1_{Z_{\boldsymbol\lambda}},
 \qquad
 \sum_{a,T}i^{\boldsymbol\lambda}_{a,T}
             r^{\boldsymbol\lambda}_{a,T}
    =P_{Z_{\boldsymbol\lambda}}|_{I(b)}.
\tag{\thesubsection.6}\label{arith:tube:eq:6}
\] For distinct simples the first equality means that the composition is
the zero morphism. Semisimplicity and \eqref{arith:tube:eq:3} give such choices. Taking
\(I\) to be the right adjoint of the forgetful functor, the inclusions
come by adjunction from a basis of
\(\operatorname{Hom}_{\mathcal B}(FZ_{\boldsymbol\lambda},b)\). Choose
dual projections in the semisimple centre and normalize them as in \eqref{arith:tube:eq:6}.

Define the annular matrix units \[
 E^{\boldsymbol\lambda}_{aT,a'U}
     =i^{\boldsymbol\lambda}_{a,T}
       r^{\boldsymbol\lambda}_{a',U}.
\tag{\thesubsection.7}\label{arith:tube:eq:7}
\] Their products are \[
 E^{\boldsymbol\lambda}_{aT,a'U}
 E^{\boldsymbol\mu}_{cV,dW}
 =\delta_{\boldsymbol\lambda,\boldsymbol\mu}
    \delta_{a',c}\delta_{U,V}
       E^{\boldsymbol\lambda}_{aT,dW}.
\tag{\thesubsection.8}\label{arith:tube:eq:8}
\] These identities hold in the endomorphism algebra \eqref{arith:tube:eq:1}, not
merely in an algebra with matching dimensions.

For $a,a'\in\mathcal A$ set \[
 M_{a,a'}=\sum_{\boldsymbol\lambda,T}
                E^{\boldsymbol\lambda}_{aT,a'T},\qquad
 e_a=M_{a,a}.
\tag{\thesubsection.9}\label{arith:tube:eq:9}
\] The \(e_a\) are mutually orthogonal idempotents, and
\(\sum_a e_a=P_p|_{I(b)}\). The \(M_{a,a'}\) are matrix units for a
unital copy of \(\operatorname{Mat}_\kappa(\mathbb C)\) inside the
record corner. When \(\kappa>1\), they supply a noncentral resolution of
the assignment multiplicity.

\subsubsection{The Hecke algebra of a resolved block}\label{an-exhausted-hecke-presentation-at-every-record}
First retain one Hecke factor for each primitive orbit.
Its parameter is raised to the length of the orbit.
The assignment index supplies the multiplicity with
which this algebra acts.

Let \(t>1\) satisfy \(t+t^{-1}=M+2\), and set \[
 \mathcal H_p^{\mathrm{coll}}
     =\bigotimes_o H_{t^{l_o}}(S_{r_o}),
\tag{\thesubsection.10}\label{arith:tube:eq:10}
\] with generators satisfying \((T_i-t^{l_o})(T_i+1)=0\) in the
\(o\)-factor. This is split semisimple. Using $q^2=t^{l_o}$ and multiplying the generators of \cite[Theorems~3.22--3.23]{RamSem} by $q$, choose the labelled Specht representations \(\rho_{\boldsymbol\lambda}\) on
\(\mathbb C^{\mathcal T_{\boldsymbol\lambda}}\). Define \[
 \iota_p(h)=\sum_{\boldsymbol\lambda,a,T,U}
       \rho_{\boldsymbol\lambda}(h)_{T,U}
       E^{\boldsymbol\lambda}_{aT,aU}.
\tag{\thesubsection.11}\label{arith:tube:eq:11}
\]

\begin{theorem}[The collapsed support]\label{arith:collapsed}\label{cont:arith:support-presentations}

The map \[
 \operatorname{Mat}_\kappa(\mathbb C)
       \otimes\mathcal H_p^{\mathrm{coll}}
       \longrightarrow A_{p,b},\qquad
 E_{a,a'}\otimes h\longmapsto M_{a,a'}\iota_p(h)
\tag{\thesubsection.12}\label{arith:tube:eq:12}\equationalias{cont:arith:collapsed-presentation}{arith:tube:eq:12}
\] is an algebra isomorphism. In particular, for every
\(a\in\mathcal A\), \[
 e_a A_{p,b}e_a\cong\mathcal H_p^{\mathrm{coll}}.
\tag{\thesubsection.13}\label{arith:tube:eq:13}
\] These statements hold for every periodic record, every mass, every
rank and every pointed charge, with no condition excluding collisions.

\end{theorem}
\begin{proof} Equation \eqref{arith:tube:eq:8} proves directly that \eqref{arith:tube:eq:11} is a homomorphism
and commutes with all the \(M_{a,a'}\). Since the direct sum of the
labelled Specht representations is faithful, \eqref{arith:tube:eq:11} is injective. More
explicitly, the split Wedderburn theorem for the Hecke algebra provides
an element \(h_{\boldsymbol\lambda,T,U}\) whose only nonzero matrix
entry in the complete list of irreducible representations is the
\((T,U)\)-entry of \(\rho_{\boldsymbol\lambda}\), equal to one. Hence \[
 M_{a,a'}\iota_p(h_{\boldsymbol\lambda,T,U})
      =E^{\boldsymbol\lambda}_{aT,a'U}.
\tag{\thesubsection.14}\label{arith:tube:eq:14}
\] Thus \eqref{arith:tube:eq:12} contains every matrix unit and is onto. Equation
\eqref{arith:tube:eq:8}, or linear independence of those same matrix units, gives
injectivity. Compression by \(e_a\) proves \eqref{arith:tube:eq:13}. Simultaneous translation of both labels by the marked invertible gives a linear equivalence with inverse translation by its dual, preserving the construction by the marked central lift. \end{proof}

The generators in the $o$-factor satisfy $(T_i-t^{l_o})(T_i+1)=0$ by their Specht
matrices in \eqref{arith:tube:eq:11}. This verifies the normalization of
\eqref{arith:tube:eq:10} for the displayed operators. The block sizes alone would
allow any split semisimple parameters with the same labelled Specht dimensions.

\subsubsection{Cyclic permutation of the Hecke factors}\label{literal-cyclic-intertwiners-require-a-different-corner}
To realize a rotation around an orbit of length $l_o$
one needs all $l_o$ factors separately. The tensor power
of a Specht module can then be larger than the original
multiplicity space. We realize the rotations on a corner
of a matrix amplification of the annular algebra.

The Hecke algebra before collapsing a primitive orbit has the form \[
 \mathcal H_p^{\mathrm{cyc}}
       =\bigotimes_o H_t(S_{r_o})^{\otimes l_o}.
\tag{\thesubsection.15}\label{arith:tube:eq:15}
\] Its simple modules fixed by cyclic permutation of the factors around
every orbit are precisely \[
 W_{\boldsymbol\lambda}
       =\bigotimes_o S_{\lambda_o,t}^{\otimes l_o},\qquad
 R_{\boldsymbol\lambda}
       =\dim W_{\boldsymbol\lambda}
       =\prod_o d_{\lambda_o}^{l_o}.
\tag{\thesubsection.16}\label{arith:tube:eq:16}
\] Here the Specht parameter is \(t\), not \(t^{l_o}\). The collapsed
presentation \eqref{arith:tube:eq:10} and the cyclic presentation \eqref{arith:tube:eq:15} are different
constructions. In general, a block of size
\(\kappa D_{\boldsymbol\lambda}\) is too small to support
\(W_{\boldsymbol\lambda}\).

Choose \[
 q\ge\max_{\boldsymbol\lambda}
       \left\lceil
          \frac{R_{\boldsymbol\lambda}}
               {\kappa D_{\boldsymbol\lambda}}
       \right\rceil.
\tag{\thesubsection.17}\label{arith:tube:eq:17}\equationalias{cont:arith:amplification}{arith:tube:eq:17}
\] The annular algebra on \(b^{\oplus q}\) is
\(\operatorname{Mat}_q(\operatorname{Ann}(b))\). In its
\(Z_{\boldsymbol\lambda}\)-block, choose a diagonal matrix-unit
idempotent of rank \(R_{\boldsymbol\lambda}\), and let \(Q_p\) be their
sum. Denote the resulting corner by \[
 A_p^{\mathrm{cyc}}
     =Q_p\operatorname{Ann}(b^{\oplus q})Q_p.
\tag{\thesubsection.18}\label{arith:tube:eq:18}
\] This is an annular Karoubi cutout. It is not asserted to be
the identity annulus of a simple boundary object. Index its chosen
matrix units by the tensor tableau basis of \eqref{arith:tube:eq:16}.

Let \(J_p\) be the sum of the simple ideals of
\(\mathcal H_p^{\mathrm{cyc}}\) whose partition labels are not constant
around at least one primitive orbit. Then \[
 \mathcal H_p^{\mathrm{cyc}}/J_p
      \cong\bigoplus_{\boldsymbol\lambda}
                    \operatorname{End}(W_{\boldsymbol\lambda}).
\tag{\thesubsection.19}\label{arith:tube:eq:19}
\] As in \eqref{arith:tube:eq:11}, insert the matrices of the factorwise Specht action into
the corresponding matrix units of \eqref{arith:tube:eq:18}. This gives a specified
homomorphism, denoted \(\rho_p\).

\begin{theorem}[The cyclic support]\label{arith:cyclic}

The homomorphism \(\rho_p\) identifies the quotient \eqref{arith:tube:eq:19} with the corner \eqref{arith:tube:eq:18}. There are specified invertible annular operators
\(P_o\in A_p^{\mathrm{cyc}}\) which commute for distinct orbits and
satisfy \[
 P_o^{l_o}=Q_p,\qquad
 P_o\rho_p(h)P_o^{-1}=\rho_p(\sigma_o(h)),
\tag{\thesubsection.20}\label{arith:tube:eq:20}
\] where \(\sigma_o\) rotates the \(l_o\) tensor factors to the right.
With \(P=\prod_o P_o\), the ordinary block traces are exactly \[
 \operatorname{Tr}_{W_{\boldsymbol\lambda}}
    \left(P\rho_p\left(\bigotimes_o
                   (h_{o,0}\otimes\cdots\otimes h_{o,l_o-1})\right)\right)
 =\prod_o\chi_{\lambda_o,t}
                  (h_{o,l_o-1}\cdots h_{o,0}).
\tag{\thesubsection.21}\label{arith:tube:eq:21}\equationalias{cont:arith:cyclic-trace}{arith:tube:eq:21}
\]

\end{theorem}
\begin{proof} On the tensor tableau basis, let \(P_o\) be the right cyclic permutation \[
 v_0\otimes v_1\otimes\cdots\otimes v_{l_o-1}
      \longmapsto
 v_{l_o-1}\otimes v_0\otimes\cdots\otimes v_{l_o-2},
\tag{\thesubsection.22}\label{arith:tube:eq:22}
\] and use the matrix units to regard it as an element of \eqref{arith:tube:eq:18}.
Equation \eqref{arith:tube:eq:20} follows by applying both sides to each tensor basis
vector. Each \(W_{\boldsymbol\lambda}\) is an irreducible external
tensor product representation of \eqref{arith:tube:eq:15}. The complete list of these
representations therefore identifies its quotient by precisely \(J_p\)
with the direct sum of their full matrix algebras. Because the entries
are inserted into matrix units, the resulting map is exactly the
asserted isomorphism onto \eqref{arith:tube:eq:18}.

For linear maps \(A_0,\ldots,A_{d-1}\) on a vector space with basis
indexed by \(i\), the diagonal-entry expansion gives \[
 \begin{split}
 \operatorname{Tr}\bigl(P(A_0\otimes\cdots\otimes A_{d-1})\bigr)
 &=\sum_{i_0,\ldots,i_{d-1}}
       (A_0)_{i_1,i_0}(A_1)_{i_2,i_1}\cdots
       (A_{d-1})_{i_0,i_{d-1}}\\
 &=\operatorname{Tr}(A_{d-1}\cdots A_0).
 \end{split}
\tag{\thesubsection.23}\label{arith:tube:eq:23}
\] The case \(d=1\) has the same interpretation. Apply \eqref{arith:tube:eq:23} to each
orbit and take the product. This proves \eqref{arith:tube:eq:21}, including the product
order. \end{proof}

No additional cyclic character labels are introduced. The operators
\(P_o\) have been specified inside the corner. Passing instead to
the unrestricted crossed product with a cyclic group would allow
different extensions of the same stable simple module and would be a
different algebra. Here the extension is fixed by \eqref{arith:tube:eq:22}.

\paragraph{Comparison with the symmetric-group trace}\label{the-ordinary-symmetric-group-trace-in-the-h4-convention}

For each orbit $o$, the return on its $r_o$ copies is a permutation in $S_{r_o}$.
The coefficient in the resolved array is the product of the ordinary character
values on these permutations, as in Lemma~\ref{arith:source-trace}. The cyclic
trace in \eqref{arith:tube:eq:21} uses Hecke characters. To compare the two traces
we specify an algebra map. On the same
tableau spaces choose the ordinary labelled Specht representations
\(\rho_\lambda^{\mathrm{sym}}\) of \(S_r\), and define \[
 j_r:\mathbb C[S_r]\longrightarrow H_t(S_r),\qquad
 j_r=
 \left(\bigoplus_{\lambda\vdash r}\rho_{\lambda,t}\right)^{-1}
 \left(\bigoplus_{\lambda\vdash r}\rho_\lambda^{\mathrm{sym}}\right).
\tag{\thesubsection.24}\label{arith:tube:eq:24}
\] The two displayed Wedderburn maps are algebra isomorphisms onto the
same direct sum of matrix algebras. Thus \eqref{arith:tube:eq:24} is a specified unital
isomorphism, satisfying \[
 \rho_{\lambda,t}(j_r(h))=\rho_\lambda^{\mathrm{sym}}(h)
 \quad(h\in\mathbb C[S_r]).
\tag{\thesubsection.25}\label{arith:tube:eq:25}
\] Use the same map in each of the \(l_o\) factors around an orbit, so
it commutes with cyclic permutation. Substituting
\(h_{o,s}=j_{r_o}(\tau_{o,s})\), \(\tau_{o,s}\in S_{r_o}\), into \eqref{arith:tube:eq:21}
gives exactly \[
 \prod_o\chi^{\lambda_o}
       (\tau_{o,l_o-1}\cdots\tau_{o,0}),
\tag{\thesubsection.26}\label{arith:tube:eq:26}
\] the twisted record coefficient of Part~I. In particular,
this identifies an operator trace with that coefficient after the
specified lifts \eqref{arith:tube:eq:24}. It does not replace a standard Hecke basis element
\(T_w\) by a group element without a map. Already in rank one,
\(j_2(s)=(2T_s+(1-t)1)/(t+1)\), which differs from \(T_s\). For larger
ranks, \eqref{arith:tube:eq:24}, not this rank-one expression independently on all
generators, defines the simultaneous algebra isomorphism.

\subsubsection{An orbit for which amplification is necessary}\label{an-exact-obstruction-to-omitting-amplification}
The dimension obstruction first becomes visible in a
simple example with two tensor factors and a Specht
module of dimension two.

Take \(M=1\), \(n=6\), and the primitive two-cycle \[
 o=\{(1/5,4/5),(4/5,1/5)\}
\] of \((u,v)\mapsto(v,3v-u)\) modulo one. Its cycle sum is zero modulo
one. Let \(p\) consist of three copies of \(o\). This is a legitimate
zero-recurrence-residue record: the sum of all six first coordinates,
and likewise the sum of all six second coordinates, is an integer. The
recurrence residue is zero. The minimal boundary permutation is
\((12)(34)(56)\), \(\Gamma_p=S_3\), and \(\kappa=1\).

For \(\lambda=(2,1)\), \(d_\lambda=2\). Thus its minimal-cycle block is
\(\operatorname{Mat}_2(\mathbb C)\), whereas its stable cyclic module
for \(H_t(S_3)^{\otimes2}\) is \(S_{(2,1),t}^{\otimes2}\), of dimension
four. The image of this irreducible external tensor product is
\(\operatorname{Mat}_4(\mathbb C)\). It cannot act faithfully in the
two-dimensional minimal multiplicity space. Globally the collapsed
corner has dimension \(1^2+2^2+1^2=6\), while the stable cyclic quotient
has dimension \(1^2+4^2+1^2=18\).

Taking \(q=2\) in \eqref{arith:tube:eq:17} supplies the cyclic cutout: the three amplified
blocks have sizes \(2,4,2\), from which ranks \(1,4,1\) are selected.
This example shows that the cyclic tensor module must not be silently
identified with the Specht multiplicity space of a minimal-cycle
boundary.

\subsubsection{Dependence on the splittings}\label{scope-of-the-result-and-the-remaining-independent-comparison}
Theorems~\ref{arith:collapsed} and~\ref{arith:cyclic} use the
splittings \eqref{arith:tube:eq:6} and the chosen tableau bases.
They give the twisted trace \eqref{arith:tube:eq:21} for these
operators. If a geometric transport $C_o$ implements $\sigma_o$
on the irreducible module \eqref{arith:tube:eq:16}, Schur's
lemma gives $C_o=\xi_oP_o$ there. The condition $C_o^{l_o}=1$
only implies $\xi_o^{l_o}=1$. Determining $\xi_o$ requires a
comparison with that transport. The central Dehn twist already
acts by a scalar on each central simple, whereas the permutation
in \eqref{arith:tube:eq:22} acts on the chosen multiplicity
spaces. The construction uses the resolved labels and their
central multiplicities throughout.

\subsubsection{The canonical lattice modular invariant}

The lattice modular invariant is independent of these
choices. Its columns before taking the Gram product are
precisely the multiplicities at the local boundary
objects.

In this paragraph $b$ denotes the branching matrix of
\eqref{cont:lb:lb:branchformula} with columns indexed by $\delta\in G$, the
transpose of the matrix used in Section~\ref{main:B2}. Thus $b^{\mathsf T}b$ is
the Gram matrix of restricted lattice modules, whereas $bb^{\mathsf T}$ acts on
the bulk labels.
For an orbit $\mathcal O\subset G$ set
$b_{\mathcal O}=\sum_{\pi\in\Irr H_\delta}(\dim\pi)e_{X_{\delta,\pi}}$
for any $\delta\in\mathcal O$. Then the type-I invariant is
\begin{equation}\label{cont:lb:lb:Z}
 Z=bb^{\mathsf T}
    =\sum_{\mathcal O\in G/W}|\mathcal O|\,
                         b_{\mathcal O}b_{\mathcal O}^{\mathsf T}.
\end{equation}
It has nonnegative integral entries, $Z_{00}=1$, and the categorical and compatibly normalized character modular
intertwining equations. The extension already supplies its algebra
multiplication. Since the orbit vectors have disjoint supports and
$\|b_{\mathcal O}\|^2=|H_\delta|$,
\[
 Z^2=N!Z,\qquad \operatorname{rank}Z=|G/W|,\qquad
 \operatorname{Tr}Z=N!|G/W|.
\]
The multiplication supplied by the lattice realizes
this invariant. The classification of other Lagrangian
algebras and a direct positive construction of the formal
bulk fusion coefficients are separate questions.

\begingroup
\let\mathscr\mathcal
\subsubsection{Exact evaluation of the Verlinde coefficients}\label{detail:exact-arithmetic}
The fusion coefficients used in these calculations
can be evaluated in a single prime field. A bound on
their size removes the ambiguity in lifting residues
to integers. This is the method of
\path{checks/nov28/certificates/exact_bulk.py} in the
supplement. Take $y,z\in D_w$ and choose trace-zero lifts in $K_w^{-1}P$. Let $d$
be a common coordinate denominator of the lift of $y$. Then $dy\in Q$ and $K_wz\in
P$, so the denominator of $(y,K_wz)$ divides $d$.
Write $|D_w|=a^2q$ with $q$ squarefree. For $q>1$ put
$\Delta=q$ if $q\equiv1\bmod4$, and $4q$ otherwise. The positive
square root $\sqrt{\Delta}$ is the quadratic Gauss sum
$\sum_j (\Delta/j)\exp(2\pi i j/\Delta)$. Use the least common multiple
$L$ of all the $d$ and all these $\Delta$. At a splitting prime
$p\equiv1\bmod L$, evaluation at a primitive $L$th root in
$\mathbb F_p$ computes the whole sum in the prime field. Inverting the
root gives complex conjugation and preserves these real Gauss sums.
Choose $p$ larger than $n!$ and
\[
 nM^{n-1}\Big(\prod_{j=1}^n\sum_{a=0}^{j-1}(M+2)^a\Big)^2,
\]
and skip primes where any vacuum entry vanishes after reduction.
Only finitely many primes divide their nonzero algebraic norms.
The displayed bound exceeds $\operatorname{FPdim}\mathcal C$, hence
every fusion multiplicity since $N_{XY}^Z d_Z\le d_Xd_Y$
and $d_Z\ge1$, with $d_X=\FPdim X$. Thus reduction determines
the nonnegative integer uniquely.

\endgroup

\subsection[Three-slot lattice characters and boundary tables]{Individual lattice characters and boundary tables in three slots}
\label{paperVII:lattice-calibrations}

In three slots the stabilizers are trivial, generated
by one reflection, or equal to $S_3$. These cases allow
us to write the individual characters explicitly. They
also show how the two simple reflections and the third
reflection differ inside the boundary ring. For $M=2$
the $36$ simple boundary objects consist of $12$ lattice
modules and $24$ nonlocal objects. The latter support
the $39$ free images with which we began.

\subsubsection*{The remaining $39$ modules of \texorpdfstring{$V_{3,4}$}{V(3,4)}}

Of these free modules, $24$ are sums of four distinct simples.
In each of the other $15$ there are six distinct simples, one
of which occurs twice. The repeated summand always belongs to
the longest permutation.

To see this, put $s=(12)$ and $c=(123)$. For $w\in S_3$ write
$K_w=4-w-w^{-1}$, $D_w=K_w^{-1}P/Q$ and $D_w^0=K_w^{-1}Q/Q$.
Translation by a simple current adds $2a$ to the charge
$[K_wx]\in P/Q$ by \eqref{paperII:eq:formal-current-translation},
where $a\in P/Q$ is the class of the current. Since $|P/Q|=3$,
it suffices to work at charge zero. Outside the identity sector
a label is a nonfixed orbit of $s$ on $D_s^0$ or of $c$ on
$D_c^0$. Indeed, the moved coordinates give one primitive cycle
of length two or three, so that all partitions are single boxes.
The two groups have orders $12$ and $25$, by taking determinants.
Their fixed points are the $s$- and $c$-fixed elements of
$D_e^0=\tfrac12 Q/Q$, respectively. Thus there are
$(12-2)/2=5$ labels of the first kind and $(25-1)/3=8$ of
the second.

For any reflection $w$, the two neutral simples over $w$
are distinguished by the coordinate of the translating charge
in $Q/2Q$ at the slot fixed by $w$. Denote the three pairs by
$Y_{1,u},Y_{2,u},Z_u$ for $w=(12),(23),(13)$ respectively,
with $u\in\Z/2$ and $Y_{i,0}=Y_i$. In the boundary ring put
\[
 L=Y_1Y_2+Y_2Y_1+Z_0+Z_1 .
\]
If $X$ is represented by $x\in D_w^0$ as above, then
\[
 [F_A(X)]=
 \begin{cases}
 L+Y_{1,u}+Y_{2,u}+Z_u,\quad u=2x_3\bmod 2,& w=s,\\
 L,& w=c .
 \end{cases}
\]
Here $2x_3$ is integral in the first case since $s$ fixes the
third slot. The other charges follow by tensoring with
$F_A(M_a)=U_{-2\omega_a}$.

By Proposition~\ref{prop:restriction} it suffices to compare
central characters. The columns $Y=Y_E$ have either one
colour or two. Write $S_{wY}$ for the entry at the nonfixed
orbit in question. In the one-colour case let $\chi$ be the
character of $S_3$ labelling $Y$. In the two-colour case let
$\epsilon=\pm1$ be the value of the character on the
transposition of the equal colours. The Fourier formula of
Part~I gives
\[
\begin{array}{lccc}
 & S_{0Y}& S_{sY}& S_{cY}\\ \midrule
 \text{one colour}
 &\dfrac{\chi(1)}{12\sqrt3}-\dfrac{\chi(s)}{12}
       +\dfrac{\chi(c)}{15\sqrt3}
 &\dfrac{\chi(s)}6&\dfrac{\chi(c)}{5\sqrt3}\\[6pt]
 \text{two colours}
 &\dfrac{\sqrt3-\epsilon}{12}
 &\dfrac{(-1)^u\epsilon}{6}&0 .
\end{array}
\]
Indeed the three discriminant orders are $12,36,75$.
In the vacuum row a two-colour column has three placements
at the identity and one at $s$. In a nonfixed row the orbit
size cancels the order of the centralizer. The one-colour
phase is trivial since $K_wx\in Q$. At $s$ the exceptional
colour must occupy the third slot and differs by $\tfrac12$
from the other two, giving the phase $(-1)^{2x_3}$.

In a two-colour block only the reflection interchanging the
equal colours contributes. Its two translates have values
$(-1)^u(1+\epsilon\sqrt3)$, so their sum vanishes.
In a one-colour block put $a=Y_1$, $b=Y_2$. Both $Z_u$
have image $aba/2$ and $a^2=2+2a$, $b^2=2+2b$.
Thus $L=ab+ba+aba$ and $a+b+aba/2$ commute with $a,b$
by the braid relation. On the two one-dimensional
representations $a=b=1\pm\sqrt3$. On the two-dimensional
representation the traces of $a,ab,aba$ are $2,-2,0$
respectively. Indeed $a,b$ are nonscalar with eigenvalues $1\pm\sqrt3$. The invertible $aba$ interchanges them by conjugation, so is nonscalar with scalar square and hence traceless. Taking traces in $a^2b=2b+2ab$ gives $\operatorname{tr}(ab)=-2$.
Substituting gives the scalars $S_{cY}/S_{0Y}$ on $L$ and
$S_{sY}/S_{0Y}$ on $L+Y_{1,u}+Y_{2,u}+Z_u$.
This proves the formula and the asserted multiplicities.

\subsubsection*{The lattice modules at arbitrary mass}
Return to arbitrary $M\ge1$. Put $V=V_{3,M+2}$, $Q=A_2$, $P=Q^*$,
$U=(V_{\sqrt M Q},\widetilde T)$ and
$U_\delta=V_{\sqrt M Q+\delta/\sqrt M}$ for $\delta\in P/MQ$.
Write $\cR=\Rep V$, $A=U|_V$,
$m_{\delta X}=[U_\delta|_V:X]$, and
$\mathsf G_{\gamma\delta}=\dim\Hom_V(U_\gamma,U_\delta)$.
The marked Hamiltonian is
$L_0^{\rm lat}-(\sqrt M\rho)(0)$.
For $x\in\delta+MQ$ write
$\xi=x/M-\rho$. The resolved lattice label is
$y_\delta=\rho-\delta/M+Q$, and its opposite Fourier coordinate
is $X_\delta=\delta/M-\rho+Q$.
Here $K_w=M+2-w-w^{-1}$ and $D_w=K_w^{-1}P/Q$. For the cosets occurring below we
abbreviate $\Theta_w(X_\delta;\tau)$ to $\Theta_w(\delta)$, with
$\Theta_w(X;\tau)=\sum_{x\in X}\exp(\pi i\tau(x,K_wx))$.
The centre and the Weyl branching used below are given by
Theorems~\ref{thm:actual-relative-centre}
and~\ref{cont:lb:lb:branch}.

For the explicit two-parent calculation take simple roots
$\alpha,\beta$ and put
$q=\sqrt M\alpha$, $p=\sqrt M(\alpha+2\beta)$.
Then $q\perp p$, $(q,q)=2M$, $(p,p)=6M$, and
the split parent is
\[
 (V_{2,M+2}\otimes V_{\mathbb Zp})
 \oplus(J_\alpha\otimes V_{\mathbb Zp+p/2}),
\]
where $J_\alpha$ is the marked odd rank-one current.
Its containment with the same diagonal algebra follows from Section~\ref{sec:lattice-parabolics}.
The other cut exchanges the two simple roots.
\begingroup
\let\mathscr\mathcal
\subsubsection{The two marked parabolics in three slots}\label{detail:uniform-two-parents}
\label{ho2:sec:two-parents-uniform}
The two split parents arise from the two cuts of the three-slot
embedding. At the first cut the longitudinal vector is
$q=\sqrt M\alpha$ and the transverse vector is
$p=\sqrt M(\alpha+2\beta)$. The two sheets of the index-two
lattice contain the rank-one vacuum and odd sectors,
respectively. Diagram reversal interchanges the two cuts.
The principal tangent theorem of
Section~\ref{detail:uniform-marked-tangents} identifies their
principal maps after torus rescaling and positive-charge
weight-one zero modes. These are defined on each lattice
coset, and \eqref{eq:marked-cut-square} and the retraction
on p.~\pageref{par:parabolic-retract} extend the identification
to the diagonal simples. Thus both parents contain the same
$V_{3,M+2}$. Part~I gives explicit examples on
p.~\pageref{par:a2-replay} and treats the extra residue at
mass one on p.~\pageref{par:mass-one-residue}.

The two reflections consequently identify restrictions on
each Weyl orbit. Theorem~\ref{thm:two-parabolic-gram} and its
mass-two argument give the Gram matrix for $M\ge2$,
and Theorem~\ref{thm:actual-mass-one-boundary} does so for
$M=1$. The next formula follows also directly from the full
branching rule.
\endgroup
\begin{theorem}[Multiplicity matrix]\label{thm:N3Gsubgroup}
For every $M\ge1$, the three-slot multiplicity matrix is
\[
 \mathsf G=\sum_{w\in W}P_w,
 \qquad
 \dim\Hom_V(U_\gamma,U_\delta)
   =\#\{w\in W:w\gamma=\delta\}.
\]
In particular $g=6$ and
$\dim\End_V(U_\gamma)=|\Stab_W(\gamma)|$.
\end{theorem}
\begin{proof}
This is the Weyl Gram consequence of the complete principal
branching theorem~\ref{cont:lb:lb:branch}. Restrictions on
different Weyl orbits have disjoint principal support. On one
orbit their multiplicity spaces form the regular representation
of its Young stabilizer, whose squared multiplicity norm is
the stabilizer order. This gives the displayed entries directly;
no finite commutant calculation is required.
\end{proof}

\begin{lemma}\label{lem:N3fixed}
For $\varepsilon\in P/MQ$ the number of simple $A$-modules $\mathsf N$ with $U_\varepsilon\otimes_A\mathsf N\cong\mathsf N$ is $\sum_\delta\mathsf G_{\delta,\delta+\varepsilon}$.
\end{lemma}

\begin{proof}
Let $I$ be right adjoint to the forgetful functor $Z(\cR_A)\to\cR_A$.  The image of $I(\one)$ in $\cR_A$ is $\bigoplus_{\mathsf N}\mathsf N\otimes_A\mathsf N^*$, in which $U_\varepsilon$ has multiplicity $\#\{\mathsf N:U_\varepsilon\otimes_A\mathsf N\cong\mathsf N\}$.  Under $Z(\cR_A)\simeq\cR\boxtimes\cP^\rev_{M,2}$ the forgetful functor is $X\boxtimes U_\delta\mapsto F(X)\otimes_AU_\delta$, with $F$ induction, and $I(\one)=\bigoplus_{\delta,X}m_{-\delta,X}X\boxtimes U_\delta$. The multiplicity of $U_\eta$ in $F(U_\gamma|_V)$ is $\mathsf G_{\gamma\eta}$.
\end{proof}

\begin{theorem}[Branching of the lattice modules]\label{thm:N3branching}
For every $M\ge1$,
\[
 \mathsf G=\sum_{w\in W}P_w,
 \qquad \operatorname{rank}\cR_A=3(M+1)(M+2).
\]
The restrictions on a free Weyl orbit are one simple module.
A restriction with stabilizer of order two is the sum of two
non-isomorphic simples. At a fixed point the three simple
constituents have multiplicities $1,1,2$.
\end{theorem}
\begin{proof}
The complete principal branching theorem gives the regular
Young-stabilizer multiplicities. The three possible stabilizers
are $1,S_2,S_3$, whose irreducible dimensions are respectively
$1$, $1,1$, and $1,1,2$.
By Lemma~\ref{lem:N3fixed} at $\varepsilon=0$, the boundary rank
is $\operatorname{Tr}\mathsf G$. The identity fixes $3M^2$
cosets, each reflection fixes $3M$, and either three-cycle fixes
three. Hence the trace is $3M^2+9M+6$ as asserted.
The two-parabolic proof of Theorem~\ref{thm:two-parabolic-gram}
and its mass-two wall argument give the independent low-rank
calibration used in the intrinsic boundary-ring construction.
\end{proof}

\subsubsection{Reflection-wall characters}

On a wall the two constituents have the same
multiplicity. Their characters distinguish the two
orientations of the rank-one block. We use the socles of
the two Fock modules to decide which character occurs
with each label.
Let $\delta$ have stabilizer $\langle s_\alpha\rangle$ with
$\alpha$ simple, and write $n(x)=(x/M-\rho,\alpha)$.
As in Lemma~\ref{lem:N3verma}, the principal blocks are a single
irreducible Fock at $n(x)=0$, or a two-element block $B$ with
$n(x)=\pm n_0$. Write $F_{\rm hi}$ and $F_{\rm lo}$ for the
higher and lower charges in the latter block.
Lemma~\ref{series:wall-orientation} proves the orientation
\textup{(F)} directly from the individual determinant:
$F_{\rm hi}$ is a Verma with simple socle $K_B$, whereas
$F_{\rm lo}$ is a co-Verma with simple socle $L_B$.
Taking traces of the two socles separately gives the
following character formulas.

Put $\Theta_{s_\alpha}(\delta)=\sum_{x\in\delta+MQ}q^{\frac M2(\xi,\xi)+(\xi,\alpha)^2}$, the theta function of the coset in the lattice $L_{s_\alpha}=(Q,k-2s_\alpha)$. Indeed $K_{s_\alpha}=M\,\mathrm{id}+2(\mathrm{id}-s_\alpha)$ and $(\mathrm{id}-s_\alpha)\xi=(\xi,\alpha)\alpha$. The extra exponent is therefore $(\xi,\alpha)^2$, exactly the grade of the singular vector below.

\begin{theorem}[Characters]\label{thm:N3char}
The complete lattice branching theorem~\ref{cont:lb:lb:branch}
gives $\mathsf G=\sum_{w\in W}P_w$, and the preceding
determinant calculation gives orientation \textup{(F)} for
the dual cosets of $U_\delta$ and $U_{-\delta}$. Thus $U_\delta=X_+\oplus X_-$ with
$X_\pm$ simple and non-isomorphic. Every two-element block $B$
contains a unique submodule $L_B\cong L(\xi)$, and after naming
the summands suitably,
\[
 X_-=\bigoplus_B L_B,\qquad
 \ch X_\pm=
 \frac{\Theta_e(\delta)\pm\Theta_{s_\alpha}(\delta)}{2\eta^2}.
\]
These are the two resolved labels at the record
$y_\delta=\rho-\delta/M+Q$. The same conclusion holds for a
coset stabilized by the third reflection, by Weyl conjugation.
\end{theorem}

\begin{proof}
By the squared norm two of its multiplicity vector, $U_\delta=X_+\oplus X_-$ with $X_\pm$ simple and non-isomorphic, so its $V$-submodules are $0,X_+,X_-,U_\delta$.  For a $V$-submodule $S$ write $S_B=S\cap B$, so $S=\bigoplus_BS_B$, and let $\operatorname{gr}_xS\subset F_x$ be the space of lowest-height components in $F_x$ of the vectors of $S$. It is a Feigin--Frenkel submodule, $\operatorname{gr}_{\rm hi}S=S_B\cap F_{\rm hi}$, and $\operatorname{gr}_{\rm lo}S$ is the image of $S_B$ in $F_{\rm lo}$.

\emph{Propagation.}  For $\lambda\in P^+\cap Q$, by triangularity and injectivity of lattice vertex operators on exponentials,
\begin{equation}\label{eq:N3prop}
 \operatorname{gr}_xS\ne0\ \Longrightarrow\ \operatorname{gr}_{x-M\lambda}S\ne0 .
\end{equation}
By (F), $F_{\rm hi}=M(\xi)$ has simple socle $K_B\cong K(\xi)$, the only submodule of $B$ of this type; $B$ has at most one submodule $L_B\cong L(\xi)$, which meets $F_{\rm hi}$ trivially; and the quotient $B\to K(\xi)$ is unique, with kernel $R_B$, the preimage of the socle of $F_{\rm lo}$, so $R_B/F_{\rm hi}\cong L(\xi)$.

(a) If $K_B\subset S$ and $(\lambda,\alpha)=n_0$, then $S$ contains the wall block of $x_{\rm hi}-M\lambda$, by \eqref{eq:N3prop}, the target being irreducible.

(b) If $S_B\subset R_B$ and $(\lambda,\alpha)=n_0$, then $S$ meets the wall block of $x_{\rm lo}+M\lambda$ trivially.  Indeed $S^\perp\subset U_{-\delta}$ is a $V$-submodule with $(S^\perp)_{B^*}=(S_B)^\perp$ for the dual block $B^*$, and $S_B\subset R_B$ means $K_{B^*}\subset S^\perp$.  The parameters of $B^*$ are $-\xi$, so its Verma-type Fock module has parameter $-\xi_{\rm lo}$, and (a) in $U_{-\delta}$ puts in $S^\perp$ the wall block dual to that of $x_{\rm lo}+M\lambda$.

\emph{Step 1: all wall blocks lie in one summand.}  Suppose wall blocks $F_y\subset X_+$ and $F_{y'}\subset X_-$.  Choose $\lambda,\lambda'\in P^+\cap Q$ with $y-M\lambda=y'-M\lambda'$ and $(\lambda,\alpha)>0$, and let $B$ be the block with $x_{\rm lo}=y-M\lambda$.  By (b) neither $X_B^+$ nor $X_B^-$ lies in $R_B$.  But $\Hom(B,K(\xi))$ is one-dimensional and $B=X_B^+\oplus X_B^-$, so one of them lies in $R_B$.  Call $X_+$ the summand containing the wall blocks.

\emph{Step 2.}  By (a), $K_B\not\subset X_-$ for every $B$, so $X^-_B\cap F_{\rm hi}=0$.  Every $x_{\rm lo}$ has the form $y-M\lambda$ with $F_y$ a wall block and $(\lambda,\alpha)=n_0$, so by (b) $X^+_B\not\subset R_B$ and as in Step 1 $X^-_B\subset R_B$.  Hence $X^-_B$ embeds in $L(\xi)$, and $X_-=\bigoplus_{B\in\mathcal B'}L_B$ for a non-empty set $\mathcal B'$ of blocks.

\emph{Step 3.}  Index blocks by $\xi=\xi_{\rm lo}$.  By \eqref{eq:N3prop}, $\xi\in\mathcal B'$ implies $\xi-\lambda\in\mathcal B'$.  In $U_{-\delta}=Y_+\oplus Y_-$ the annihilator $(X_+)^\perp$ contains no wall block, so it is $Y_-$, whose blocks are the duals of those in $\mathcal B'$. The co-Verma parameter of $B^*$ is $-s_\alpha\xi$, so $\xi\in\mathcal B'$ implies $\xi+s_\alpha\lambda\in\mathcal B'$.  For $(\lambda,\alpha)=0$ the two moves are $\mp\lambda$, and these generate $Q\cap\alpha^\perp$; with $(\lambda,\alpha)=1$ the first move lowers the signed pairing by one, increasing $n_0$ by one.  Hence $\mathcal B'=\{B:n_0\ge N_0\}$ for some $N_0\ge1$.

\emph{Step 4: $N_0=1$.}  Since $\ch L(\xi)=q^{\frac M2(\xi,\xi)}(1-q^{n_0^2})/\eta^2$,
\[
 \ch X_--\frac{\Theta_e(\delta)-\Theta_{s_\alpha}(\delta)}{2\eta^2}=-\frac1{\eta^2}\sum_{0<n_0<N_0}\vartheta_{n_0}(\tau)\bigl(q^{Mn_0^2/4}-q^{(M+4)n_0^2/4}\bigr),
\]
with $\vartheta_{n_0}$ a theta function of a coset of the rank-one lattice $\sqrt M(Q\cap\alpha^\perp)$.  By Zhu's theorem \cite{Zhu} the left side at $\tau=i\epsilon$ is a finite sum $\sum_jc_je^{2\pi a_j/\epsilon}(1+O(e^{-2\pi r/\epsilon}))$ with $a_j$ real and $r>0$, while if $N_0>1$ the right side is $-C\epsilon^{3/2}e^{\pi/6\epsilon}(1+O(\epsilon))$ with $C>0$.  These are incompatible, so $N_0=1$.
\end{proof}

\begin{corollary}\label{cor:N3charFP}
In the setting of Theorem~\ref{thm:N3char}, put $s=s_\alpha$ and
$u_w=|D_w|^{-1/2}$. By the minimum assertion \textup{(U)}, $\FPdim X_-/\FPdim
A=(u_e-u_s)/2u_e=1/(1+t)$ and $\FPdim X_+/\FPdim A=t/(1+t)$.
\end{corollary}

\begin{proof}
The argument of Proposition~\ref{prop:N3dims} applies since
$\Theta_w/\eta^2\sim|D_w|^{-1/2}e^{\pi/6\epsilon}$ and
$u_s/u_e=\sqrt{M/(M+4)}=(t-1)/(t+1)$.
\end{proof}

\begin{corollary}[The individual characters in the three-slot lattice restrictions]
\label{cor:lattice-characters}
For $N=3$ and every $k\ge3$, the complete lattice branching
theorem identifies the individual constituents of every
$U_\delta|_V$. There are $(M+1)(M+8)/2$ such isomorphism classes.

On a free Weyl orbit the restriction is simple, with character $\Theta_e(\delta)/\eta^2$. At a reflection wall the two characters are those in Theorem~\ref{thm:N3char}. At a fixed point write $\delta_a=-M\omega_a\pmod{MQ}$, $a\in P/Q$, with the common charge convention of Section~\ref{detail:paired-fundamental-grading}. Write $J_a=M_a$, $o$ for the positive simple and
\[
 T_w(a)=\sum_{y\in\omega_a+Q}q^{(y,K_wy)/2},\qquad
 C_a^-=\frac{\sum_w\sgn(w)T_w(a)}{6\eta^2},\quad
 C_a^+=\frac{\sum_w T_w(a)}{6\eta^2}.
\]
There is one further simple $Y$ in $U_0|_V$. At $\delta_a$ the simples $J_a,J_a\boxtimes o,J_a\boxtimes Y$ have respective multiplicities $1,1,2$ and characters
\[
 C_a^-,\qquad C_a^+,\qquad
 \tfrac12\bigl(T_e(a)/\eta^2-C_a^--C_a^+\bigr).
\]
The two current formulas $\ch J_a=C_a^-$ and $\ch(J_a\boxtimes o)=C_a^+$ hold for every $k\ge3$ in three slots, including in the absence of a lattice marking.
\end{corollary}
\begin{proof}
The complete branching theorem gives one constituent at a free orbit,
two at a reflection wall, and the three Specht multiplicity spaces
of dimensions $1,1,2$ at a fixed point. Their Young marking
is fixed by Lemma~\ref{lem:actual-young}: the sign representation
gives the vacuum, the trivial representation gives the positive
simple, and the standard representation gives $Y$. Consequently
$U_0|_V=V\oplus o\oplus2Y$. The marked current formula
$F_A(J_a)=U_{-M\omega_a}=U_{\delta_a}$ transports this
decomposition to every fixed coset. The signed and unsigned
$S_3$ averages are $C^-_a$ and $C^+_a$, and subtracting these
two multiplicity-one characters gives the displayed character of
the multiplicity-two constituent.

The current formulas also have the stated proof without a lattice
marking. Theorem~\ref{thm:KL} and Proposition~\ref{prop:character}
give $C^-_a$. Extend $t\leftrightarrow t^{-1}$ to the cyclotomic
field of the modular data, and let $\ell$ be its exponent on third
roots of unity. The current row is
$S_{J_a,i}=m_a(i)S_{0i}$ with $m_a(i)^3=1$.
Corollary~\ref{cor:unsigned-positive} sends the vacuum row to
the row of $o$ up to a common sign, so it sends the current row
to that of $J_{\ell a}\boxtimes o$ with the same sign.
In the Poisson transform of $C^-_a$ the coset phase is
$\exp(\pm2\pi i(\omega_a,z))$, $z\in P$; conjugation replaces
$a$ by $\ell a$, while covolume conjugation cancels $\sgn(w)$.
Transforming back therefore gives $C^+_{\ell a}$, with the
common sign fixed by its positive first coefficient. Since $\ell$
permutes $P/Q$, this proves every asserted current formula.

Finally the closed affine $A_2$ alcove has three vertices,
$3(M-1)$ open-edge lattice points and
$(M-1)(M-2)/2$ interior lattice points. Their respective
numbers of constituents are three, two and one. Distinct orbits
have disjoint principal support, so the number of isomorphism
classes is $(M+1)(M+8)/2$, including when scalar characters coincide.
\end{proof}

The proof of Theorem~\ref{thm:N3char} also shows that $\bigoplus_BL_B$ is closed under $V$ and that $L_B$ exists in every two-element block.  Indeed the lowest lines of $L_B$ and $F_{\rm hi}$ are independent since $L_B\cap F_{\rm hi}=0$. They have the same highest weight, so $L_0,W_0$ act by scalars on their two-dimensional span.

\subsubsection{The fusion algebra of \texorpdfstring{$\cR_A$}{RA}}
\label{sec:N3fusionRA}

The constituents of the lattice modules give the simple
matrix blocks of the complexified fusion ring. To recover
the integral multiplicities over the third reflection
we also use the decomposition of the induced algebra
$A\otimes A$ and the characters on the reflection walls.
For every $M\ge1$, use the marked ring of
Corollary~\ref{cont:actualR2} and the complete three-slot lattice
branching. Write $K=Q/MQ\subset P/MQ$,
$Z_\alpha=\{j\alpha\}\cong\mathbb Z/M$ for a positive root
$\alpha$, and $H_\alpha=Z_\alpha^\perp\subset G=P/MQ$, of order $3M$. The
annihilator is taken for the character pairing $(\delta,\varepsilon)\mapsto
e^{2\pi i(\delta,\varepsilon)/M}$.
Let $\mathcal N$ be the set of simple $A$-modules other than the
local invertibles $U_\delta$. It has $9M+6$ elements.

\begin{proposition}[Orbits of the invertible objects]\label{prop:N3orbits}
Under $\mathsf N\mapsto U_\delta\otimes_A\mathsf N$, the set
$\mathcal N$ has exactly five orbits: two orbits $\mathcal C_1$
and $\mathcal C_2$ of size three with stabilizer $K$, and for each
positive root $\alpha$ one orbit $\mathcal B_\alpha$ of size $3M$
with stabilizer $Z_\alpha$.
\end{proposition}
\begin{proof}
The ring has basis $b_{a,w}$, with charge orbit
$G/H_w$ and $H_w=(1-w)G$. For a transposition $s_\alpha$,
$H_w=Z_\alpha$, of order $M$. The three transpositions therefore
give three orbits of size $|G|/M=3M$. For either three-cycle $c$,
$(1-c)P=Q$, so $H_c=K$, of order $M^2$, and the orbit has size
three. The identity permutation gives exactly the local invertibles.
These six permutation strata exhaust the boundary ring and account
for all simples, including at $M=1,2$.
\end{proof}

All objects in an orbit have the same
Frobenius--Perron dimension. Write $d_\alpha$ for this
dimension on $\mathcal B_\alpha$.

\begin{proposition}[The complexified fusion algebra]\label{prop:N3K0C}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item There is an isomorphism \[K_0(\cR_A)\otimes\C\cong\textstyle\bigoplus_{(\delta,X)}\operatorname{Mat}_{m_{\delta X}}(\C),\] with the sum over $\delta\in P/MQ$ and the simple $V$-modules $X\subset U_\delta$: one character $\varphi_\delta$ for each free $\delta$, two characters $\varphi^\pm_\delta$ for each $\delta$ with stabilizer of order two, and at each $W$-fixed $\delta$ exactly two characters and one irreducible representation of dimension two.
\item In the representation labelled by $(\delta,X)$, $U_\varepsilon$ acts by $\chi_\delta(\varepsilon)^{-1}=e^{-2\pi i(\delta,\varepsilon)/M}$, where $\chi_\delta(\varepsilon)=e^{2\pi i(\delta,\varepsilon)/M}$. Here $\delta$ labels the lattice module containing $X$, so its induced-unit pair has second factor $U_{-\delta}$.  Hence a module $\mathsf N\in\mathcal N$ acts by zero unless $\delta\in\Stab(\mathsf N)^\perp$.
\item Let $\delta$ have stabilizer $\langle s_\alpha\rangle$ and $\mathsf N_0\in\mathcal B_\alpha$.  Write $\mathsf N_0\otimes_A\mathsf N_0^*=\bigoplus_{\varepsilon\in Z_\alpha}U_\varepsilon\oplus\bigoplus_jn_jU_{\varepsilon_j}\mathsf N_0\oplus(\text{other orbits})$, $j\in P/MQ/Z_\alpha$, and $\hat n(\delta)=\sum_jn_j\chi_\delta(\varepsilon_j)$.  Then $\varphi^\pm_\delta(\mathsf N_0)=x_\pm u$ with $|u|=1$, $x_\pm^2=M+|\hat n(\delta)|x_\pm$ and $x_+x_-=-M$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) $K_0(\mathcal D)\otimes\C\cong\End_{Z(\mathcal D)}(I(\one))$ for a spherical fusion category $\mathcal D$ by the multiplicities in \cite[Theorem~2.13]{h3-Ostrik} and semisimple matrix decomposition, and $I(\one)=\bigoplus m_{-\delta,X}X\boxtimes U_\delta$ by the proof of Lemma~\ref{lem:N3fixed}. The multiplicities are given by Theorem~\ref{thm:identitysector}(1), whose Hecke block at a fixed coset is $H_3(t)$ with irreducible dimensions $1,1,2$.  (2) $U_\varepsilon$ is central and lifts to $\one\boxtimes U_\varepsilon$. Its inverse-monodromy link ratio against $X\boxtimes U_{-\delta}$ is $\chi_\delta(\varepsilon)^{-1}$. If $U_\varepsilon\mathsf N\cong\mathsf N$ and $\chi_\delta(\varepsilon)\ne1$, then $\mathsf N$ acts by zero.  (3) Put $p=\varphi^\pm_\delta(\mathsf N_0)$.  By (2) only $\mathcal B_\alpha$ and the invertible objects contribute, $\chi_\delta$ is trivial on $Z_\alpha$, and $\varphi(\mathsf N^*)=\overline{\varphi(\mathsf N)}$, so $|p|^2=M+p\,\overline{\hat n(\delta)}$.  The characters $\varphi^+_\delta,\varphi^-_\delta$ are orthogonal: $3M^2+3M\varphi^+_\delta(\mathsf N_0)\overline{\varphi^-_\delta(\mathsf N_0)}=0$.
\end{proof}

In the following theorem and its proof write $F=F_A$ for free induction from $\cR$
to $\cR_A$.

\begin{theorem}[$A\otimes A$]\label{thm:N3AA}
Label the orbits of Proposition~\ref{prop:N3orbits} by $W\setminus\{e\}$: $\mathcal B_\alpha\leftrightarrow s_\alpha$, and $\mathcal C_1,\mathcal C_2\leftrightarrow c,c^2$ in a suitable order.  Choose $\mathsf N_w$ in the orbit of $w$, with stabilizer $S_w$, and put $E_e=A$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For each $w\ne e$ there is an object $E_w$, depending only on the orbit, with $\mathsf N_w\otimes_A\mathsf N_w^*\cong\bigoplus_{g\in S_w}U_g\otimes_AE_w$; $E_w$ contains $A$ once and no other invertible object, and $\FPdim E_w=d_{\mathsf N_w}^2/|S_w|$.
\item For every $\gamma$, $F(U_\gamma|_V)\cong\bigoplus_{w\in W}U_{w\gamma}\otimes_AE_w$. In particular $A\otimes A\cong\bigoplus_wE_w$ as algebras in $\cR_A$, the $E_w$ being the six minimal ideals, and $\sum_w\FPdim E_w=P_{S_3}(t)$.
\item For $\mathsf N'\in\mathcal B_\alpha$, the multiplicity of $\mathsf N'$ in $\mathsf N_{s_\alpha}\otimes_A\mathsf N_{s_\alpha}^*$ is $M$ times its multiplicity in $E_{s_\alpha}$.
\end{enumerate}
\end{theorem}

\begin{proof}

The six summands arise from the action of the charges
on the algebra underlying the induced unit. We describe
this action on each simple block and then take its Fourier
components.
Let $\mathbb L=I(\one)$ with the algebra structure of the
right adjoint. By \eqref{eq:actual-lattice-induced-unit} its
summand at $\delta$ is $U_{-\delta}|_V\boxtimes U_\delta$.
Write $L$ for the underlying object and
$\mathsf T_\delta=F(U_{-\delta}|_V)\otimes_A U_\delta$
for this summand after forgetting. We use $\one=A$ in the
boundary and suppress $\otimes_A$ in the proof.

There is a canonical algebra identification
\[
 L=\bigoplus_{\mathsf N\ {\rm simple}}\mathsf N\mathsf N^*.
\]
Indeed $L$ represents natural families of maps
$X\mathsf N\to\mathsf N$. On a semisimple category such a
family is specified by its values on simples, and composition
is matrix multiplication in each summand. Write $\tau_{\mathsf N}$
for evaluation. For $h\in P/MQ$ the charge lift has half-braiding
$c_{h,-}$. Define $a_h$ by transporting a family to the
translate $U_h\mathsf N$ via
\[
 \tau_{U_h\mathsf N}(a_h\otimes1)=
 (1_{U_h}\otimes\tau_{\mathsf N})(c_{h,L}^{-1}\otimes1_{\mathsf N}).
\]
This preserves composition and translates the summand of
$\mathsf N$ to that of $U_h\mathsf N$. The half-braiding of
$\mathbb L$ is characterized by the same equation with
$a_h=\id$ and $c_{L,h}$ in place of $c_{h,L}^{-1}$. Hence $a_h$
is inverse monodromy after cancelling $U_h$. On $\mathsf T_\delta$
its eigenvalue is $\chi_\delta(h)$ because the pointed factor
has reversed braiding. In particular the invariant algebra is
$\mathsf T_0=F(A)$.

Fix an orbit representative $\mathsf N$ and its stabilizer
$S$. For $g\in S$ choose $\varphi_g:U_g\mathsf N\to\mathsf N$
and define
\[
 \varphi_h(1\otimes\varphi_g)=
 \psi^{\mathsf N}(g,h)\,
 \varphi_g(1\otimes\varphi_h)(c_{h,g}\otimes1).
\]
By the preceding evaluation formula, $a_h$ acts on the unique
copy of $U_g$ in $\mathsf N\mathsf N^*$ by
$\psi^{\mathsf N}(g,h)$. The scalar is independent of the
choices. Multiplication of the invertible channels and the
action law make it a bicharacter, with
$\psi(g,h)\psi(h,g)=(c_{g,h}c_{h,g})^{-1}$.

We compute this character on each orbit separately. Put
$\zeta=\exp(2\pi i/M)$. In the triangular gauge
$c_{h,g}=\zeta^{-e(h,g)}$ on $K$. On a root line
$S=Z_\gamma$ the commutator of the return cocycle is trivial
by cyclicity. Hence $\psi(j\gamma,l\gamma)=\zeta^{jl}$ and
the character $\chi_\delta|_S$ corresponds to
$g=(\delta,\gamma)\gamma=(1-s_\gamma)\delta$.
For $w=s_\alpha s_\beta$ take the product of the two marked
root simples. This product is simple by
Corollary~\ref{cont:actualR2}. In its two-slot charge algebra
the multiplication factor for $u,v$ is
$\zeta^{-u_\beta v_\alpha e(\beta,\alpha)}=1$.
Consequently $\psi(g,h)=\zeta^{e(h,g)}$. The reversed word has
the transposed pairing. Translation of a representative by a
charge leaves this commutator unchanged, by naturality of the
central crossings.

Since $(1-w)^{-1}$ sends $\alpha,\beta$ to
$\omega_\alpha,-\omega_\alpha+\omega_\beta$, respectively,
we obtain for either cycle and $\mathsf C$ in its orbit
\begin{equation}\label{eq:N3psi}
 \psi^{\mathsf C}(g,h)=
 \exp\bigl(2\pi i((1-w)^{-1}g,h)/M\bigr),\qquad g,h\in K.
\end{equation}
The inverse is taken on the rational root plane. It carries
$Q$ isomorphically onto $P$, so this expression descends to a
perfect pairing for every $M$, including $3\mid M$.
Again $\chi_\delta|_S$ corresponds to $g=(1-w)\delta$.
The free orbit has $S=0$.

Let $E_w$ be the invariant part of the single matrix algebra
$\mathsf N_w\mathsf N_w^*$ under $S_w$. Evaluation at the
representative identifies a $\chi_\delta$-eigenobject on the
whole orbit with the $\chi_\delta|_{S_w}$-eigenobject there.
Indeed all its other components are determined by translation,
and precisely this stabilizer condition makes the prescription
independent of the translating element. Multiplication by the
$U_g$ channel identifies $U_g E_w$ with the corresponding
eigenobject, with inverse given by the $U_{-g}$ channel after
scalar normalization. Perfectness gives (1), and
\[
 \mathsf T_\delta=\bigoplus_{w\in W} U_{(1-w)\delta} E_w .
\]
Multiplying by $U_{-\delta}$ gives (2) for $\gamma=-\delta$.
At $\delta=0$ the orbit summands are ideals with componentwise
multiplication. The algebra $F(A)$ is separable by tensoriality
of $F$, so the regular right module is semisimple. Each ideal
has endomorphism space $\Hom(\one,E_w)$ of dimension one and
is therefore minimal. The dimension sum follows from
$\FPdim F(A)=P_{S_3}(t)$. Finally $S_{s_\alpha}$ fixes every
simple of $\mathcal B_\alpha$, giving (3).
\end{proof}

The decomposition of $A\otimes A$ relates the dimensions
on the two cycle orbits to those on the three reflection
orbits. The character values give a second relation which
distinguishes the noncommutative blocks.

\begin{lemma}\label{lem:N3CN}
Assume $M\ge2$. Let $\mathsf C\in\mathcal C_1\cup\mathcal C_2$ and $\mathsf N_s\in\mathcal B_\alpha$.  There are root lines $K_0\ne K_0'$ in $K$ and objects $\mathsf P,\mathsf P'$ fixed by $K_0$, respectively $K_0'$, with $\mathsf C\otimes_A\mathsf N_s\cong\bigoplus_{h\in K/K_0}U_h\otimes_A\mathsf P$ and $\mathsf N_s\otimes_A\mathsf C\cong\bigoplus_{h\in K/K_0'}U_h\otimes_A\mathsf P'$.
\end{lemma}

\begin{proof}
Put $g\in Z_\alpha$. On $\mathsf C\mathsf N_s$ compare
absorption on $\mathsf C$ with absorption on $\mathsf N_s$
after passing $U_g$ through $\mathsf C$. Their ratio is an
endomorphism $\beta_g$ of the product. After rescaling it is
a representation of $Z_\alpha$ since its multiplier is a
cyclic coboundary. Use the analogous construction on the
reversed product. For $h\in K$ the absorption on $\mathsf C$
permutes the eigenspaces. Moving the $h$-absorption past
the $g$-absorption by the defining equation for $\psi$ gives
translation of the character by $\psi^{\mathsf C}(h,-)$ on
the first product and by $\psi^{\mathsf C}(-,h)$ on the
reverse, up to inverting the character if the ratio is
reversed. Their kernels are
\[
 K_0=\{h:\psi^{\mathsf C}(h,Z_\alpha)=1\},\qquad
 K'_0=\{h:\psi^{\mathsf C}(Z_\alpha,h)=1\}.
\]
For $w=s_\alpha s_\beta$ these are $Z_{\alpha+\beta}$ and
$Z_\beta$, by \eqref{eq:N3psi}. For the opposite cycle they
are interchanged. For the third root the identical calculation
in the basis $\alpha,\beta$ gives the other two lines.
Both actions are transitive on the characters because the
pairing is perfect and every line is a direct summand.
Taking the trivial eigenspaces gives the asserted decompositions.
\end{proof}

\begin{theorem}\label{thm:N3noncomm}
For every $M\ge1$, $K_0(\cR_A)$ is not commutative. Each
$W$-fixed lattice restriction has multiplicities $1,1,2$; in
particular, writing $o$ for the positive simple,
\[
 U_0|_V\cong V\oplus o\oplus2Y,
 \qquad
 \End_V(U_0)\cong\C\oplus\C\oplus\operatorname{Mat}_2(\C),
\]
with $V,o,Y$ simple and pairwise non-isomorphic.
\end{theorem}
\begin{proof}
The identity-sector block at a fixed coset is $H_3(t)$
by Theorem~\ref{thm:identitysector}(1). Since $t>1$, this
semisimple algebra has irreducible dimensions $1,1,2$ and
contains a $2\times2$ matrix block. The full complexified
fusion ring is therefore noncommutative. The induced-unit
identification gives the stated multiplicities, with $V$ and
$o$ identified by their sign and trivial Young labels as in
Corollary~\ref{cor:lattice-characters}.
\end{proof}

\begin{proposition}\label{prop:N3codeg}
Let $\delta$ have stabilizer $\langle s_\alpha\rangle$. Write $X^\pm_\delta=X_\pm$
for the two constituents of $U_\delta|_V$ in Theorem~\ref{thm:N3char}. Index the
characters $\varphi^\pm_\delta$ of Proposition~\ref{prop:N3K0C} by the
corresponding pairs $(\delta,X^\pm_\delta)$, and use $x_\pm,\hat n(\delta)$ as in
part~(3) of that proposition. For the categorical dimensions in $\cR$,
\[
 \frac{\dim X^\pm_\delta}{\dim A}=\frac M{M+x_\pm^2},\qquad\frac{\dim X^+_\delta\dim X^-_\delta}{(\dim A)^2}=\frac M{4M+|\hat n(\delta)|^2}.
\]
The following are equivalent: $|\hat n(\delta)|=M$. The two ratios are $\frac1{1+t}$, $\frac t{1+t}$. The product is $\frac1{M+4}$.
\end{proposition}

\begin{proof}
The formal codegree of $\varphi^\pm_\delta$ is $\sum_{\mathsf N}|\varphi^\pm_\delta(\mathsf N)|^2=3M^2+3Mx_\pm^2$, and by \cite[Theorem~2.13]{h3-Ostrik} it equals $\dim\cR_A/\dim(X^\pm_\delta\boxtimes U_{-\delta})$ with $\dim\cR_A=3M^2\dim A$.  The rest follows from $x_\pm^2=M+|\hat n|x_\pm$ and $x_+x_-=-M$. If $|\hat n|=M$ then $x_+^2=Mt$, $x_-^2=M/t$.

\end{proof}

\begin{corollary}\label{cor:N3nearmult}
Fix a root $\alpha$ and suppose $\dim X^+_\delta\dim X^-_\delta=(\dim A)^2/(M+4)$ for every $\delta$ with stabilizer $\langle s_\alpha\rangle$.  Write $n=Me$ as in Theorem~\ref{thm:N3AA}(3), $e\colon P/MQ/Z_\alpha\to\Z_{\ge0}$.  Then either $e$ is the indicator function of a point, so that $\mathsf N_0\otimes_A\mathsf N_0^*$ contains exactly one element of $\mathcal B_\alpha$, with multiplicity $M$, or $E:=\sum_je_j\ge M-1$ and $d_\alpha>M(M-1)$.
\end{corollary}

\begin{proof}
If $M=1$ the second alternative follows immediately from
$d_\alpha>0$. Suppose $M\ge2$, so there are characters with
stabilizer of order two.
By Proposition~\ref{prop:N3codeg}, $|\hat e(\delta)|=1$ at the $3M-3$ characters $\delta\in H_\alpha$ with stabilizer of order two, and $|\hat e|\le E$ at the three $W$-fixed characters.  Parseval on $P/MQ/Z_\alpha$ gives $3M\sum e_j^2\le3M-3+3E^2$, and $\sum e_j^2\ge E\ge1$, so $(E-1)(E-M+1)\ge0$.  If $E>1$ then $d_\alpha^2=M\FPdim E_{s_\alpha}\ge M(1+Ed_\alpha)$.
\end{proof}

\begin{proposition}[Galois action on the constituents of $A$]\label{prop:N3Galois}
Let $A_1$ be the set of simple $V$-modules occurring in $A$ with multiplicity one, $o\subset A$ the module of minimal weight, $\Gamma$ the Galois group of the field of the entries of $S^\cR$, acting by $\sigma(S_{XY})=\varepsilon_\sigma(X)S_{\sigma X,Y}$, and $\Pi_\pm=P_{S_3}(t^{\pm1})$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $V,o\in A_1$, and $\Gamma$ preserves $A_1$.
\item There is $\sigma_0\in\Gamma$ with $\sigma_0\sqrt{M(M+4)}=-\sqrt{M(M+4)}$; for every such $\sigma_0$, $\sigma_0(V)\ne V$ and $\FPdim\sigma_0(V)=\Pi_+/\Pi_-=t^3$.
\item $A_1=\{V,o\}$, $\sigma_0$ exchanges $V$ and $o$, and $\FPdim Y=\sigma_0(\dim Y)$ for every simple $Y\in\cR$.  Consequently $\FPdim o=t^3$, $\dim A=\Pi_-$, and for every $\delta$ with stabilizer of order two, $\dim X^-_\delta/\dim A=t/(1+t)$, $\dim X^+_\delta/\dim A=1/(1+t)$ and $|\hat n(\delta)|=M$.
\end{enumerate}
\end{proposition}

\begin{proof}
Corollary~\ref{cor:lattice-characters} gives $A_1=\{V,o\}$.
By Corollary~\ref{cor:unsigned-positive}, every simple
Frobenius--Perron dimension lies in $\Q(t)$, and its
nontrivial quadratic conjugate is its categorical dimension.
The normalized $S$-rows of $V$ and $o$ are precisely these
two dimension characters. Thus every Galois automorphism
fixing $t$ fixes both labels, and every one reversing $t$
exchanges them: equality of their normalized rows determines
the label because $S$ is invertible. This proves (1) and the
exchange assertion without a finite check of free cosets.

The dimension formulas give
$\FPdim o=\Pi_+/\Pi_-=t^3\notin\Q$, so the modular field contains
$\Q(t)$ and its nontrivial automorphism extends to that
Galois field. Hence the automorphisms in (2) exist. Applying
the quadratic conjugation to $\FPdim A=\Pi_+$ and to the wall
ratios of Corollary~\ref{cor:N3charFP} gives all remaining
dimension formulas. Proposition~\ref{prop:N3codeg} then gives
$|\hat n(\delta)|=M$.
\end{proof}

\begin{lemma}\label{lem:N3types}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\psi^{\mathsf N^*}(g,h)=\psi^{\mathsf N}(h,g)$; duality exchanges $\mathcal C_1$ and $\mathcal C_2$, whose elements have a common dimension $d_C$.
\item Let $\mathsf C,\mathsf C'\in\mathcal C_1\cup\mathcal C_2$.  If they lie in the same orbit, $\mathsf C\otimes_A\mathsf C'\cong\Xi^{\oplus M}$ with $\Xi$ fixed by $K$. Otherwise $\mathsf C\otimes_A\mathsf C'\cong\bigoplus_{k\in K}U_k\otimes_A\mathsf P$.
\item For roots $\alpha\ne\beta$ and $\mathsf N\in\mathcal B_\alpha$, $\mathsf N'\in\mathcal B_\beta$, the object $\mathsf N\otimes_A\mathsf N'$ is fixed by $K$ and contains no invertible object.
\item For $M\ge2$, in Lemma~\ref{lem:N3CN}, $K_0\ne Z_\alpha$ and $K_0'\ne Z_\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $M=1$, assertions (1)--(3) follow directly from the six permutation strata of the boundary ring in Corollary~\ref{cont:actualR2}. The charge group $K$ is then trivial. Assume $M\ge2$ for the following stabilizer calculation.
For (1), the maps $\varphi_g$ make $\mathsf N$ a module
over $\bigoplus_{g\in S}U_g$ with multiplication
$\mu_{g,h}$. By definition
$\mu_{h,g}=\psi^{\mathsf N}(g,h)\mu_{g,h}c_{h,g}$.
The dual is a module for $\mu'_{g,h}=\mu_{h,g}c_{g,h}$.
It follows that
\[
 \psi^{\mathsf N^*}(g,h)
 =\psi^{\mathsf N}(g,h)^{-1}b(g,h)^{-1}
 =\psi^{\mathsf N}(h,g).
\]
In \eqref{eq:N3psi} we have
$((1-w)^{-1}h,g)=((1-w^{-1})^{-1}g,h)$.
Transposition thus exchanges $c$ and $c^2$.

For (2) compare the two absorption maps as in the proof of Lemma~\ref{lem:N3CN}, now on $\mathsf C\otimes_A\mathsf C^{\prime}$ with $g\in K$. Write $\beta_g$ for their ratio, retaining its projective multiplier.
For $g,h\in K$ we find
\[
 \beta_h\beta_g\beta_h^{-1}
 =\psi^{\mathsf C'}(g,h)\psi^{\mathsf C}(h,g)^{-1}\beta_g .
\]
For opposite types the factor is one. The symmetric multiplier splits as in the proof of Theorem~\ref{h3:pivot:thm:central-rigidity}, so the character argument of Lemma~\ref{lem:N3CN} applies. For equal type $w$ it is
$\exp(\pm2\pi i((1+w)(1-w)^{-1}g,h)/M)$. Since $1+w=-w^2$
and $(1-w)^{-1}Q=P$, the form is unimodular on $Q$. The
factor is therefore a nondegenerate alternating bicharacter
of $K$. The operators $\beta_g$ span a copy of
$\operatorname{Mat}_M(\C)$, giving
$\mathsf C\otimes_A\mathsf C'\cong\Xi^{\oplus M}$.

For (3), $Z_\alpha+Z_\beta=K$ fixes
$\mathsf N\otimes_A\mathsf N'$. Duality preserves stabilizers,
so $\mathsf N'\not\cong U_\delta\otimes_A\mathsf N^*$.
This excludes invertible summands by rigidity.

Finally, for (4) put $v=(1-w)^{-1}\alpha$. Then
$(v,\alpha)=|v|^2-(v,wv)=\frac32|v|^2=1$, whence
$\psi^{\mathsf C}(\alpha,\alpha)\ne1$ for $M\ge2$.
\end{proof}

\begin{lemma}\label{lem:N3Qt}
The Frobenius--Perron dimensions of all simple objects of
$\cR$ and $\cR_A$ lie in $\Q(t)$. Quadratic conjugation
$t\mapsto t^{-1}$ sends them to their respective categorical
dimensions. In particular, for an $A$-module $\mathsf N$,
\[
 \sigma\bigl(\FPdim_{\cR_A}\mathsf N\bigr)
 =\dim_{\cR_A}\mathsf N
 =\frac{\dim_{\cR}(\operatorname{Res}\mathsf N)}{\dim_{\cR}A}.
\]
For each root $d_\alpha\ge t-1$, and $d_C\ge M$.
\end{lemma}
\begin{proof}
The assertion for $\cR$ is
Corollary~\ref{cor:unsigned-positive}. Divide the underlying
dimensions of an $A$-module by $\FPdim A=\Pi_+$ and
$\dim A=\Pi_-$ respectively to obtain the boundary assertion.
The lower bounds follow either from the dimension
formula of Corollary~\ref{cont:actualR2} and Theorem~\ref{thm:RM},
or from the root character and the $M^2$ invertibles in
$\mathsf C\otimes_A\mathsf C^*$.
\end{proof}

\begin{theorem}[Frobenius--Perron dimensions]\label{thm:N3FP}
For every $M\ge1$, the two simple roots $\alpha,\beta$ have
$d_\alpha=d_\beta=t-1$, the third positive root
$\theta=\alpha+\beta$ has $d_\theta=t(t-1)$, and $d_C=Mt$.
Consequently $\FPdim E_w$ is $t,t,t^3$ for the three
reflections and $t^2$ for either three-cycle.
\end{theorem}
\begin{proof}
The ring theorem and Theorem~\ref{thm:RM} give
$\FPdim b_{a,w}=M^{d(w)/2}t^{\ell(w)/2}$, where
$d(w)=3-\#\operatorname{cycles}(w)$. The three reflections
have lengths $1,1,3$ and $d(w)=1$, while the three-cycles
have length two and $d(w)=2$. Using $(t-1)^2=Mt$ gives
the displayed dimensions. Divide their squares by the
stabilizer orders $M,M^2$ in Theorem~\ref{thm:N3AA}(1)
to obtain the dimensions of $E_w$.
\end{proof}

It remains to determine the multiplicities in the
longest reflection orbit. Passing to the quotient by
neutral charge translations gives their sum. The wall
characters determine the absolute values of the other
Fourier coefficients, which suffice by Parseval's identity.

Write $\alpha,\beta$ for the two simple roots and
$\theta=\alpha+\beta$. The half-braidings of the unit coming
from $J_a\boxtimes U_{Ma}$ in
Section~\ref{detail:paired-fundamental-grading} give the
$P/Q$-grading. Each $P/MQ$-orbit contains one $K$-orbit in
each degree since its stabilizer lies in $K=Q/MQ$.

\begin{theorem}[Fusion rules of $\cR_A$]\label{thm:N3fusion}
For every $M\ge1$, with the simple roots fixed as in Theorem~\ref{thm:N3FP}:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For $\gamma\in\{\alpha,\beta\}$ there is a unique self-dual $\rho_\gamma\in\mathcal B_\gamma$ with $E_{s_\gamma}=A\oplus\rho_\gamma$, and $\mathsf N\otimes_A\mathsf N^*\cong\bigoplus_{g\in Z_\gamma}U_g\oplus M\rho_\gamma$ for every $\mathsf N\in\mathcal B_\gamma$; so $Z_\gamma$ and $\rho_\gamma$ span a fusion subcategory with the near-group rules $\Z_M+M$.
\item $\rho_\alpha\otimes_A\rho_\beta$ and $\rho_\beta\otimes_A\rho_\alpha$ are simple, dual to each other, and lie in different orbits $\mathcal C_1$, $\mathcal C_2$.
\item $\rho_\alpha\rho_\beta\rho_\alpha\cong\rho_\beta\rho_\alpha\rho_\beta\cong\Theta$, the sum of the $M$ elements of the $K$-orbit of degree $0$ in $\mathcal B_\theta$.
\item In the complexified quotient by $[U_k]=1$ for $k\in K$,
the degree-zero algebra is generated by the images $x_\alpha,x_\beta$
of the two roots, with relations $x^2=M+Mx$ and
$x_\alpha x_\beta x_\alpha=x_\beta x_\alpha x_\beta$.
Writing $T_\gamma=x_\gamma/\sqrt M$ identifies it with the
Hecke algebra of $S_3$ in the normalization $T^2=1+\sqrt M T$.
The orbit basis is
\[
 1,\ x_\alpha,\ x_\beta,\ x_\alpha x_\beta,\ x_\beta x_\alpha,\
 M^{-1}x_\alpha x_\beta x_\alpha .
\]
\item $E_{s_\theta}$ is the sum of $A$, one element of degree $0$ from each of $\mathcal B_\alpha,\mathcal B_\beta,\mathcal C_1,\mathcal C_2$, and the elements of the $K$-orbit of degree $0$ in $\mathcal B_\theta$, one with multiplicity two and the others with multiplicity one.
\end{enumerate}
\end{theorem}

\begin{proof}
Use the marked ring of Corollary~\ref{cont:actualR2}.
For a simple root the square is the sum of its line of
invertibles and $M$ copies of the generator. In
Theorem~\ref{thm:N3AA}(1) all summands are positive and the
line fixes that generator. Thus $E_{s_\gamma}=A\oplus\rho_\gamma$
with a uniquely specified nonunit summand. The two length-two
words are simple in the distinct cycle strata and duality
reverses the word. Appending the remaining letter to either
word splits the cycle. The length-additive multiplication rule
then gives each of the $M$ degree-zero translates over $s_\theta$
once, proving (1)--(3).

The quotient by charge translations has a basis indexed by
$K$-orbits, with six in degree zero. Parts (1) and (3) give the
quadratic and braid relations. They reduce all monomials to
the six displayed classes, which are independent in the
quotient. This proves (4). Over $\Z$ the last orbit class
exists integrally, but division by $M$ in this generating
presentation requires a change of scalars.

Put $b_\theta=[\Theta]/M$ in the quotient. Part (1) of
Theorem~\ref{thm:N3AA} gives
$[\Theta]^2=M^3[E_{s_\theta}]$, by summing over the translates
of a representative and its dual. Expanding the Hecke square
using (4) yields
\[
 [E_{s_\theta}]=1+x_\alpha+x_\beta+
 x_\alpha x_\beta+x_\beta x_\alpha+(M+1)b_\theta .
\]
The whole object has degree zero since it is a summand of
$\mathsf N_{s_\theta}\mathsf N_{s_\theta}^*$. Let $e_j$ be
its multiplicities on the degree-zero $\theta$-orbit,
indexed by $K/Z_\theta$. Their sum is $M+1$. Each nontrivial
character of this quotient extends to $P/MQ$ and the extension
has stabilizer exactly $\langle s_\theta\rangle$, since
triviality on another root line would imply triviality on $K$.
Theorem~\ref{thm:N3AA}(3) and Proposition~\ref{prop:N3Galois}(3)
therefore give $|\widehat e|=1$ at all these characters.
Parseval gives
\[
 M\sum_j e_j^2=(M+1)^2+M-1,\qquad
 \sum_j e_j(e_j-1)=2 .
\]
There is one double occurrence, and the sum forces all other
entries to be one. The argument includes $M=1$.
\end{proof}

\Needspace{15\baselineskip}
Return to arbitrary $N\ge2$ and $M\ge1$, with $r=N-1$, $k=M+2$,
$\cR=\Rep(V_{N,k})$, $A=V_{\sqrt M Q}|_{V_{N,k}}$ and $\mathcal B=\cR_A$. The two
uses of the lattice inclusion come together in the
centre equivalence. The local modules give the pointed factor
$\cP_{M,r}^{\rev}$ in $Z(\mathcal B)$. On forgetting the
half-braiding, the multiplicity of $b$ in the restriction of
$(X,g)$ is $n_X(b\otimes U_{-g})$. Thus the free images of the
$V_{N,k}$-modules and their charge translates account for all
the simple representations of the tube algebra.

One can now ask when $\cR$ itself is a Drinfeld centre.
Since $[\cR]=[\cP_{M,r}]$ in the Witt group, the question
reduces to the discriminant form $(G,q_M)$. Here it is the
self-braiding $q_M$ that matters, whereas the ribbon twist is
$q_Md_\rho$. Part~III shows that $\cR$ is braided equivalent
to a Drinfeld centre precisely when $N$ is an odd square,
independently of $M$ (Theorem~\ref{thm:witt}).

At mass one the centralizer of the simple currents is already
a centre, namely $Z(\cF^-_r)$. The lattice algebra is
Lagrangian in it. Which other sums of simples admit such a
multiplication? By Proposition~\ref{prop:lagrangian}, the Lagrangian algebras in this centre correspond
to the indecomposable module categories over $\cF^-_r$.
Thus the associativity maps of the boundary enter the
classification of boundary conditions.

\clearpage
\phantomsection
\end{document}